\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage{mathtools,amssymb,mathrsfs}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont,beginpenalty=10000}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}
\title[The Brou\'e--Digne--Michel conjectures]
{The Brou\'e--Digne--Michel conjectures}
\date{}
\begin{document}
\begin{abstract}
Let $p$ and $\ell$ be distinct primes and let $\mathbf{G}$ be a connected reductive group over an algebraic closure of $\mathbb{F}_p$ with a Steinberg endomorphism $F$. In 1990 Brou\'e suggested that some of the derived equivalences predicted by his abelian defect group conjecture for $\mathbf{G}^F$ could be obtained from the cohomology of Deligne--Lusztig varieties. In 1997 Brou\'e and Michel considered the varieties associated with roots of the full twist in the braid group of the Weyl group. They conjectured that the ordinary $\ell$-adic cohomology groups of such a variety in distinct degrees have no common constituent as $\mathbf{G}^F$-modules, and that the algebra of $\mathbf{G}^F$-endomorphisms of the total cohomology is a specialisation of a cyclotomic Hecke algebra of a complex reflection group. In 2006 Digne and Michel stated precise forms of these conjectures for cohomology with compact support, together with conjectures on cyclic conjugacy of these roots and on their centralisers in the braid group. In 2014 they extended their conjectures to parabolic Deligne--Lusztig varieties. Their paper of 2006 also contains a conjecture for the full twist specifying which irreducible character of the Hecke algebra corresponds to each constituent of the principal series. This preprint proposes a proof of all these conjectures of Digne and Michel. By Poincar\'e duality the proposed proof also covers the two conjectures of Brou\'e and Michel stated above. The preprint also proposes a proof that the cohomological degree attached to each irreducible character of the reflection group is independent of $(\mathbf{G},F)$ once the Coxeter system, its automorphism and the periodic element are fixed.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\setcounter{tocdepth}{2}

\section{Introduction}

Let $p$ be a prime, let $\mathbf{G}$ be a connected reductive group over an algebraic closure of $\mathbb{F}_p$, and let $F$ be an isogeny of $\mathbf{G}$ such that $F^\delta$ is a split Frobenius endomorphism for $\mathbb{F}_{q^\delta}$, where $\delta\ge1$ is an integer and $q>1$ is a real number. The groups $G=\mathbf{G}^F$ are the finite groups of Lie type, and the Suzuki and Ree groups are included. Let $W$ be the Weyl group of $\mathbf{G}$ and let $\ell\ne p$ be a prime. Deligne and Lusztig~\cite{DL76} constructed representations of $G$ on the $\ell$-adic cohomology of varieties attached to the elements of $W$. In its usual formulation the abelian defect group conjecture of Brou\'e~\cite[Question~6.2]{Broue90} asserts that a block of $G$ with an abelian defect group is derived equivalent to its Brauer correspondent. For finite reductive groups Brou\'e~\cite[R\^eves~1 and~2]{Broue90} proposed to obtain such equivalences in certain cases from the cohomology with compact support of Deligne--Lusztig varieties.

Brou\'e and Michel~\cite{BM97} studied the resulting questions about unipotent characters for varieties associated with roots of the full twist in the braid group of $W$. In~\cite[Conjectures~5.7]{BM97} they conjectured that the ordinary cohomology groups of each such variety in different degrees have no common constituent and that the endomorphism algebra of its cohomology is a specialisation of a cyclotomic Hecke algebra. Digne and Michel~\cite[Conjectures~2.1--2.6]{DM06} stated a precise form of these conjectures for cohomology with compact support and in~\cite[Conjectures~8.9 and~9.1]{DM14} extended them to varieties of parabolic subgroups. The two lists also include conjectures on cyclic conjugacy of periodic elements and on their centralisers in braid groups. For a nontrivial automorphism $\phi$ of the Coxeter system Digne and Michel also conjectured cyclic conjugacy for elements of the same period~\cite[Section~5.1, p.~159]{DM14}. For the full twist they conjectured the precise correspondence between principal series characters and characters of the Hecke algebra~\cite[Conjecture~7.3]{DM06}. We propose a proof of all these conjectures with the conventions in Remark~\ref{s5:comparison}.

The varieties are smooth. In Section~\ref{s6:ordsec} we use Poincar\'e duality to deduce the assertions of Brou\'e and Michel on disjointness and on the endomorphism algebra for ordinary cohomology. The simple modules of the specialised Hecke algebra can be labelled by the irreducible characters of the complex reflection group so that the degree in which each occurs is independent of $q$, as conjectured in~\cite[Conjectures~5.7(4)]{BM97}. By Theorem~\ref{thm:end}\textup{(iii)} the alternating trace on cohomology with compact support is a nonzero multiple of the specialisation of the canonical symmetrising trace. For inverse images on ordinary cohomology Proposition~\ref{s6:ordinary}\textup{(iii)} gives a different formula. An example in type~$\mathsf{A}_1$ shows that the formula conjectured for this action in~\cite[Conjectures~5.7(3)(b)]{BM97} can fail.

\subsection{Periodic elements}

We fix an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ and an $F$-stable Borel subgroup $\mathbf{B}$ containing $\mathbf{T}$. Let $(W,S)$ be the corresponding Coxeter system, let $\phi$ be the automorphism of $(W,S)$ induced by $F$, and let $B$ be the braid group of $W$ with its monoid $B^+$ of positive braids. For $w\in W$ let $\mathbf{w}\in B^+$ be the lift of $w$ whose length is the length of $w$. The image of $u\in B$ in $W$ is denoted by $\overline{u}$. The automorphism of $B$ induced by $\phi$ is also denoted by $\phi$. For $I\subseteq S$ let $W_I$ be the subgroup of $W$ generated by $I$, let $w_I$ be its longest element, and let $B_I^+$ be the submonoid of $B^+$ generated by the elements $\mathbf{s}$ with $s\in I$. Let $w_0=w_S$. The \emph{full twist} is $\boldsymbol{\pi}=\mathbf{w}_0^2$, and we write $\boldsymbol{\pi}_I=\mathbf{w}_I^2$ and $\Pi_I=\boldsymbol{\pi}\boldsymbol{\pi}_I^{-1}$.

Let $I,J\subseteq S$. A \emph{ribbon} $u\colon I\to J$ is an element $u\in B^+$ such that $u^{-1}\{\mathbf{s}\mid s\in I\}u=\{\mathbf{s}\mid s\in J\}$ and no element $\mathbf{s}$ with $s\in I$ divides $u$ on the left. Let $d$ and $k$ be positive integers and let $b\colon I\to\phi(I)$ be a ribbon. We say that $b\phi$ is \emph{$(d,2k)$-periodic} at $I$ if
\begin{equation*}
 (b\phi)^d=\Pi_I^k\,\phi^d
\end{equation*}
in the semidirect product of $B$ with the group generated by $\phi$. A $(d,2k)$-periodic element $b\phi$ at $I$ is \emph{extendable} if there are a proper subset $J$ of $I$ and an element $v\in B_I^+$ such that $vb$ is a ribbon $J\to\phi(J)$ and $vb\phi$ is $(d,2k)$-periodic at $J$. Otherwise it is \emph{non-extendable}. If $I=\varnothing$, then every element of $B^+$ is a ribbon $\varnothing\to\varnothing$. An element $b\phi$ with $b\in B^+$ and $(b\phi)^d=\boldsymbol{\pi}^k\phi^d$ is called a \emph{$d$th root} of $\boldsymbol{\pi}^k$, even if $\phi^d\ne1$. Every such root is non-extendable at $\varnothing$.

Let $b=uv$ with ribbons $u\colon I\to J$ and $v\colon J\to\phi(I)$. Then $v\phi(u)$ is a ribbon $J\to\phi(J)$, and $v\phi(u)\phi=u^{-1}(b\phi)u$. We say that $v\phi(u)\phi$ at $J$ is obtained from $b\phi$ at $I$ by the \emph{cyclic conjugation} by $u$. If $b\phi$ is $(d,2k)$-periodic and $\phi^d(u)=u$, then $v\phi(u)\phi$ is also $(d,2k)$-periodic.

Let $E$ be the complexification of the reflection representation of $W$, on which $\phi$ acts by a permutation of the simple roots of norm $1$. For a non-extendable $(d,2k)$-periodic element $b\phi$ at $I$ let
\begin{equation*}
 \zeta=\exp(2\pi ik/d),\qquad V=\ker(\overline{b}\phi-\zeta)\subseteq E,\qquad C=N_W(V)/W_I .
\end{equation*}
By a theorem of Digne and Michel~\cite[Theorem~8.3 and Lemma~8.6]{DM14}, the group $W_I$ is the pointwise stabiliser of $V$ in $W$, and $V$ is maximal among the eigenspaces for $\zeta$ of the elements of $W\phi$. Each coset of $W_I$ in $N_W(V)$ contains exactly one element that permutes the simple roots of $W_I$. These elements form a subgroup of $W$, and we also write $C$ for this subgroup. The group $C$ acts faithfully on $V$ as a complex reflection group by a theorem of Lehrer and Springer~\cite[Theorem~5.1]{LSfirst}, see Lemma~\ref{s2:springer}. Let $V^{\mathrm{reg}}$ be the complement in $V$ of the reflecting hyperplanes of $C$. The \emph{braid group} of $C$ is the fundamental group $B(C)=\pi_1(V^{\mathrm{reg}}/C)$. These definitions involve $\mathbf{G}$ and $F$ only through $(W,S)$ and $\phi$, and we also use them for arbitrary finite Coxeter systems with an automorphism.

\begin{theorem}\label{thm:conj}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, let $B$ be the braid group of $W$ with the induced automorphism $\phi$, and let $E$ be the complexification of the reflection representation of $W$, on which $\phi$ permutes the simple roots of norm $1$. For positive integers $d$ and $k$ and a subset $I$ of $S$ let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is a non-extendable $(d,2k)$-periodic element at $I$. With $W_I=\langle I\rangle$ and $\overline{b}$ the image of $b$ in $W$, let $V=\ker(\overline{b}\phi-\exp(2\pi ik/d))\subseteq E$ and $C=N_W(V)/W_I$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $I'\subseteq S$, and let $b'\colon I'\to\phi(I')$ be a ribbon such that $b'\phi$ is a non-extendable $(d,2k)$-periodic element at $I'$. Then $b\phi$ is obtained from $b'\phi$ by a finite sequence of cyclic conjugations through non-extendable $(d,2k)$-periodic elements.
\item The subgroup of $B$ generated by all ribbons $u\colon I\to I$ with $ub=b\phi(u)$ is isomorphic to the braid group $B(C)$ of the complex reflection group $C$.
\end{enumerate}
\end{theorem}

We denote the subgroup in Theorem~\ref{thm:conj}\textup{(ii)} by $C_{\mathcal{C}}(b\phi)$, where the centraliser is taken in the groupoid $\mathcal{C}$ of Section~\ref{s2:ribbons}. We use the isomorphism $B(C)\to C_{\mathcal{C}}(b\phi)$ of Theorem~\ref{s2:conjthm}\textup{(ii)} for a choice of base point.

\subsection{Cohomology}

Let $b\colon I\to\phi(I)$ be a ribbon. Digne and Michel~\cite[Definitions~7.5 and~7.6]{DM14} defined the variety $X(I,b\phi)$. We choose a factorisation $b=\mathbf{w}_1\mathbf{w}_2\cdots\mathbf{w}_r$ into ribbons $\mathbf{w}_j\colon I_{j-1}\to I_j$ with $r\ge1$, $w_j\in W$, $I_0=I$ and $I_r=\phi(I)$. Such a factorisation exists by Lemma~\ref{s2:ribbonlemma}\textup{(iv)} if $b\ne1$. If $b=1$, then we take $r=1$ and $w_1=1$. The points of $X(I,b\phi)$ are the sequences $(\mathbf{P}_0,\mathbf{P}_1,\dots,\mathbf{P}_r)$ of parabolic subgroups of $\mathbf{G}$ such that $\mathbf{P}_j$ has type $I_j$, such that $\mathbf{P}_{j-1}$ and $\mathbf{P}_j$ are in relative position $w_j$ for $1\le j\le r$, and such that $\mathbf{P}_r=F(\mathbf{P}_0)$. Another factorisation of $b$ leads to a variety which is canonically isomorphic to this one. The group $G$ acts on $X(I,b\phi)$ by conjugation. If $I=\varnothing$ and $b=\mathbf{w}$ with $w\in W$, then $X(I,b\phi)$ is the Deligne--Lusztig variety attached to $w$.

For $0\le j\le r$ let $u=\mathbf{w}_1\cdots\mathbf{w}_j$ and $v=\mathbf{w}_{j+1}\cdots\mathbf{w}_r$, with empty products equal to $1$. Then
\begin{equation*}
 D_u(\mathbf{P}_0,\dots,\mathbf{P}_r)=(\mathbf{P}_j,\dots,\mathbf{P}_r,F(\mathbf{P}_1),\dots,F(\mathbf{P}_j))
\end{equation*}
defines a morphism from $X(I,b\phi)$ to $X(I_j,v\phi(u)\phi)$. It commutes with $G$ and induces isomorphisms on cohomology. Suppose that $b\phi$ is a non-extendable $(d,2k)$-periodic element at $I$. By Theorem~\ref{s2:conjthm}\textup{(i)} every ribbon in $C_{\mathcal{C}}(b\phi)$ is a product of ribbons that define successive cyclic conjugations from $b\phi$ to itself. The inverse images under the corresponding morphisms define an action of $B(C)$ on the cohomology groups with compact support of $X(I,b\phi)$ which commutes with $G$. In Proposition~\ref{s3:action}\textup{(i)} we prove that this action is well defined. We write $D_u^*$ for the operator defined by $u\in B(C)$.

Let $K$ be an algebraic closure of $\mathbb{Q}_\ell$, and let $\overline{\mathbb{Q}}$ be the field of algebraic numbers. We fix an embedding of $\overline{\mathbb{Q}}$ in $K$. For a reflecting hyperplane $H$ of $C$ in $V$ let $e_H$ be the order of the pointwise stabiliser of $H$ in $C$. Let $a$ be a positive integer. For each $H$ and each integer $j$ with $0\le j<e_H$ let $n_{H,j}$ be a nonnegative integer which depends only on $j$ and on the $C$-orbit of $H$. For these integers let $\mathcal{H}_q(C)$ be the quotient of the group algebra $K[B(C)]$ by the relations
\begin{equation}\label{s1:relations}
 \prod_{j=0}^{e_H-1}\Bigl(\sigma-\exp\Bigl(\frac{2\pi ij}{e_H}\Bigr)\Bigl(\exp\Bigl(-\frac{2\pi ik}{ad}\Bigr)q^{1/a}\Bigr)^{n_{H,j}}\Bigr)=0
\end{equation}
for all $H$ and all braid reflections $\sigma\in B(C)$ around $H$, where $q^{1/a}$ is the positive root. The braid reflections around the hyperplanes in the $C$-orbit of $H$ are the generators of the monodromy around the image of $H$ in $V/C$, see Definition~\ref{s2:braidreflection} and Lemma~\ref{s2:reflections}\textup{(ii)}. If $q^{1/a}$ is replaced by $\exp(2\pi ik/(ad))$ in these relations, then they become $\sigma^{e_H}=1$, and the quotient is the group algebra of $C$ by~\cite[Proposition~2.18]{BMR98}. With an indeterminate in place of $q^{1/a}$ the relations define a cyclotomic Hecke algebra of $C$, and $\mathcal{H}_q(C)$ is a specialisation of it. Both algebras are specialisations of the generic Hecke algebra of $C$. The generic Hecke algebra has a \emph{canonical symmetrising trace}. Among the symmetrising forms it is determined by two conditions of Brou\'e, Malle and Michel~\cite[2.1(1)]{BMM99}, see Section~\ref{s5:formsec}. Its existence is a theorem of Chavli, Chlouveraki, Pfeiffer and Psaromiligkos~\cite[Theorem~1.2]{CCPP26}. The value of a linear form on $\mathcal{H}_q(C)$ at the image of $u\in B(C)$ is called its value at $u$.

\begin{theorem}\label{thm:end}
Let $p$ and $\ell$ be distinct primes, let $\mathbf{G}$ be a connected reductive group over an algebraic closure of $\mathbb{F}_p$, and let $K$ be an algebraic closure of $\mathbb{Q}_\ell$ with an embedding of $\overline{\mathbb{Q}}$. Suppose that $F$ is an isogeny of $\mathbf{G}$ such that $F^\delta$ is a split Frobenius endomorphism for $\mathbb{F}_{q^\delta}$ with an integer $\delta\ge1$ and a real number $q>1$. Let $G=\mathbf{G}^F$ and let $(W,S)$ be the Coxeter system of $\mathbf{G}$ with the automorphism $\phi$ induced by $F$. Let $B$ be the braid group of $W$ and let $E$ be the complexification of the reflection representation of $W$, on which $\phi$ permutes the simple roots of norm $1$. For positive integers $d$ and $k$ and a subset $I$ of $S$ let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is a non-extendable $(d,2k)$-periodic element at $I$. With $W_I=\langle I\rangle$ and $\overline{b}$ the image of $b$ in $W$, let $V=\ker(\overline{b}\phi-\exp(2\pi ik/d))\subseteq E$ and $C=N_W(V)/W_I$. For the parabolic Deligne--Lusztig variety $X=X(I,b\phi)$ with $G$ acting by conjugation let the braid group $B(C)$ act on $\bigoplus_n\mathrm{H}_c^n(X,K)$ via an isomorphism $B(C)\cong C_{\mathcal{C}}(b\phi)$ as in Theorem~\textup{\ref{s2:conjthm}(ii)} and the action of Proposition~\textup{\ref{s3:action}(i)}. For $u\in B(C)$ let $D_u^*$ be the corresponding operator. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For distinct integers $n$ and $n'$ the $KG$-modules $\mathrm{H}_c^n(X,K)$ and $\mathrm{H}_c^{n'}(X,K)$ have no common constituent.
\item Let $a$ be the least common multiple of the orders $e_H$ of the pointwise stabilisers in $C$ of the reflecting hyperplanes $H$ of $C$, with $a=1$ if $C=1$. Let $l\colon B\to\mathbb{Z}$ be the homomorphism which takes each standard generator to $1$. Then there are integers $n_{H,j}\ge0$ in~\eqref{s1:relations} for all $H$ and $0\le j<e_H$ with the following properties. Each $n_{H,j}$ depends only on $j$ and on the $C$-orbit of $H$. The map $u\mapsto D_u^*$ induces an isomorphism of $K$-algebras
\begin{equation*}
 \mathcal{H}_q(C)\ \xrightarrow{\ \sim\ }\ \operatorname{End}_{KG}\Bigl(\bigoplus_n\mathrm{H}_c^n(X,K)\Bigr)
\end{equation*}
where $\mathcal{H}_q(C)$ is the quotient of $K[B(C)]$ by the relations~\eqref{s1:relations}. We have $n_{H,j}\le a\,l(\sigma)$ for all $H$, all $j$ and all braid reflections $\sigma$ around $H$, where $l(\sigma)$ is the value of $l$ at the image of $\sigma$ in $C_{\mathcal{C}}(b\phi)$.
\item Let $P=\sum_n(-1)^n\dim\mathrm{H}_c^n(X,K)$, and let $\tau$ be the specialisation of the canonical symmetrising trace to the algebra $\mathcal{H}_q(C)$ for the integers in~\textup{(ii)}. Then $P\ne0$, and for all $u\in B(C)$ we have
\begin{equation*}
 \sum_n(-1)^n\operatorname{Tr}\bigl(D_u^*\mid\mathrm{H}_c^n(X,K)\bigr)=P\,\tau(u).
\end{equation*}
\end{enumerate}
\end{theorem}

With the conventions in Remark~\ref{s5:comparison}, Theorems~\ref{s2:conjthm} and~\ref{thm:end} give the conjectures of Digne and Michel~\cite[Conjectures~2.1--2.6]{DM06} and~\cite[Section~5.1, p.~159 and Conjectures~8.9 and~9.1]{DM14}. Theorem~\ref{thm:full} below gives their Conjecture~7.3 in~\cite{DM06}.

By Theorem~\ref{thm:end} for each simple $\mathcal{H}_q(C)$-module there is exactly one integer $n$ such that it occurs in $\mathrm{H}_c^n(X,K)$. Brou\'e and Michel~\cite[Conjectures~5.7(4)]{BM97} conjectured that for ordinary cohomology this degree is independent of $q$. By Proposition~\ref{s6:ordinary}\textup{(iv)} their assertion follows from the next theorem for cohomology with compact support.

\begin{theorem}\label{thm:degree}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$ and let $E$ be the complexification of the reflection representation of $W$, on which $\phi$ permutes the simple roots of norm $1$. For positive integers $d$ and $k$ and a subset $I$ of $S$ let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is a non-extendable $(d,2k)$-periodic element at $I$. With $W_I=\langle I\rangle$ and $\overline{b}$ the image of $b$ in $W$, let $V=\ker(\overline{b}\phi-\exp(2\pi ik/d))\subseteq E$ and $C=N_W(V)/W_I$. For each reflecting hyperplane $H$ of $C$ in $V$ let $e_H$ be the order of its pointwise stabiliser in $C$. Let $B(C)$ be the braid group of $C$ and let $y$ be an indeterminate. Then there are a positive integer $a$ and a family of nonnegative integers $n_{H,j}$ indexed by $H$ and $0\le j<e_H$ with the following properties. Each $n_{H,j}$ depends only on $j$ and on the $C$-orbit of $H$. Let $\mathscr{H}$ be the quotient of the group algebra of $B(C)$ over $\overline{\mathbb{Q}}[y,y^{-1}]$ by the relations~\eqref{s1:relations} with $y$ in place of $q^{1/a}$. Every irreducible character of $\mathscr{H}$ over an algebraic closure of $\overline{\mathbb{Q}}(y)$ has values in $\overline{\mathbb{Q}}[y,y^{-1}]$ on $\mathscr{H}$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $p,\ell,\mathbf{G},F,q,K$ and $G$ be as in Theorem~\textup{\ref{thm:end}}. Suppose that $\iota$ is an isomorphism from $(W,S)$ onto the Coxeter system of $\mathbf{G}$ that takes $\phi$ to the automorphism induced by $F$. Let $X=X(I,b\phi)$, where $I$ and $b$ now denote their images under $\iota$ and the induced isomorphism of braid groups, respectively. Let $G$ act on $X$ by conjugation and let $B(C)$ act on $\bigoplus_n\mathrm{H}_c^n(X,K)$ by the operators $D_u^*$ for $u\in B(C)$ as in Theorem~\textup{\ref{thm:end}}. For these integers $a$ and $n_{H,j}$ let $\mathcal{H}_q(C)$ be the quotient of $K[B(C)]$ by the relations~\eqref{s1:relations}. Then $u\mapsto D_u^*$ induces an isomorphism from $\mathcal{H}_q(C)$ onto $\operatorname{End}_{KG}\bigl(\bigoplus_n\mathrm{H}_c^n(X,K)\bigr)$.
\item Let $\chi$ be an irreducible character of $C$, and let $\widetilde{\chi}$ be the irreducible character of $\mathscr{H}$ with the specialisation $\chi$ at $y=\exp(2\pi ik/(ad))$. Then there is an integer $n_\chi$ such that, for all choices in~\textup{(i)} and all integers $n$, the simple module of $\mathcal{H}_q(C)$ whose character is the specialisation of $\widetilde{\chi}$ at $y=q^{1/a}$ occurs in $\mathrm{H}_c^n(X,K)$ if and only if $n=n_\chi$.
\end{enumerate}
\end{theorem}

If there is a pair $(\mathbf{G},F)$ as in Theorem~\ref{thm:degree}\textup{(i)}, then $n_\chi$ is unique. In Remark~\ref{s6:computation} we show how to compute $n_\chi$ from the character table of $C$ and from traces on the cohomology groups, modulo torsion, of a complex constructed from Soergel bimodules. For the varieties associated with unipotent blocks Craven~\cite[Conjecture~1.3]{Craven12} proposed a formula for the degree in which a unipotent character occurs in ordinary cohomology. We do not prove Craven's formula.

\subsection{The principal series}\label{s1:principal}

Let $C=W^\phi$. Its simple reflections are the longest elements $w_J$ of the parabolic subgroups $W_J$ for the orbits $J$ of $\phi$ in $S$. Write $l$ for length in $W$. For an indeterminate $v$ consider the Iwahori--Hecke algebra over $K[v,v^{-1}]$ with generators $T_{w_J}$, the braid relations of $C$ and the quadratic relations
\begin{equation*}
 (T_{w_J}-v^{2l(w_J)})(T_{w_J}+1)=0.
\end{equation*}
For $w\in C$ let $T_w$ be the product of the generators along a reduced expression of $w$ in $C$. These elements form a basis. Write $\mathcal{H}_q(C)$ for the algebra obtained by specialising $v$ to the positive square root of $q$.

The algebra over an algebraic closure of $K(v)$ is semisimple since at $v=1$ it specialises to $K[C]$. Its irreducible characters have values in $K[v]$ on the standard basis by~\cite[Section~3.1.20 and formula~$(*)$ on pp.~221--222]{GM20}, with $v^{l(w_J)}$ as square root of each parameter. By the deformation theorem each irreducible character $\chi$ of $C$ is the specialisation at $v=1$ of a unique such character $\widetilde{\chi}$. Write $\chi_q$ for its specialisation at $v=\sqrt q$. Replacing $v$ by $-v$ in the values of $\widetilde{\chi}$ on the standard basis gives another irreducible character since the parameters are unchanged. Denote its specialisation at $v=1$ by $\chi^\natural$.

Let $\mathcal{B}$ be the variety of Borel subgroups of $\mathbf{G}$. The permutation module $\mathcal{P}_G=K[\mathcal{B}^F]$ has commuting left actions of $G$ and $\mathcal{H}_q(C)$. The group $G$ acts by conjugation, and $T_w$ takes $\mathbf{B}'$ to the sum of all $\mathbf{B}''$ with $(\mathbf{B}'',\mathbf{B}')$ in relative position $w$. These operators form a basis of $\operatorname{End}_{KG}(\mathcal{P}_G)$~\cite[Proposition~5.3.2]{DMR07}. We pass from the right Hecke actions of~\cite[Section~5.3]{DMR07} to left actions by the anti-involution $T_w\mapsto T_{w^{-1}}$, which fixes each generator. Since the endomorphism algebra is split semisimple, specialisation at $v=\sqrt q$ also gives a bijection on irreducible characters. Writing square brackets for characters, we define the irreducible principal series characters $\rho_\chi$ of $G$ by
\begin{equation}\label{s1:flags}
 [\mathcal{P}_G]=\sum_{\chi\in\operatorname{Irr}(C)}\rho_\chi\otimes\chi_q .
\end{equation}

\Needspace{14\baselineskip}\begin{theorem}\label{thm:full}
Let $p$ and $\ell$ be distinct primes and let $K$ be an algebraic closure of $\mathbb{Q}_\ell$ with an embedding of $\overline{\mathbb{Q}}$. Let $\mathbf{G}$ be a connected reductive group over an algebraic closure of $\mathbb{F}_p$ and let $F$ be an isogeny of $\mathbf{G}$ such that $F^\delta$ is a split Frobenius endomorphism for $\mathbb{F}_{q^\delta}$ with an integer $\delta\ge1$ and a real number $q>1$. Write $G=\mathbf{G}^F$ and $C=W^\phi$, where $\phi$ is the automorphism induced by $F$ on the Coxeter system $(W,S)$ of $\mathbf{G}$. For the full twist $\boldsymbol{\pi}=\mathbf{w}_0^2$ let $X=X(\varnothing,\boldsymbol{\pi}\phi)$. On $\mathrm{H}_c^i(X,K)$ let $g\in G$ act by inverse image under conjugation by $g^{-1}$ and let the generator $T_{w_J}$ of $\mathcal{H}_q(C)$ act by $D_{\mathbf{w}_J}^*$ for each orbit $J$ of $\phi$ in $S$. Then these are commuting left actions. With $\rho_\chi$ as in~\eqref{s1:flags} and $\chi^\natural$ defined by the change of sign of $v$, we have the following equality of characters of $KG\otimes_K\mathcal{H}_q(C)$.
\begin{equation*}
 \sum_i(-1)^i[\mathrm{H}_c^i(X,K)]
    =\sum_{\chi\in\operatorname{Irr}(C)}\rho_\chi\otimes(\chi^\natural)_q .
\end{equation*}
\end{theorem}

The change of sign fixes all the labels except on orbits consisting of an odd number of components of type $\mathsf{E}_7$ or $\mathsf{E}_8$. In type $\mathsf{E}_7$ it interchanges the two characters of degree $512$. In type $\mathsf{E}_8$ it interchanges the two characters in each of two pairs of degree $4096$ described in Proposition~\ref{s7:sign}.

\subsection{Fixed points on universal coverings}

The proof of Theorem~\ref{thm:conj} uses a theorem on arrangements of hyperplanes. A finite arrangement of hyperplanes through $0$ in a Euclidean space is \emph{simplicial} if all its chambers are open simplicial cones.

\begin{theorem}\label{thm:fixed}
Let $\mathcal{A}$ be a finite simplicial arrangement of hyperplanes through $0$ in a Euclidean space $M_{\mathbb{R}}$, let $M=M_{\mathbb{R}}\otimes_{\mathbb{R}}\mathbb{C}$, let $M^{\mathrm{reg}}$ be the complement in $M$ of the complexified hyperplanes, and let $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$ be a universal covering. Let $T$ be a homeomorphism of $\widetilde{M}$ of finite order. Suppose that there are a real number $\vartheta$ and a linear isometry $g$ of $M_{\mathbb{R}}$ which permutes the hyperplanes in $\mathcal{A}$ such that $\varpi(T(y))=e^{-i\vartheta}g(\varpi(y))$ for all $y\in\widetilde{M}$, where the complex linear extension of $g$ to $M$ is also denoted by $g$. Then the set of fixed points of $T$ in $\widetilde{M}$ is nonempty and contractible.
\end{theorem}

If $T$ is the identity, then this is the theorem of Deligne~\cite{Deligne72} that $\widetilde{M}$ is contractible. For Theorem~\ref{thm:conj} we use the arrangement induced on the fixed space of $W_I$ by the reflecting hyperplanes of $W$ which do not contain this space. This arrangement is simplicial by Lemma~\ref{s2:chambers}\textup{(i)} and~\eqref{s2:cone}. The element $b\phi$ determines a homeomorphism $T$ as in Theorem~\ref{thm:fixed} with $\vartheta=2\pi k/d$. We deduce part~\textup{(i)} of Theorem~\ref{thm:conj} from the existence of a fixed point and part~\textup{(ii)} from the contractibility of the fixed point set.

\subsection{Outline of the proofs}

By cyclic conjugations we may assume that $b\phi$ is a rotation through $2\pi k/d$ in the sense of Definition~\ref{s2:rotdef}. We filter the endomorphism complex of $\mathrm{R}\Gamma_c(X(\varnothing,b\phi),\mathbb{Z}_\ell)$ over $\mathbb{Z}_\ell G$ by the relative position of two Borel subgroups. The variety $X(\varnothing,b\phi)$ is a finite \'etale cover of $X(I,b\phi)$. Thus over $K$ the cohomology with compact support of $X(I,b\phi)$ is a direct summand of that of the cover. The vanishing of the cohomology of the endomorphism complex in negative degrees implies Theorem~\ref{thm:end}\textup{(i)}. In degree $0$ the filtration yields a basis of the endomorphism algebra for $X(I,b\phi)$ consisting of operators $D_{u_z}^*$ for certain lifts $u_z$ of the elements $z$ of $C$.

To determine the relations among these operators we replace $F$ by $F^r$ and $b$ by $b\phi(b)\cdots\phi^{r-1}(b)$ for infinitely many primes $r\ne p$ with $r\equiv1\pmod{d\delta}$. We divide the alternating traces of powers of braid reflections by the Euler characteristic. In Proposition~\ref{s5:relations} we use divisibility properties of these quotients and bounds on the eigenvalues of the operators to obtain relations of the form~\eqref{s1:relations} with $q^{r/a}$ in place of $q^{1/a}$. We compare the resulting trace on the cyclotomic Hecke algebra with the canonical symmetrising trace. A congruence modulo $r$ for the alternating traces allows us to deduce the result for $F$.

For Theorem~\ref{thm:degree} we use complexes of Soergel bimodules and apply the theorem of Deligne~\cite[Th\'eor\`eme~1.6]{Deligne74} to the cohomology of smooth projective varieties.

In Section~\ref{s7:full} we use restriction to standard Levi subgroups as in~\cite[Lemma~7.5]{DM06} to prove Theorem~\ref{thm:full}. In type $\mathsf{E}_7$ we distinguish the two characters of degree $512$ by counting fixed points first on the rational flags and then on the variety for the full twist. The only computer calculation in the proof is the comparison of columns of four Weyl group character tables in Section~\ref{s7:exceptional}.

\subsection{Earlier results}\label{s1:history}

Suppose that $I=\varnothing$, $k=1$ and $\phi=1$. For $W$ irreducible the conjugacy in $B$ and the description of the centraliser in Theorem~\ref{thm:conj} are due to Bessis~\cite[Theorem~12.4]{Bessis15}. For reducible $W$ the same assertions follow by taking direct products. Digne and Michel~\cite[Theorem~5.1]{DM14} proved that the roots are related by cyclic conjugations and conjectured the same for nontrivial $\phi$ in~\cite[Section~5.1, p.~159]{DM14}. Garnier~\cite[Theorem~1.2]{Garnier23} proved the corresponding results on conjugacy in the braid group and on centralisers for all complex reflection groups. The interpretation of the centraliser of a periodic element by fixed points goes back to Bessis, Digne and Michel~\cite{BDM02} and to Bessis~\cite[Sections~11 and~12]{Bessis15}. Bessis~\cite[Conjecture~11.34]{Bessis15} conjectured that the methods used in~\cite[Section~11]{Bessis15} extend to the theory of Lehrer and Springer~\cite{LSfirst}.

Part~(i) of Theorem~\ref{thm:end} was known in many cases. For a connected Coxeter graph Lusztig~\cite[1.4, 1.7 and Theorem~6.1]{Lusztig76} proved it for a product of one simple reflection from each $\phi$-orbit in $S$ when $F$ is a Frobenius endomorphism or when $F^2$ is a Frobenius endomorphism and $q$ is an odd power of $\sqrt{2}$ or $\sqrt{3}$. The case of $\mathbf{w}_0$ is due to Lusztig~\cite{Lusztig78}. Digne, Michel and Rouquier~\cite[Section~4]{DMR07} computed cohomology groups in rank $2$. In Remark~\ref{s5:twistedG} we determine the integer $\varepsilon_n$ in their table for twisted type $\mathsf{G}_2$.

Digne and Michel~\cite[Sections~9 and~12]{DM06} treated the $n$th roots of $\boldsymbol{\pi}$ in split type $\mathsf{A}_n$ and the fourth roots in split type $\mathsf{D}_4$. The case $b=\boldsymbol{\pi}$ follows from a theorem of Bonnaf\'e, Dudas and Rouquier~\cite[Theorem~4.2]{BDR20}. For $\mathrm{GL}_n$ with the standard Frobenius endomorphism Bonnaf\'e, Dudas and Rouquier~\cite[Theorem~4.3]{BDR20} used a reduction of Dudas~\cite[Corollary~3.2]{Dudas13} to deduce disjointness for all roots of $\boldsymbol{\pi}$ from the case $b=\boldsymbol{\pi}$.

Let $d\ge2$. A $d$th root $b\phi$ of $\boldsymbol{\pi}$ is called \emph{good} if $b\,\phi(b)\cdots\phi^{i-1}(b)$ is the lift of an element of $W$ for $1\le i\le d/2$. By~\cite[Th\'eor\`eme~6.8]{BM97} every $d$th root is related to a good one by cyclic conjugations. For $F$ a Frobenius endomorphism and for the regular elements of order $d$ in $W\rtimes\langle\phi\rangle$ considered in~\cite[Section~3.1]{EteveDisj}, Eteve~\cite[Theorem~3.4.1]{EteveDisj} proved disjointness for one good root and in~\cite[Corollary~3.4.2]{EteveDisj} stated it for all good roots in this class. For $F$ a Frobenius endomorphism and $2k\le d$ Eteve~\cite[Lemma~3.2.4 and Theorem~3.5.2]{EteveDisj} also proved disjointness for a choice of a non-extendable $(d,2k)$-periodic element when such an element exists. These disjointness assertions concern finite \'etale covers of the varieties. For such a cover the composite of pullback and trace is multiplication by its degree. Thus over $\overline{\mathbb{Q}}_\ell$ the cohomology with compact support of the base is a direct summand of that of the cover.

For $b=\boldsymbol{\pi}$ and $\phi=1$ Brou\'e and Michel~\cite[Th\'eor\`eme~2.7]{BM97} obtained a homomorphism from a Hecke algebra to the endomorphism algebra in Theorem~\ref{thm:end}\textup{(ii)}. Digne, Michel and Rouquier~\cite[Th\'eor\`emes~5.3.4 and~5.4.1]{DMR07} obtained such homomorphisms for all positive powers of $\mathbf{w}_0$. The case $b=\mathbf{w}_0$ with $w_0\phi(w)w_0^{-1}=w$ for all $w\in W$ is due to Lusztig~\cite[3.10(b)]{Lusztig78}. For $d\ge2$ Digne and Michel~\cite[Theorems~10.1 and~11.1 and the erratum]{DM06} proved the factorisation through a Hecke algebra for representatives of the $d$th roots of $\boldsymbol{\pi}$ in split type $\mathsf{A}$ and, for even $d$, in split type $\mathsf{B}_n$.

For $I=\varnothing$ and $k=1$ Digne and Michel~\cite[Sections~4, 9 and~12]{DM06} proved their conjectures~\cite[Conjectures~2.4--2.6]{DM06} for Coxeter elements in split quasi-simple reductive groups, for the $n$th roots of $\boldsymbol{\pi}$ in split type $\mathsf{A}_n$ and for the fourth roots in split type $\mathsf{D}_4$. The choice of $a$ and the bounds on $n_{H,j}$ in Theorem~\ref{thm:end}\textup{(ii)} are additional assertions. Digne and Michel~\cite[Theorem~7.4]{DM06} proved the correspondence in Theorem~\ref{thm:full} when $(W,F)$ is irreducible of untwisted type $\mathsf{A}_n$, $\mathsf{B}_2$, $\mathsf{B}_3$, $\mathsf{B}_4$, $\mathsf{D}_4$, $\mathsf{D}_5$, $\mathsf{D}_6$, $\mathsf{D}_7$, $\mathsf{G}_2$ or $\mathsf{E}_6$, assuming in the last two types that $p$ is good. Eteve~\cite[Theorem~3.4.3]{EteveDisj} states that the group algebra of $B(C)$ maps onto the endomorphism algebra if $F$ is a split Frobenius endomorphism, $I=\varnothing$, $d\ge2$ and $b$ is a good $d$th root of $\boldsymbol{\pi}$ with $\overline{b}$ regular of order $d$.

\section{Braids and periodic elements}\label{s2:sec}

In this section we prove Theorems~\ref{thm:conj} and~\ref{thm:fixed}. For a non-extendable $(d,2k)$-periodic element $b\phi$ at $I$ let $V=\ker(\overline{b}\phi-\exp(2\pi ik/d))$ and $C=N_W(V)/W_I$. Let $H$ be a reflecting hyperplane of $C$ in $V$. The pointwise stabiliser of $H$ in $W$ is conjugate to a standard parabolic subgroup $W_{I'}$ for a subset $I'$ of $S$. We show that every braid reflection in $B(C)$ around $H$ is conjugate in $B$ to the lift $\mathbf{z}$ of an element $z$ of $W_{I'}$.

\subsection{Ribbons}\label{s2:ribbons}

We use the following notation throughout this section. Let $(W,S)$ be a finite Coxeter system with length function $l$. Let $E_{\mathbb{R}}$ be its real reflection representation, with a
$W$-invariant scalar product, and let $E$ be the complexification of $E_{\mathbb{R}}$. Let $\Phi$ be the set of roots, normalised to have
norm $1$, let $\Phi^+$ be the set of positive roots, and let $\alpha_s$, $s\in S$, be the simple roots. We regard roots as linear forms on
$E$ by means of the scalar product. We fix a linear isometry $\phi$ of $E_{\mathbb{R}}$ which permutes the simple roots. It induces the
automorphism $w\mapsto\phi w\phi^{-1}$ of $(W,S)$. This automorphism and the complex linear extension of $\phi$ to $E$ are also denoted by $\phi$.

For $J\subseteq S$ let $W_J$ be the subgroup generated by $J$, let $w_J$ be its longest element, let $\Phi_J$ be its root system, let
$\alpha_J=\{\alpha_s\mid s\in J\}$, and let
\begin{equation}\label{s2:cone}
 \mathfrak{C}_J=\{x\in E_{\mathbb{R}}\mid\alpha_s(x)=0\ (s\in J),\ \alpha_s(x)>0\ (s\in S\setminus J)\}.
\end{equation}
Write $w_0=w_S$. The set $\mathfrak{C}_\varnothing$ is the fundamental chamber. Every point of $E_{\mathbb{R}}$ is conjugate under $W$ to a point
of exactly one of the sets $\mathfrak{C}_J$, and $W_J$ is the stabiliser of each point of $\mathfrak{C}_J$. For a subset $Y$ of $E$ let
$C_W(Y)$ be the pointwise stabiliser and $N_W(Y)$ the setwise stabiliser of $Y$ in $W$. By a theorem of Steinberg~\cite[Theorem~1.5]{Steinberg64} the group $C_W(Y)$ is generated by the reflections in the roots which vanish on $Y$.

Let $I,J\subseteq S$, and let $w\in W\cup W\phi$ with $wW_Jw^{-1}=W_I$. Then
\begin{equation}\label{s2:coset}
 w\Phi_J=\Phi_I,\qquad v\alpha_J=\alpha_I\text{ for exactly one }v\in W_Iw .
\end{equation}
Indeed the isometry $w$ takes the reflecting hyperplanes of $W_J$ to those of $W_I$, and the roots have norm $1$. Hence $w\Phi_J=\Phi_I$, and
$w\alpha_J$ is a basis of $\Phi_I$. The group $W_I$ acts simply transitively on the bases of $\Phi_I$.

For $w\in W$ let $N(w)=\{\alpha\in\Phi^+\mid w^{-1}\alpha\notin\Phi^+\}$. This is the set of positive roots which are negative on
$w\mathfrak{C}_\varnothing$, and $l(w)=|N(w)|$. Hence for $w,w'\in W$ we have
\begin{equation}\label{s2:signs}
 l(w^{-1}w')=\bigl|\{\alpha\in\Phi\mid\alpha>0\text{ on }w\mathfrak{C}_\varnothing\text{ and }\alpha<0\text{ on }w'\mathfrak{C}_\varnothing\}\bigr| .
\end{equation}

Let $B$ be the braid group of $(W,S)$ with the generators $\mathbf{s}$, $s\in S$, and let $B^+$ be the monoid of positive braids. We also write $l$
for the homomorphism $B\to\mathbb{Z}$ with $l(\mathbf{s})=1$ for $s\in S$. For $w\in W$ let $\mathbf{w}\in B^+$ be the lift of $w$ of length $l(w)$. The
image of $u\in B$ in $W$ is denoted by $\overline{u}$. The automorphism $\phi$ of $(W,S)$ induces automorphisms of $B$ and $B^+$, which are also
denoted by $\phi$. For $u,u'\in B$ let $u\le u'$ if $u$ divides $u'$ on the left, that is, if $u^{-1}u'\in B^+$.
This is a partial order on $B$, and multiplication on the left by an element of $B$ is an automorphism of the ordered set $B$. We use the
following facts, which are due to Brieskorn and Saito~\cite{BrSa72} and to Deligne~\cite{Deligne72}. For the bounds in $B^+$ and the expression for elements of $B$ see Paris~\cite[Section~2.4]{Paris14}.
The monoid $B^+$ has a presentation with the generators $\mathbf{s}$, $s\in S$, and the braid relations, and the element $\boldsymbol{\pi}=\mathbf{w}_0^2$ is central in $B$. Any two elements of $B^+$ have a greatest
lower bound in $B^+$. They also have a least upper bound, because they divide a common power of $\boldsymbol{\pi}$. Every element of $B$ has the form
$\boldsymbol{\pi}^{-m}u$ with $u\in B^+$ and $m\ge0$. Since multiplication by powers of the central element $\boldsymbol{\pi}$ preserves the order, $B$ is a lattice, that is, any two elements $u,u'\in B$ have a greatest lower bound
$u\wedge u'$ and a least upper bound $u\vee u'$. The elements $u$ with $1\le u\le\mathbf{w}_0$ are the elements $\mathbf{w}$ with $w\in W$, and for
$w,w'\in W$ we have $\mathbf{w}\le\mathbf{w}'$ if and only if $N(w)\subseteq N(w')$.

For $J\subseteq S$ let $\mathbf{J}=\{\mathbf{s}\mid s\in J\}$, and let $B_J^+$ and $B_J$ be the monoid and the group generated by $\mathbf{J}$.
The braid relations do not change the set of letters of a word. Therefore $B_J^+$ is the monoid of positive braids of $(W_J,J)$, and an
element of $B^+$ which divides an element of $B_J^+$ on the left or on the right belongs to $B_J^+$. Every element of the braid group of
$(W_J,J)$ has the form $u\,\mathbf{w}_J^{-2m}$ with $u\in B_J^+$ and $m\ge0$. Hence the natural homomorphism from this group to $B$ is injective, and its
image is $B_J$. Let
\begin{equation*}
 \boldsymbol{\pi}_J=\mathbf{w}_J^2,\qquad\Pi_J=\boldsymbol{\pi}\boldsymbol{\pi}_J^{-1} .
\end{equation*}
Then $\boldsymbol{\pi}_J$ is central in $B_J$, and $\Pi_J$ commutes with all elements of $B_J$. If $J\subseteq I\subseteq S$, then
$\mathbf{w}_J^{-1}\mathbf{w}_I$ is the lift of $w_Jw_I$, since $l(w_Jw_I)=l(w_I)-l(w_J)$. The element $\mathbf{w}_J$ is the
least upper bound of $\mathbf{J}$ in $B^+$, and also in $B_J^+$. Indeed every $\mathbf{s}\in\mathbf{J}$ divides $\mathbf{w}_J$ on the left, and hence the least upper bound in $B^+$ also divides $\mathbf{w}_J$ on the left. It therefore belongs to $B_J^+$ and is the lift of an element $w\in W_J$. Since $\alpha_J\subseteq N(w)$, we have $w=w_J$.

\begin{definition}
Let $(W,S)$ be a finite Coxeter system and let $B$ be its braid group with standard generators $\mathbf{s}$, $s\in S$, and positive monoid $B^+$. For $J,J'\subseteq S$ a \emph{ribbon} $u\colon J\to J'$ is an element $u\in B^+$ such that $u^{-1}\{\mathbf{s}\mid s\in J\}u=\{\mathbf{s}\mid s\in J'\}$ and
no $\mathbf{s}$ with $s\in J$ divides $u$ on the left. Its source is $J$ and its target is $J'$.
\end{definition}

The ribbons are the morphisms of a category which occurs in the work of Paris~\cite{Paris97} and Godelle~\cite{Godelle03}. For the definition see~\cite[Definition~4.7]{DM14}. Part \textup{(i)} of the next lemma is contained in~\cite[Proposition~4.8(ii)]{DM14}.
For the inequality $\mathbf{w}\le\mathbf{w}_J^{-1}\mathbf{w}_0$ and the ribbons $\mathbf{w}_J^{-1}\mathbf{w}_I$ in part \textup{(iii)} see~\cite[Lemma~4.12 and Proposition~4.14]{DM14}.
For the formula $\mathbf{w}_Ju=u\mathbf{w}_{J'}$ and the factorisation in part \textup{(iv)} see~\cite[Lemma~4.13 and Proposition~4.15]{DM14}. The proofs of part \textup{(i)} and of the factorisation
follow those of Digne and Michel.

\begin{lemma}\label{s2:ribbonlemma}
Let $(W,S)$ be a finite Coxeter system with the notation of Section~\textup{\ref{s2:ribbons}}, and let $J\subseteq S$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $J'\subseteq S$, let $u\colon J\to J'$ be a ribbon, let $v\in B^+$ and let $J''\subseteq S$. Then $v$ is a ribbon $J'\to J''$ if and only if $uv$ is a
ribbon $J\to J''$.
\item If $u$ and $v$ are ribbons with source $J$, then their greatest lower bound $u\wedge v$ in $B$ is a ribbon with source $J$.
\item Let $w\in W$. Then $\mathbf{w}$ is a ribbon with source $J$ if and only if $w^{-1}\alpha_J=\alpha_{J'}$ for some $J'\subseteq S$. In this
case $J'$ is its target, and $\mathbf{w}\le\mathbf{w}_J^{-1}\mathbf{w}_0$. If $J\subseteq I\subseteq S$, then
$\mathbf{w}_J^{-1}\mathbf{w}_I$ is a ribbon $J\to w_IJw_I$. In particular $\mathbf{w}_J^{-1}\mathbf{w}_0$ is a ribbon $J\to J^*$ with
$J^*=w_0Jw_0$, and $\Pi_J$ is the product of the ribbons $\mathbf{w}_J^{-1}\mathbf{w}_0\colon J\to J^*$ and
$\mathbf{w}_{J^*}^{-1}\mathbf{w}_0\colon J^*\to J$.
\item Let $J'\subseteq S$, and let $u\colon J\to J'$ be a ribbon. Then $u=\mathbf{w}_1\mathbf{w}_2\cdots\mathbf{w}_r$ with $r\ge0$ and with ribbons $\mathbf{w}_i\colon J_{i-1}\to J_i$ such that $J_0=J$, $J_r=J'$ and, for $1\le i\le r$, $w_i=w_{J_{i-1}}w_{J_{i-1}\cup\{s_i\}}$ for some $s_i\in S\setminus J_{i-1}$.
Moreover $u\le\Pi_J^m$ for some $m\ge0$, and $\overline{u}\alpha_{J'}=\alpha_J$, $\mathbf{w}_Ju=u\mathbf{w}_{J'}$ and $\Pi_Ju=u\Pi_{J'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $u^{-1}\mathbf{J}u=\mathbf{J}'$, the equations $v^{-1}\mathbf{J}'v=\mathbf{J}''$ and $(uv)^{-1}\mathbf{J}(uv)=\mathbf{J}''$ are equivalent.
Let $s\in J$, and let $s'\in J'$ with $\mathbf{s}u=u\mathbf{s}'$. Then $u\le\mathbf{s}\vee u\le u\mathbf{s}'$ and $l(u\mathbf{s}')=l(u)+1$. Since
$\mathbf{s}\not\le u$, we have $\mathbf{s}\vee u\ne u$, and hence $\mathbf{s}\vee u=u\mathbf{s}'$. We have $u\le uv$, and therefore $\mathbf{s}\le uv$
if and only if $u\mathbf{s}'\le uv$, that is, if and only if $\mathbf{s}'\le v$. When $s$ runs through $J$, the element $s'$ runs through $J'$.
This proves the assertion.

(ii) Let $a=u\wedge v$ and $s\in J$. Since $u$ and $v$ are ribbons with source $J$, we have $\mathbf{s}u\in u\mathbf{S}$ and $\mathbf{s}v\in
v\mathbf{S}$. Hence $\mathbf{s}u\ge u\ge a$ and $\mathbf{s}v\ge v\ge a$. Multiplication by $\mathbf{s}$ on the left is an automorphism of the lattice
$B$. Therefore $\mathbf{s}a=\mathbf{s}u\wedge\mathbf{s}v\ge a$, and $a^{-1}\mathbf{s}a$ is an element of $B^+$ of length $1$. Such an element belongs
to $\mathbf{S}$. Moreover $\mathbf{s}\not\le a$, since $\mathbf{s}\not\le u$.

(iii) Let $s\in J$. Suppose that $w^{-1}\alpha_s=\alpha_{s'}$ with $s'\in S$. Then $\alpha_s\notin N(w)$. Therefore $\mathbf{s}\not\le\mathbf{w}$
and $l(sw)=l(w)+1$. Since $sw=ws'$, both $\mathbf{s}\mathbf{w}$ and $\mathbf{w}\mathbf{s}'$ are the lift of this element. Conversely suppose that
$\mathbf{s}\mathbf{w}=\mathbf{w}\mathbf{s}'$ with $s'\in S$ and that $\mathbf{s}\not\le\mathbf{w}$. Then $sw=ws'$, and $w^{-1}\alpha_s=\pm\alpha_{s'}$.
The sign is $+$, since $\alpha_s\notin N(w)$. This proves the equivalence and the assertion on the target. If the condition holds, then
$N(w)\subseteq\Phi^+\setminus\Phi_J=N(w_Jw_0)$ and $\mathbf{w}\le\mathbf{w}_J^{-1}\mathbf{w}_0$. Let $J\subseteq I\subseteq S$. For
$w=w_Jw_I$ we have $w^{-1}\alpha_J=w_Iw_J\alpha_J=-w_I\alpha_J=\alpha_{J'}$ with $J'=w_IJw_I$, since $-w_I$ permutes $\alpha_I$. Since $\mathbf{w}_0^{-1}\mathbf{w}_J\mathbf{w}_0=\mathbf{w}_{J^*}$, the product in
\textup{(iii)} is $\mathbf{w}_J^{-1}\mathbf{w}_0\mathbf{w}_{J^*}^{-1}\mathbf{w}_0=\mathbf{w}_J^{-2}\mathbf{w}_0^2=\Pi_J$.

(iv) Since $u^{-1}\mathbf{J}u=\mathbf{J}'$, the map $x\mapsto u^{-1}xu$ is an isomorphism from the monoid $B_J^+$ to the monoid $B_{J'}^+$
which takes $\mathbf{J}$ to $\mathbf{J}'$. Hence it takes the least upper bound $\mathbf{w}_J$ of $\mathbf{J}$ in $B_J^+$ to the least upper bound
$\mathbf{w}_{J'}$ of $\mathbf{J}'$ in $B_{J'}^+$, and we obtain $\mathbf{w}_Ju=u\mathbf{w}_{J'}$. Since $\boldsymbol{\pi}$ is central, it follows
that $\Pi_Ju=u\Pi_{J'}$.

We prove the other assertions by induction on $l(u)$. If $u=1$, then $J'=J$, and they hold with $r=m=0$. Let $u\ne1$, and let $s\in S$ with
$\mathbf{s}\le u$. Then $s\notin J$. We have $\mathbf{t}\le\mathbf{w}_J\le\mathbf{w}_Ju$ for $t\in J$, and $\mathbf{s}\le u\le u\mathbf{w}_{J'}=\mathbf{w}_Ju$. Hence the least upper bound $\mathbf{w}_{J\cup\{s\}}$ of $\mathbf{J}\cup\{\mathbf{s}\}$ divides $\mathbf{w}_Ju$. Let
$w=w_Jw_{J\cup\{s\}}$. Then $w\ne1$ and $\mathbf{w}=\mathbf{w}_J^{-1}\mathbf{w}_{J\cup\{s\}}\le u$. By \textup{(iii)} the element $\mathbf{w}$ is
a ribbon $J\to J_1$ with $J_1\subseteq S$, and we have $w\alpha_{J_1}=\alpha_J$ and $\mathbf{w}\le\mathbf{w}_J^{-1}\mathbf{w}_0\le\Pi_J$. Let
$u=\mathbf{w}u_1$. By \textup{(i)} the element $u_1$ is a ribbon $J_1\to J'$, and it is shorter than $u$. By induction $u_1$ is a product of
ribbons as in \textup{(iv)}, and so is $u$. Moreover $\overline{u_1}\alpha_{J'}=\alpha_{J_1}$, and $u_1\le\Pi_{J_1}^m$ for some $m\ge0$.
Therefore $\overline{u}\alpha_{J'}=w\alpha_{J_1}=\alpha_J$ and $u\le\mathbf{w}\Pi_{J_1}^m=\Pi_J^m\mathbf{w}\le\Pi_J^{m+1}$.
\end{proof}

Let $B\rtimes\langle\phi\rangle$ be the semidirect product in which $\phi u\phi^{-1}=\phi(u)$ for $u\in B$. For $b\in B$ and $j\ge0$ let
\begin{equation}\label{s2:bj}
 b^{(j)}=b\,\phi(b)\cdots\phi^{j-1}(b).
\end{equation}
Then $(b\phi)^j=b^{(j)}\phi^j$.

\begin{definition}\label{s2:groupoid}
Let $(W,S)$, $B$ and the braids $\Pi_J$ for $J\subseteq S$ be as in Section~\ref{s2:ribbons}. Let $\mathcal{C}$ be the groupoid whose objects are the subsets of $S$ and whose morphisms are
\begin{equation*}
 \mathcal{C}(J,J')=\{u\in B\mid\Pi_J^mu\text{ is a ribbon }J\to J'\text{ for some }m\ge0\}\qquad(J,J'\subseteq S).
\end{equation*}
For $J,J',J''\subseteq S$ the composite of $u\in\mathcal{C}(J,J')$ and $v\in\mathcal{C}(J',J'')$ is the product $uv$ in $B$.
\end{definition}

This is a groupoid by Lemma~\ref{s2:ribbonlemma}. Indeed $\Pi_J$ is a ribbon $J\to J$, and $\Pi_Ju=u\Pi_{J'}$ for every ribbon $u\colon J\to J'$. Hence products of
morphisms are morphisms. Let $u\colon J\to J'$ be a ribbon. By Lemma~\ref{s2:ribbonlemma}\textup{(i)} and \textup{(iv)} there are an integer $m\ge0$ and a ribbon $v\colon J'\to J$ with $\Pi_J^m=uv$. Since $v\Pi_J=\Pi_{J'}v$, the element $u^{-1}=v\Pi_J^{-m}=\Pi_{J'}^{-m}v$ belongs to
$\mathcal{C}(J',J)$. Every morphism in $\mathcal{C}(J,J')$ has the form $\Pi_J^{-n}u$ with $n\ge0$ and such a ribbon $u$. Hence its inverse $u^{-1}\Pi_J^n$ belongs to $\mathcal{C}(J',J)$. The image of $\Pi_J$ in $W$ is $1$. Therefore every $u\in\mathcal{C}(J,J')$ satisfies
\begin{equation}\label{s2:morphisms}
\begin{gathered}
 \overline{u}\alpha_{J'}=\alpha_J,\qquad\mathbf{w}_Ju=u\mathbf{w}_{J'},\qquad\Pi_Ju=u\Pi_{J'},\\
 u\in B^+\quad\text{if and only if}\quad u\text{ is a ribbon }J\to J' .
\end{gathered}
\end{equation}
The last assertion holds by Lemma~\ref{s2:ribbonlemma}\textup{(i)}, applied to the ribbons $\Pi_J^m$ and $\Pi_J^mu$. The automorphism $\phi$ of $B$ induces an
automorphism of $\mathcal{C}$, which is also denoted by $\phi$.

\subsection{Chambers of restricted arrangements}

Let $M_{\mathbb{R}}$ be a finite-dimensional Euclidean space and let $\Psi$ be a finite set of nonzero linear forms on $M_{\mathbb{R}}$. The
\emph{chambers} of $\Psi$ are the connected components of the set of all $x\in M_{\mathbb{R}}$ with $\alpha(x)\ne0$ for all $\alpha\in\Psi$. For
chambers $\mathfrak{C}$ and $\mathfrak{C}'$ let $\Psi(\mathfrak{C},\mathfrak{C}')$ be the set of all $\alpha\in\Psi$ which have different signs on
$\mathfrak{C}$ and $\mathfrak{C}'$. For a fixed chamber $\mathfrak{C}$ we write $\mathfrak{C}'\le_{\mathfrak{C}}\mathfrak{C}''$ if $\Psi(\mathfrak
{C},\mathfrak{C}')\subseteq\Psi(\mathfrak{C},\mathfrak{C}'')$. This is a partial order on the set of chambers with least element $\mathfrak{C}$ and
greatest element $-\mathfrak{C}$.

The main example for the next hypothesis is the ordered set $L=B$ with $M_{\mathbb{R}}=E_{\mathbb{R}}$, $\Psi=\Phi$, $h(a)=a\mathbf{w}_0$ and
$\mathfrak{C}(a)=\overline{a}\mathfrak{C}_\varnothing$ for $a\in B$.

\begin{hypothesis}\label{s2:gallery}
Let $M_{\mathbb{R}}$ be a finite-dimensional Euclidean space, and let $\Psi$ be a finite set of nonzero linear forms on $M_{\mathbb{R}}$. Suppose that $L$ is a nonempty partially ordered set in which any two elements $a,a'$ have a greatest lower bound $a\wedge a'$. Let $h$ be an automorphism of the
ordered set $L$, and let $a\mapsto\mathfrak{C}(a)$ be a map from $L$ to the set of chambers of $\Psi$. Suppose that the following hold.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item\label{s2:G1} For $a\in L$ we have $a\le h(a)$, and $a'\mapsto\mathfrak{C}(a')$ is an isomorphism of ordered sets from
$\{a'\in L\mid a\le a'\le h(a)\}$ to the set of chambers of $\Psi$ with the order $\le_{\mathfrak{C}(a)}$.
\item\label{s2:G2} For $a,a'\in L$ there is an integer $m\ge0$ with $a\le h^m(a')$.
\end{enumerate}
\end{hypothesis}

By \ref{s2:G1} we have $\mathfrak{C}(h(a))=-\mathfrak{C}(a)$. If $a\le a'$ in $L$, then the elements $a_i=a'\wedge h^i(a)$, $i\ge0$, satisfy
\begin{equation}\label{s2:chain}
 a_0=a,\qquad a_i\le a_{i+1}\le h(a_i),\qquad a_m=a'\text{ for some }m .
\end{equation}
The second inequality holds, since $a'\wedge h^{i+1}(a)\le h(a')\wedge h^{i+1}(a)=h(a_i)$, and the last assertion follows from \ref{s2:G2}.

For Theorem~\ref{thm:fixed} we need Hypothesis~\ref{s2:gallery} for sets $\Psi$ whose chambers are open simplicial cones. A \emph{gallery} from $\mathfrak{C}$ to $\mathfrak{C}'$ is a finite sequence of chambers of $\Psi$ which begins with $\mathfrak{C}$ and ends with $\mathfrak{C}'$ such
that any two consecutive chambers are separated by exactly one of the hyperplanes $\ker(\alpha)$, $\alpha\in\Psi$. It is \emph{minimal} if no
gallery from $\mathfrak{C}$ to $\mathfrak{C}'$ is shorter. The chambers of $\Psi$ are the objects of a category whose morphisms are equivalence classes of galleries. We take the smallest equivalence relation compatible with composition for which any two minimal galleries with the same source and target are equivalent. If the chambers of $\Psi$ are open simplicial cones, then this relation is the one defined by Deligne~\cite[Definition~1.10 and Proposition~1.12]{Deligne72}. The \emph{Deligne groupoid} of $\Psi$ is obtained by adding formal inverses to all morphisms of this category. The composite of morphisms $a\colon\mathfrak{C}\to\mathfrak{C}'$ and $a'\colon\mathfrak{C}'\to\mathfrak{C}''$ is denoted by $aa'$. The image of the class of a gallery in the Deligne groupoid is also called the class of the gallery.

\begin{proposition}\label{s2:simplicial}
Let $M_{\mathbb{R}}$ be a finite-dimensional Euclidean space, and let $\Psi$ be a finite set of nonzero linear forms on $M_{\mathbb{R}}$ whose chambers are open simplicial cones. For a fixed chamber of $\Psi$ let $L$ be the set of all morphisms in the Deligne groupoid of $\Psi$ with this source, and for $a,a'\in L$ let $a\le a'$ if $a^{-1}a'$ is the class of a gallery. For a chamber $\mathfrak{C}$ of $\Psi$ let $\Delta_{\mathfrak{C}}$ be the class of the minimal galleries from $\mathfrak{C}$ to $-\mathfrak{C}$, and for $a\in L$ let $\mathfrak{C}(a)$ be the target of $a$ and let $h(a)=a\Delta_{\mathfrak{C}(a)}$. Then $\le$ is a partial order on $L$, and Hypothesis~\textup{\ref{s2:gallery}} holds for $M_{\mathbb{R}}$, $\Psi$ and the ordered set $L$ with the maps $h$ and $a\mapsto\mathfrak{C}(a)$.
\end{proposition}

\begin{proof}
The canonical functor from the category of classes of galleries to the Deligne groupoid is faithful by~\cite[Proposition~1.27(ii)]{Deligne72}. We therefore regard the classes of galleries as morphisms of the groupoid. Minimal galleries with the same source and target have the same length. Hence equivalent galleries have the same length, and the length is additive on classes of galleries. If $a\le a'$ and $a'\le a$ in $L$, then $a^{-1}a'$ and its inverse are classes of galleries, and the sum of their lengths is $0$. Hence both are identity morphisms, and $a=a'$. Therefore $\le$ is a partial order on $L$.

The map $h$ is bijective, and its inverse is
$a\mapsto a\Delta_{-\mathfrak{C}(a)}^{-1}$. By~\cite[Lemma~1.26(i)]{Deligne72} the morphisms $\Delta_{\mathfrak{C}}$ form a natural transformation from the identity to the automorphism induced by $x\mapsto-x$. Hence for $a,a'\in L$ the morphism $h(a)^{-1}h(a')=\Delta_{\mathfrak{C}(a)}^{-1}a^{-1}a'\Delta_{\mathfrak{C}(a')}$ is the image of $a^{-1}a'$ under $x\mapsto-x$. Since $x\mapsto-x$ permutes the classes of galleries, $h$
is an automorphism of the ordered set $L$.

For $c\in L$ the map $a\mapsto c^{-1}a$ is an isomorphism of ordered sets from $\{a\in L\mid c\le a\}$ onto the set of classes of galleries with source $\mathfrak{C}(c)$, which is ordered by division on the left. For chambers $\mathfrak{C}$, $\mathfrak{C}'$ and $\mathfrak{C}''$ there is a minimal gallery from $\mathfrak{C}$ to
$\mathfrak{C}''$ through $\mathfrak{C}'$ if and only if $\mathfrak{C}'\le_{\mathfrak{C}}\mathfrak{C}''$, see~\cite[Corollary~1.4]{Deligne72}. Since equivalent galleries have the same length, every gallery which is equivalent to a minimal gallery is minimal, and so is each part of it. Hence the left divisors of the class of the minimal galleries from $\mathfrak{C}$ to $\mathfrak{C}''$ are the classes of the minimal galleries from $\mathfrak{C}$ to the chambers $\mathfrak{C}'$ with $\mathfrak{C}'\le_{\mathfrak{C}}\mathfrak{C}''$. Since $a^{-1}h(a)=\Delta_{\mathfrak{C}(a)}$ for $a\in L$, we obtain~\ref{s2:G1} by taking $c=a$ and $\mathfrak{C}=\mathfrak{C}(a)$. By~\cite[Proposition~1.27(ii)]{Deligne72} every morphism of the groupoid
becomes the class of a gallery when it is composed on the right with sufficiently many morphisms $\Delta_{\mathfrak{C}}$. This
implies~\ref{s2:G2}. Hence any two elements $a$ and $a'$ of $L$ have a common lower bound, namely $h^{-m}(a)$ with an integer $m\ge0$ such that $a\le h^m(a')$.

It remains to show that any two elements $a,a'\in L$ have a greatest lower bound. By~\cite[Corollary~1.20]{Deligne72} a set of classes of galleries with a fixed source and of bounded length is the set of all left divisors of a class of galleries if and only if it satisfies the three conditions in~\cite[Proposition~1.14(i)]{Deligne72}. The intersection of two such sets also satisfies these conditions. Hence any two classes of galleries with the same source have a greatest lower bound with respect to division on the left. Let $c$ be a common lower bound of $a$ and $a'$. By applying this to $c^{-1}a$ and $c^{-1}a'$ we obtain a greatest element $p_c$ among the common lower bounds $a''$ of $a$ and $a'$ with $c\le a''$. Let $c'$ be any common lower bound of $a$ and $a'$, and let $c''$ be a common lower bound of $c$ and $c'$. Then $c\le p_{c''}$ and $c'\le p_{c''}$. The first inequality implies $p_{c''}\le p_c$, and hence $c'\le p_c$. Thus $p_c$ is the greatest lower bound of $a$ and $a'$.
\end{proof}

The results on braid groups use
only the following arrangements, for which Hypothesis~\ref{s2:gallery} is proved directly in Proposition~\ref{s2:lattice}. For $I\subseteq S$ let $M_I=E^{W_I}$ and $M_{I,\mathbb{R}}=M_I\cap E_{\mathbb{R}}$, and let
\begin{equation*}
 M_I^{\mathrm{reg}}=\{x\in M_I\mid\alpha(x)\ne0\text{ for all }\alpha\in\Phi\setminus\Phi_I\}=\{x\in E\mid C_W(x)=W_I\}.
\end{equation*}
Let $\Psi_I$ be the set of restrictions to $M_{I,\mathbb{R}}$ of the roots in $\Phi\setminus\Phi_I$. Each restriction is nonzero, since the corresponding root has a nonzero coefficient at a simple root outside $I$. The bijection in the next lemma is due to Iyama and Wemyss~\cite[Section~1.5]{IW}.
The groupoid $\mathcal{C}$ is generated by the ribbons. By Lemma~\ref{s2:ribbonlemma}\textup{(iv)} every ribbon is a product of ribbons of the
form $\mathbf{w}_J^{-1}\mathbf{w}_{J\cup\{s\}}$ with source $J$, where $J\subseteq S$ and $s\in S\setminus J$. These are the generators of the
reduced ribbon groupoids of Godelle~\cite{Godelle10} in the notation of~\cite[Definition~5.5]{GHLY25}. By~\eqref{s2:coset} and Lemma~\ref{s2:ribbonlemma}\textup{(iii)} the objects in the component of $I$ are precisely the $J$ with $W_J$ conjugate to $W_I$. Thus these groupoids are the connected components of $\mathcal{C}$. Garnier, Heng, Licata and Yacobi~\cite[Lemma~6.2]{GHLY25} proved that the Deligne groupoid of $\Psi_I$ is a covering of the component of $I$.

\begin{lemma}\label{s2:chambers}
Let $I\subseteq S$ in the notation of Section~\textup{\ref{s2:ribbons}}, and let $\mathfrak{C}_J$ be as in~\eqref{s2:cone} for $J\subseteq S$. Let $\Psi_I$ be the set of restrictions of the roots in $\Phi\setminus\Phi_I$ to $M_{I,\mathbb{R}}=E_{\mathbb{R}}^{W_I}$, and let $A_I$ be the set of all pairs $(w,J)$ with $w\in W$, $J\subseteq S$ and $w\alpha_J=\alpha_I$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $(w,J)\mapsto w\mathfrak{C}_J$ is a bijection from $A_I$ onto the set of chambers of $\Psi_I$.
\item For every $(w,J)\in A_I$ each root in $\Phi\setminus\Phi_I$ has the same sign on $w\mathfrak{C}_\varnothing$ as on $w\mathfrak{C}_J$, and the roots in $\Phi_I\cap\Phi^+$ are positive on $w\mathfrak{C}_\varnothing$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $w\alpha_J=\alpha_I$, then $wW_Jw^{-1}=W_I$ and $wM_{J,\mathbb{R}}=M_{I,\mathbb{R}}$. Hence $w\mathfrak{C}_J$ is an open convex subset of
$M_{I,\mathbb{R}}$, and $W_I$ is the stabiliser of each of its points. Therefore no root in $\Phi\setminus\Phi_I$ has a zero on
$w\mathfrak{C}_J$, and $w\mathfrak{C}_J$ is contained in a chamber of $\Psi_I$. Let $x$ be a point of a chamber $\mathfrak{C}$ of $\Psi_I$. Then
$x\in v\mathfrak{C}_J$ for some $v\in W$ and $J\subseteq S$, and $vW_Jv^{-1}=C_W(x)=W_I$. Since the closure of $\mathfrak{C}_\varnothing$
contains exactly one point of the orbit of $x$ under $W$, the set $J$ and the coset $vW_J=W_Iv$ are determined by $x$. We have
$x\in w\mathfrak{C}_J$ for all $w$ in this coset, since $W_J$ fixes $\mathfrak{C}_J$ pointwise, and by~\eqref{s2:coset} exactly one of these
elements satisfies $w\alpha_J=\alpha_I$. Thus $\mathfrak{C}$ is the disjoint union of open sets $w\mathfrak{C}_J$ with $w\alpha_J=\alpha_I$.
Since $\mathfrak{C}$ is connected, it is one of these sets. This proves \textup{(i)}. Part \textup{(ii)} holds since $\mathfrak{C}_J$ lies
in the closure of $\mathfrak{C}_\varnothing$ and $w^{-1}(\Phi_I\cap\Phi^+)=\Phi_J\cap\Phi^+$.
\end{proof}

Let $L_I=\bigcup_{J\subseteq S}\mathcal{C}(I,J)$ be the set of all morphisms of $\mathcal{C}$ with source $I$, with the order induced by that of $B$. For
$a\in\mathcal{C}(I,J)$ we have $\overline{a}\alpha_J=\alpha_I$ by~\eqref{s2:morphisms}. Hence $a$ determines $J$, and we can define
\begin{equation}\label{s2:L}
 \mathfrak{C}(a)=\overline{a}\mathfrak{C}_J,\qquad h(a)=a\,\mathbf{w}_J^{-1}\mathbf{w}_0 .
\end{equation}
By Lemma~\ref{s2:chambers} the set $\mathfrak{C}(a)$ is a chamber of $\Psi_I$, and it determines $J$ and $\overline{a}$. We have
$\mathfrak{C}(1)=\mathfrak{C}_I$. For $I=\varnothing$ we obtain the example before Hypothesis~\ref{s2:gallery}.

\begin{proposition}\label{s2:lattice}
Let $I\subseteq S$ and let $M_{I,\mathbb{R}}$ and $\Psi_I$ be as in Lemma~\textup{\ref{s2:chambers}}. Let $L_I$ be the set of morphisms with source $I$ in the groupoid $\mathcal{C}$ of Definition~\textup{\ref{s2:groupoid}}, with the order induced by left divisibility in $B$. Then Hypothesis~\textup{\ref{s2:gallery}} holds for $M_{I,\mathbb{R}}$, $\Psi_I$ and the ordered set $L_I$ with the
maps~\eqref{s2:L}, and greatest lower bounds in $L_I$ are those in $B$. For $J,J'\subseteq S$, $a\in\mathcal{C}(I,J)$ and $a'\in\mathcal{C}(I,J')$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $a\le a'$ if and only if $a^{-1}a'$ is a ribbon $J\to J'$. If $a\le a'\le h(a)$, then $a^{-1}a'=\mathbf{w}$ with
$w=\overline{a}^{\,-1}\overline{a'}$.
\item We have $h^2(a)=a\Pi_J=\Pi_Ia$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $a^{-1}a'\in\mathcal{C}(J,J')$, it belongs to $B^+$ if and only if it is a ribbon $J\to J'$ by~\eqref{s2:morphisms}. By Lemma~\ref{s2:ribbonlemma}\textup{(iii)} the map $h$ takes $L_I$
into itself. By~\eqref{s2:morphisms} we have $h(a)=\mathbf{w}_I^{-1}a\mathbf{w}_0$. Hence $h^2(a)=\mathbf{w}_I^{-2}a\mathbf{w}_0^2=\Pi_Ia=a\Pi_J$,
since $\mathbf{w}_0^2$ is central. This proves \textup{(ii)}. Multiplication by $\Pi_I$ on the left is bijective on $L_I$, and therefore $h$ is
bijective. Multiplication on the left by $\mathbf{w}_I^{-1}$ is an automorphism of the ordered set $B$, and so is multiplication on the right by $\mathbf{w}_0$, since
conjugation by $\mathbf{w}_0$ permutes $\mathbf{S}$. Hence $h$ is an automorphism of the ordered set $L_I$.

The elements $\Pi_I$ and $\Pi_J$ are ribbons $I\to I$ and $J\to J$. Hence by Definition~\ref{s2:groupoid} and Lemma~\ref{s2:ribbonlemma}\textup{(i)} the elements $\Pi_I^ma$, $\Pi_I^ma'$ and $\Pi_J^ma^{-1}a'$ are ribbons for all
sufficiently large integers $m$. By Lemma~\ref{s2:ribbonlemma}\textup{(ii)} the greatest lower bound $\Pi_I^ma\wedge\Pi_I^ma'=\Pi_I^m(a\wedge a')$
is a ribbon with source $I$. Thus $a\wedge a'\in L_I$. By~\eqref{s2:morphisms} and \textup{(ii)} we have
$\Pi_J^ma^{-1}a'=a^{-1}\Pi_I^ma'=a^{-1}h^{2m}(a')$. Hence $a\le h^{2m}(a')$, which proves \ref{s2:G2}.

For \ref{s2:G1} let $a\in\mathcal{C}(I,J)$. We have $1\le\mathbf{w}_J^{-1}\mathbf{w}_0\le\mathbf{w}_0$. By the first assertion of \textup{(i)} and
Lemma~\ref{s2:ribbonlemma}\textup{(iii)} the elements $a'\in L_I$ with $a\le a'\le h(a)$ are the elements $a\mathbf{w}$, where $w\in W$ and
$w^{-1}\alpha_J=\alpha_{J'}$ for some $J'\subseteq S$. This proves the second assertion of \textup{(i)}. For $a'=a\mathbf{w}$ we have
$\overline{a'}=\overline{a}w$ and $\overline{a'}\alpha_{J'}=\alpha_I$. When $w$ varies, $\overline{a'}$ runs through all elements of $W$ which
take $\alpha_{J'}$ to $\alpha_I$ for some $J'\subseteq S$. By Lemma~\ref{s2:chambers} the map $a'\mapsto\mathfrak{C}(a')$ is a bijection onto the
set of chambers of $\Psi_I$. The set $\overline{a}N(w)$ consists of the roots which are positive on $\overline{a}\mathfrak{C}_\varnothing$ and
negative on $\overline{a'}\mathfrak{C}_\varnothing$. By Lemma~\ref{s2:chambers} these are the roots in $\Phi\setminus\Phi_I$ which are positive on
$\mathfrak{C}(a)$ and negative on $\mathfrak{C}(a')$. Hence for a second element $a''=a\mathbf{w}''$ of this kind we have $a'\le a''$ if and only if
$N(w)\subseteq N(w'')$, that is, $\mathfrak{C}(a')\le_{\mathfrak{C}(a)}\mathfrak{C}(a'')$.
\end{proof}

For part \textup{(i)} of the next lemma we use the arguments of Digne and Michel~\cite[proofs of Propositions~3.6 and~3.9]{DM14}. In~\cite[Proposition~3.9]{DM14} the Garside element divides a power of the element being conjugated. Here we assume only that the ribbon $u$ divides $b^{(m)}$ on the left for some $m\ge0$.

\begin{lemma}\label{s2:factorisation}
Let $(W,S)$, $\phi$ and the order on the braid group $B$ be as in Section~\textup{\ref{s2:ribbons}}. Let $I,J\subseteq S$, let $b\colon I\to\phi(I)$ and $b'\colon J\to\phi(J)$ be ribbons, and for $j\ge0$ let $b^{(j)}$ be as
in~\eqref{s2:bj}. Suppose that $u\colon I\to J$ is a ribbon such that $ub'=b\phi(u)$ and $u\le b^{(m)}$ for some $m\ge0$. Then there are an integer
$n\ge0$, subsets $I_0,\dots,I_n$ of $S$, ribbons $b_i\colon I_i\to\phi(I_i)$ for $0\le i\le n$ and elements $w_1,\dots,w_n$ of $W$ with $I_0=I$,
$I_n=J$, $b_0=b$, $b_n=b'$ and $u=\mathbf{w}_1\cdots\mathbf{w}_n$ such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\le i\le n$ the element $\mathbf{w}_i$ is a ribbon $I_{i-1}\to I_i$ with $\mathbf{w}_i\le b_{i-1}$ and $\mathbf{w}_i^{-1}b_{i-1}\phi(\mathbf{w}_i)=b_i$.
\item Every automorphism of $(W,S)$ which commutes with $\phi$, preserves $I$ and fixes $b$ and $u$ also preserves all subsets $I_i$ and
fixes all elements $b_i$ and $w_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $m\ge0$ with $u\le b^{(m)}$. For $0\le i\le m$ let $p_i=u\wedge b^{(i)}$. By Lemma~\ref{s2:ribbonlemma}\textup{(i)} each $b^{(i)}$ is a ribbon with source $I$, since it is a product of ribbons.
Hence $p_i\in L_I$ by Proposition~\ref{s2:lattice}. We have $p_0=1$ and $p_m=u$. For $0\le i<m$ we have
\begin{equation*}
 p_i\le p_{i+1}\le b\phi(u)\wedge b\phi(b^{(i)})=b\phi(p_i) .
\end{equation*}
Indeed $b^{(i)}\le b^{(i+1)}=b\phi(b^{(i)})$, $u\le ub'=b\phi(u)$ and the map $v\mapsto b\phi(v)$ is an automorphism of the lattice $B$.

For $0\le i<m$ we insert between $p_i$ and $p_{i+1}$ the elements of the chain~\eqref{s2:chain} in $L_I$ for $a=p_i$ and $a'=p_{i+1}$. After deletion of repetitions the resulting chain is $1=a_0<a_1<\dots<a_n=u$, with $n=0$ if $u=1$. For $1\le j\le n$ there is an index $i$ with $0\le i<m$ such that $a_{j-1}$ and $a_j$ are consecutive distinct terms of the chain from $p_i$ to $p_{i+1}$. By~\eqref{s2:chain} and the inequality for $p_{i+1}$ we have
\begin{equation*}
 a_j\le h(a_{j-1}),\qquad a_j\le p_{i+1}\le b\phi(p_i)\le b\phi(a_{j-1}) .
\end{equation*}
Let $I_j$ be the target of $a_j$ and let $b_j=a_j^{-1}b\phi(a_j)$ for $0\le j\le n$. We have $b_0=b$ and $b_n=b'$.
For $0\le j<n$ we have $a_j\le a_{j+1}\le b\phi(a_j)$, and $b\phi(a_j)$ belongs to $\mathcal{C}(I,\phi(I_j))$. Hence $b_j$ is a ribbon $I_j\to\phi(I_j)$ by Proposition~\ref{s2:lattice}\textup{(i)}. The element $b_n=b'$ is a ribbon by hypothesis.
For $1\le j\le n$ the ribbon $a_{j-1}^{-1}a_j$ is the lift $\mathbf{w}_j$ of $w_j=\overline{a_{j-1}}^{\,-1}\overline{a_j}$ by the inequality
$a_j\le h(a_{j-1})$ and Proposition~\ref{s2:lattice}\textup{(i)}. Multiplying $a_j\le b\phi(a_{j-1})$ on the left by $a_{j-1}^{-1}$ gives
$\mathbf{w}_j\le b_{j-1}$. We have $u=\mathbf{w}_1\cdots\mathbf{w}_n$ and $\mathbf{w}_j^{-1}b_{j-1}\phi(\mathbf{w}_j)=b_j$ by construction.

An automorphism as in \textup{(ii)} induces an automorphism of the lattice $B$ which commutes with $\phi$ and fixes $b$ and $u$. Hence it fixes all $b^{(i)}$ and all $p_i$. Since it preserves $I$, it maps $L_I$ onto itself. It commutes with $h$ by~\eqref{s2:L}, since it takes
the longest element of each standard parabolic subgroup to the longest element of its image. Hence it fixes the $a_j$, preserves their targets
and fixes the $b_j$ and $w_j$.
\end{proof}

\subsection{Step functions and the universal covering}\label{s2:cover}

Assume Hypothesis~\ref{s2:gallery}. We construct a universal covering of the complement in $M_{\mathbb{R}}\otimes_{\mathbb{R}}\mathbb{C}$ of the hyperplanes
$\ker(\alpha)\otimes_{\mathbb{R}}\mathbb{C}$ with $\alpha\in\Psi$. Let $x$ be a point of this complement. When $t$ runs through a half-open interval of length $\pi$, the real vector
$\operatorname{Re}(e^{it}x)$ crosses each hyperplane $\ker(\alpha)$ exactly once. The nondecreasing right-continuous step functions $f\colon\mathbb{R}\to L$ with
$f(t+\pi)=h(f(t))$ for all $t\in\mathbb{R}$ form a metric space $Q$. A point of the covering over $x$ corresponds to an element $f$ of $Q$ such that for each $t$ outside a discrete set the chamber $\mathfrak{C}(f(t))$ contains $\operatorname{Re}(e^{it}x)$. In the proof of
Theorem~\ref{s2:contractible} we use greatest lower bounds in $L$ to show that $Q$ is contractible.

\begin{definition}\label{s2:Q}
Assume Hypothesis~\ref{s2:gallery}. Let $Q$ be the set of nondecreasing functions $f\colon\mathbb{R}\to L$ with the following properties. For all $t\in\mathbb{R}$ we have $f(t+\pi)=h(f(t))$, and for each $t\in\mathbb{R}$ there is $\varepsilon>0$ such that $f$ is constant on $[t,t+\varepsilon)$. Let $f,f'\in Q$. We write $f\le f'$ if $f(t)\le f'(t)$ for all $t\in\mathbb{R}$. For $t\in\mathbb{R}$ let $R_tf\in Q$ be the
function $t'\mapsto f(t+t')$, and let
\begin{equation}\label{s2:metric}
 \operatorname{dist}(f,f')=\inf\{\kappa\ge0\mid f\le R_\kappa f'\text{ and }f'\le R_\kappa f\}.
\end{equation}
\end{definition}

Let $f\in Q$ and $t\in\mathbb{R}$. For $t\le t'\le t+\pi$ we have $f(t)\le f(t')\le f(t+\pi)=h(f(t))$. By \ref{s2:G1} the sets
$\Psi(\mathfrak{C}(f(t)),\mathfrak{C}(f(t')))$ increase from $\varnothing$ to $\Psi$ when $t'$ increases from $t$ to $t+\pi$, and they determine $f(t')$.
Hence $f$ has at most $|\Psi|$ jumps in the interval $(t,t+\pi]$. Any two elements $f,f'$ of $Q$ have a greatest lower bound
$f\wedge f'$ in $Q$, which is given by $(f\wedge f')(t)=f(t)\wedge f'(t)$, since $h$ preserves greatest lower bounds. The maps $R_t$ are automorphisms of the ordered set $Q$, we have
$R_tR_{t'}=R_{t+t'}$, and $f\le R_tf$ for $t\ge0$. The number~\eqref{s2:metric} is finite. Indeed by \ref{s2:G1} and \ref{s2:G2} there is
$m\ge0$ with $f(\pi)\le h^m(f'(0))$ and $f'(\pi)\le h^m(f(0))$. For $0\le t<\pi$ we obtain $f(t)\le f(\pi)\le f'(m\pi)\le f'(t+m\pi)$. Since $h$ is an automorphism of the ordered set $L$, it follows that
$f\le R_{m\pi}f'$. In the same way $f'\le R_{m\pi}f$, and hence $\operatorname{dist}(f,f')\le m\pi$.

\begin{lemma}\label{s2:metriclemma}
Assume Hypothesis~\textup{\ref{s2:gallery}}, and let $Q$, $R_t$ and $\operatorname{dist}$ be as in Definition~\textup{\ref{s2:Q}}. For $f_1,f_2\in Q$ let $f_1\wedge f_2$ be their pointwise greatest lower bound. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $\operatorname{dist}$ is a metric on $Q$.
\item For $f_1,f_1',f_2,f_2'\in Q$ and $t,t'\in\mathbb{R}$ we have
\begin{equation*}\begin{aligned}[c]
 \operatorname{dist}(f_1\wedge f_2,f_1'\wedge f_2')&\le\max\{\operatorname{dist}(f_1,f_1'),\operatorname{dist}(f_2,f_2')\},\\
 \operatorname{dist}(R_tf_1,R_{t'}f_1')&\le|t-t'|+\operatorname{dist}(f_1,f_1').
\end{aligned}\end{equation*}
\item Let $f,f'\in Q$, and let $\kappa\in\mathbb{R}$ with $\operatorname{dist}(f,f')<\kappa$. Then $f(t-\kappa)\le f'(t)\le f(t+\kappa)$ for all $t\in\mathbb{R}$. In particular
for every $t\in\mathbb{R}$ we have $f(t)=f'(t)$ if $f$ has no jump in $(t-\kappa,t+\kappa]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part \textup{(iii)} follows from the definition of $\operatorname{dist}$, since $f\le R_tf$ for $t\ge0$. For $f,f',f''\in Q$ let $r>\operatorname{dist}(f,f')$ and $r'>\operatorname{dist}(f',f'')$. Then $f\le R_rf'\le R_{r+r'}f''$ and $f''\le R_{r'}f'\le R_{r+r'}f$. Taking infima gives the triangle inequality. Symmetry follows from~\eqref{s2:metric}. If $\operatorname{dist}(f,f')=0$, then $f(t)\le
f'(t+\kappa)$ and $f'(t)\le f(t+\kappa)$ for all $t$ and all $\kappa>0$. Since both functions are constant on some interval $[t,t+\varepsilon)$,
they are equal. This proves~\textup{(i)}.

The first inequality in \textup{(ii)} follows by taking greatest lower bounds in $f_i\le R_rf_i'$ and $f_i'\le R_rf_i$ for $i=1,2$ and every $r$ greater than both distances on the right, since $R_r$ preserves these bounds. The second inequality follows from the triangle inequality, since the maps $R_t$ preserve $\operatorname{dist}$ and $\operatorname{dist}(R_tf,R_{t'}f)\le|t-t'|$ for $f\in Q$.
\end{proof}

Assume Hypothesis~\ref{s2:gallery}. Let $M=M_{\mathbb{R}}\otimes_{\mathbb{R}}\mathbb{C}$, extend each $\alpha\in\Psi$ to a complex linear form on $M$, let
$\operatorname{Re}\colon M\to M_{\mathbb{R}}$ denote the real part, and let
\begin{equation*}
 M^{\mathrm{reg}}=\{x\in M\mid\alpha(x)\ne0\text{ for all }\alpha\in\Psi\}.
\end{equation*}
Let $x\in M^{\mathrm{reg}}$. For $\alpha\in\Psi$ the number $\alpha(\operatorname{Re}(e^{it}x))=\operatorname{Re}(e^{it}\alpha(x))$ vanishes for
exactly one $t$ in each half-open interval of length $\pi$, and it changes sign there. Let $\mathfrak{C}_t(x)$ be the chamber of $\Psi$ which
contains $\operatorname{Re}(e^{it'}x)$ for all $t'>t$ sufficiently close to $t$. For $t\le t'\le t+\pi$ the set $\Psi(\mathfrak{C}_t(x),\mathfrak
{C}_{t'}(x))$ consists of those $\alpha\in\Psi$ for which $\operatorname{Re}(e^{i\tau}\alpha(x))$ vanishes for some $\tau\in(t,t']$. Therefore
\begin{equation}\label{s2:rotation}
 \mathfrak{C}_{t'}(x)\le_{\mathfrak{C}_t(x)}\mathfrak{C}_{t''}(x)\ \text{ for }t\le t'\le t''\le t+\pi,\qquad\mathfrak{C}_{t+\pi}(x)=-\mathfrak{C}_t(x).
\end{equation}

\begin{definition}\label{s2:Mtilde}
Assume Hypothesis~\ref{s2:gallery}. Let $Q$, $R_t$ and $\operatorname{dist}$ be as in Definition~\ref{s2:Q}. In $M=M_{\mathbb{R}}\otimes_{\mathbb{R}}\mathbb{C}$ let $M^{\mathrm{reg}}$ be the complement of the complexified hyperplanes $\ker(\alpha)$ for $\alpha\in\Psi$. Let $x\in M^{\mathrm{reg}}$ and let $\mathfrak{C}_t(x)$ be the chamber defined above~\eqref{s2:rotation}. We say that $f\in Q$ \emph{lies over} $x$ if $\mathfrak{C}(f(t))=\mathfrak
{C}_t(x)$ for all $t\in\mathbb{R}$. Let
\begin{equation*}
 \widetilde{M}=\{(x,f)\in M^{\mathrm{reg}}\times Q\mid f\text{ lies over }x\},\qquad\varpi(x,f)=x,\qquad R_t(x,f)=(e^{it}x,R_tf)\quad(t\in\mathbb{R}).
\end{equation*}
The topology of $\widetilde{M}$ is that of a subspace of $M^{\mathrm{reg}}\times Q$, where $Q$ carries the topology of the metric
$\operatorname{dist}$. For $a\in L$ let $\widetilde{M}_a$ be the set of all $(x,f)\in\widetilde{M}$ such that $\operatorname{Re}x$ lies in a
chamber of $\Psi$ and $f(0)=a$.
\end{definition}

For example let $M_{\mathbb{R}}=\mathbb{R}$, $\Psi=\{\alpha\}$ with $\alpha(x)=x$, $L=\mathbb{Z}$ and $h(a)=a+1$, and let $\mathfrak{C}(a)$ be the
set of positive numbers if $a$ is even and the set of negative numbers if $a$ is odd. An element $f$ of $Q$ is determined by the number
$t_0$ at which it jumps from $-1$ to $0$, and $f$ lies over $x\in\mathbb{C}^\times$ if and only if $-\pi/2-t_0$ is a value of the argument of $x$.
Hence $\widetilde{M}$ is the usual universal covering of $\mathbb{C}^\times$.

\begin{lemma}\label{s2:covering}
Assume Hypothesis~\textup{\ref{s2:gallery}}, let $Q$ be as in Definition~\textup{\ref{s2:Q}}, and let $M$, $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$, $R_t$, $\widetilde{M}_a$ and $\mathfrak{C}_t(x)$ be as in
Definition~\textup{\ref{s2:Mtilde}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $x\in M^{\mathrm{reg}}$, $t_0\in\mathbb{R}$ and $a\in L$ with $\mathfrak{C}(a)=\mathfrak{C}_{t_0}(x)$. Then there is exactly one $f\in Q$
which lies over $x$ and satisfies $f(t_0)=a$.
\item The map $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$ is a covering.
\item The maps $R_t$ form a continuous action of $\mathbb{R}$ on $\widetilde{M}$. For $a\in L$ the set $\widetilde{M}_a$ is open in $\widetilde{M}$, and
$\varpi$ maps it homeomorphically onto the convex set $\{x\in M\mid\operatorname{Re}x\in\mathfrak{C}(a)\}$. Moreover for $(x,f)\in\widetilde{M}$ and $t\in\mathbb{R}$, if $\operatorname{Re}(e^{it}x)$ lies in a chamber of $\Psi$, then $R_t(x,f)\in\widetilde{M}_{f(t)}$.
\item The space $\widetilde{M}$ is path connected. If $a\le a'\le h(a)$ in $L$, then there is $y\in\widetilde{M}_a$ with $R_{\pi/2}(y)\in\widetilde{M}_{a'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $f\in Q$ lie over $x$ with $f(t_0)=a$. For $t_0\le t\le t_0+\pi$ we have $a\le f(t)\le h(a)$ and $\mathfrak{C}(f(t))=\mathfrak{C}_t(x)$. By
\ref{s2:G1} these two properties determine $f(t)$, and hence $f$ is unique. Conversely let $f(t)$ be the element with these two properties.
By~\eqref{s2:rotation} and \ref{s2:G1} the function $f$ is nondecreasing on $[t_0,t_0+\pi]$, and $f(t_0+\pi)=h(a)$. It is constant on every interval in $[t_0,t_0+\pi]$ on
which $t\mapsto\mathfrak{C}_t(x)$ is constant. Hence $f$ extends by $f(t+\pi)=h(f(t))$ to an element of $Q$, which lies over $x$
by~\eqref{s2:rotation}.

(ii) Let $x_0\in M^{\mathrm{reg}}$. Choose $t_0$ such that $\operatorname{Re}(e^{it_0}x_0)$ lies in a chamber, which is then $\mathfrak
{C}_{t_0}(x_0)$. Let $\Omega=\{x\in M\mid\operatorname{Re}(e^{it_0}x)\in\mathfrak{C}_{t_0}(x_0)\}$. This set is open and
convex and contains $x_0$. It is contained in $M^{\mathrm{reg}}$, since no $\alpha\in\Psi$ has a zero on a chamber. For $a\in L$ with $\mathfrak{C}(a)=\mathfrak{C}_{t_0}(x_0)$ and $x\in\Omega$ let $f_{a,x}$ be the element of
$Q$ over $x$ with $f_{a,x}(t_0)=a$, and let $\Omega_a=\{(x,f_{a,x})\mid x\in\Omega\}$. By \textup{(i)} the set $\varpi^{-1}(\Omega)$ is the
disjoint union of these sets, and there is at least one of them by \ref{s2:G1}. We show that $\Omega_a$ is open and that $x\mapsto(x,f_{a,x})$ is
continuous.

Let $(x,f)\in\Omega_a$. By \ref{s2:G1} the function $f$ has a jump only where $t\mapsto\mathfrak{C}_t(x)$ has one. Since $\operatorname{Re}(e^{it_0}x)$ lies in a chamber, the map $t\mapsto\mathfrak{C}_t(x)$ is constant in a neighbourhood of $t_0$. Therefore there is $\kappa>0$
such that $f$ has no jump in $(t_0-\kappa,t_0+\kappa]$. If $(x',f')\in\varpi^{-1}(\Omega)$ and $\operatorname{dist}(f,f')<\kappa$, then
$f'(t_0)=f(t_0)=a$ by Lemma~\ref{s2:metriclemma}\textup{(iii)}, and $(x',f')\in\Omega_a$. Hence $\Omega_a$ is open.

Fix $x\in\Omega$ and let $\kappa>0$. Choose $t_0<t_1<\dots<t_m=t_0+\pi$ with $t_j-t_{j-1}<\kappa$ for $1\le j\le m$ such that
$\operatorname{Re}(e^{it_j}x)$ lies in a chamber for $0\le j\le m$. The condition holds for $t_0$ and $t_0+\pi$. In $(t_0,t_0+\pi)$ each
$\alpha\in\Psi$ excludes only one point, and $\Psi$ is finite. Since the chambers are open, for all $x'$ in a neighbourhood of $x$ in
$\Omega$ we have $\operatorname{Re}(e^{it_j}x')\in\mathfrak{C}_{t_j}(x)$ for $0\le j\le m$. Hence $f_{a,x'}(t_j)=f_{a,x}(t_j)$ by \ref{s2:G1}, since both values
lie between $a$ and $h(a)$. The functions also agree at $t_j+n\pi$ for all $n\in\mathbb{Z}$ by Definition~\ref{s2:Q}. Each interval
$[t,t+\kappa]$ contains such a point $\tau$. Thus
\begin{equation*}
 f_{a,x'}(t)\le f_{a,x'}(\tau)=f_{a,x}(\tau)\le f_{a,x}(t+\kappa).
\end{equation*}
Exchanging $x$ and $x'$ gives $\operatorname{dist}(f_{a,x},f_{a,x'})\le\kappa$ by~\eqref{s2:metric}. This proves the continuity.
Hence $\varpi$ maps each of the open sets $\Omega_a$ homeomorphically onto $\Omega$, and $\varpi$ is a covering.

(iii) The first assertion holds by Lemma~\ref{s2:metriclemma}\textup{(ii)}, since $\mathfrak{C}_{t'}(e^{it}x)=\mathfrak{C}_{t+t'}(x)$. For the second one take
$t_0=0$ and $x_0\in\mathfrak{C}(a)$ in the proof of \textup{(ii)}. Then $\Omega_a=\widetilde{M}_a$. The third one follows from the definition
of $\widetilde{M}_a$.

(iv) Let $a\le a'\le h(a)$ in $L$. Choose $x_1\in\mathfrak{C}(a)$ and $x_2\in\mathfrak{C}(a')$, and let $x=x_1-ix_2$. Then $x\in M^{\mathrm{reg}}$, $\operatorname{Re}x=x_1$ and
$\operatorname{Re}(ix)=x_2$. By \textup{(i)} there is a point $y=(x,f)$ of $\widetilde{M}$ with $f(0)=a$. Then $a\le f(\pi/2)\le h(a)$ and $\mathfrak{C}(f(\pi/2))=\mathfrak{C}(a')$. Hence
$f(\pi/2)=a'$ and $R_{\pi/2}(y)\in\widetilde{M}_{a'}$. The path $t\mapsto R_t(y)$ with $0\le t\le\pi/2$ leads from
$\widetilde{M}_a$ to $\widetilde{M}_{a'}$, and by \textup{(iii)} these sets are homeomorphic to convex sets. Therefore each point of $\widetilde{M}_a$ is joined to
each point of $\widetilde{M}_{a'}$ by a path.
By~\eqref{s2:chain} this holds whenever $a\le a'$. By \ref{s2:G2} any two elements of $L$ have a common upper bound, and therefore it holds for
all $a,a'\in L$. Finally each $y\in\widetilde{M}$ is joined to a point of some $\widetilde{M}_a$ by a path $t\mapsto R_t(y)$.
\end{proof}

\subsection{Fixed points}\label{s2:fixed}

Assume Hypothesis~\ref{s2:gallery}, and let $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$ be the covering of Definition~\ref{s2:Mtilde}. We consider homeomorphisms $T$ of $\widetilde{M}$ for which there are $\vartheta\in\mathbb{R}$ and a linear
isometry $g$ of $M_{\mathbb{R}}$ which permutes the chambers of $\Psi$ such that
\begin{equation}\label{s2:lift}
 \varpi(T(y))=e^{-i\vartheta}g(\varpi(y))\qquad(y\in\widetilde{M}).
\end{equation}
The complex linear extension of $g$ to $M$ is also denoted by $g$.

\begin{lemma}\label{s2:action}
Assume Hypothesis~\textup{\ref{s2:gallery}}, and let $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$ and $R_t$ be as in Definition~\textup{\ref{s2:Mtilde}}. Let $T$ be a homeomorphism
of $\widetilde{M}$, let $\vartheta\in\mathbb{R}$, and let $g$ be a linear isometry of $M_{\mathbb{R}}$ which permutes the chambers of $\Psi$.
Suppose that~\eqref{s2:lift} holds for the complex linear extension of $g$. Then $T$ commutes with $R_t$ for all $t\in\mathbb{R}$. Moreover there is an automorphism $\nu$ of the ordered set $L$ which commutes with $h$ such that $\mathfrak{C}(\nu(a))=g(\mathfrak{C}(a))$
for $a\in L$ and
\begin{equation*}
 T(x,f)=\bigl(e^{-i\vartheta}g(x),\ t\mapsto\nu(f(t-\vartheta))\bigr)\qquad((x,f)\in\widetilde{M}).
\end{equation*}
\end{lemma}

\begin{proof}
For $y\in\widetilde{M}$ the paths $t\mapsto TR_t(y)$ and $t\mapsto R_tT(y)$ agree at $t=0$ and are lifts of the path $t\mapsto
e^{i(t-\vartheta)}g(\varpi(y))$. Since $\varpi$ is a covering by Lemma~\ref{s2:covering}\textup{(ii)}, they are equal. Let $\widehat{T}=R_\vartheta T$. Then $\varpi(\widehat{T}(y))=g(\varpi(y))$. By
Lemma~\ref{s2:covering}\textup{(iii)} the sets $\widetilde{M}_a$ are the connected components of the set of all $y\in\widetilde{M}$ for which
$\operatorname{Re}\varpi(y)$ lies in a chamber. Since $\widehat{T}$ permutes them, there is a bijection $\nu\colon L\to L$ with $\widehat
{T}(\widetilde{M}_a)=\widetilde{M}_{\nu(a)}$ and $\mathfrak{C}(\nu(a))=g(\mathfrak{C}(a))$. It commutes with $h$, since $R_\pi(\widetilde
{M}_a)=\widetilde{M}_{h(a)}$. Let $(x,f)\in\widetilde{M}$ and $\widehat{T}(x,f)=(g(x),f')$. For all $t$ outside a discrete set we have
$R_t(x,f)\in\widetilde{M}_{f(t)}$, and then $R_t\widehat{T}(x,f)=\widehat{T}R_t(x,f)\in\widetilde{M}_{\nu(f(t))}$ and $f'(t)=\nu(f(t))$. The last
equation holds for all $t$, because $f$ and $f'$ are constant on small intervals $[t,t+\varepsilon)$. The formula for $T=R_{-\vartheta}\widehat
{T}$ follows.

Let $a\le a'\le h(a)$. By Lemma~\ref{s2:covering}\textup{(iv)} there is $y=(x,f)\in\widetilde{M}$ with $f(0)=a$ and $f(\pi/2)=a'$. Since $\nu\circ f$ belongs to
$Q$, we have $\nu(a)\le\nu(a')$. By~\eqref{s2:chain} this holds for all $a\le a'$. The bijection of $L$ that corresponds
to $T^{-1}$ with angle $-\vartheta$ and isometry $g^{-1}$ is $\nu^{-1}$, since $R_{-\vartheta}T^{-1}=(R_\vartheta T)^{-1}$. Therefore $\nu^{-1}$ also preserves the order. Hence $\nu$ is an automorphism of the ordered set $L$.
\end{proof}

Let $Q$ be as in Definition~\ref{s2:Q} and let $T$, $g$, $\vartheta$ and $\nu$ be as in Lemma~\ref{s2:action}. For $f\in Q$ we define $Tf$ by the first of the following formulas. The second holds by Lemma~\ref{s2:action}.
\begin{equation}\label{s2:TonQ}
 \begin{aligned}
  (Tf)(t)&=\nu(f(t-\vartheta))&& (f\in Q,\ t\in\mathbb{R}),\\
  T(x,f)&=(e^{-i\vartheta}g(x),Tf)&& ((x,f)\in\widetilde{M}).
 \end{aligned}
\end{equation}
The map $f\mapsto Tf$ is an automorphism of the ordered set $Q$ which commutes with all maps $R_t$, and hence it is an isometry.

Let $M_\varnothing^{\mathrm{reg}}$ be the complement of the reflecting hyperplanes of $W$ in $E$. For a positive integer $d$ let $x\in M_\varnothing^{\mathrm{reg}}$ be an eigenvector of an element of $W$ with the eigenvalue
$e^{2\pi i/d}$. Let $\rho$ be the class in $\pi_1(M_\varnothing^{\mathrm{reg}}/W,Wx)$ of the loop $t\mapsto W(e^{it}x)$ for $0\le t\le2\pi/d$. Then $\rho^d$ is the full twist, represented by the same formula for $0\le t\le2\pi$. The $d$th roots of unity act on
$M_\varnothing^{\mathrm{reg}}/W$ by multiplication. Bessis, Digne and Michel~\cite[Conjecture~0.1]{BDM02} conjectured that the inclusion of the
fixed point set induces an isomorphism from its fundamental group onto the centraliser of $\rho$. The conjecture is stated for irreducible complex
reflection groups, and Bessis~\cite[Theorem~12.4(iii)]{Bessis15} proved for those which are well-generated that the fundamental group of the fixed point set is isomorphic to the centraliser of $\rho$.
In the proof of Theorem~\ref{s2:conjthm} we use the next theorem to determine the centralisers of
non-extendable periodic elements.

\begin{theorem}\label{s2:contractible}
Assume Hypothesis~\textup{\ref{s2:gallery}}, let $M$ be the complexification of $M_{\mathbb{R}}$ and let $\varpi\colon\widetilde{M}\to M^{\mathrm{reg}}$ be the covering of
Definition~\textup{\ref{s2:Mtilde}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The space $\widetilde{M}$ is contractible, and $\varpi$ is a universal covering.
\item Let $T$ be a homeomorphism of
$\widetilde{M}$ of finite order, and suppose that there are $\vartheta\in\mathbb{R}$ and a linear isometry $g$ of $M_{\mathbb{R}}$ which permutes
the chambers of $\Psi$ such that $\varpi(T(y))=e^{-i\vartheta}g(\varpi(y))$ for all $y\in\widetilde{M}$, where $g$ also denotes its complex linear extension to $M$. Then the set $\widetilde{M}^T$ of fixed points of $T$ in $\widetilde{M}$ is nonempty and contractible.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:fixed} is a special case of Theorem~\ref{s2:contractible}\textup{(ii)}. To see this let $\mathcal{A}$ be as in Theorem~\ref{thm:fixed}, and let $\Psi$ consist
of one linear form with kernel $H$ for each $H\in\mathcal{A}$. By Proposition~\ref{s2:simplicial}, Hypothesis~\ref{s2:gallery}
holds for $\Psi$ and the ordered set $L$ of all morphisms in the Deligne groupoid of $\Psi$ whose source is a fixed chamber. The linear isometry $g$ in Theorem~\ref{thm:fixed} permutes the hyperplanes in $\mathcal{A}$, and hence it permutes the chambers
of $\Psi$. Every universal covering of $M^{\mathrm{reg}}$ is isomorphic to $\varpi$ over $M^{\mathrm{reg}}$, and conjugation by such an
isomorphism takes a homeomorphism as in Theorem~\ref{thm:fixed} to one as in Theorem~\ref{s2:contractible}. For these arrangements the contractibility of $\widetilde
{M}$ is due to Deligne~\cite{Deligne72}. The points of $Q$ then correspond to the points of the universal covering of the geometric realisation of
the Garside nerve of the Deligne groupoid of $\Psi$, see~\cite[Example~3.4 and Section~7]{BessisGar}. The vertices of this covering are the elements of $L$, and its nondegenerate simplices are the chains $a_0<\dots<a_n\le h(a_0)$. An element $f$ of $Q$ corresponds
to the point of the simplex with the vertices $f(t)$, $0\le t<\pi$, whose barycentric coordinate at a vertex $a$ is $\pi^{-1}$ times the length of the
interval $\{t\in[0,\pi)\mid f(t)=a\}$. The metric~\eqref{s2:metric} on $Q$ is defined in the same way as the metric on a lattice with an action of $\mathbb{R}$
in~\cite[Section~2]{Haettel24}. The maps $R_t$ take the place of this action.

\begin{proof}[Proof of Theorem~\textup{\ref{s2:contractible}}]
For $T=1$ part~\textup{(ii)} says that $\widetilde{M}$ is contractible. Then the covering $\varpi$ of Lemma~\ref{s2:covering}\textup{(ii)} is universal. Therefore it is enough to prove~\textup{(ii)}. Let $Q$, $R_t$ and $\operatorname{dist}$ be as in Definition~\ref{s2:Q}, and let $T$ act on $Q$ as in~\eqref{s2:TonQ}. To use a $T$-equivariant contraction of $Q$ we construct a map from $Q$ to $M^{\mathrm{reg}}$ by integrating vectors chosen in the successive chambers and multiplied by $e^{-it}$ at time $t$.

\emph{Step 1. There is an element $f_0\in Q$ with $Tf_0=f_0$. Moreover there is a homotopy $\gamma_\lambda\colon Q\to Q$, $0\le\lambda\le1$,
from the identity to the constant map with value $f_0$ such that $T\gamma_\lambda=\gamma_\lambda T$ for all $\lambda$.} Since $L$ is nonempty,
there is a point $(x,f_1)\in\widetilde{M}$ by Lemma~\ref{s2:covering}\textup{(iii)}. Let $m$ be the order of $T$. By~\eqref{s2:TonQ} we have
$T^mf_1=f_1$. Since $T$ is an automorphism of the ordered set $Q$, it fixes the element $f_0=f_1\wedge Tf_1\wedge\dots\wedge T^{m-1}f_1$. For
$f\in Q$ let $\kappa=1+\operatorname{dist}(f,f_0)$, and for $0\le\lambda\le1$ let
\begin{equation*}
 \gamma_\lambda(f)=R_{\lambda\kappa}f\wedge R_{(1-\lambda)\kappa}f_0 .
\end{equation*}
The number $\kappa$ depends continuously on $f$, since $\operatorname{dist}$ is a metric. Hence $\gamma_\lambda(f)$ depends continuously on
$(f,\lambda)$ by Lemma~\ref{s2:metriclemma}\textup{(ii)}. By part~\textup{(iii)} we have $f\le R_\kappa f_0$ and $f_0\le R_\kappa f$, since
$\operatorname{dist}(f,f_0)<\kappa$. Therefore $\gamma_0(f)=f\wedge R_\kappa f_0=f$ and $\gamma_1(f)=R_\kappa f\wedge f_0=f_0$. The map $f\mapsto
Tf$ is an isometry of $Q$. It fixes $f_0$, preserves greatest lower bounds and commutes with all maps $R_t$. Hence $\kappa$ does not change if $f$
is replaced by $Tf$, and $\gamma_\lambda(Tf)=T\gamma_\lambda(f)$.

\emph{Step 2. There is a continuous map $\Xi\colon Q\to M^{\mathrm{reg}}$ such that $\Xi(Tf)=e^{-i\vartheta}g(\Xi(f))$ for all $f\in Q$, and such
that for every $(x,f)\in\widetilde{M}$ the segment from $\Xi(f)$ to $x$ is contained in $M^{\mathrm{reg}}$.} For a chamber $\mathfrak{C}$ let
$x_{\mathfrak{C}}$ be the centre of mass of the set of all $x\in\mathfrak{C}$ with $|x|\le1$. Then $x_{\mathfrak{C}}\in\mathfrak{C}$, since
$\mathfrak{C}$ is convex and open. We have $x_{g(\mathfrak{C})}=g(x_{\mathfrak{C}})$ and $x_{-\mathfrak{C}}=-x_{\mathfrak{C}}$. For $f\in Q$ let
\begin{equation*}
 \Xi(f)=\int_0^{2\pi}e^{-it}\,x_{\mathfrak{C}(f(t))}\,dt\in M .
\end{equation*}
Since $\mathfrak{C}(f(t+\pi))=-\mathfrak{C}(f(t))$, the integrand has period $\pi$. If $f_n\to f$, then for each $t$ at which $f$ is continuous we have $f_n(t)=f(t)$ for all sufficiently large $n$ by Lemma~\ref{s2:metriclemma}\textup{(iii)}. There are only finitely many jumps in $[0,2\pi]$. The integrands have norm at most $1$. Hence $\Xi$ is continuous by the dominated convergence theorem.
We have $x_{\mathfrak{C}((Tf)(t))}=g(x_{\mathfrak{C}(f(t-\vartheta))})$ by Lemma~\ref{s2:action}. The substitution $t\mapsto t+\vartheta$
and the periodicity of the integrand prove the formula for $\Xi(Tf)$.

Let $f\in Q$ and $\alpha\in\Psi$, and let $\beta(t)=\alpha(x_{\mathfrak{C}(f(t))})$ for $t\in\mathbb{R}$. By \ref{s2:G1} the sets $\Psi(\mathfrak{C}(f(0)),\mathfrak{C}(f(t)))$
increase from $\varnothing$ to $\Psi$ as $t$ increases from $0$ to $\pi$. Thus $\beta$ changes sign exactly once in $(0,\pi]$.
Since $\beta(t+\pi)=-\beta(t)$, we can choose $z\in\mathbb{C}^\times$ such that $\operatorname{Re}(e^{it}z)$ has the sign of $\beta(t)$
except at the zeros of the real part. Indeed there is $t_1\in\mathbb{R}$ such that $\beta$ is positive on $[t_1,t_1+\pi)$ and negative on $[t_1+\pi,t_1+2\pi)$, and we take $z=e^{-i(t_1+\pi/2)}$. Then $\operatorname{Re}(e^{it}z)=\sin(t-t_1)$. For any such $z$ we have
\begin{equation*}
 \operatorname{Re}\bigl(\overline{z}\,\alpha(\Xi(f))\bigr)
 =\int_0^{2\pi} \beta(t)\operatorname{Re}(e^{it}z)\,dt>0 .
\end{equation*}
This proves that $\Xi(f)\in M^{\mathrm{reg}}$. If $f$ lies over $x$, then we can take $z=\alpha(x)$ by the definition of $\mathfrak{C}_t(x)$.
The real linear form $\operatorname{Re}(\overline{z}\,\alpha)$ then takes the value $|z|^2>0$ at $x$. Its value at $\Xi(f)$ is also positive by the integral formula for $\operatorname{Re}\bigl(\overline{z}\,\alpha(\Xi(f))\bigr)$. Hence it is positive on the whole segment,
and $\alpha$ does not vanish there.

\emph{Step 3. The set $\widetilde{M}^T$ is nonempty and contractible.} Let $f_0$ and $\gamma_\lambda$ be as in Step~1, and let $\Xi$ be as in
Step~2. For $y=(x,f)\in\widetilde{M}$ let
\begin{equation*}
 \Theta_\lambda(y)=\begin{cases}(1-\lambda)x+\lambda\,\Xi(f)&(0\le\lambda\le1),\\\Xi(\gamma_{\lambda-1}(f))&(1\le\lambda\le2).\end{cases}
\end{equation*}
The two formulas agree for $\lambda=1$, since $\gamma_0(f)=f$. By Steps~1 and~2 the point $\Theta_\lambda(y)$ belongs to $M^{\mathrm{reg}}$ and
depends continuously on $(y,\lambda)$. Hence the maps $\Theta_\lambda\colon\widetilde{M}\to M^{\mathrm{reg}}$, $0\le\lambda\le2$, form a homotopy from
$\varpi$ to the constant map with value $\Xi(f_0)$. By the homotopy lifting property of the covering $\varpi$ there is a homotopy
$\widetilde{\Theta}_\lambda\colon\widetilde{M}\to\widetilde{M}$, $0\le\lambda\le2$, such that $\widetilde{\Theta}_0$ is the identity and
$\varpi\widetilde{\Theta}_\lambda=\Theta_\lambda$ for all $\lambda$. The map $\widetilde{\Theta}_2$ takes $\widetilde{M}$ into the fibre of $\varpi$ over
$\Xi(f_0)$. This fibre is discrete, and $\widetilde{M}$ is connected by Lemma~\ref{s2:covering}\textup{(iv)}. Hence $\widetilde{\Theta}_2$ is constant.
Let $y_0$ be its value.

For $y\in\widetilde{M}$ and $0\le\lambda\le2$ we have $\Theta_\lambda(T(y))=e^{-i\vartheta}g(\Theta_\lambda(y))$ by~\eqref{s2:TonQ}, Step~1 and
Step~2. Hence by~\eqref{s2:lift} the paths $\lambda\mapsto\widetilde{\Theta}_\lambda(T(y))$ and $\lambda\mapsto T\widetilde{\Theta}_\lambda(y)$ are lifts of
the same path, and both start at $T(y)$. Since $\varpi$ is a covering, they are equal. Therefore $\widetilde{\Theta}_\lambda T=T\widetilde{\Theta}_\lambda$ for
all $\lambda$. For $\lambda=2$ this says that $y_0=T(y_0)$. Hence $\widetilde{M}^T$ is nonempty. The maps $\widetilde{\Theta}_\lambda$ preserve
$\widetilde{M}^T$, and their restrictions form a homotopy from the identity of $\widetilde{M}^T$ to the constant map with value $y_0$. Therefore
$\widetilde{M}^T$ is contractible.
\end{proof}

\subsection{Maps between the coverings}

By Proposition~\ref{s2:lattice} we can apply the results of Sections~\ref{s2:cover} and~\ref{s2:fixed} to the ordered sets $L_J$ with $J\subseteq S$.

\begin{definition}\label{s2:coverings}
We use $W,S,E$ and $\Phi$ as in Section~\ref{s2:ribbons}. For $J\subseteq S$ let $\Psi_J$ be the set of restrictions of the roots in $\Phi\setminus\Phi_J$ to $M_{J,\mathbb{R}}=E_{\mathbb{R}}^{W_J}$, and let $L_J=\bigcup_{J'\subseteq S}\mathcal{C}(J,J')$ have the order induced by $B$ and the maps~\eqref{s2:L}.
Let $\varpi\colon\widetilde{M}_J\to M_J^{\mathrm{reg}}$ be the covering of Definition~\ref{s2:Mtilde} for $M_{J,\mathbb{R}}$, $\Psi_J$ and $L_J$, where $M_J^{\mathrm{reg}}=\{x\in E\mid C_W(x)=W_J\}$.
For $a\in L_J$ let $\widetilde{M}_{J,a}$ be the subset $\widetilde{M}_a$ of $\widetilde{M}_J$ in that definition. For $x\in M_J^{\mathrm{reg}}$ with $\operatorname{Re}x\in\mathfrak{C}_J$ let $f_x\colon\mathbb{R}\to L_J$ be the function with $(x,f_x)\in\widetilde{M}_J$ and $f_x(0)=1$.
\end{definition}

By Theorem~\ref{s2:contractible}\textup{(i)} the space $\widetilde{M}_J$ is contractible, and $\varpi$ is a universal covering. The function $f_x$ exists and
is unique by Lemma~\ref{s2:covering}\textup{(i)}, since $\mathfrak{C}(1)=\mathfrak{C}_J$. The point $(x,f_x)$ belongs to $\widetilde{M}_{J,1}$. The
map $u\mapsto\overline{u}$ extends to a homomorphism from $B\rtimes\langle\phi\rangle$ to $\operatorname{GL}(E)$ which maps $\phi$ to $\phi$. Let
$m\in\mathbb{Z}$, $J,J'\subseteq S$ and $u\in\mathcal{C}(J,\phi^m(J'))$. Then $\overline{u}\phi^m\alpha_{J'}=\alpha_J$, and $a\mapsto u\phi^m(a)$ is
an isomorphism of ordered sets $L_{J'}\to L_J$ which commutes with $h$. Since $\phi\mathfrak{C}_{J''}=\mathfrak{C}_{\phi(J'')}$ for $J''\subseteq S$, we
also have $\mathfrak{C}(u\phi^m(a))=\overline{u}\phi^m(\mathfrak{C}(a))$ for $a\in L_{J'}$. Therefore we have a homeomorphism
\begin{equation}\label{s2:star}
 (u\phi^m)_*\colon\widetilde{M}_{J'}\to\widetilde{M}_J,\qquad(x,f)\mapsto\bigl(\overline{u}\phi^m(x),\ t\mapsto u\phi^m(f(t))\bigr).
\end{equation}
These maps are compatible with the product in $B\rtimes\langle\phi\rangle$, and they commute with the maps $R_t$. If $f(0)=1$, then the second
component of $(u\phi^m)_*(x,f)$ has the value $u$ at $0$. Hence $u$ is determined by $m$ and $(u\phi^m)_*$. By
Proposition~\ref{s2:lattice}\textup{(ii)} we have
\begin{equation}\label{s2:fulltwist}
 (\Pi_J)_*=R_{2\pi}\quad\text{on }\widetilde{M}_J .
\end{equation}

\begin{lemma}\label{s2:transitive}
With $W,S$ and $\mathcal C$ as in Section~\ref{s2:ribbons}, let $J,J'\subseteq S$, and let $y=(x,f)\in\widetilde{M}_J$ and
$y'=(x',f')\in\widetilde{M}_{J'}$ be points of the coverings in Definition~\textup{\ref{s2:coverings}}. Suppose that $x$ and $x'$ are conjugate under $W$. For morphisms $u$ of $\mathcal{C}$ and $m\in\mathbb{Z}$ let $(u\phi^m)_*$ be the map~\eqref{s2:star}, and for $t\in\mathbb{R}$ let $R_t$ be as in Definition~\textup{\ref{s2:Mtilde}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is exactly one $u\in\mathcal{C}(J,J')$ with $u_*(y')=y$.
We have $u=f(0)f'(0)^{-1}$, and $\overline{u}$ is the unique $w\in W$ with $w(x')=x$ and $w\alpha_{J'}=\alpha_J$.
\item Let $u$ be as in \textup{(i)}, and let $\vartheta\in\mathbb{R}$, $b\in\mathcal{C}(J,\phi(J))$ and $b'\in\mathcal{C}(J',\phi(J'))$. If $(b\phi)_*(y)=R_\vartheta(y)$ and
$(b'\phi)_*(y')=R_\vartheta(y')$, then $u(b'\phi)u^{-1}=b\phi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $C_W(x')=W_{J'}$ and $C_W(x)=W_J$, the elements $w\in W$ with $w(x')=x$ form a coset of $W_J$ and satisfy $wW_{J'}w^{-1}=W_J$.
By~\eqref{s2:coset} these elements take $\Phi_{J'}$ to $\Phi_J$, and exactly one of them takes $\alpha_{J'}$ to $\alpha_J$. Let $w$ be this element. Since
$w\Phi_{J'}=\Phi_J$, the set $w\mathfrak{C}_0(x')$ is a chamber of $\Psi_J$. It contains $w\operatorname{Re}(e^{it}x')=\operatorname{Re}(e^{it}x)$ for
all sufficiently small $t>0$, and hence it is $\mathfrak{C}_0(x)$. The functions $f$ and $f'$ lie over $x$ and $x'$, respectively. Therefore
$\mathfrak{C}(f(0))=\mathfrak{C}_0(x)=w\mathfrak{C}_0(x')=w\mathfrak{C}(f'(0))$. Let $J''$ be the target of
$f'(0)$. By~\eqref{s2:L} and~\eqref{s2:morphisms} we have $w\mathfrak{C}(f'(0))=w\overline{f'(0)}\mathfrak{C}_{J''}$ and
$w\overline{f'(0)}\alpha_{J''}=w\alpha_{J'}=\alpha_J$. Hence by Lemma~\ref{s2:chambers} the set $J''$ is also the target of $f(0)$, and
$\overline{f(0)}=w\overline{f'(0)}$. Thus $u=f(0)f'(0)^{-1}$ belongs to $\mathcal{C}(J,J')$ and $\overline{u}=w$.
The points $u_*(y')$ and $y$ lie over $x$, and their second components agree at $0$. Hence $u_*(y')=y$ by Lemma~\ref{s2:covering}\textup{(i)}.
Conversely let $v\in\mathcal{C}(J,J')$ with $v_*(y')=y$. Then $vf'(0)=f(0)$ and $v=u$. Therefore $u$ is unique.

(ii) The element $b\phi(u)b'^{-1}$ belongs to $\mathcal{C}(J,J')$, since $\phi(u)\in\mathcal{C}(\phi(J),\phi(J'))$. In
$B\rtimes\langle\phi\rangle$ we have $b\phi(u)b'^{-1}(b'\phi)=b\phi(u)\phi=(b\phi)u$. Hence the assumptions on $b$ and $b'$ imply
\begin{equation*}
 (b\phi(u)b'^{-1})_*R_\vartheta(y')=(b\phi(u)b'^{-1})_*(b'\phi)_*(y')=(b\phi)_*u_*(y')=(b\phi)_*(y)=R_\vartheta(y) .
\end{equation*}
Since $(b\phi(u)b'^{-1})_*$ commutes with $R_\vartheta$, it takes $y'$ to $y$. By uniqueness in \textup{(i)} we have $b\phi(u)b'^{-1}=u$, that is, $u(b'\phi)u^{-1}=b\phi$.
\end{proof}

Let $J\subseteq S$. The stabiliser in $W$ of each point of $M_J^{\mathrm{reg}}$ is $W_J$. Thus $N_W(W_J)/W_J$ acts with trivial stabilisers on $M_J^{\mathrm{reg}}$, and two points there are $W$-conjugate only if they are $N_W(W_J)$-conjugate. Moreover $M_J^{\mathrm{reg}}=M_J\cap WM_J^{\mathrm{reg}}$. Indeed if $x\in M_J$ is $W$-conjugate to a point of $M_J^{\mathrm{reg}}$, then its stabiliser contains $W_J$ and has order $|W_J|$. Hence $M_J^{\mathrm{reg}}$ is closed in $WM_J^{\mathrm{reg}}$, and its quotient by $N_W(W_J)/W_J$ is homeomorphic to its image in $E/W$ since $W$ is finite. Therefore $y\mapsto W\varpi(y)$ is a universal covering of this image by $\widetilde{M}_J$. By
Lemma~\ref{s2:transitive}\textup{(i)} for $J'=J$ the group $\mathcal{C}(J,J)$ acts simply transitively on the fibres of this map. With paths composed from left to right we therefore obtain for $y\in\widetilde{M}_J$ an isomorphism from the fundamental group of the image of $M_J^{\mathrm{reg}}$ in $E/W$ with base point $W\varpi(y)$ onto $\mathcal{C}(J,J)$. The class of a loop is mapped to $u$ if its lift starting at $y$ ends at $u_*(y)$. Garnier, Heng, Licata and Yacobi~\cite[Theorems~1.8 and~6.7]{GHLY25} described the same fundamental group as the quotient of the normaliser of $B_J$ in $B$ by $B_J$. By Godelle's theorem~\cite[Proposition~4.4]{Godelle03} in the form of~\cite[Theorem~5.6]{GHLY25}, this quotient is isomorphic to $\mathcal{C}(J,J)$.

\subsection{Eigenspaces}

Part~\textup{(i)} of the next lemma is due to Springer~\cite{Springer74} and part~\textup{(ii)} to Lehrer and Springer~\cite{LSfirst}.
Brou\'e, Malle and Michel~\cite[Theorems~5.1(3) and~5.2]{BMM99} formulated part~\textup{(i)} and the first assertion of part~\textup{(ii)} in the language of Sylow theory.

\begin{lemma}\label{s2:springer}
With $W,E$ and $\Phi$ as in Section~\ref{s2:ribbons}, let $\zeta$ be a root of unity, let $\phi_1\in\operatorname{GL}(E)$ be an element of finite order which normalises $W$, and let $\mathcal{V}$ be
the set of subspaces $\ker(c-\zeta)$ of $E$ with $c\in W\phi_1$, ordered by inclusion. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The maximal elements of $\mathcal{V}$ form one orbit under $W$.
\item Let $V$ be a maximal element of $\mathcal{V}$, and let $C=N_W(V)/C_W(V)$. Then $C$ acts on $V$ as a group
generated by reflections. Its reflecting hyperplanes are the subspaces $V\cap\ker(\alpha)$ with $\alpha\in\Phi$ and $\alpha(V)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By a theorem of Springer~\cite[Theorem~6.2(ii),(iii)]{Springer74} every element of $\mathcal{V}$ is contained in an element of
$\mathcal{V}$ of maximal dimension, and the elements of maximal dimension form one orbit under $W$. Hence these are the maximal elements of
$\mathcal{V}$.

(ii) Let $c\in W\phi_1$ with $V=\ker(c-\zeta)$. Since $\phi_1$ has finite order and normalises $W$, the group generated by $W$ and $\phi_1$
is finite, and it preserves a positive definite Hermitian form on $E$. By \textup{(i)} no element of $\mathcal{V}$ has a larger dimension than $V$,
and we have $W\phi_1=cW$. By~\cite[Lemma~6.1(i)]{Springer74} there is a set of basic invariants of $W$ which are eigenvectors of $c$. Hence
the first assertion of~\textup{(ii)} follows from~\cite[Theorem~5.1]{LSfirst} and the description of the reflecting hyperplanes from~\cite[Theorem~1.1]{LS99}.
\end{proof}

\subsection{Rotations and periodic elements}

\begin{definition}\label{s2:rotdef}
With $S,\phi$ and $\mathcal C$ as in Section~\ref{s2:ribbons}, let $I\subseteq S$, $b\in\mathcal{C}(I,\phi(I))$ and $\vartheta\in\mathbb{R}$, and let $x\in M_I^{\mathrm{reg}}$ with
$\operatorname{Re}x\in\mathfrak{C}_I$. Let $f_x$ be the function in Definition~\ref{s2:coverings}, let $(b\phi)_*$ be the map~\eqref{s2:star}, and let $R_\vartheta$ be as in Definition~\ref{s2:Mtilde}. We say that $b\phi$ is \emph{the rotation
through $\vartheta$ at $x$} if $(b\phi)_*(x,f_x)=R_\vartheta(x,f_x)$.
\end{definition}

By Lemma~\ref{s2:covering}\textup{(i)} and~\eqref{s2:star} this means that $\overline{b}\phi(x)=e^{i\vartheta}x$ and $b=f_x(\vartheta)$. For
example let $\phi=1$. By~\eqref{s2:fulltwist} the element $\Pi_I$ is the rotation through $2\pi$ at every point $x\in M_I^{\mathrm{reg}}$ with
$\operatorname{Re}x\in\mathfrak{C}_I$. If $I=\varnothing$ and such a point $x$ satisfies $w_0(x)=-x$, then $\mathbf{w}_0$ is the rotation through
$\pi$ at $x$, since $f_x(\pi)=h(1)=\mathbf{w}_0$.

\begin{lemma}\label{s2:rotationlemma}
With $W,S,\phi$ and $E$ as in Section~\ref{s2:ribbons}, let $I\subseteq S$ and $c\in W\phi$ with $c\alpha_I=\alpha_I$. For integers $k\ge0$ and $d\ge1$ let $\vartheta=2\pi k/d$ and
$\zeta=e^{i\vartheta}$. Suppose that $x\in M_I^{\mathrm{reg}}$, $\operatorname{Re}x\in\mathfrak{C}_I$ and $c(x)=\zeta x$. For this $x$ let $f_x$ be the function in
Definition~\textup{\ref{s2:coverings}}, and let $b=f_x(\vartheta)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The element $b$ is a ribbon $I\to\phi(I)$ with $\overline{b}\phi=c$, and $b\phi$ is the rotation through $\vartheta$ at $x$.
\item We have $\phi^d(I)=I$ and $(b\phi)^d=\Pi_I^k\phi^d$.
\item Let $j\in\mathbb{Z}$ with $|\vartheta-2\pi j|\le\pi$, and let $w=\overline{b}$ and $v=w^{-1}$. Then
\begin{equation}\label{s2:shape}
 b=\Pi_I^j\,\mathbf{w}\quad\text{if }0\le\vartheta-2\pi j\le\pi,\qquad b=\Pi_I^j\,\mathbf{v}^{-1}\quad\text{if }{-\pi}\le\vartheta-2\pi j\le0 .
\end{equation}
In particular $b$ depends only on $c$, $I$ and $\vartheta$, and not on $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $y=(x,f_x)$. The points $R_\vartheta(y)$ of $\widetilde{M}_I$ and $\phi_*(y)$ of $\widetilde{M}_{\phi(I)}$ lie over $\zeta x$ and $\phi(x)$, respectively. Their second
components have at $0$ the values $f_x(\vartheta)=b$ and $\phi(f_x(0))=1$. The element $c\phi^{-1}$ of $W$ takes $\phi(x)$ to $\zeta x$ and
$\alpha_{\phi(I)}$ to $\alpha_I$. By Lemma~\ref{s2:transitive}\textup{(i)}, applied to $R_\vartheta(y)$ and $\phi_*(y)$ in place of $y$ and $y'$, we
have $b\in\mathcal{C}(I,\phi(I))$, $\overline{b}=c\phi^{-1}$ and $(b\phi)_*(y)=b_*\phi_*(y)=R_\vartheta(y)$. The last equation says that $b\phi$ is
the rotation through $\vartheta$ at $x$. Since $k\ge0$, we have $b=f_x(\vartheta)\ge f_x(0)=1$, and hence $b$ is a ribbon by~\eqref{s2:morphisms}.

(ii) Since $(b\phi)_*$ commutes with $R_\vartheta$, we can iterate the equality in \textup{(i)}. By~\eqref{s2:fulltwist} we obtain $(b\phi)^d_*(x,f_x)=R_{2\pi k}(x,f_x)=(\Pi_I^k)_*(x,f_x)$. Let $(b\phi)^d=u\phi^d$ with
$u\in\mathcal{C}(I,\phi^d(I))$. The values of the second components at $0$ are $u$ and $\Pi_I^k$. Hence $u=\Pi_I^k$, and its target $\phi^d(I)$ is $I$.

(iii) Let $a=f_x(\vartheta-2\pi j)$. By~\eqref{s2:fulltwist} we have $b=\Pi_I^ja$, and $\overline{a}=w$. If $0\le\vartheta-2\pi j\le\pi$, then
$1\le a\le h(1)$ and $a=\mathbf{w}$ by Proposition~\ref{s2:lattice}\textup{(i)}. If $-\pi\le\vartheta-2\pi j\le0$, then $a\le1\le h(a)$ and
$a^{-1}=\mathbf{v}$.
\end{proof}

\begin{definition}\label{s2:periodicdef}
We use the notation of Section~\ref{s2:ribbons} for $(W,S)$, the groupoid $\mathcal{C}$, the automorphism $\phi$ and the braids $\Pi_I$. Let $I\subseteq S$ and $b\in\mathcal{C}(I,\phi(I))$. The \emph{centraliser} of $b\phi$ in $\mathcal{C}(I,I)$ is the group
\begin{equation*}
 C_{\mathcal{C}}(b\phi)=\{u\in\mathcal{C}(I,I)\mid ub=b\phi(u)\}.
\end{equation*}
Let $d,k\ge1$ be integers. We say that $b\phi$ is \emph{$(d,2k)$-periodic} at $I$ if $(b\phi)^d=\Pi_I^k\phi^d$.
\end{definition}

The equation $ub=b\phi(u)$ says that $u$ commutes with $b\phi$ in $B\rtimes\langle\phi\rangle$. By~\eqref{s2:morphisms} we have
$b\phi(\Pi_I)=b\,\Pi_{\phi(I)}=\Pi_Ib$. Hence $\Pi_I$ belongs to the centre of $C_{\mathcal{C}}(b\phi)$, and for each $u\in
C_{\mathcal{C}}(b\phi)$ the element $\Pi_I^mu$ is a ribbon if $m$ is large. If $b\phi$ is $(d,2k)$-periodic at $I$, then $\phi^d(I)=I$, since
$(b\phi)^d\phi^{-d}\in\mathcal{C}(I,\phi^d(I))$. For ribbons $b$ the definition of a periodic element is that of Digne and
Michel~\cite[Section~5]{DM14}. If $b\phi$ is $(d,2k)$-periodic at $I$, then by the next theorem there is a point $x\in E$ with
$\overline{b}\phi(x)=\exp(2\pi ik/d)\,x$ and $C_W(x)=W_I$. For ribbons $b$ compare~\cite[Theorem~8.3(ii)]{DM14}.

\begin{theorem}\label{s2:eigenvector}
With $W,S,E,\phi$ and $\mathcal C$ as in Section~\ref{s2:ribbons}, let $d,k\ge1$ be integers, let $I\subseteq S$, and let $b\in\mathcal{C}(I,\phi(I))$ be such that $b\phi$ is $(d,2k)$-periodic at $I$. Let
$\vartheta=2\pi k/d$, $\zeta=e^{i\vartheta}$ and $c=\overline{b}\phi$. On the space $\widetilde{M}_I$ in Definition~\textup{\ref{s2:coverings}} let $T$ be the homeomorphism $R_{-\vartheta}(b\phi)_*$, where $R_{-\vartheta}$ is as in Definition~\textup{\ref{s2:Mtilde}} and $(b\phi)_*$ is the map~\eqref{s2:star}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The order of $T$ is finite, and the fixed point set $\widetilde{M}_I^T$ is nonempty and contractible.
\item The map $\varpi\colon\widetilde{M}_I\to M_I^{\mathrm{reg}}$ of Definition~\textup{\ref{s2:coverings}} restricts to a universal covering
\begin{equation*}
 \widetilde{M}_I^T\longrightarrow\ker(c-\zeta)\cap M_I^{\mathrm{reg}}=\{x\in E\mid c(x)=\zeta x,\ C_W(x)=W_I\} .
\end{equation*}
\item Let $\Psi_I$ be the set of forms in Definition~\textup{\ref{s2:coverings}}. Then there is a point $x\in\ker(c-\zeta)\cap M_I^{\mathrm{reg}}$ whose real part lies in a chamber of $\Psi_I$. For every such $x$ there is
a point $(x,f_1)\in\widetilde{M}_I^T$ such that $f_1(0)$ is a ribbon. For any point $(x,f)\in\widetilde{M}_I^T$ such that $\operatorname{Re}x$ lies in a chamber of $\Psi_I$, let $a=f(0)$, let $J$ be the target of $a$, and let
$x'=\overline{a}^{\,-1}x$ and $b_1=a^{-1}b\phi(a)$. Then $\operatorname{Re}x'\in\mathfrak{C}_J$ and $(a^{-1})_*(x,f)=(x',f_{x'})$,
where $f_{x'}$ is the function in Definition~\textup{\ref{s2:coverings}}.
Moreover $b_1$ is a ribbon $J\to\phi(J)$, and $b_1\phi=a^{-1}(b\phi)a$ is $(d,2k)$-periodic at $J$, and it is the rotation
through $\vartheta$ at $x'$.
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{s2:fulltwist} we have $T^d=R_{-2\pi k}(\Pi_I^k)_*(\phi^d)_*=(\phi^d)_*$ on $\widetilde{M}_I$. Since $\phi$ has finite order, the order
of $T$ is finite. By~\eqref{s2:morphisms} we have $c\alpha_I=\alpha_I$. Hence the isometry $c$ of $E_{\mathbb{R}}$ preserves $M_{I,\mathbb{R}}$ and permutes the roots in $\Phi\setminus\Phi_I$ and the chambers of $\Psi_I$. By~\eqref{s2:star} the homeomorphism $T$ satisfies~\eqref{s2:lift}, where $g$ is the restriction of $c$ to $M_{I,\mathbb{R}}$.
Therefore \textup{(i)} holds by Theorem~\ref{s2:contractible}\textup{(ii)}.

(ii) By~\eqref{s2:lift} with $g=c$ we have $\varpi(T(y))=\zeta^{-1}c(\varpi(y))$ for $y\in\widetilde{M}_I$. Hence $\varpi$ maps
$\widetilde{M}_I^T$ into the set $\ker(c-\zeta)\cap M_I^{\mathrm{reg}}$ of fixed points of $\zeta^{-1}c$ on $M_I^{\mathrm{reg}}$. This set is
not empty by \textup{(i)}. Thus no root in $\Phi\setminus\Phi_I$ vanishes identically on $\ker(c-\zeta)\cap M_I$. Hence $\ker(c-\zeta)\cap M_I^{\mathrm{reg}}$ is the complement of finitely many complex hyperplanes in $\ker(c-\zeta)\cap M_I$. In particular it is path connected and locally path connected. Let $\gamma$ be a path in
this set, and let $\widetilde{\gamma}$ be a lift of $\gamma$ to $\widetilde{M}_I$ with initial point in $\widetilde{M}_I^T$. Since $\zeta^{-1}c$
fixes the points of $\gamma$, the path $T\widetilde{\gamma}$ is a lift of $\gamma$ with the same initial point. Thus
$T\widetilde{\gamma}=\widetilde{\gamma}$. This shows that $\widetilde{M}_I^T$ contains every path component of
$\varpi^{-1}(\ker(c-\zeta)\cap M_I^{\mathrm{reg}})$ which it meets. By \textup{(i)} the set $\widetilde{M}_I^T$ is nonempty and path connected.
Hence it is one of these path components. As $\ker(c-\zeta)\cap M_I^{\mathrm{reg}}$ is path connected and locally path connected, the
restriction of $\varpi$ to $\widetilde{M}_I^T$ is a covering of the whole set. It is a universal covering, since $\widetilde{M}_I^T$ is simply
connected by \textup{(i)}.

(iii) If $x\in\ker(c-\zeta)\cap M_I^{\mathrm{reg}}$, then $e^{it}x$ also belongs to this set, and $\operatorname{Re}(e^{it}x)$ lies in a chamber for all sufficiently
small $t>0$. As the set is not empty by \textup{(ii)}, this proves the first assertion of \textup{(iii)}. Let $x$ be any point of this set whose real part lies in a chamber. By \textup{(ii)} there is a point $(x,f)\in\widetilde{M}_I^T$. Since $R_{2\pi m}$ commutes with $T$,
the points $R_{2\pi m}(x,f)=(x,\Pi_I^mf)$ also belong to $\widetilde{M}_I^T$ for integers $m\ge0$, and $\Pi_I^mf(0)$ is a ribbon for large $m$.
Now let $(x,f)$, $a$, $J$, $x'$ and $b_1$ be as in the last part of \textup{(iii)}. The element $a$ need not be a ribbon. The map $(a^{-1})_*\colon\widetilde{M}_I\to\widetilde{M}_J$ takes $(x,f)$ to a
point over $x'=\overline{a}^{\,-1}x$ whose second component has the value $1$ at $0$. Since $\operatorname{Re}x\in\mathfrak{C}(a)=\overline
{a}\mathfrak{C}_J$, we have $\operatorname{Re}x'\in\mathfrak{C}_J$, and this point is $(x',f_{x'})$. It is fixed by
$(a^{-1})_*Ta_*=R_{-\vartheta}(b_1\phi)_*$. Hence $b_1\phi$ is the rotation through $\vartheta$ at $x'$, that is,
$\overline{b_1}\phi(x')=\zeta x'$ and $b_1=f_{x'}(\vartheta)$. Since $\overline{b_1}\phi\alpha_J=\alpha_J$ by~\eqref{s2:morphisms}, the other assertions hold by
Lemma~\ref{s2:rotationlemma}\textup{(i)} and~\textup{(ii)} for $J$, $\overline{b_1}\phi$ and $x'$ in place of $I$, $c$ and $x$.
\end{proof}

\subsection{Non-extendable elements}

\begin{definition}\label{s2:nonextdef}
We use the notation of Section~\ref{s2:ribbons} for $(W,S)$, $\phi$, the monoids $B_I^+$ and the braids $\Pi_I$. Let $d,k\ge1$ be integers, let $I\subseteq S$, and let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is $(d,2k)$-periodic at $I$. We say
that $b\phi$ is \emph{extendable} if there are a proper subset $J$ of $I$ and an element $v\in B_I^+$ such that $vb$ is a ribbon $J\to\phi(J)$
and $vb\phi$ is $(d,2k)$-periodic at $J$. Otherwise $b\phi$ is called \emph{non-extendable}.
\end{definition}

Digne and Michel~\cite[Theorem~8.3(iv)]{DM14} only require that $\phi^d(J)=J$ and $(vb\phi)^d=\Pi_J^k\phi^d$. Then $vb$ is a ribbon $J\to\phi(J)$
by~\cite[Theorem~8.3(i)]{DM14}, and therefore the two definitions agree. The next theorem is due to Digne and Michel~\cite{DM14}.

\begin{theorem}\label{s2:nonextthm}
We use the notation of Section~\ref{s2:ribbons} for $(W,S)$, $E$, $\phi$ and the root systems $\Phi_I$. For positive integers $d$ and $k$ and a subset $I$ of $S$ let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is
$(d,2k)$-periodic at $I$. Let $\zeta=\exp(2\pi ik/d)$, $c=\overline{b}\phi$, $V=\ker(c-\zeta)\subseteq E$ and $E_I=\operatorname{span}_{\mathbb{C}}\Phi_I$. Then the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The element $b\phi$ is non-extendable.
\item No element of $W_Ic$ has the eigenvalue $\zeta$ on $E_I$.
\item We have $C_W(V)=W_I$, and $V$ is maximal among the subspaces $\ker(c'-\zeta)$ of $E$ with $c'\in W\phi$.
\end{enumerate}
\end{theorem}

\begin{proof}
By~\cite[Theorem~8.3]{DM14} the assertions \textup{(i)} and \textup{(ii)} are equivalent, and $C_W(V)\subseteq W_I$. We have
$c\alpha_I=\alpha_I$ by~\eqref{s2:morphisms}, since $b$ is a ribbon $I\to\phi(I)$. Therefore $c$ normalises $W_I$. Hence \textup{(ii)} and \textup{(iii)} are equivalent by~\cite[Lemma~8.6]{DM14} for the parabolic subgroup $W_I$.
\end{proof}

\subsection{Conjugacy and centralisers}

Let $I,J\subseteq S$, and let $b\colon I\to\phi(I)$ and $a\colon I\to J$ be ribbons with $a\le b$. Then $a^{-1}b$ is a ribbon $J\to\phi(I)$ by Lemma~\ref{s2:ribbonlemma}\textup{(i)}. Hence $b_1=a^{-1}b\phi(a)$ is
a ribbon $J\to\phi(J)$, and $b_1\phi=a^{-1}(b\phi)a$. We say that $b_1\phi$ at $J$ is obtained from $b\phi$ at $I$ by the \emph{cyclic conjugation} by $a$.

\begin{hypothesis}\label{s2:setting}
Let $(W,S)$ be a finite Coxeter system, let $E_{\mathbb{R}}$, $E$, $\Phi$, $B$ and $\mathcal{C}$ be as in Section~\ref{s2:ribbons}, and let $\phi$ be a linear isometry of $E_{\mathbb{R}}$ which permutes the simple roots. For integers $d,k\ge1$ let $\vartheta=2\pi k/d$ and $\zeta=e^{i\vartheta}$. Let $I\subseteq S$, and let $b\colon I\to\phi(I)$ be a ribbon
such that $b\phi$ is a non-extendable $(d,2k)$-periodic element at $I$. Let $W_I$, $\alpha_I$ and $\Pi_I$ be as in Section~\ref{s2:ribbons}, and let $C_{\mathcal{C}}(b\phi)$ be the centraliser of $b\phi$ in $\mathcal{C}(I,I)$ as in Definition~\ref{s2:periodicdef}. For $c=\overline{b}\phi$ let $V=\ker(c-\zeta)\subseteq E$.
For $J\subseteq S$ let $\varpi\colon\widetilde{M}_J\to M_J^{\mathrm{reg}}$ be the covering of Definition~\ref{s2:coverings} with the maps $R_t$ of Definition~\ref{s2:Mtilde} for $t\in\mathbb{R}$. For morphisms $u$ of $\mathcal{C}$ and $m\in\mathbb{Z}$ let $(u\phi^m)_*$ be the map~\eqref{s2:star}. Let $T$ be the homeomorphism $R_{-\vartheta}(b\phi)_*$ of $\widetilde{M}_I$, and let $\widetilde{M}_I^T$ be the set of fixed points of $T$. Let
\begin{equation*}
 V^{\mathrm{reg}}=\{x\in V\mid C_W(x)=W_I\},\qquad C=\{z\in W\mid z\alpha_I=\alpha_I,\ zc=cz\}.
\end{equation*}
\end{hypothesis}

By Theorem~\ref{s2:nonextthm} we have $C_W(V)=W_I$, and $V$ is maximal among the subspaces $\ker(c'-\zeta)$ with $c'\in W\phi$. The
elements of $C$ preserve $V$. Each element of $N_W(V)$ normalises $C_W(V)=W_I$. Hence by~\eqref{s2:coset} each coset of $W_I$ in $N_W(V)$
contains exactly one element $z$ with $z\alpha_I=\alpha_I$. Since $c$ acts as $\zeta$ on $V$ and $z$ preserves $V$, the element
$zcz^{-1}c^{-1}$ of $W$ fixes $V$ pointwise, and hence it belongs to $C_W(V)=W_I$. It also preserves $\alpha_I$, since
$c\alpha_I=\alpha_I$ by~\eqref{s2:morphisms}, and therefore it is $1$ by~\eqref{s2:coset}. Hence $z\in C$, and $C\to N_W(V)/W_I$ is an isomorphism, as in~\cite[Lemma~8.7(ii)]{DM14}. By Lemma~\ref{s2:springer}\textup{(ii)}
the group $C$ acts on $V$ as a group generated by reflections, and
$V^{\mathrm{reg}}$ is the complement in $V$ of its reflecting hyperplanes, since the roots which vanish on $V$ are those in $\Phi_I$. The stabiliser in $C$ of a point of $V^{\mathrm{reg}}$ is
$C\cap W_I=\{1\}$. The braid group of $C$ is $B(C)=\pi_1(V^{\mathrm{reg}}/C)$. If $\gamma_1$ is a path from $x_0$ to $x_1$ and $\gamma_2$ is
a path from $x_1$ to $x_2$, then $\gamma_1\gamma_2$ denotes the composite path from $x_0$ to $x_2$. We write $\gamma_1^{-1}$ for the inverse path from $x_1$ to $x_0$.

\begin{lemma}\label{s2:conjugation}
Assume Hypothesis~\textup{\ref{s2:setting}}. Let $J\subseteq S$, and let $a\in\mathcal{C}(I,J)$ be such that $b_1=a^{-1}b\phi(a)$ is a ribbon
$J\to\phi(J)$ and $b_1\phi=a^{-1}(b\phi)a$ is $(d,2k)$-periodic at $J$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The element $b_1\phi$ is non-extendable, and $C_{\mathcal{C}}(b_1\phi)=a^{-1}C_{\mathcal{C}}(b\phi)a$. The objects $c$, $V$,
$V^{\mathrm{reg}}$ and $C$ of Hypothesis~\textup{\ref{s2:setting}} for $b_1\phi$ are $\overline{a}^{\,-1}c\,\overline{a}$, $\overline{a}^{\,-1}V$,
$\overline{a}^{\,-1}V^{\mathrm{reg}}$ and $\overline{a}^{\,-1}C\,\overline{a}$.
\item The homeomorphism $(a^{-1})_*\colon\widetilde{M}_I\to\widetilde{M}_J$ maps $\widetilde{M}_I^T$ onto the set of fixed points of
the map $R_{-\vartheta}(b_1\phi)_*$. For $y\in\widetilde{M}_I$ and $u\in C_{\mathcal{C}}(b\phi)$ we have $\varpi((a^{-1})_*(y))=\overline
{a}^{\,-1}\varpi(y)$ and $(a^{-1})_*u_*(y)=(a^{-1}ua)_*(a^{-1})_*(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\overline{a}\alpha_J=\alpha_I$, conjugation by $\overline{a}^{\,-1}$ takes $W_I$ to $W_J$ and $c$ to $\overline{b_1}\phi$, and $\overline
{a}^{\,-1}$ takes $V$ to $\ker(\overline{b_1}\phi-\zeta)$. Hence condition \textup{(iii)} of Theorem~\ref{s2:nonextthm} holds for $b_1\phi$, which
is therefore non-extendable. The other assertions of \textup{(i)} follow from the definitions. The last two formulas in \textup{(ii)} hold
by~\eqref{s2:star}, and the first assertion follows from $(a^{-1})_*Ta_*=R_{-\vartheta}(b_1\phi)_*$.
\end{proof}

The next theorem contains Theorem~\ref{thm:conj}. Indeed by part \textup{(iii)} the group in Theorem~\ref{thm:conj}\textup{(ii)} is
$C_{\mathcal{C}}(b\phi)$, and $C\cong N_W(V)/W_I$ is the reflection group defined there. Two conjectures of Digne and
Michel~\cite[Conjectures~8.9 and~9.1(i)]{DM14} follow from the next theorem, see Remark~\ref{s5:comparison}. Earlier results for $I=\varnothing$ are
described in Section~\ref{s1:history}. The factorisation of $u$ in part~\textup{(i)} is due to Digne and Michel~\cite[Proposition~3.9]{DM14}. In Step~4 we check that the intermediate elements are again non-extendable and $(d,2k)$-periodic.

\begin{theorem}\label{s2:conjthm}
Assume Hypothesis~\textup{\ref{s2:setting}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $I'\subseteq S$, and let $b'\colon I'\to\phi(I')$ be a ribbon such that $b'\phi$ is a non-extendable $(d,2k)$-periodic element at $I'$.
Then there is a ribbon $u\colon I'\to I$ with $u^{-1}(b'\phi)u=b\phi$. Every such ribbon is a product $u=a_1a_2\cdots a_n$ of ribbons with $n\ge0$ such that
successive cyclic conjugations by $a_1,a_2,\dots,a_n$ lead from $b'\phi$ to $b\phi$ through non-extendable $(d,2k)$-periodic elements.
\item The map $\varpi$ restricts to a universal covering $\widetilde{M}_I^T\to V^{\mathrm{reg}}$. The maps $u_*$ with $u\in C_{\mathcal{C}}(b\phi)$
preserve $\widetilde{M}_I^T$, and they form the group of covering transformations of the universal covering $\widetilde{M}_I^T\to
V^{\mathrm{reg}}/C$. Let $y\in\widetilde{M}_I^T$ and $x=\varpi(y)$, and let paths be composed from left to right. Then there is an isomorphism
\begin{equation*}
 B(C)=\pi_1(V^{\mathrm{reg}}/C,Cx)\xrightarrow{\ \sim\ }C_{\mathcal{C}}(b\phi) .
\end{equation*}
It takes the class of a loop to the element $u$ such that the lift of the loop to $\widetilde{M}_I^T$ which starts at $y$ ends at $u_*(y)$. The image
$\overline{u}$ is the element of $C$ such that the lift of the loop to $V^{\mathrm{reg}}$ which starts at $x$ ends at $\overline{u}(x)$. The
class of the image in $V^{\mathrm{reg}}/C$ of the loop $\lambda\mapsto e^{i\lambda}x$, $0\le\lambda\le2\pi$, is mapped to $\Pi_I$.
\item Every element of $C_{\mathcal{C}}(b\phi)$ has the form $u\Pi_I^{-m}$ with a ribbon $u\in C_{\mathcal{C}}(b\phi)$ and an integer $m\ge0$. The group
$C_{\mathcal{C}}(b\phi)$ is generated by the ribbons which it contains, and each of these ribbons is a product as in \textup{(i)} with $b'=b$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. The map $\varpi\colon\widetilde{M}_I^T\to V^{\mathrm{reg}}$ is a universal covering.} By Hypothesis~\ref{s2:setting} we have
$V^{\mathrm{reg}}=\{x\in\ker(c-\zeta)\mid C_W(x)=W_I\}$. Hence Theorem~\ref{s2:eigenvector}\textup{(ii)} applies.

\emph{Step 2. We determine the covering transformations and prove the isomorphism in \textup{(ii)}.} Let $u\in C_{\mathcal{C}}(b\phi)$. Then $u_*$ commutes with $T$ and preserves $\widetilde{M}_I^T$,
and $\varpi(u_*(y))=\overline{u}\varpi(y)$ for $y\in\widetilde{M}_I$. The element $\overline{u}$ commutes with $c$, and $\overline
{u}\alpha_I=\alpha_I$ by~\eqref{s2:morphisms}. Hence $\overline{u}\in C$. Conversely let $y,y'\in\widetilde{M}_I^T$ with $\varpi(y')=z\varpi(y)$ and
$z\in C$. Since $T$ fixes $y$ and $y'$, we have $(b\phi)_*(y)=R_\vartheta(y)$ and $(b\phi)_*(y')=R_\vartheta(y')$.
By Lemma~\ref{s2:transitive}\textup{(i)} there is exactly one $u\in\mathcal{C}(I,I)$ with $u_*(y)=y'$, and by part \textup{(ii)} of this lemma for
$b'=b$ the element $u$ belongs to $C_{\mathcal{C}}(b\phi)$. Therefore $C_{\mathcal{C}}(b\phi)$
acts simply transitively on the fibres of $\widetilde{M}_I^T\to V^{\mathrm{reg}}/C$. Since $C$ is finite and the stabilisers in $C$ of points
of $V^{\mathrm{reg}}$ are trivial, this map is a universal covering by Step~1. Hence the maps $u_*$ with $u\in C_{\mathcal{C}}(b\phi)$ form the group of its covering transformations. Let $y$ and $x$ be as in \textup{(ii)}. Then the map from $\pi_1(V^{\mathrm{reg}}/C,Cx)$ to $C_{\mathcal{C}}(b\phi)$ in \textup{(ii)} is bijective. Let $\gamma_1$ and $\gamma_2$ be loops based at $Cx$ whose classes are mapped to $u_1$ and $u_2$, respectively, and let $\widetilde{\gamma}_1$ and $\widetilde{\gamma}_2$ be their lifts which start at $y$. Then $\widetilde{\gamma}_1\,((u_1)_*\widetilde{\gamma}_2)$ is the lift of $\gamma_1\gamma_2$ which starts at $y$, and it ends at $(u_1)_*(u_2)_*(y)=(u_1u_2)_*(y)$. Hence the map is an isomorphism of groups. The assertion on $\overline{u}$ follows from $\varpi(u_*(y))=\overline{u}(x)$. Since $R_\lambda$ commutes with $T$, the path $\lambda\mapsto R_\lambda(y)$ for $0\le\lambda\le2\pi$ lies in $\widetilde{M}_I^T$. It starts at $y$ and lifts the loop $\lambda\mapsto C(e^{i\lambda}x)$ in $V^{\mathrm{reg}}/C$. By~\eqref{s2:fulltwist} it ends at $(\Pi_I)_*(y)$.

\emph{Step 3. In the situation of \textup{(i)} there is a ribbon $u\colon I'\to I$ with $u^{-1}(b'\phi)u=b\phi$.} Let $c'=\overline{b'}\phi$ and
$V'=\ker(c'-\zeta)$. By Theorem~\ref{s2:nonextthm} and Lemma~\ref{s2:springer}\textup{(i)} there is $w\in W$ with $wV=V'$, and then
$wW_Iw^{-1}=C_W(V')=W_{I'}$. Let $y\in\widetilde{M}_I^T$, and let $T'$ be the homeomorphism $R_{-\vartheta}(b'\phi)_*$ of $\widetilde{M}_{I'}$. The stabiliser of the point
$w\varpi(y)$ of $V'$ is $wW_Iw^{-1}=W_{I'}$. Hence by Step~1 for $b'\phi$ there is a point $y'\in\widetilde{M}_{I'}^{T'}$ over $w\varpi(y)$.
Since $T$ fixes $y$ and $T'$ fixes $y'$, we have $(b\phi)_*(y)=R_\vartheta(y)$ and $(b'\phi)_*(y')=R_\vartheta(y')$. We apply Lemma~\ref{s2:transitive} with $y'$, $y$, $b'$ and $b$ in place of $y$, $y'$, $b$ and $b'$. By part~\textup{(i)} there is a unique $u\in\mathcal{C}(I',I)$ with $u_*(y)=y'$, and by part~\textup{(ii)} we have $u(b\phi)u^{-1}=b'\phi$. Since $\Pi_{I'}$ commutes with $b'\phi$, we may
multiply $u$ on the left by a power of $\Pi_{I'}$ and assume that $u$ is a ribbon.

\emph{Step 4. We prove the factorisation of $u$ in \textup{(i)}.} Let $u\colon I'\to I$ be a ribbon with
$u^{-1}(b'\phi)u=b\phi$. The elements $(b'\phi)^d=\Pi_{I'}^k\phi^d$ and $\Pi_{I'}$ commute with $b'\phi$. Therefore $\phi^d$ commutes with $b'\phi$, that is, $\phi^d(b')=b'$. The
equation $u(b\phi)=(b'\phi)u$ implies $u(b\phi)^d=(b'\phi)^du$, that is, $u\Pi_I^k\phi^d=\Pi_{I'}^k\phi^d(u)\phi^d$. Since
$u\Pi_I^k=\Pi_{I'}^ku$, we have $\phi^d(u)=u$. For $j\ge0$ let $b'^{(j)}$ be as in~\eqref{s2:bj}. Since $\phi^d(I')=I'$, we have
$b'^{(dm)}=(b'\phi)^{dm}\phi^{-dm}=\Pi_{I'}^{km}$ for $m\ge0$. As $k\ge1$, it follows that $u\le b'^{(dm)}$ for large $m$ by
Lemma~\ref{s2:ribbonlemma}\textup{(iv)}. Moreover $ub=b'\phi(u)$. Hence we can apply Lemma~\ref{s2:factorisation} to $b'$, $b$ and $u$.

Let $b_i\colon I_i\to\phi(I_i)$ and $w_i$ be as in Lemma~\ref{s2:factorisation}, with $b_0=b'$, $b_n=b$ and $u=\mathbf{w}_1\cdots\mathbf{w}_n$. For $1\le i\le n$
the cyclic conjugation by $\mathbf{w}_i$ leads from $b_{i-1}\phi$ to $b_i\phi$, and $\phi^d(w_i)=w_i$ by part \textup{(ii)} of the lemma for the automorphism $\phi^d$. Let
$0\le i\le n$ and $v=\mathbf{w}_1\cdots\mathbf{w}_i$. Then $v$ is a ribbon $I'\to I_i$ with $\phi^d(v)=v$, and $b_i\phi=v^{-1}(b'\phi)v$. Hence
$(b_i\phi)^d=v^{-1}\Pi_{I'}^k\phi^dv=v^{-1}\Pi_{I'}^kv\phi^d=\Pi_{I_i}^k\phi^d$. Therefore $b_i\phi$ is $(d,2k)$-periodic at $I_i$. It is non-extendable by Lemma~\ref{s2:conjugation}\textup{(i)}, applied to $b'\phi$ at $I'$ in place of $b\phi$ at $I$ and to $a=v$.

\emph{Step 5. We prove the assertion on generators of $C_{\mathcal{C}}(b\phi)$ in \textup{(iii)}.} For $u\in C_{\mathcal{C}}(b\phi)$ and large $m$ the element $u\Pi_I^m=\Pi_I^mu$ is a ribbon in
$C_{\mathcal{C}}(b\phi)$. Since $\Pi_I$ is also a ribbon in $C_{\mathcal{C}}(b\phi)$, part \textup{(iii)} follows from \textup{(i)} for $b'=b$.
\end{proof}

\subsection{Square-free braids}\label{s2:straightsec}

Assume Hypothesis~\ref{s2:setting}, and let $x\in V^{\mathrm{reg}}$ be a point with $\operatorname{Re}x\in\mathfrak{C}_I$ such that $b\phi$ is the rotation through $\vartheta$ at $x$. In Proposition~\ref{s2:straight}\textup{(ii)} we construct for each $z\in C$ an element of $C_{\mathcal{C}}(b\phi)$ with image $z$ in $C$. It is defined by a path close to the segment from
$x$ to $z(x)$, and it is a square-free braid in the following sense. Let $w\in W$. A braid $u\in B$ is called \emph{square-free with image $w$} if there are a reduced expression $w=s_1\cdots s_n$ with $s_i\in S$ and signs $\varepsilon_i\in\{1,-1\}$ such that $u=\mathbf{s}_1^{\varepsilon_1}\cdots\mathbf{s}_n^{\varepsilon_n}$, see~\cite[Definition~4.1]{DG17}. For $I=\varnothing$ the last assertion of the next lemma is due to van der Lek~\cite{vdL83}.

\begin{lemma}\label{s2:crossing}
Let $I\subseteq S$, let $L_I$ be the ordered set in Definition~\textup{\ref{s2:coverings}}, and let $a,a'\in L_I$ and $w=\overline{a}^{\,-1}\overline{a'}$. For the covering in that definition let $\widetilde{\gamma}\colon[0,1]\to\widetilde{M}_I$ be a path
from a point of $\widetilde{M}_{I,a}$ to a point of $\widetilde{M}_{I,a'}$, and let $\gamma=\varpi\circ\widetilde{\gamma}$. Suppose that for each
$\alpha\in\Phi\setminus\Phi_I$ the function $\lambda\mapsto\operatorname{Re}\alpha(\gamma(\lambda))$ has at most one zero and changes sign at each zero. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The braid $a^{-1}a'$ is square-free with image $w$.
\item Suppose that for each $\alpha\in\Phi\setminus\Phi_I$ and each zero $\lambda_0$ of $\operatorname{Re}\alpha(\gamma(\lambda))$ the numbers
$\operatorname{Im}\alpha(\gamma(\lambda_0))$ and $\operatorname{Re}\alpha(\gamma(0))$ have the same sign. Then $a^{-1}a'=\mathbf{w}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{s2:signs} and Lemma~\ref{s2:chambers} the length $l(w)$ is the number of roots in $\Phi\setminus\Phi_I$ which are positive on
$\mathfrak{C}(a)$ and negative on $\mathfrak{C}(a')$. We subdivide $\gamma$ into finitely many parts such that the real parts of the subdivision points
lie in chambers of $\Psi_I$. Let $a=a_0,a_1,\dots,a_r=a'$ be the elements of $L_I$ such that the successive subdivision points of $\widetilde{\gamma}$, including its two ends, belong to $\widetilde{M}_{I,a_0},\widetilde{M}_{I,a_1},\dots,\widetilde{M}_{I,a_r}$, and for $1\le j\le r$ let $w_j=\overline{a_{j-1}}^{\,-1}\overline{a_j}$. Then $a^{-1}a'$ is the product of the elements $a_0^{-1}a_1,\dots,a_{r-1}^{-1}a_r$, and $w=w_1\cdots w_r$. Since $\operatorname{Re}\alpha(\gamma(\lambda))$ changes sign at most once for each $\alpha$, we have $l(w)=l(w_1)+\dots+l(w_r)$. If the additional sign condition holds for $\gamma$, then it holds on each part. Indeed for each $\alpha$ the real part of $\alpha(\gamma(\lambda))$ has its initial sign strictly before its zero, if any. Thus it suffices to prove the lemma for each part. On a part on which none of the functions $\operatorname{Re}\alpha(\gamma(\lambda))$ has a zero the path
$\widetilde{\gamma}$ stays in one of the pairwise disjoint open sets $\widetilde{M}_{I,a''}$ with $a''\in L_I$. Then its two ends belong to the same
set, and the lemma holds for this part. Therefore we may assume that all zeros of these functions are equal to one number $\lambda_0$ and that
$\widetilde{\gamma}$ lies in a given neighbourhood of $\widetilde{\gamma}(\lambda_0)$.

Let $\widetilde{\gamma}(\lambda_0)=(x,f)$. Choose $\kappa$ with $0<\kappa<\pi/2$ such that $f$ has a constant value $a_-$ on $[-\kappa,0)$ and a
constant value $a_+$ on $[0,\kappa]$. For the map $h$ in~\eqref{s2:L} we have $a_-\le a_+\le h(a_-)$. We may assume that $\operatorname{dist}(f,f')<\kappa$ in the metric~\eqref{s2:metric} for all points $(x',f')$
of $\widetilde{\gamma}$. By Lemma~\ref{s2:metriclemma}\textup{(iii)} we have $f(-\kappa)\le f'(0)\le f(\kappa)$. In particular $a$ and $a'$ lie between $a_-$ and
$a_+$. By Proposition~\ref{s2:lattice}\textup{(i)} there are $v,v'\in W$ with $a=a_-\mathbf{v}$ and $a'=a_-\mathbf{v}'$. Therefore
$a^{-1}a'=\mathbf{v}^{-1}\mathbf{v}'$ and $w=v^{-1}v'$. Let $w=s_1s_2\cdots s_m$ be a reduced expression and let $v_i=vs_1\cdots s_i$ for $0\le
i\le m$. We have $\mathbf{v}_{i-1}^{-1}\mathbf{v}_i=\mathbf{s}_i$ if $l(v_i)>l(v_{i-1})$, and $\mathbf{v}_{i-1}^{-1}\mathbf{v}_i=\mathbf{s}_i^{-1}$
otherwise. The product of these elements is $\mathbf{v}^{-1}\mathbf{v}'$, which proves the first assertion.

Suppose now that the sign condition in \textup{(ii)} holds. The chambers $\mathfrak{C}(a)$ and $\mathfrak{C}(a')$ contain $\operatorname{Re}\gamma(0)$ and $\operatorname{Re}\gamma(1)$, respectively. Since $f$ lies over $x$, the chamber $\mathfrak{C}(a_-)$ contains $\operatorname{Re}(e^{it}x)$ for $-\kappa<t<0$, and $\mathfrak{C}(a_+)$ contains it for $0<t<\kappa$. Let $\alpha\in\Phi\setminus\Phi_I$. If $\operatorname{Re}\alpha(x)\ne0$, then
$\alpha$ has the same sign on $\mathfrak{C}(a)$, $\mathfrak{C}(a_-)$, $\mathfrak{C}(a_+)$ and $\mathfrak{C}(a')$. If $\operatorname{Re}\alpha(x)=0$,
then $\operatorname{Re}\alpha(e^{it}x)=-\sin(t)\operatorname{Im}\alpha(x)$. Hence $\alpha$ has on $\mathfrak{C}(a_-)$ the sign of
$\operatorname{Im}\alpha(x)$ and on $\mathfrak{C}(a_+)$ the opposite sign. By the condition $\alpha$ has the sign of $\operatorname{Im}\alpha(x)$ also on $\mathfrak{C}(a)$. It has the opposite sign on $\mathfrak
{C}(a')$, since $\operatorname{Re}\alpha(\gamma(\lambda))$ changes sign at $\lambda_0$. This shows that $\mathfrak{C}(a)=\mathfrak{C}(a_-)$ and $\mathfrak{C}(a')=\mathfrak{C}(a_+)$. By \ref{s2:G1} we have $a=a_-$ and $a'=a_+$,
and $a^{-1}a'=\mathbf{w}$ by Proposition~\ref{s2:lattice}\textup{(i)}.
\end{proof}

\begin{proposition}\label{s2:straight}
Assume Hypothesis~\textup{\ref{s2:setting}}. Let $x\in V^{\mathrm{reg}}$ with $\operatorname{Re}x\in\mathfrak{C}_I$, and suppose that $b\phi$ is the
rotation through $\vartheta$ at $x$. For $z\in C$ and $\kappa>0$ let
\begin{equation*}
 \xi_{z,\kappa}(\lambda)=(1-\lambda)x+\lambda z(x)+i\kappa\lambda(1-\lambda)x\qquad(0\le\lambda\le1).
\end{equation*}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all sufficiently small $\kappa>0$ and all $z\in C$ the path $\xi_{z,\kappa}$ lies in $V^{\mathrm{reg}}$, and its homotopy class in
$V^{\mathrm{reg}}$ does not depend on $\kappa$.
\item Let $f_x$ be the function in Definition~\textup{\ref{s2:coverings}}. For $z\in C$ let $u_z\in C_{\mathcal{C}}(b\phi)$ correspond under the isomorphism of Theorem~\textup{\ref{s2:conjthm}(ii)} for $(x,f_x)\in\widetilde{M}_I^T$ to the class of the image of $\xi_{z,\kappa}$ in $V^{\mathrm{reg}}/C$ for sufficiently small $\kappa>0$. Then
$u_z$ is a square-free braid with image $z$. In particular $u_1=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Suppose that $\alpha(\xi_{z,\kappa}(\lambda))=0$ with $\alpha\in\Phi\setminus\Phi_I$. Then $0<\lambda<1$, since $x$ and $z(x)$ belong to
$V^{\mathrm{reg}}$. We divide this equation by $\lambda\alpha(x)$ and take imaginary parts, and we obtain
\begin{equation*}
 \operatorname{Im}\frac{\alpha(z(x))}{\alpha(x)}=-\kappa(1-\lambda)\in(-\kappa,0).
\end{equation*}
The left side takes only finitely many values when $z$ and $\alpha$ vary. Hence for all sufficiently small $\kappa>0$ and all $z\in C$ the path
$\xi_{z,\kappa}$ lies in $V^{\mathrm{reg}}$. For fixed $z$ these paths lead from $x$ to $z(x)$ and depend continuously on $\kappa$. Therefore they are
homotopic in $V^{\mathrm{reg}}$.

(ii) We have $(x,f_x)\in\widetilde{M}_I^T$ by Definition~\ref{s2:rotdef}, since $b\phi$ is the rotation through $\vartheta$ at $x$. By
Theorem~\ref{s2:conjthm}\textup{(ii)} we have $\overline{u_z}=z$, and the lift of $\xi_{z,\kappa}$ which starts at $(x,f_x)\in\widetilde{M}_{I,1}$
ends at $(z(x),u_zf_x)\in\widetilde{M}_{I,u_z}$. Let $\alpha\in\Phi\setminus\Phi_I$. The real part of $\alpha(\xi_{z,\kappa}(\lambda))$ is a
polynomial in $\lambda$ of degree at most $2$. Its values at $0$ and $1$ are not $0$, since $\mathfrak{C}_I$ and $z\mathfrak{C}_I$ are chambers of
$\Psi_I$. If they have different signs, then it has exactly one zero in $(0,1)$ and changes sign there. If they have the same sign, then it has no
zero in $[0,1]$ for $\kappa=0$ and hence none for small $\kappa$. Therefore $u_z$ is square-free with image $z$ by Lemma~\ref{s2:crossing} with $a=1$ and
$a'=u_z$.
\end{proof}

\begin{remark}\label{s2:dmhom}
Assume Hypothesis~\ref{s2:setting} with $I=\varnothing$ and $k=1$, and let $y\in\widetilde{M}_\varnothing^T$ and $x=\varpi(y)$. We regard $\pi_1(M_\varnothing^{\mathrm{reg}}/W,Wx)$ as $B$ by means of the isomorphism that is defined by $y$ after Lemma~\ref{s2:transitive}. The homomorphism of Digne and Michel~\cite[Section~3]{DM06} is induced by the map $V^{\mathrm{reg}}/C\to M_\varnothing^{\mathrm{reg}}/W$. For a loop in $V^{\mathrm{reg}}/C$ the lift to $\widetilde{M}_\varnothing^T$ which starts at $y$ is also the lift to $\widetilde{M}_\varnothing$ of its image in $M_\varnothing^{\mathrm{reg}}/W$. Hence the homomorphism is the composite of the isomorphism $B(C)\cong C_{\mathcal{C}}(b\phi)$ of Theorem~\ref{s2:conjthm}\textup{(ii)} and the inclusion of $C_{\mathcal{C}}(b\phi)$ in $B$.

In~\cite[Section~3]{DM06} the centraliser of $b\phi$ is the group of fixed points of the automorphism $\gamma\mapsto\xi\,c(\gamma)\,\xi^{-1}$ of $\pi_1(M_\varnothing^{\mathrm{reg}}/W,Wx)$, where $\xi$ is the image of the path $\lambda\mapsto e^{i\lambda}x$ with $0\le\lambda\le\vartheta$. Since $T$ fixes $y$, the lift $\lambda\mapsto R_\lambda(y)$ of $\xi$ ends at $(b\phi)_*(y)$. For a loop $\gamma$ in $M_\varnothing^{\mathrm{reg}}/W$ at $Wx$ let $u\in B$ be such that the lift of $\gamma$ which starts at $y$ ends at $u_*(y)$, and let $u'=(b\phi)u(b\phi)^{-1}$. Then the lift of $c(\gamma)$ which starts at $(b\phi)_*(y)$ ends at $(b\phi)_*u_*(y)=u'_*(b\phi)_*(y)$. Hence the lift of $\xi\,c(\gamma)\,\xi^{-1}$ which starts at $y$ ends at $u'_*(y)$. Thus the automorphism is the conjugation by $b\phi$.

The generators of $B$ are also the same. Indeed let $x_0\in\mathfrak{C}_\varnothing$ be the base point fixed by $\phi$ in~\cite[Section~3]{DM06}, let $f_{x_0}$ be as in Definition~\ref{s2:coverings}, and let $s\in S$. On the path $\lambda\mapsto(1-\lambda)x_0+\lambda s(x_0)+i\lambda(1-\lambda)x_0$ with $0\le\lambda\le1$ the real part of every positive root $\alpha\ne\alpha_s$ is positive, since $s$ permutes these roots, and the value of $\alpha_s$ is $(1-2\lambda+i\lambda(1-\lambda))\alpha_s(x_0)$. By~\cite[Proposition~3.5]{DM06} the image of this path in $M_\varnothing^{\mathrm{reg}}/W$ represents $\mathbf{s}$. By Lemma~\ref{s2:crossing} its lift which starts at $(x_0,f_{x_0})$ ends at $\mathbf{s}_*(x_0,f_{x_0})$. The isomorphisms onto $B$ that are defined by $(x_0,f_{x_0})$ and by $y$ agree if the base point is changed by the image of a path in $\widetilde{M}_\varnothing$ from $(x_0,f_{x_0})$ to $y$.
\end{remark}

\subsection{Braid reflections}

\begin{definition}\label{s2:braidreflection}
Assume Hypothesis~\ref{s2:setting}. Let $H$ be a reflecting hyperplane of $C$ in $V$, and let $e_H$ be the order of the pointwise stabiliser
of $H$ in $C$. Let $z_H$ be the element of this stabiliser with determinant $e^{2\pi i/e_H}$ on $V$, and let $U=(z_H-1)V$.
We call $(x_0,x_1)\in H\times U$ an \emph{admissible pair} for $H$ if $x_1\ne0$ and $|\alpha(x_1)|<|\alpha(x_0)|$ for all $\alpha\in\Phi$ which
do not vanish on $H$. Let $(x_0,x_1)$ be an admissible pair for $H$, let $y\in\widetilde{M}_I^T$ be a point over $x_0+x_1$, and let $\gamma$ be
the path
\begin{equation}\label{s2:arc}
 \gamma(t)=x_0+e^{it}x_1\qquad(0\le t\le2\pi/e_H).
\end{equation}
The \emph{braid reflection} around $H$ defined by $(x_0,x_1)$ and $y$ is the element $\sigma\in C_{\mathcal{C}}(b\phi)$ such that the lift of
$\gamma$ to $\widetilde{M}_I^T$ which starts at $y$ ends at $\sigma_*(y)$.
\end{definition}

The group $C$ acts faithfully on $V$, since $C\cap C_W(V)=C\cap W_I=\{1\}$. An element of finite order in $\operatorname{GL}(V)$ which acts trivially on $H$ and has
determinant $1$ is the identity. Hence the determinant maps the pointwise stabiliser of $H$ in $C$ isomorphically onto the group of $e_H$th roots of
unity. Therefore $z_H$ exists, is unique and generates the stabiliser. We have $e_H\ge2$, since $H$ is a reflecting hyperplane. Hence $V=H\oplus U$, and $z_H$
acts on the line $U$ as $e^{2\pi i/e_H}$.

Since $\Phi$ is finite, there is a point $x_0\in H$ with $\alpha(x_0)\ne0$ for all $\alpha\in\Phi$ which do not
vanish on $H$. Then $(x_0,x_1)$ is an admissible pair for every sufficiently small $x_1\in U\setminus\{0\}$. If $(x_0,x_1)$ is any admissible
pair, then $x_0+\mu x_1\in V^{\mathrm{reg}}$ for all $\mu\in\mathbb{C}$ with $0<|\mu|\le1$. Indeed let $\alpha\in\Phi\setminus\Phi_I$. If
$\alpha$ vanishes on $H$, then $\alpha(x_1)\ne0$, since $\alpha$ does not vanish on $V=H\oplus U$. Otherwise
$|\alpha(\mu x_1)|<|\alpha(x_0)|$. In both cases $\alpha(x_0+\mu x_1)\ne0$.
Therefore the path~\eqref{s2:arc} leads from $x_0+x_1$ to $z_H(x_0+x_1)$ in $V^{\mathrm{reg}}$. By Theorem~\ref{s2:conjthm}\textup{(ii)} the
element $\sigma$ exists and is unique, and $\overline{\sigma}=z_H$. Bessis~\cite[Definition~1.6]{Bessis15} uses the term \emph{braid reflection} suggested by Brou\'e. For the generators of the monodromy around an irreducible divisor see~\cite[Appendix~1]{BMR98}.

\begin{lemma}\label{s2:reflections}
Assume Hypothesis~\textup{\ref{s2:setting}}, and let $H$ be a reflecting hyperplane of $C$ in $V$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $J\subseteq S$, and let $a\in\mathcal{C}(I,J)$ be such that $b_1=a^{-1}b\phi(a)$ is a ribbon $J\to\phi(J)$ and $b_1\phi$ is
$(d,2k)$-periodic at $J$. For an admissible pair $(x_0,x_1)$ for $H$ and a point $y\in\widetilde{M}_I^T$ over $x_0+x_1$ let $\sigma$ be the braid reflection around $H$ defined by this pair and $y$ as in Definition~\textup{\ref{s2:braidreflection}}. Then
$a^{-1}\sigma a$ is the braid reflection around $\overline{a}^{\,-1}H$ for $b_1\phi$ defined by the pair $(\overline{a}^{\,-1}(x_0),\overline
{a}^{\,-1}(x_1))$ and the point $(a^{-1})_*(y)$.
\item The braid reflections around the hyperplanes in the $C$-orbit of $H$ form one conjugacy class of $C_{\mathcal{C}}(b\phi)$.
Under the isomorphism of Theorem~\textup{\ref{s2:conjthm}(ii)} for any point of $\widetilde{M}_I^T$ they correspond to the generators of the
monodromy around the image of $H$ in $V/C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $z_H$ and $U$ be as in Definition~\ref{s2:braidreflection}. By Lemma~\ref{s2:conjugation}\textup{(i)} the objects $V$ and $C$ for $b_1\phi$ are $\overline{a}^{\,-1}V$ and $\overline{a}^{\,-1}C\,\overline
{a}$. Hence conjugation by $\overline{a}^{\,-1}$ takes $z_H$ to the element $z_{\overline{a}^{\,-1}H}$ for $b_1\phi$. The element $\overline{a}^{\,-1}$ also permutes $\Phi$. Hence it takes $H$, the decomposition $V=H\oplus U$ and the admissible pairs for $H$
to the corresponding objects for $b_1\phi$. By Lemma~\ref{s2:conjugation}\textup{(ii)} the map $(a^{-1})_*$ takes the lift of the
path~\eqref{s2:arc} which starts at $y$ to the lift of the corresponding path which starts at $(a^{-1})_*(y)$. This lift ends at
$(a^{-1})_*\sigma_*(y)=(a^{-1}\sigma a)_*(a^{-1})_*(y)$.

(ii) Fix $y_0\in\widetilde{M}_I^T$ and use the isomorphism of Theorem~\ref{s2:conjthm}\textup{(ii)} for $y_0$. Let $H'$ be in the $C$-orbit of
$H$, and let $\sigma$ be the braid reflection around $H'$ defined by an admissible pair $(x_0,x_1)$ for $H'$ and a point $y\in\widetilde{M}_I^T$ over
$x_0+x_1$. Let $\gamma$ be the path~\eqref{s2:arc} for this pair and $\widetilde{\gamma}$ its lift starting at $y$. Choose a path
$\widetilde{\xi}$ from $y_0$ to $y$ in $\widetilde{M}_I^T$, which is path connected by Theorem~\ref{s2:conjthm}\textup{(ii)}. Let
$\xi=\varpi\circ\widetilde{\xi}$. The path
$\widetilde{\xi}\,\widetilde{\gamma}\,(\sigma_*\widetilde{\xi})^{-1}$ ends at $\sigma_*(y_0)$, since $\widetilde{\gamma}$ ends at $\sigma_*(y)$.
Since $\overline{\sigma}=z_{H'}$, we have $\varpi\circ\sigma_*\widetilde{\xi}=z_{H'}\xi$. Therefore the image in $V^{\mathrm{reg}}/C$ of
$\xi\,\gamma\,(z_{H'}\xi)^{-1}$ is a loop whose class corresponds to $\sigma$.

For $0<\mu\le1$ the pair $(x_0,\mu x_1)$ is admissible. Let $\gamma_\mu$ be its path~\eqref{s2:arc}, and let $\xi_\mu$ be $\xi$ followed by
the segment from $x_0+x_1$ to $x_0+\mu x_1$. This segment lies in $V^{\mathrm{reg}}$, as shown after Definition~\ref{s2:braidreflection}. The images of
$\xi_\mu\,\gamma_\mu\,(z_{H'}\xi_\mu)^{-1}$ in $V^{\mathrm{reg}}/C$ are loops based at the same point and depend continuously on $\mu$. Thus they are homotopic, and their common class corresponds to $\sigma$ by the case $\mu=1$. By Lemma~\ref{s2:springer}\textup{(ii)} the point $x_0$ belongs to no reflecting hyperplane other than $H'$, since $(x_0,x_1)$ is an admissible pair for $H'$. The component of $\gamma_\mu(t)$ in $H'$ is $x_0$, and its component in the line $(z_{H'}-1)V$
is $e^{it}\mu x_1$ with $0\le t\le2\pi/e_{H'}$. For a $C$-invariant Hermitian form this line is orthogonal to $H'$. Hence for small $\mu$ the path $\xi_\mu\,\gamma_\mu\,(z_{H'}\xi_\mu)^{-1}$ agrees up to reparametrisation with the path in~\cite[(2.12) and (2.13)]{BMR98}, where paths are composed from right to left. Its image in $V^{\mathrm{reg}}/C$ represents a generator of the monodromy around the image of $H'$ in $V/C$. The hyperplanes $H'$ and $H$ have the same image in $V/C$.

Since $C$ acts on $V$ as a complex reflection group, $V/C$ is an affine space by the theorem of Shephard, Todd and Chevalley. The images of the reflecting hyperplanes are irreducible divisors, since the quotient map is finite,
and their complement is $V^{\mathrm{reg}}/C$. Hence the generators of the monodromy around the image of $H$ are conjugate
by~\cite[Appendix~1]{BMR98}.

There are braid reflections around $H$, since there are admissible pairs for $H$ and $\varpi\colon\widetilde{M}_I^T\to V^{\mathrm{reg}}$
is surjective. Let $u\in C_{\mathcal{C}}(b\phi)$. For $a=u^{-1}$ we have $b_1=b$ in \textup{(i)}. Hence by \textup{(i)} for $H'$ the element
$u\sigma u^{-1}$ is a braid reflection around $\overline{u}(H')$.
Since $\overline{u}\in C$, the set of braid reflections around the hyperplanes in the $C$-orbit of $H$ is stable under conjugation. Under the isomorphism for $y_0$ it corresponds to a nonempty subset of the conjugacy class of generators of the monodromy around the image of $H$. By stability under conjugation the subset is the whole class.
\end{proof}

Assume Hypothesis~\ref{s2:setting}, and let $H$ be a reflecting hyperplane of $C$ in $V$. The pointwise stabiliser of $H$ in $W$ is conjugate to a standard parabolic subgroup $W_{I'}$ for some $I'\subseteq S$. By the next theorem a suitable braid reflection $\sigma$ around
$H$ is conjugate in $B$ to the lift of an element of $W_{I'}$. All other braid reflections around $H$ are conjugate to $\sigma$ in $C_{\mathcal{C}}(b\phi)$ by Lemma~\ref{s2:reflections}\textup{(ii)}. For $I=\varnothing$ and $k=1$, with the lift of the regular element used in their construction, Digne and Michel~\cite[Section~3]{DM06} constructed an element of $C_{\mathcal{C}}(b\phi)$ in the braid group of $W_{I'}$ whose image in $C$ is $z_H$. It is assumed there that $V^{\mathrm{reg}}$ contains a point whose real part lies in $\mathfrak{C}_\varnothing$ and that the pointwise stabiliser of $H$ in $W$ is equal to $W_{I'}$.

\begin{theorem}\label{s2:localform}
Assume Hypothesis~\textup{\ref{s2:setting}}. Let $H$ be a reflecting hyperplane of $C$ in $V$, and let $e_H$ and $z_H$ be as in
Definition~\textup{\ref{s2:braidreflection}}. Then there are a braid reflection $\sigma\in C_{\mathcal{C}}(b\phi)$ around $H$, subsets
$J\subseteq I'\subseteq S$ and a ribbon $a\colon I\to J$ such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $b_1=a^{-1}b\phi(a)$. Then $b_1$ is a ribbon $J\to\phi(J)$, and $b_1\phi$ is a non-extendable $(d,2k)$-periodic element at $J$.
Moreover $C_W(\overline{a}^{\,-1}H)=W_{I'}$.
\item Let $z=\overline{a}^{\,-1}z_H\overline{a}$. Then $z\in W_{I'}$, $a^{-1}\sigma a=\mathbf{z}\in B_{I'}^+$ and $\zeta^{e_H l(\sigma)}=1$. Moreover $\mathbf{z}^{e_H}=\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_J^{-1}$.
\item Let $b_1$ and $z$ be as in~\textup{(i)} and~\textup{(ii)}, respectively. Then there are a ribbon $b'\colon I'\to\phi(I')$ and an element $v\in B_{I'}^+$ such that $b_1=vb'$ and such that $v$ is a ribbon $J\to\psi(J)$ for the Coxeter system $(W_{I'},I')$, where $\psi=\overline{b'}\phi$. For this Coxeter system and the restriction of $\psi$ to the span of $\Phi_{I'}$ the element $v\psi$ is a non-extendable $(d,2k)$-periodic element at $J$. For $v\psi$ at $J$ let $V'$, $(V')^{\mathrm{reg}}$ and $C'$ be the eigenspace, its regular set and the group of Hypothesis~\textup{\ref{s2:setting}}. Then $\dim V'=1$, $|C'|=e_H$ and $v\psi$ is the rotation through $\vartheta$ at a point of $(V')^{\mathrm{reg}}$ whose real part is in the cone~\eqref{s2:cone} for $J$ in this Coxeter system. Moreover $\mathbf{z}$ is a ribbon $J\to J$ in $B_{I'}^+$, and $\mathbf{z}v=v\psi(\mathbf{z})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $U=(z_H-1)V$ as in Definition~\ref{s2:braidreflection}. We choose a point of $H$ and a small displacement in $U$ so that only roots vanishing on $H$ can change sign on the real part of the arc~\eqref{s2:arc}.

\emph{Step 1. We may assume that $J=I$ and $a=1$ and that $\sigma$ is the braid reflection around $H$ defined by an admissible pair $(x_0,x_1)$
and the point $(x,f_x)$ with $x=x_0+x_1$ and $f_x$ as in Definition~\textup{\ref{s2:coverings}}. We may also assume that $\operatorname{Re}x\in\mathfrak{C}_I$, that $b\phi$ is the rotation through
$\vartheta$ at $x$ and that}
\begin{equation}\label{s2:realparts}
 |\alpha(x_1)|<|\operatorname{Re}\alpha(x_0)|\qquad\text{for all }\alpha\in\Phi\text{ which do not vanish on }H.
\end{equation}
We choose $x_0\in H$ with
$\operatorname{Re}\alpha(x_0)\ne0$ for all $\alpha\in\Phi$ which do not vanish on $H$, and $x_1\in U$ with $\operatorname{Re}\alpha(x_1)\ne0$ for
all $\alpha\in\Phi\setminus\Phi_I$ which vanish on $H$. This is possible. Indeed no root in $\Phi\setminus\Phi_I$ vanishes on $V=H\oplus U$, since
$C_W(V)=W_I$, and therefore each root excludes only a real hyperplane. By Lemma~\ref{s2:springer}\textup{(ii)} some root in
$\Phi\setminus\Phi_I$ vanishes on $H$, and hence $x_1\ne0$. We multiply $x_1$ by a small positive number such that~\eqref{s2:realparts} holds. Then
the pair $(x_0,x_1)$ is admissible, and for $x=x_0+x_1$ we have $\operatorname{Re}\alpha(x)\ne0$ for all $\alpha\in\Phi\setminus\Phi_I$. Therefore
$x\in V^{\mathrm{reg}}$, and $\operatorname{Re}x$ lies in a chamber of $\Psi_I$.

By Theorem~\ref{s2:eigenvector}\textup{(iii)} there is a point $y=(x,f)\in\widetilde{M}_I^T$ over this point $x$ such that $a=f(0)$ is a
ribbon. Let $J$ be the target of $a$, and let $x'=\overline{a}^{\,-1}x$ and $b_1=a^{-1}b\phi(a)$. By Theorem~\ref{s2:eigenvector}\textup{(iii)} we have $\operatorname{Re}x'\in\mathfrak{C}_J$ and $(a^{-1})_*(y)=(x',f_{x'})$. Moreover $b_1$ is a ribbon $J\to\phi(J)$, and $b_1\phi$ is $(d,2k)$-periodic at $J$ and is the rotation through $\vartheta$ at $x'$. It is non-extendable by Lemma~\ref{s2:conjugation}\textup{(i)}. Let
$\sigma$ be the braid reflection around $H$ defined by $(x_0,x_1)$ and $y$. By Lemma~\ref{s2:reflections}\textup{(i)} the element $a^{-1}\sigma a$
is the braid reflection around $\overline{a}^{\,-1}H$ for $b_1\phi$ defined by $(\overline{a}^{\,-1}x_0,\overline{a}^{\,-1}x_1)$ and $(x',f_{x'})$.
The order of the pointwise stabiliser is unchanged by this conjugation, and $l(a^{-1}\sigma a)=l(\sigma)$, since $l$ is a homomorphism on $B$.
As $\overline{a}$ permutes $\Phi$, the inequalities~\eqref{s2:realparts} also hold for this pair. Hence we may replace $I$, $b\phi$, $H$,
$\sigma$ and $(x_0,x_1)$ by $J$, $b_1\phi$, $\overline{a}^{\,-1}H$, $a^{-1}\sigma a$ and $(\overline{a}^{\,-1}x_0,\overline{a}^{\,-1}x_1)$.

\emph{Step 2. Let $I'=\{s\in S\mid\alpha_s\text{ vanishes on }H\}$. Then $I\subseteq I'$, $C_W(H)=W_{I'}$ and
$\sigma=\mathbf{z}$ with $z=z_H\in W_{I'}$.} Since
$C_W(V)=W_I$, the roots in $\Phi_I$ vanish on $H$, and $I\subseteq I'$. For $s\in S\setminus I'$ the number
$\operatorname{Re}\alpha_s(x_0)$ has the sign of $\operatorname{Re}\alpha_s(x)>0$ by~\eqref{s2:realparts}. Hence $\operatorname{Re}x_0\in\mathfrak
{C}_{I'}$. By~\eqref{s2:realparts} the roots which vanish at $\operatorname{Re}x_0$ are those which vanish on $H$. Therefore $
C_W(H)=C_W(\operatorname{Re}x_0)=W_{I'}$, and the roots which vanish on $H$ are those in $\Phi_{I'}$.

We have $z=\overline{\sigma}=z_H$, and $z\in C_W(H)=W_{I'}$. Let
$\gamma$ be the path~\eqref{s2:arc} from $x$ to $z(x)$. Its lift which starts at $(x,f_x)$ ends in $\widetilde{M}_{I,\sigma}$. For
$\alpha\in\Phi\setminus\Phi_{I'}$ the number $\operatorname{Re}\alpha(\gamma(t))$ is never $0$ by~\eqref{s2:realparts}. For
$\alpha\in\Phi_{I'}\setminus\Phi_I$ we have $\operatorname{Re}\alpha(\gamma(t))=\operatorname{Re}(e^{it}\alpha(x_1))$. This number is not $0$ at
the two ends, since $\mathfrak{C}_I$ and $z\mathfrak{C}_I$ are chambers of $\Psi_I$. As $2\pi/e_H\le\pi$, it is $0$ for at most one $t$. At such a
zero $t$ the function $\operatorname{Re}\alpha(\gamma(t))$ changes sign, and its derivative is $-\operatorname{Im}\alpha(\gamma(t))$. Hence
$\operatorname{Im}\alpha(\gamma(t))$ has the sign of $\operatorname{Re}\alpha(\gamma(0))$. By Lemma~\ref{s2:crossing} with $a=1$ and $a'=\sigma$ we have $\sigma=\mathbf{z}$. Since $z\in W_{I'}$, we have $\mathbf{z}\in B_{I'}^+$.

\emph{Step 3. We have $\mathbf{z}^{e_H}=\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_I^{-1}$.} Let $E'$ be the span of $\Phi_{I'}$ in $E$. We have $H\subseteq(E')^\perp$ and $U=(z-1)V\subseteq E'$, since $z\in W_{I'}$. Hence $V\cap E'=U$. For every $\alpha\in\Phi_{I'}$ we have $\alpha(x_1)=\alpha(x)$, since $x_0\in H$. Thus for $(W_{I'},I')$ the point $x_1$ belongs to $M_I^{\mathrm{reg}}$, and its real part belongs to $\mathfrak{C}_I$. We have $z\alpha_I=\alpha_I$ and $z(x_1)=\exp(2\pi i/e_H)x_1$. We apply Lemma~\ref{s2:rotationlemma} in this Coxeter system to $x_1$ and $z$, with the identity automorphism and angle $2\pi/e_H$. Since $2\pi/e_H\leq\pi$, the ribbon in the lemma is $\mathbf{z}$ by~\eqref{s2:shape}. The assertion follows from Lemma~\ref{s2:rotationlemma}\textup{(ii)}.

\emph{Step 4. We have $\zeta^{e_H l(\sigma)}=1$, and \textup{(iii)} holds.} Since $c$ acts on $H$ as $\zeta$, it normalises $C_W(H)=W_{I'}$. By~\eqref{s2:coset} there is a unique $\psi\in W_{I'}c$ with $\psi\alpha_{I'}=\alpha_{I'}$. Write $c=h\psi$ and $\psi=w\phi$, with $h\in W_{I'}$ and $w\in W$. Then $\psi(x_0)=\zeta x_0$, since $h$ fixes $H$ pointwise. By Step~2 the point $x_0$ belongs to $M_{I'}^{\mathrm{reg}}$ with $\operatorname{Re}x_0\in\mathfrak{C}_{I'}$. By Lemma~\ref{s2:rotationlemma} for $x_0$ and $w\phi$ there is a ribbon $b'\colon I'\to\phi(I')$ with $\overline{b'}=w$. In $(W_{I'},I')$ we apply Lemma~\ref{s2:rotationlemma} to $x_1$ and $h\psi$, since $c\alpha_I=\alpha_I$ and $c(x_1)=\zeta x_1$. We obtain a ribbon $v\colon I\to\psi(I)$ with $\overline{v}=h$ such that $v\psi$ is $(d,2k)$-periodic and is the rotation through $\vartheta$ at $x_1$. As $\psi$ permutes the simple reflections of $W_{I'}$, it preserves length. Hence the equation $(v\psi)^d=(\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_I^{-1})^k\psi^d$ and Step~3 imply
\begin{equation*}
 d\,l(v)=k\,l(\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_I^{-1})=ke_H l(\sigma).
\end{equation*}
It follows that $\zeta^{e_H l(\sigma)}=1$.

The criterion of Theorem~\ref{s2:nonextthm}\textup{(ii)} is the same for $v\psi$ and $b\phi$, since the elements of $W_Ic$ act on the same span of $\Phi_I$. Thus $v\psi$ is non-extendable. We have $V'=V\cap E'=U$, and $C'=C\cap W_{I'}$, since $c$ preserves $E'$ and $(E')^\perp$ and $W_{I'}$ fixes $(E')^\perp$ pointwise. This group is the pointwise stabiliser of $H$ in $C$, of order $e_H$.

As $w^{-1}\alpha_{I'}=\alpha_{\phi(I')}$, we have $l(hw)=l(h)+l(w)$. Thus the lift of $hw$ is the product of the lifts of $h$ and $w$, and the lift of $(hw)^{-1}$ is the product of the lifts of $w^{-1}$ and $h^{-1}$. Let $h'=h^{-1}$ and $w'=w^{-1}$, and choose $j\in\mathbb{Z}$ with $|\vartheta-2\pi j|\le\pi$. We apply~\eqref{s2:shape} to $v$, $b'$ and $b$ with this same $j$. Since $\Pi_{I'}$ commutes with $B_{I'}$, we have
\begin{equation*}
 vb'=(\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_I^{-1})^j\Pi_{I'}^j
 \begin{cases}
  \mathbf{h}\mathbf{w} & (0\le\vartheta-2\pi j\le\pi),\\
  (\mathbf{h}')^{-1}(\mathbf{w}')^{-1}&(-\pi\le\vartheta-2\pi j\le0)
 \end{cases}.
\end{equation*}
As $(\boldsymbol{\pi}_{I'}\boldsymbol{\pi}_I^{-1})\Pi_{I'}=\Pi_I$, we obtain $vb'=b$ in both cases. For $u\in B_{I'}$ we have $b'\phi(u)=\psi(u)b'$. Indeed for $s\in I'$ the element $b'\phi(\mathbf{s})b'^{-1}$ belongs to $\mathbf{I}'$, since $b'$ is a ribbon $I'\to\phi(I')$, and its image in $W$ is $w\phi(s)w^{-1}=\psi(s)$. The positive braid $\mathbf{z}=\sigma$ belongs to $C_{\mathcal{C}}(b\phi)$. Hence it is a ribbon $I\to I$ by~\eqref{s2:morphisms}, and $\mathbf{z}b=b\phi(\mathbf{z})$ gives $\mathbf{z}v=v\psi(\mathbf{z})$.
\end{proof}

\begin{example}
Let $W$ be the symmetric group on $4$ letters with $S=\{s_1,s_2,s_3\}$ and $s_i=(i,i+1)$, acting on the vectors in $\mathbb{C}^4$ whose coordinates add up to $0$. Let $\phi=1$,
$I=\varnothing$, $b=\mathbf{w}_0$, $d=2$ and $k=1$, where $w_0$ is the longest element of $W$. In the notation of Hypothesis~\ref{s2:setting} we have $\zeta=-1$ and $V=\{(\eta_1,\eta_2,-\eta_2,-\eta_1)\mid\eta_1,\eta_2\in\mathbb{C}\}$, and
$C$ is of type $\mathsf{B}_2$. Let $\kappa>0$ be small. We use the notation of Theorem~\ref{s2:localform} for $\sigma$, $a$, $I'$ and $z$. For the hyperplane $H$ of $V$ given by $\eta_2=0$ we can take $\sigma=\mathbf{s}_2$, $a=1$ and
the admissible pair $(x_0,x_1)$ of Definition~\ref{s2:braidreflection} with $x_0=(1,0,0,-1)$ and $x_1=(0,\kappa,-\kappa,0)$. Then we have $I'=\{s_2\}$ and $z=s_2$. For the
hyperplane $H$ given by $\eta_1=\eta_2$ we can take $\sigma=\mathbf{s}_1\mathbf{s}_3$, $a=1$, $x_0=(1,1,-1,-1)$ and $x_1=(\kappa,-\kappa,\kappa,-\kappa)$. Then
$I'=\{s_1,s_3\}$ and $z=s_1s_3$. In both cases $e_H=2$. The numbers $e_H l(\sigma)$ are $2$ and $4$, respectively, which are the numbers of
roots of the two parabolic subgroups.
\end{example}

\section{Deligne--Lusztig varieties and the action of braids}

In this section we describe the Deligne--Lusztig varieties that are attached to ribbons, and the action of braids on their $\ell$-adic cohomology. These constructions are due to Brou\'e and Michel~\cite{BM97} and to Digne and Michel~\cite{DM14}. For a periodic element $b\phi$ at $I$ we then show that the alternating traces of the braid operators on the cohomology with compact support of $X(I,b\phi)$ belong to $\mathbb{Z}[1/p]$ and do not depend on $\ell$.

\subsection{The setting}\label{s3:setting}

\begin{hypothesis}\label{s3:group}
Let $p$ be a prime, and let $\mathbf{G}$ be a connected reductive group over an algebraic closure of $\mathbb{F}_p$. Let $F\colon\mathbf{G}\to\mathbf{G}$ be an isogeny, let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$, and let $\mathbf{B}$ be an $F$-stable Borel subgroup that contains $\mathbf{T}$. Suppose that for an integer $\delta\ge1$ and a real number $q>1$ the map $F^\delta$ is a split Frobenius endomorphism for $\mathbb{F}_{q^\delta}$. This means that $F^\delta$ is the Frobenius endomorphism of an $\mathbb{F}_{q^\delta}$-structure on $\mathbf{G}$ with $F^\delta(t)=t^{q^\delta}$ for all $t\in\mathbf{T}$. Let $G=\mathbf{G}^F$, let $W=N_{\mathbf{G}}(\mathbf{T})/\mathbf{T}$, and let $S$ be the set of simple reflections of $W$ with respect to $\mathbf{B}$. Let $X_*(\mathbf{T})$ be the group of one-parameter subgroups of $\mathbf{T}$, and let $\phi$ be the linear map such that $F$ acts on $X_*(\mathbf{T})\otimes\mathbb{R}$ as $q\phi$.
\end{hypothesis}

We assume this hypothesis throughout this section. Then $\phi^\delta=1$. We choose a scalar product on $X_*(\mathbf{T})\otimes\mathbb{R}$ that is invariant under $W$ and $\phi$. Let $E_{\mathbb{R}}$ be the span of the coroots, let $E$ be its complexification, and let $\Phi$ be the set of coroots divided by their norms. As $F(\mathbf{B})=\mathbf{B}$, the pullback by $F$ permutes the simple roots of $\mathbf{G}$ up to positive scalars, see for example~\cite[Lemma~4.2.21]{DM20}. On $X_*(\mathbf{T})$ the isogeny $F$ permutes the simple coroots up to positive scalars, with the inverse permutation. Therefore $\phi$ permutes the vectors $\alpha_s\in\Phi$ with $s\in S$, and Section~\ref{s2:sec} applies to $(W,S)$, $\phi$ and the space $E_{\mathbb{R}}$ with the restriction of the chosen scalar product. The automorphism of $W$ induced by $F$ is $w\mapsto\phi(w)=\phi w\phi^{-1}$. We index the root subgroups of $\mathbf{G}$ with respect to $\mathbf{T}$ by the elements of $\Phi$.

We use the Lang--Steinberg theorem in the following form. Let $\mathbf{H}$ be a connected linear algebraic group, and let $F'$ be an endomorphism of $\mathbf{H}$ such that a power of $F'$ is a Frobenius endomorphism. Then the \emph{Lang map} $\mathcal{L}\colon\mathbf{H}\to\mathbf{H}$, $x\mapsto x^{-1}F'(x)$, is surjective, and its fibres are the cosets $\mathbf{H}^{F'}x$. It is also \'etale. Indeed the differential of a Frobenius endomorphism is $0$. Hence the differential $\mathrm{d}F'$ at $1$ is nilpotent, and the differential $\mathrm{d}F'-1$ of $\mathcal{L}$ at $1$ is invertible. Therefore $\mathcal{L}$ is \'etale at $1$, and it is \'etale everywhere, since $\mathcal{L}(yh)=h^{-1}\mathcal{L}(y)F'(h)$ for $y,h\in\mathbf{H}$.

Let $B$ and $B^+$ be the braid group and the monoid of positive braids of $(W,S)$ as in Section~\ref{s2:ribbons}. By Tits' construction~\cite[Theorem~4.4]{Tits66} and~\cite[Proposition~7.14]{DM14} there is a homomorphism $u\mapsto\dot{u}$ from $B$ to $N_{\mathbf{G}}(\mathbf{T})$ such that for all $u\in B$ the element $\dot{u}$ represents $\overline{u}$ and $F(\dot{u})$ is the image of $\phi(u)$. For $w\in W$ let $\dot{w}$ be the image of $\mathbf{w}$.

\subsection{Relative positions of parabolic subgroups}\label{s3:pathsec}

For $J\subseteq S$ let $\mathbf{P}_J\supseteq\mathbf{B}$ be the standard parabolic subgroup of type $J$, let $\mathbf{U}_J$ be its unipotent radical, and let $\mathbf{L}_J\supseteq\mathbf{T}$ be its Levi subgroup. Let $\mathbf{U}=\mathbf{U}_\varnothing$ and $\mathcal{B}=\mathbf{G}/\mathbf{B}$. The points of $\mathbf{G}/\mathbf{P}_J$ are the cosets $\mathbf{Q}=g\mathbf{P}_J$, and $\mathbf{Q}$ corresponds to the parabolic subgroup $g\mathbf{P}_Jg^{-1}$. Left multiplication on the cosets corresponds to conjugation of the parabolic subgroups. A coset $\mathbf{B}'\in\mathcal{B}$ is contained in $\mathbf{Q}$ if and only if the Borel subgroup for $\mathbf{B}'$ is contained in the parabolic subgroup for $\mathbf{Q}$. For $w\in W$ let $\mathbf{U}_w$ be the product of the root subgroups for the roots $\beta\in\Phi^+$ with $w^{-1}\beta\notin\Phi^+$. Then $\mathbf{U}_w$ is a subgroup of $\mathbf{U}$, and as a variety it is isomorphic to an affine space of dimension $l(w)$.

Let $J,J'\subseteq S$, and let $w\in W$ with $w^{-1}\alpha_J=\alpha_{J'}$. By Lemma~\ref{s2:ribbonlemma}\textup{(iii)} this means that $\mathbf{w}$ is a ribbon $J\to J'$. We have $\dot{w}^{-1}\mathbf{L}_J\dot{w}=\mathbf{L}_{J'}$, and $w^{-1}$ maps $\Phi_J\cap\Phi^+$ onto $\Phi_{J'}\cap\Phi^+$. Let $\mathcal{O}(J,\mathbf{w})$ be the orbit of $(\mathbf{P}_J,\dot{w}\mathbf{P}_{J'})$ under $\mathbf{G}$ in $\mathbf{G}/\mathbf{P}_J\times\mathbf{G}/\mathbf{P}_{J'}$. For $g\in\mathbf{G}$ the map
\begin{equation}\label{s3:cell}
 \mathbf{U}_w\longrightarrow\{\mathbf{Q}'\in\mathbf{G}/\mathbf{P}_{J'}\mid(g\mathbf{P}_J,\mathbf{Q}')\in\mathcal{O}(J,\mathbf{w})\},\qquad x\longmapsto gx\dot{w}\mathbf{P}_{J'},
\end{equation}
is an isomorphism of varieties. Indeed $\mathbf{U}_J$ is the product of $\mathbf{U}_w$ and $\mathbf{U}_J\cap\dot{w}\mathbf{U}_{J'}\dot{w}^{-1}$, and therefore $\mathbf{U}_J\dot{w}\mathbf{U}_{J'}=\mathbf{U}_w\dot{w}\mathbf{U}_{J'}$ and $\mathbf{P}_J\dot{w}\mathbf{P}_{J'}=\mathbf{U}_w\dot{w}\mathbf{P}_{J'}$. The group $\dot{w}^{-1}\mathbf{U}_w\dot{w}$ is contained in the unipotent radical of the parabolic subgroup opposite to $\mathbf{P}_{J'}$ with respect to $\mathbf{T}$, and $y\mapsto y\mathbf{P}_{J'}$ is an isomorphism from this unipotent radical onto an open subset of $\mathbf{G}/\mathbf{P}_{J'}$.

Now let $u\colon J\to J'$ be any ribbon. By Lemma~\ref{s2:ribbonlemma}\textup{(iv)} it is a product $u=\mathbf{w}_1\cdots\mathbf{w}_n$ of ribbons $\mathbf{w}_i\colon J_{i-1}\to J_i$ with $n\ge1$, $w_i\in W$, $J_0=J$ and $J_n=J'$, where we take $n=1$ and $w_1=1$ if $u=1$. Let $\mathcal{O}(J,u)$ be the variety of sequences $(\mathbf{Q}_0,\dots,\mathbf{Q}_n)$ with $(\mathbf{Q}_{i-1},\mathbf{Q}_i)\in\mathcal{O}(J_{i-1},\mathbf{w}_i)$ for $1\le i\le n$. If $n=2$ and $l(w_1w_2)=l(w_1)+l(w_2)$, then $(\mathbf{Q}_0,\mathbf{Q}_1,\mathbf{Q}_2)\mapsto(\mathbf{Q}_0,\mathbf{Q}_2)$ is an isomorphism onto $\mathcal{O}(J,\mathbf{w})$ with $w=w_1w_2$ by~\cite[Lemma~7.3]{DM14}. Indeed the morphism $\mathbf{G}\to\mathbf{G}/\mathbf{P}_J$ has local sections, and in the coordinates given by~\eqref{s3:cell} the map is the multiplication $\mathbf{U}_{w_1}\dot{w}_1\times\mathbf{U}_{w_2}\dot{w}_2\to\mathbf{U}_w\dot{w}$, which is an isomorphism of varieties by~\cite[Lemma~7.12]{DM14}. In a longer product we can apply this to two consecutive factors whose lengths add. The varieties for any two products that are equal to $u$ are related by composites of such isomorphisms and their inverses, and any two composites between the same two varieties are equal. For $J=\varnothing$ this follows from a theorem of Deligne~\cite[Application~2 and Th\'eor\`eme~1.5]{Deligne97}, see~\cite[Th\'eor\`eme~1.5]{BM97}, and in general it is due to Digne and Michel~\cite[Theorem~6.2 and Definition~7.5]{DM14}. In this sense $\mathcal{O}(J,u)$ depends only on $J$ and $u$.

We obtain a category $\mathcal{P}$. Its objects are the points of the varieties $\mathbf{G}/\mathbf{P}_J$ with $J\subseteq S$. The morphisms from $\mathbf{Q}\in\mathbf{G}/\mathbf{P}_J$ to $\mathbf{Q}'\in\mathbf{G}/\mathbf{P}_{J'}$ are the points $(\mathbf{Q}_0,\dots,\mathbf{Q}_n)$ of the varieties $\mathcal{O}(J,u)$ with $\mathbf{Q}_0=\mathbf{Q}$ and $\mathbf{Q}_n=\mathbf{Q}'$, where $u$ runs over the ribbons $J\to J'$. We call them the morphisms of \emph{type} $u$. We write the composition in $\mathcal{P}$ from left to right. If $u\colon J\to J'$ and $u'\colon J'\to J''$ are ribbons, then composition is an isomorphism of varieties
\begin{equation}\label{s3:unique}
 \mathcal{O}(J,u)\times_{\mathbf{G}/\mathbf{P}_{J'}}\mathcal{O}(J',u')\xrightarrow{\ \sim\ }\mathcal{O}(J,uu').
\end{equation}
Let $a$ be a morphism of type $u''$ with source in $\mathbf{G}/\mathbf{P}_J$, and let $u$ be a ribbon with source $J$ and $u\le u''$. By Lemma~\ref{s2:ribbonlemma}\textup{(i)} and~\eqref{s3:unique} there is exactly one pair of morphisms $a_1,a_2$ with $a=a_1a_2$ such that $a_1$ has type $u$. We write $a_u=a_1$. If a composite $aa'$ is defined, then $(aa')_u=a_u$. Moreover $a_1a_2=a_1a_2'$ implies $a_2=a_2'$. The group $\mathbf{G}$ acts on $\mathcal{P}$ by automorphisms that preserve the types. Since $F^\delta$ is a Frobenius endomorphism, the isogeny $F$ is bijective on points. It acts as an automorphism of $\mathcal{P}$ that maps the morphisms of type $u$ to those of type $\phi(u)$.

\begin{lemma}\label{s3:cosets}
Assume Hypothesis~\textup{\ref{s3:group}}. For $J,J'\subseteq S$ let $u\colon J\to J'$ be a ribbon. Let $\mathbf{P}_J$, $\mathbf{U}_J$, $\mathbf{L}_J$, $\mathcal{B}$, $\mathcal{P}$ and $\mathcal{O}(J,u)$ be as in Section~\textup{\ref{s3:pathsec}}. Let $a\colon\mathbf{Q}\to\mathbf{Q}'$ be a morphism of type $u$ in $\mathcal{P}$ with $a\in\mathcal{O}(J,u)$, and let $g\in\mathbf{G}$ with $g\mathbf{U}_J\subseteq\mathbf{Q}$. Suppose that $u=\mathbf{w}_1\cdots\mathbf{w}_n$ is a product of ribbons $\mathbf{w}_i\colon J_{i-1}\to J_i$ with $n\ge1$, $w_i\in W$, $J_0=J$ and $J_n=J'$ and that $a=(\mathbf{Q}_0,\dots,\mathbf{Q}_n)$ for this product. Let $\dot{u}$ and $\dot{w}_i$ for $1\le i\le n$ be as in Section~\textup{\ref{s3:setting}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is exactly one sequence of cosets $g_i\mathbf{U}_{J_i}\subseteq\mathbf{Q}_i$ with $g_i\in\mathbf{G}$ for $0\le i\le n$ such that $g_0\mathbf{U}_J=g\mathbf{U}_J$ and $g_i\mathbf{U}_{J_i}\subseteq g_{i-1}\mathbf{U}_{J_{i-1}}\dot{w}_i\mathbf{U}_{J_i}$ for $1\le i\le n$. The last coset $g_n\mathbf{U}_{J'}$ depends only on $g\mathbf{U}_J$ and $a$, and it is denoted by $(g\mathbf{U}_J)a$.
\item Let $g'\in\mathbf{G}$ with $(g\mathbf{U}_J)a=g'\mathbf{U}_{J'}$, and let $m\in\mathbf{L}_J$. Then $\dot{u}^{-1}m\dot{u}\in\mathbf{L}_{J'}$ and $(gm\mathbf{U}_J)a=g'\dot{u}^{-1}m\dot{u}\mathbf{U}_{J'}$.
\item There is exactly one morphism $\widetilde{a}=(\mathbf{B}_0,\dots,\mathbf{B}_n)$ of type $u$ in $\mathcal{P}$ with $\mathbf{B}_i\in\mathcal{B}$ and $\mathbf{B}_i\subseteq\mathbf{Q}_i$ for $0\le i\le n$ and $\mathbf{B}_0=g\mathbf{B}$. As a morphism in $\mathcal{P}$ it depends only on $g\mathbf{B}$ and $a$. If $g'\in\mathbf{G}$ satisfies $(g\mathbf{U}_J)a=g'\mathbf{U}_{J'}$, then $\widetilde{a}$ has the target $g'\mathbf{B}$. The map $(\mathbf{B}_0,\dots,\mathbf{B}_n)\mapsto(\mathbf{B}_0,(\mathbf{B}_0\mathbf{P}_{J_0},\dots,\mathbf{B}_n\mathbf{P}_{J_n}))$ is an isomorphism from $\mathcal{O}(\varnothing,u)$ onto the variety of all pairs $(\mathbf{B}',a')$ such that $a'\in\mathcal{O}(J,u)$ and $\mathbf{B}'\in\mathcal{B}$ is contained in the source of $a'$.
\end{enumerate}
\end{lemma}

\begin{proof}
First let $n=1$ and $u=\mathbf{w}$ with $w\in W$, and let $x$ be the element of $\mathbf{U}_w$ with $\mathbf{Q}'=gx\dot{w}\mathbf{P}_{J'}$ in~\eqref{s3:cell}. As $\mathbf{U}_J\dot{w}\mathbf{U}_{J'}=\mathbf{U}_w\dot{w}\mathbf{U}_{J'}$, the cosets of $\mathbf{U}_{J'}$ in $g\mathbf{U}_J\dot{w}\mathbf{U}_{J'}$ are the cosets $gy\dot{w}\mathbf{U}_{J'}$ with $y\in\mathbf{U}_w$. By~\eqref{s3:cell} for the empty subsets of $S$ the elements $\mathbf{B}'\in\mathcal{B}$ with $(g\mathbf{B},\mathbf{B}')\in\mathcal{O}(\varnothing,\mathbf{w})$ are the cosets $gy\dot{w}\mathbf{B}$ with $y\in\mathbf{U}_w$. In both cases the coset for $y$ is contained in $gy\dot{w}\mathbf{P}_{J'}$, which by~\eqref{s3:cell} is equal to $\mathbf{Q}'$ only for $y=x$. This proves the first assertions of \textup{(i)} and \textup{(iii)} for $n=1$, with $g_1=gx\dot{w}$ and $\mathbf{B}_1=g_1\mathbf{B}$. The formula in \textup{(ii)} for $n=1$ holds because $gm\mathbf{U}_J\dot{w}\mathbf{U}_{J'}=g\mathbf{U}_J\dot{w}\mathbf{U}_{J'}(\dot{w}^{-1}m\dot{w})$ for $m\in\mathbf{L}_J$. For arbitrary $n$ and the given product these assertions follow by induction. We obtain $g_i=g_{i-1}x_i\dot{w}_i$ with $x_i\in\mathbf{U}_{w_i}$ and $g_0=g$, and $\mathbf{B}_i=g_i\mathbf{B}$ for all $i$.

Now let $1\le i<n$ be such that $l(w)=l(w_i)+l(w_{i+1})$ for $w=w_iw_{i+1}$. Then $\mathbf{w}=\mathbf{w}_i\mathbf{w}_{i+1}$ is a ribbon $J_{i-1}\to J_{i+1}$, and hence $\mathbf{U}_w\subseteq\mathbf{U}_{J_{i-1}}$. As the lengths add, $\mathbf{U}_{w_i}$ and $\dot{w}_i\mathbf{U}_{w_{i+1}}\dot{w}_i^{-1}$ are contained in $\mathbf{U}_w$. Therefore $g_{i+1}=g_{i-1}x_i\dot{w}_ix_{i+1}\dot{w}_{i+1}$ belongs to $g_{i-1}\mathbf{U}_{J_{i-1}}\dot{w}$. Hence, if the two factors $\mathbf{w}_i$ and $\mathbf{w}_{i+1}$ of $u$ are replaced by $\mathbf{w}$, then the cosets $g_i\mathbf{U}_{J_i}$ and $\mathbf{B}_i$ are omitted, and the other cosets in \textup{(i)} and \textup{(iii)} do not change. By the definition of the varieties $\mathcal{O}(J,u)$ this implies that $g_n\mathbf{U}_{J'}$ and the morphism $\widetilde{a}$ do not depend on the product. The conditions in \textup{(i)} depend on $g$ only through $g\mathbf{U}_J$, and those in \textup{(iii)} depend on $g$ only through $g\mathbf{B}$. This proves the second assertions of \textup{(i)} and \textup{(iii)}.

If $(g\mathbf{U}_J)a=g'\mathbf{U}_{J'}$, then $g_n\mathbf{U}_{J'}=g'\mathbf{U}_{J'}$, and hence $\mathbf{B}_n=g'\mathbf{B}$, since $\mathbf{U}_{J'}\subseteq\mathbf{B}$. As $\mathcal{O}(\varnothing,\mathbf{w})$ is the orbit of $(\mathbf{B},\dot{w}\mathbf{B})$ for $w\in W$, the map in \textup{(iii)} is defined, and by the first assertion of \textup{(iii)} it is bijective. The morphism $\mathbf{G}\to\mathcal{B}$, $g\mapsto g\mathbf{B}$, has local sections. Therefore, locally on $\mathcal{B}$, we can choose $g$ with $g\mathbf{B}=\mathbf{B}_0$ such that $\mathbf{B}_0\mapsto g$ is a morphism of varieties. By~\eqref{s3:cell} the maps $(\mathbf{B}_0,a)\mapsto g_i=g_{i-1}x_i\dot{w}_i$ are then also morphisms of varieties, and so is the inverse map.
\end{proof}

We say that the morphism $\widetilde{a}$ in Lemma~\ref{s3:cosets}\textup{(iii)} \emph{lies over} $a$. The map $(g\mathbf{U}_J,a)\mapsto (g\mathbf{U}_J)a$ of Lemma~\ref{s3:cosets}\textup{(i)} is a morphism of varieties, since $\mathbf{G}\to\mathbf{G}/\mathbf{U}_J$ has local sections and the elements $g_i$ in the proof are then obtained successively by~\eqref{s3:cell}. The uniqueness in Lemma~\ref{s3:cosets}\textup{(i)} implies that
\begin{equation*}
 (g\mathbf{U}_J)(aa')=((g\mathbf{U}_J)a)a',\quad
 (hg\mathbf{U}_J)(ha)=h((g\mathbf{U}_J)a),\quad
 F(g\mathbf{U}_J)F(a)=F((g\mathbf{U}_J)a)
\end{equation*}
for $h\in\mathbf{G}$ and for all morphisms $a'$ in $\mathcal{P}$ such that the composite $aa'$ is defined.

\subsection{The varieties and their covers}

\begin{definition}\label{s3:defXY}
Assume Hypothesis~\ref{s3:group}. Let $I\subseteq S$, and let $b\colon I\to\phi(I)$ be a ribbon. Let $\mathbf{L}_I$, $\mathbf{U}_I$, $\mathbf{U}$ and $\mathcal{O}(I,b)$ be as in Section~\ref{s3:pathsec}, and let $B^+$ and $\dot{b}$ be as in Section~\ref{s3:setting}. We write $X(I,b\phi)$ for the variety of morphisms $a\in\mathcal{O}(I,b)$ such that the target of $a$ is the image under $F$ of the source of $a$. Let $Y(I,b\phi)$ be the variety of pairs $(a,g\mathbf{U}_I)$ with $a\in X(I,b\phi)$ and $g\in\mathbf{G}$ such that $g\mathbf{U}_I$ is contained in the source of $a$ and $(g\mathbf{U}_I)a=F(g\mathbf{U}_I)$, where $(g\mathbf{U}_I)a$ is as in Lemma~\ref{s3:cosets}\textup{(i)}. Let $F_I\colon\mathbf{L}_I\to\mathbf{L}_I$ be the endomorphism $m\mapsto\dot{b}F(m)\dot{b}^{-1}$, and let $G_I=\mathbf{L}_I^{F_I}$, $T_b=\mathbf{T}^{F_I}$ and $U_b=(\mathbf{U}\cap\mathbf{L}_I)^{F_I}$. Every element $v\in B^+$ is a ribbon $\varnothing\to\varnothing$, and we write $X(v\phi)=X(\varnothing,v\phi)$ and $Y(v\phi)=Y(\varnothing,v\phi)$.
\end{definition}

As $\overline{b}\alpha_{\phi(I)}=\alpha_I$, the endomorphism $F_I$ is defined, and it maps $\mathbf{B}\cap\mathbf{L}_I$ to itself. By the next lemma the group $\mathbf{L}_I$ and the endomorphism $F_I$ satisfy Hypothesis~\ref{s3:group}.

\begin{lemma}\label{s4:levigroup}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $I\subseteq S$, let $b\colon I\to\phi(I)$ be a ribbon, and let $c=\overline{b}\phi$. For the Levi subgroup $\mathbf{L}_I$ of Section~\textup{\ref{s3:pathsec}} let $F_I$ be as in Definition~\textup{\ref{s3:defXY}}. Let $\alpha_I=\{\alpha_s\mid s\in I\}$, where $\alpha_s$ is the normalised simple coroot in Section~\textup{\ref{s3:setting}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a multiple $\delta'\ge1$ of $\delta$ such that $F_I^{\delta'}=F^{\delta'}$ on $\mathbf{L}_I$ and such that Hypothesis~\textup{\ref{s3:group}} holds for $\mathbf{L}_I$, $F_I$, $\mathbf{T}$, $\mathbf{B}\cap\mathbf{L}_I$ and $\delta'$ with the same number $q$.
\item The endomorphism $F_I$ acts on $X_*(\mathbf{T})\otimes\mathbb{R}$ as $qc$, the Weyl group of $\mathbf{L}_I$ is $W_I$ with the set $I$ of simple reflections, and $c$ permutes $\alpha_I$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $F^\delta(\dot{b})$ is the image $\dot{b}$ of $\phi^\delta(b)=b$, the element $\dot{b}F(\dot{b})\cdots F^{\delta-1}(\dot{b})$ is fixed by $F^\delta$ and belongs to the finite group $\mathbf{G}^{F^\delta}$. Let $n$ be its order. Then $F_I^{\delta n}=F^{\delta n}$ on $\mathbf{L}_I$, and this is a split Frobenius endomorphism for $\mathbb{F}_{q^{\delta n}}$. The other assertions follow from the definition of $F_I$ and from $\overline{b}\alpha_{\phi(I)}=\alpha_I$.
\end{proof}

For $I=\varnothing$ we have $G_I=T_b$. The varieties $X(I,b\phi)$ and $Y(I,b\phi)$ are those of Digne and Michel~\cite[Definitions~7.6 and~7.16]{DM14}. If $F$ is a Frobenius endomorphism, $I=\varnothing$ and $b=\mathbf{w}$ with $w\in W$, then they are the varieties of Deligne and Lusztig~\cite[1.4 and~1.8]{DL76}.

The group $G$ acts on $X(I,b\phi)$ by $a\mapsto ha$ and on $Y(I,b\phi)$ by $(a,g\mathbf{U}_I)\mapsto(ha,hg\mathbf{U}_I)$ for $h\in G$. The isogeny $F$ defines maps $X(I,b\phi)\to X(\phi(I),\phi(b)\phi)$ and $Y(I,b\phi)\to Y(\phi(I),\phi(b)\phi)$, where $F(a,g\mathbf{U}_I)=(F(a),F(g\mathbf{U}_I))$. Since $\phi^\delta=1$, the representatives $\dot{w}_i$ in a factorisation of $b$ are fixed by $F^\delta$. Thus the orbit and coset conditions are defined over $\mathbb{F}_{q^\delta}$, as is the graph of $F$ since $F$ commutes with $F^\delta$. Hence $F^\delta$ is a Frobenius endomorphism of $X(I,b\phi)$ and of $Y(I,b\phi)$.

Let $b=\mathbf{w}_1\cdots\mathbf{w}_n$ be an element of $B^+$ with $w_1,\dots,w_n\in W$. For $I=\varnothing$ Definition~\ref{s3:defXY} means that
\begin{equation}\label{s3:explicit}
 X(b\phi)=\{(\mathbf{B}_0,\dots,\mathbf{B}_n)\in\mathcal{B}^{n+1}\mid(\mathbf{B}_{i-1},\mathbf{B}_i)\in\mathcal{O}(\varnothing,\mathbf{w}_i)\ (1\le i\le n),\ \mathbf{B}_n=F(\mathbf{B}_0)\}.
\end{equation}

Digne and Michel~\cite[Lemma~7.18]{DM14} proved part~\textup{(i)} of the next lemma. Part~\textup{(ii)} is the case $\mathbf{J}=\varnothing$ and $\mathbf{v}=1$ of~\cite[Proposition~7.19(ii)]{DM14}. In this case the second factor in the contracted product is the variety of $F_I$-stable Borel subgroups of $\mathbf{L}_I$. It is isomorphic to $G_I/(T_bU_b)$ by the Lang--Steinberg theorem for $\mathbf{B}\cap\mathbf{L}_I$.

\begin{lemma}\label{s3:torsor}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $I\subseteq S$, let $b\colon I\to\phi(I)$ be a ribbon, and let $X(I,b\phi)$, $Y(I,b\phi)$, $X(b\phi)$, $F_I$, $G_I$, $T_b$ and $U_b$ be as in Definition~\textup{\ref{s3:defXY}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The group $G_I$ acts on $Y(I,b\phi)$ on the right by $(a,g\mathbf{U}_I)m=(a,gm\mathbf{U}_I)$ for $m\in G_I$, and $(a,g\mathbf{U}_I)\mapsto a$ is an \'etale $G_I$-torsor $Y(I,b\phi)\to X(I,b\phi)$.
\item For $(a,g\mathbf{U}_I)\in Y(I,b\phi)$ let $\widetilde{a}$ be the morphism with source $g\mathbf{B}$ that lies over $a$ as in Lemma~\textup{\ref{s3:cosets}(iii)}. Then the map $(a,g\mathbf{U}_I)\mapsto\widetilde{a}$ induces an isomorphism $Y(I,b\phi)/T_bU_b\cong X(b\phi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathbf{H}=\mathbf{L}_I$ and $\mathbf{P}=\mathbf{P}_I$ for \textup{(i)}, and let $\mathbf{H}=\mathbf{B}\cap\mathbf{L}_I$ and $\mathbf{P}=\mathbf{B}$ for \textup{(ii)}. Then $\mathbf{H}$ is connected, and $\mathbf{P}=\mathbf{H}\ltimes\mathbf{U}_I$. As $\overline{b}\alpha_{\phi(I)}=\alpha_I$, we have $F(\mathbf{H})=\dot{b}^{-1}\mathbf{H}\dot{b}$ and hence $F_I(\mathbf{H})=\mathbf{H}$. By Lemma~\ref{s4:levigroup} a power of $F_I$ is a Frobenius endomorphism of $\mathbf{L}_I$ and therefore also of $\mathbf{H}$. Since $F_I$ preserves $\mathbf{T}$ and $\mathbf{U}\cap\mathbf{L}_I$, the group $\mathbf{H}^{F_I}$ is $G_I$ for \textup{(i)} and $T_bU_b$ for \textup{(ii)}.

Let $Z$ be the variety of all pairs $z=(g\mathbf{P},a)$ such that $a$ is a morphism of type $b\colon I\to\phi(I)$, its source contains $g$, and $(g\mathbf{U}_I)a\subseteq F(g\mathbf{P})$. By Lemma~\ref{s3:cosets}\textup{(ii)} this condition depends only on $g\mathbf{P}$ and $a$, since $\dot{b}^{-1}\mathbf{H}\dot{b}=F(\mathbf{H})\subseteq F(\mathbf{P})$. For \textup{(i)} the last condition means that $a\in X(I,b\phi)$, and $z\mapsto a$ is an isomorphism $Z\cong X(I,b\phi)$. For \textup{(ii)} it means that the morphism $\widetilde{a}$ with source $g\mathbf{B}$ over $a$ belongs to $X(b\phi)$, and $z\mapsto\widetilde{a}$ is an isomorphism $Z\cong X(b\phi)$ by Lemma~\ref{s3:cosets}\textup{(iii)}. Therefore it is enough to show that the map $(a,g\mathbf{U}_I)\mapsto(g\mathbf{P},a)$ from $Y(I,b\phi)$ to $Z$ is an \'etale $\mathbf{H}^{F_I}$-torsor.

Let $z=(g\mathbf{P},a)\in Z$, and let $(g\mathbf{U}_I)a=g'\mathbf{U}_{\phi(I)}$. Since $F(\mathbf{P})=F(\mathbf{H})\ltimes\mathbf{U}_{\phi(I)}$, we have $F(g)\mathbf{U}_{\phi(I)}=g'm_1\mathbf{U}_{\phi(I)}$ with a unique $m_1\in F(\mathbf{H})$. Let $m\in\mathbf{H}$. By Lemma~\ref{s3:cosets}\textup{(ii)} the pair $(a,gm\mathbf{U}_I)$ belongs to $Y(I,b\phi)$ if and only if $\dot{b}^{-1}m\dot{b}=m_1F(m)$, that is, $mF_I(m)^{-1}=\dot{b}m_1\dot{b}^{-1}$. Since the morphism $\mathbf{G}\to\mathbf{G}/\mathbf{P}$ has local sections, we can choose $g$ locally on $Z$ such that $z\mapsto g$ is a morphism of varieties. As shown after Lemma~\ref{s3:cosets}, we can then choose $g'$ locally such that $z\mapsto g'$ is a morphism of varieties. The element $m_1$ is the image of $g'^{-1}F(g)$ under the projection $F(\mathbf{P})\to F(\mathbf{H})$ with kernel $\mathbf{U}_{\phi(I)}$. Hence $z\mapsto m_1$ is also a morphism of varieties. As $m\mapsto m\mathbf{U}_I$ is an isomorphism from $\mathbf{H}$ onto $\mathbf{P}/\mathbf{U}_I$, the map $(z,m)\mapsto(z,gm\mathbf{U}_I)$ is locally on $Z$ an isomorphism from $Z\times\mathbf{H}$ onto the variety of all pairs $(z,g_1\mathbf{U}_I)$ with $g_1\in g\mathbf{P}$. By the Lang--Steinberg theorem for $\mathbf{H}$ and $F_I$, applied to $m^{-1}$, the map $m\mapsto mF_I(m)^{-1}$ from $\mathbf{H}$ to $\mathbf{H}$ is an \'etale torsor for the action of $\mathbf{H}^{F_I}$ by right multiplication. Hence $Y(I,b\phi)\to Z$ is locally the inverse image of this torsor under the map $z\mapsto\dot{b}m_1\dot{b}^{-1}$. This inverse image is reduced, since it is \'etale over the variety $Z$.
\end{proof}

By Lemma~\ref{s3:torsor} we have finite \'etale maps
\begin{equation}\label{s3:chain}
 Y(I,b\phi)\to X(b\phi)\to X(I,b\phi) .
\end{equation}
The last map sends a morphism that lies over $a$ to $a$, and the composite is the torsor in Lemma~\ref{s3:torsor}\textup{(i)}.

\subsection{The maps \texorpdfstring{$D_u$}{D\_u}}\label{s3:maps}

\begin{definition}\label{s3:defD}
Assume Hypothesis~\ref{s3:group}. Let $I,J\subseteq S$, and let $b\colon I\to\phi(I)$ and $b'\colon J\to\phi(J)$ be ribbons. For integers $j\ge0$ let $b^{(j)}$ be as in~\eqref{s2:bj}. For $a\in X(I,b\phi)$ as in Definition~\ref{s3:defXY} let $a^{(j)}=a\,F(a)\cdots F^{j-1}(a)$, where $a^{(0)}$ is the identity at the source of $a$. Let $\mathcal{D}(b,b')$ be the set of all ribbons $u\colon I\to J$ such that $ub'=b\phi(u)$ and $u\le b^{(j)}$ for some $j\ge0$.
\end{definition}

The morphism $a^{(j)}$ has the type $b^{(j)}$. We have $b^{(j)}\phi^j(b)=b^{(j+1)}=b\phi(b^{(j)})$, and therefore $b^{(j)}\in\mathcal{D}(b,\phi^j(b))$. For $u\in\mathcal{D}(b,b')$ induction on $j$ shows that
\begin{equation}\label{s3:iterate}
 ub'^{(j)}=b^{(j)}\phi^j(u)\qquad(j\ge0).
\end{equation}

Let $u\in\mathcal{D}(b,b')$ as in Definition~\ref{s3:defD}, and let $a\in X(I,b\phi)$. For all large $j$ the initial factor $(a^{(j)})_u$ of type $u$ as in Section~\ref{s3:pathsec} is defined and does not depend on $j$, and we denote it by $a_u$. The morphism $aF(a_u)$ has the type $b\phi(u)=ub'$. For large $j$ the morphism $a^{(j+1)}=aF(a^{(j)})$ is the composite of $aF(a_u)$ and of another morphism. Therefore $(aF(a_u))_u=a_u$, and there is exactly one morphism $D_u(a)$ of type $b'$ with
\begin{equation}\label{s3:Du}
 aF(a_u)=a_u\,D_u(a).
\end{equation}
The source of $D_u(a)$ is the target of $a_u$, and the target of $D_u(a)$ is the target of $F(a_u)$. Hence $D_u(a)\in X(J,b'\phi)$. For $(a,g\mathbf{U}_I)\in Y(I,b\phi)$ we have $((g\mathbf{U}_I)a_u)D_u(a)=F(g\mathbf{U}_I)F(a_u)=F((g\mathbf{U}_I)a_u)$. By~\eqref{s3:unique} and the description of the map $(g\mathbf{U}_I,a_u)\mapsto(g\mathbf{U}_I)a_u$ after Lemma~\ref{s3:cosets} we obtain morphisms of varieties
\begin{equation*}
 D_u\colon X(I,b\phi)\to X(J,b'\phi),\qquad D_u\colon Y(I,b\phi)\to Y(J,b'\phi),\quad(a,g\mathbf{U}_I)\mapsto(D_u(a),(g\mathbf{U}_I)a_u).
\end{equation*}
By induction on $j$ we obtain from~\eqref{s3:Du}
\begin{equation}\label{s3:Dun}
 a^{(j)}F^j(a_u)=a_u\,D_u(a)^{(j)}\qquad(j\ge0).
\end{equation}
The element $u$ has the same properties if $b$, $b'$ and $u$ are regarded as ribbons $\varnothing\to\varnothing$. Therefore we also have a morphism $D_u\colon X(b\phi)\to X(b'\phi)$.

Suppose that $u\le b$. Then $a=a_1a_2$ with a morphism $a_1=a_u$ of type $u$ and a morphism $a_2$ of type $u^{-1}b$. In this case $D_u(a)=a_2F(a_1)$, and $D_u$ is the map of Digne and Michel~\cite[Definition~7.21]{DM14}. For an arbitrary element $u$ of $\mathcal{D}(b,b')$ let $u=\mathbf{w}_1\cdots\mathbf{w}_n$ and $b_0,\dots,b_n$ be as in Lemma~\ref{s2:factorisation}. Then $\mathbf{w}_i\le b_{i-1}$ and $\mathbf{w}_i\in\mathcal{D}(b_{i-1},b_i)$ for $1\le i\le n$, and $D_u=D_{\mathbf{w}_n}\cdots D_{\mathbf{w}_1}$ by Lemma~\ref{s3:points}\textup{(i)}. For $I=\varnothing$, $u\le b$ and $b=\mathbf{w}$, $b'=\mathbf{w}'$ with $w,w'\in W$, the maps $D_u$ on $X(b\phi)$ and the argument with the two composites in the proof of Lemma~\ref{s3:degree} go back to Deligne and Lusztig~\cite[proof of Theorem~1.6, Case~1]{DL76}. If $I=\varnothing$ and $\phi=1$, then part \textup{(i)} of Lemma~\ref{s3:points} for the variety $X(b\phi)$ and for elements $u,u'\in B^+$ with $uu'\le b$ is due to Brou\'e and Michel~\cite[2.3]{BM97}. In general part \textup{(i)} for the varieties $X(I,b\phi)$ and the compatibility of $D_u$ with the right action of $G_I$ in part \textup{(iv)} are due to Digne and Michel~\cite[Section~7.4]{DM14}. They also observe that the maps $D_u$ induce equivalences of \'etale sites, as in~\cite[Proposition~3.1.6]{DMR07}. Lemma~\ref{s3:degree} is a form of this statement.

\begin{lemma}\label{s3:points}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $I,J,J'\subseteq S$, let $b\colon I\to\phi(I)$, $b'\colon J\to\phi(J)$ and $b''\colon J'\to\phi(J')$ be ribbons, and let $u\in\mathcal{D}(b,b')$ and $u'\in\mathcal{D}(b',b'')$ as in Definition~\textup{\ref{s3:defD}}. For $b$ and $b'$ let $G_I\subseteq\mathbf{L}_I$ and $G'_J\subseteq\mathbf{L}_J$ be the respective groups in Definition~\textup{\ref{s3:defXY}}, and let $\dot{u}$ be as in Section~\textup{\ref{s3:setting}}. Then the following hold for the maps $D_u$ on $X(I,b\phi)$, $Y(I,b\phi)$ and $X(b\phi)$ that are defined after~\eqref{s3:Du}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $uu'\in\mathcal{D}(b,b'')$ and $D_{uu'}=D_{u'}D_u$.
\item Let $G$ act by left multiplication on the cosets in each of the three varieties. Then $D_ug=gD_u$ for $g\in G$, and $FD_u=D_{\phi(u)}F$.
\item For every integer $j\ge0$ let $b^{(j)}$ be as in~\eqref{s2:bj}. Then the map $D_{b^{(j)}}$ for $b^{(j)}\in\mathcal{D}(b,\phi^j(b))$ is $F^j$.
\item We have $\dot{u}^{-1}G_I\dot{u}=G'_J$, and $D_u(ym)=D_u(y)\,\dot{u}^{-1}m\dot{u}$ for $y\in Y(I,b\phi)$ and $m\in G_I$, with the right actions in Lemma~\textup{\ref{s3:torsor}(i)}. The maps $D_u$ commute with the maps~\eqref{s3:chain} for $b$ and $b'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The assumptions remain true if $b$, $b'$, $b''$, $u$ and $u'$ are regarded as ribbons $\varnothing\to\varnothing$. Then $X(I,b\phi)$ is replaced by $X(b\phi)$. Therefore it is enough to prove \textup{(i)} to \textup{(iii)} for $X(I,b\phi)$ and $Y(I,b\phi)$.

\textup{(i)} We have $uu'b''=ub'\phi(u')=b\phi(uu')$. Let $u\le b^{(i)}$ and $u'\le b'^{(j)}$. By~\eqref{s3:iterate} we obtain $uu'\le ub'^{(j)}=b^{(j)}\phi^j(u)\le b^{(i+j)}$. Hence $uu'\in\mathcal{D}(b,b'')$. Let $a\in X(I,b\phi)$ and $a'=D_u(a)$. For large $j$ we have $(a^{(j)}F^j(a_u))_{uu'}=a_{uu'}$ and $(a_ua'^{(j)})_{uu'}=a_ua'_{u'}$. By~\eqref{s3:Dun} these two morphisms are equal, that is, $a_{uu'}=a_ua'_{u'}$. By~\eqref{s3:Du} we have
\begin{equation*}
 aF(a_{uu'})=aF(a_u)F(a'_{u'})=a_ua'F(a'_{u'})=a_ua'_{u'}D_{u'}(a')=a_{uu'}D_{u'}(a').
\end{equation*}
This proves \textup{(i)} on $X(I,b\phi)$. For $(a,g\mathbf{U}_I)\in Y(I,b\phi)$ we also have $(g\mathbf{U}_I)a_{uu'}=((g\mathbf{U}_I)a_u)a'_{u'}$.

\textup{(ii)} We apply $g$ or $F$ to~\eqref{s3:Du} and use that $(ga)_u=ga_u$ and $F(a)_{\phi(u)}=F(a_u)$. For $Y(I,b\phi)$ we also use the last two formulas after Lemma~\ref{s3:cosets}.

\textup{(iii)} By~\eqref{s3:Du} the map $D_1$ is the identity, and $D_b(a)=F(a)$, since $a_b=a$. If $(a,g\mathbf{U}_I)\in Y(I,b\phi)$, then $(g\mathbf{U}_I)a=F(g\mathbf{U}_I)$. This proves the assertion for $j\le1$. As $b^{(j+1)}=b^{(j)}\phi^j(b)$, the general case follows from \textup{(i)}.

\textup{(iv)} Let $F'_J$ be the endomorphism $m\mapsto\dot{b}'F(m)\dot{b}'^{-1}$ of $\mathbf{L}_J$. As $\dot{b}'=\dot{u}^{-1}\dot{b}F(\dot{u})$, we have $F'_J(\dot{u}^{-1}m\dot{u})=\dot{u}^{-1}F_I(m)\dot{u}$ for $m\in\mathbf{L}_I$, which proves the first assertion. The formula for $D_u(ym)$ follows from Lemma~\ref{s3:cosets}\textup{(ii)} for $a_u$. The maps $\mathbf{B}_i\mapsto\mathbf{B}_i\mathbf{P}_{J_i}$ in Lemma~\ref{s3:cosets}\textup{(iii)} are compatible with the composition in $\mathcal{P}$ and with $F$. Hence, if $\widetilde{a}\in X(b\phi)$ lies over $a$, then $\widetilde{a}_u$ lies over $a_u$, and $D_u(\widetilde{a})$ lies over $D_u(a)$. If $(g\mathbf{U}_I)a_u=g'\mathbf{U}_J$ and $\widetilde{a}$ has the source $g\mathbf{B}$, then $\widetilde{a}_u$ has the target $g'\mathbf{B}$ by Lemma~\ref{s3:cosets}\textup{(iii)}, and this is the source of $D_u(\widetilde{a})$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{s3:degree}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $I,J\subseteq S$, let $b\colon I\to\phi(I)$ and $b'\colon J\to\phi(J)$ be ribbons, and let $u\in\mathcal{D}(b,b')$ as in Definition~\textup{\ref{s3:defD}}. Then the maps $D_u\colon X(I,b\phi)\to X(J,b'\phi)$, $D_u\colon Y(I,b\phi)\to Y(J,b'\phi)$ and $D_u\colon X(b\phi)\to X(b'\phi)$ defined after~\eqref{s3:Du} are finite universal homeomorphisms.
\end{lemma}

\begin{proof}
Let $j\ge0$ be a multiple of $\delta$ with $u\le b^{(j)}$, and let $v=u^{-1}b^{(j)}$. By Lemma~\ref{s2:ribbonlemma}\textup{(i)} this is a ribbon $J\to I$, since $\phi^j=1$. By~\eqref{s3:iterate} we have $ub'^{(j)}=b^{(j)}u=uvu$, and hence $b'^{(j)}=vu$. In particular $v\le b'^{(j)}$. We also have $uvb=b^{(j+1)}=b\phi(uv)=ub'\phi(v)$, and hence $vb=b'\phi(v)$. Therefore $v\in\mathcal{D}(b',b)$. By Lemma~\ref{s3:points}\textup{(i)} and \textup{(iii)} we obtain
\begin{equation*}
 D_vD_u=D_{b^{(j)}}=F^j,\qquad D_uD_v=D_{b'^{(j)}}=F^j
\end{equation*}
on the varieties for $b$ and for $b'$. The map $F^j$ is a power of the Frobenius endomorphism $F^\delta$ of these varieties, and hence it is a finite universal homeomorphism. By the first equation $D_u$ is universally injective, and it is finite, since $F^j$ is finite and $D_v$ is separated. By the second equation $D_u$ is surjective. This proves the lemma.
\end{proof}

\subsection{The operators on cohomology}\label{s3:operators}

Let $\ell\ne p$ be a prime, let $K=\overline{\mathbb{Q}}_\ell$, and let $\Lambda$ be one of the rings $\mathbb{Z}_\ell$, $\mathbb{F}_\ell$ and $K$. If $G$ acts on a variety $Z$ on the left, then $g\in G$ acts on $\mathrm{R}\Gamma_c(Z,\Lambda)$ and on the groups $\mathrm{H}_c^i(Z,\Lambda)$ by the inverse image under $z\mapsto g^{-1}z$. We regard $\mathrm{R}\Gamma_c(Z,\Lambda)$ as an object of the derived category of $\Lambda G$-modules.

\begin{hypothesis}\label{s3:periodic}
Assume Hypothesis~\ref{s3:group}. Let $d,k\ge1$ be integers, let $I\subseteq S$, and let $b\colon I\to\phi(I)$ be a ribbon such that $b\phi$ is $(d,2k)$-periodic at $I$. We use the notation $\Pi_I$ of Section~\ref{s2:ribbons}. Let $C_{\mathcal{C}}(b\phi)$ be the centraliser of $b\phi$ in $\mathcal{C}(I,I)$, as in Definition~\ref{s2:periodicdef}.
\end{hypothesis}

For the products~\eqref{s2:bj} we have $b^{(dj)}=\Pi_I^{kj}$ for all $j\ge0$, since $\phi^d$ commutes with $\Pi_I$. By Lemma~\ref{s2:ribbonlemma}\textup{(iv)} every ribbon with source $I$ divides one of these elements on the left. Let $J\subseteq S$, and let $b'\colon J\to\phi(J)$ be any ribbon. Then $\mathcal{D}(b,b')$ in Definition~\ref{s3:defD} is the set of all ribbons $u\colon I\to J$ with $u^{-1}(b\phi)u=b'\phi$. In particular $\mathcal{D}(b,b)$ is the set of ribbons in $C_{\mathcal{C}}(b\phi)$. As shown after Definition~\ref{s2:periodicdef}, the ribbon $\Pi_I$ belongs to the centre of $C_{\mathcal{C}}(b\phi)$, and for every $u\in C_{\mathcal{C}}(b\phi)$ the element $\Pi_I^ju$ is a ribbon if $j$ is large. For $I=\varnothing$ and $k=1$ Brou\'e and Michel~\cite[Sections~5 and~6]{BM97} constructed the maps for cyclic conjugations on $X(b\phi)$ and considered their action on ordinary cohomology. Digne, Michel and Rouquier~\cite[5.2.1]{DMR07} considered the action on the groups $\mathrm{H}_c^i(X(b\phi),\overline{\mathbb{Q}}_\ell)$ for $I=\varnothing$ and arbitrary $k$. For arbitrary $I$ Digne and Michel~\cite[Section~7 and Conjecture~9.1(ii)]{DM14} constructed the corresponding maps on the varieties attached to ribbons and considered the induced action on cohomology. We use inverse images on complexes of $\Lambda G$-modules.

\begin{proposition}\label{s3:action}
Assume Hypothesis~\textup{\ref{s3:periodic}}. Let $\ell\ne p$ be a prime, let $\Lambda\in\{\mathbb{Z}_\ell,\mathbb{F}_\ell,\overline{\mathbb{Q}}_\ell\}$, and let $Z$ be one of the varieties $X(I,b\phi)$, $Y(I,b\phi)$ and $X(b\phi)$ in Definition~\textup{\ref{s3:defXY}}. Let $G$ act on $Z$ by left multiplication on the cosets. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is exactly one homomorphism $u\mapsto D_u^*$ from $C_{\mathcal{C}}(b\phi)$ to the group of automorphisms of $\mathrm{R}\Gamma_c(Z,\Lambda)$ in the derived category of $\Lambda G$-modules that has the following property. For every ribbon $u\in C_{\mathcal{C}}(b\phi)$ the automorphism $D_u^*$ is the inverse image under the map $D_u$ on $Z$ defined after~\eqref{s3:Du}. Moreover the automorphisms $D_u^*$ commute with $(F^\delta)^*$. The inverse images under the maps~\eqref{s3:chain} intertwine the actions of $C_{\mathcal{C}}(b\phi)$ on the three complexes. For every integer $i$ the quotient of $\mathrm{H}_c^i(Z,\mathbb{Z}_\ell)$ by its torsion subgroup is a lattice in $\mathrm{H}_c^i(Z,\mathbb{Q}_\ell)$. The group $G$, the centraliser $C_{\mathcal{C}}(b\phi)$ and $(F^\delta)^*$ act on this lattice by automorphisms.
\item We have
\begin{equation}\label{s3:frob}
 D^*_{\Pi_I^{k\delta}}=(F^{d\delta})^* .
\end{equation}
\item Let $J\subseteq S$, let $b'\colon J\to\phi(J)$ be a ribbon such that $b'\phi$ is $(d,2k)$-periodic at $J$, and let $u_0\colon I\to J$ be a ribbon with $u_0^{-1}(b\phi)u_0=b'\phi$. For $Z=X(I,b\phi)$ let $Z'=X(J,b'\phi)$, and for $Z=Y(I,b\phi)$ let $Z'=Y(J,b'\phi)$. For $Z=X(b\phi)$ let $Z'=X(b'\phi)$. Then the inverse image $D_{u_0}^*\colon \mathrm{R}\Gamma_c(Z',\Lambda)\to \mathrm{R}\Gamma_c(Z,\Lambda)$ under the map $D_{u_0}\colon Z\to Z'$ defined after~\eqref{s3:Du} is an isomorphism in the derived category of $\Lambda G$-modules. For $u\in C_{\mathcal{C}}(b\phi)$ the element $u'=u_0^{-1}uu_0$ belongs to $C_{\mathcal{C}}(b'\phi)$, and
\begin{equation}\label{s3:transport}
 D_u^*D_{u_0}^*=D_{u_0}^*D_{u'}^* .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(i)} Since a finite universal homeomorphism induces an equivalence of \'etale sites, the inverse image under it is an isomorphism on $\mathrm{R}\Gamma_c$. Hence the Frobenius endomorphism $F^\delta$ and, by Lemma~\ref{s3:degree}, the maps $D_u$ for ribbons $u\in C_{\mathcal{C}}(b\phi)$ induce automorphisms $(F^\delta)^*$ and $D_u^*$ of $\mathrm{R}\Gamma_c(Z,\Lambda)$. We have $D_{uu'}=D_{u'}D_u$ by Lemma~\ref{s3:points}\textup{(i)}, and therefore $D_{uu'}^*=D_u^*D_{u'}^*$ for all ribbons $u,u'\in C_{\mathcal{C}}(b\phi)$. By Lemma~\ref{s3:points}\textup{(ii)} the maps $D_u$ are $G$-equivariant and commute with $F^\delta$ since $\phi^\delta=1$. These inverse images are isomorphisms in the derived category of $\Lambda G$-modules, since their cones are acyclic after forgetting the $G$-action. For each map $h$ in~\eqref{s3:chain} we have $h^*D_u^*=D_u^*h^*$ by Lemma~\ref{s3:points}\textup{(iv)}. As $\Pi_I$ is central in $C_{\mathcal{C}}(b\phi)$, the formula $D_{u\Pi_I^{-j}}^*=D_u^*(D_{\Pi_I}^*)^{-j}$ with ribbons $u\in C_{\mathcal{C}}(b\phi)$ and integers $j\ge0$ defines the unique homomorphism with the required property. The last assertion holds because $\mathrm{H}_c^i(Z,\mathbb{Z}_\ell)$ is finitely generated.

\textup{(ii)} We have $b^{(d\delta)}=\Pi_I^{k\delta}$, and Lemma~\ref{s3:points}\textup{(iii)} applies.

\textup{(iii)} We have $u_0\in\mathcal{D}(b,b')$. By Lemma~\ref{s3:degree} the map $D_{u_0}^*$ is an isomorphism. If $u$ and $u'$ are ribbons, then~\eqref{s3:transport} follows from $uu_0=u_0u'$ and Lemma~\ref{s3:points}\textup{(i)}. In general $\Pi_I^ju$ and $u_0^{-1}(\Pi_I^ju)u_0=\Pi_J^ju'$ are ribbons for large $j$. Hence~\eqref{s3:transport} holds for $\Pi_I^ju$. It also holds for $\Pi_I^j$, because $u_0^{-1}\Pi_I^ju_0=\Pi_J^j$, and therefore for $u$.
\end{proof}

\begin{hypothesis}\label{s3:nonext}
Assume Hypothesis~\ref{s3:group}, and assume Hypothesis~\ref{s2:setting} for $(W,S)$ and the restriction of $\phi$ to the span $E_{\mathbb{R}}$ of the coroots as in Section~\ref{s3:setting}. Let $\mathfrak{C}_I$ be the cone in~\eqref{s2:cone}, and let $x\in V^{\mathrm{reg}}$ be a point with $\operatorname{Re}x\in\mathfrak{C}_I$ such that $b\phi$ is the rotation through $\vartheta$ at $x$ in the sense of Definition~\ref{s2:rotdef}. Let $B(C)=\pi_1(V^{\mathrm{reg}}/C,Cx)$.
\end{hypothesis}

This hypothesis implies Hypothesis~\ref{s3:periodic}. By Theorem~\ref{s2:eigenvector}\textup{(iii)} and Lemma~\ref{s2:conjugation}\textup{(i)} every non-extendable $(d,2k)$-periodic element is conjugate, by a ribbon $u_0$ as in Proposition~\ref{s3:action}\textup{(iii)}, to an element that satisfies Hypothesis~\ref{s3:nonext}. For non-extendable elements it is therefore enough by~\eqref{s3:transport} to study the operators under this hypothesis. The equation $(b\phi)^d=\Pi_I^k\phi^d$ implies that
\begin{equation}\label{s3:length}
 d\,l(b)=k\,l(\Pi_I)\qquad\text{and}\qquad c^{d\delta}=1 .
\end{equation}

\subsection{Traces and powers of \texorpdfstring{$F$}{F}}\label{s3:passage}

Let $\ell\ne p$ be a prime and $K=\overline{\mathbb{Q}}_\ell$. For a variety $Z$ let $\mathrm{H}_c^*(Z,K)=\bigoplus_i\mathrm{H}_c^i(Z,K)$. For an endomorphism $\theta$ of $\mathrm{H}_c^*(Z,K)$ that preserves the degrees let
\begin{equation*}
 \operatorname{str}(\theta)=\operatorname{str}(\theta\mid\mathrm{H}_c^*(Z,K))=\sum_i(-1)^i\operatorname{Tr}(\theta\mid\mathrm{H}_c^i(Z,K))
\end{equation*}
be its \emph{alternating trace}. Deligne and Lusztig~\cite[Proposition~3.3]{DL76} proved that if $\sigma$ is an automorphism of $Z$ of finite order, then the alternating trace of $\sigma^*$ does not depend on $\ell$. For the next lemma we use the argument of Digne and Michel~\cite[Corollaries~8.1.5 and~8.1.6]{DM20}.

\begin{lemma}\label{s3:traces}
Assume Hypothesis~\textup{\ref{s3:periodic}}, and let $X=X(I,b\phi)$ as in Definition~\textup{\ref{s3:defXY}}. Let $\ell\ne p$ be a prime and $K=\overline{\mathbb{Q}}_\ell$, let $u\in C_{\mathcal{C}}(b\phi)$, and let $D_u^*$ be the operator on $\mathrm{H}_c^*(X,K)$ in Proposition~\textup{\ref{s3:action}}. Let $\operatorname{str}$ denote the alternating trace. Suppose that $j\ge0$ is an integer and that $u_+\in C_{\mathcal{C}}(b\phi)$ is a ribbon such that $u=\Pi_I^{-k\delta j}u_+$. Let $D_{u_+}$ be the map on $X$ defined after~\eqref{s3:Du}. Then for all sufficiently large integers $n$ we have
\begin{equation}\label{s3:lefschetz}
 \operatorname{str}\bigl(D_u^*(F^{\delta n})^*\mid\mathrm{H}_c^*(X,K)\bigr)=\bigl|\{a\in X\mid F^{\delta(n-dj)}D_{u_+}(a)=a\}\bigr| .
\end{equation}
Moreover the number $\operatorname{str}(D_u^*\mid\mathrm{H}_c^*(X,K))$ belongs to $\mathbb{Z}[1/p]$ and does not depend on $\ell$.
\end{lemma}

\begin{proof}
By~\eqref{s3:frob} the operator $D_u^*(F^{\delta n})^*$ is the inverse image under the map $F^{\delta(n-dj)}D_{u_+}$, if $n\ge dj$. The map $D_{u_+}$ is finite by Lemma~\ref{s3:degree} and commutes with $F^\delta$, which is a Frobenius endomorphism of the quasi-projective variety $X$. By the theorem of Fujiwara~\cite{Fujiwara97} in the form of~\cite[Th\'eor\`eme~2.2.7]{DMR07}, the alternating trace is the number of fixed points if $n$ is large. This is~\eqref{s3:lefschetz}.

For every $u\in C_{\mathcal{C}}(b\phi)$ such $j$ and $u_+$ exist, since $\Pi_I^{k\delta j}u$ is a ribbon for large $j$. Let $f(n)=\operatorname{str}(D_u^*(F^{\delta n})^*)$ for $n\ge0$. For two primes different from $p$ there is by~\eqref{s3:lefschetz} an integer $m\ge1$ such that the numbers $f(n)$ with $n\ge m$ are the same integers for both primes. The power series
\begin{equation*}
 \xi(\lambda)=\sum_{n\ge m}f(n)\lambda^n=\operatorname{str}\bigl(D_u^*(1-\lambda(F^\delta)^*)^{-1}\bigr)-\sum_{0\le n<m}f(n)\lambda^n
\end{equation*}
belongs to $K(\lambda)$. Hence there are polynomials $\mu\neq0$ and $\mu'$ over $K$ with $\mu\xi=\mu'$. For fixed upper bounds on the degrees of $\mu$ and $\mu'$ this is a system of homogeneous linear equations with rational coefficients. Since the number of unknowns is finite, we can choose finitely many equations of which all the others are rational linear combinations. Thus the space of solutions over $K$ is spanned by rational solutions. As some solution has $\mu\ne0$, we can choose such a solution over $\mathbb{Q}$. Hence $\xi\in\mathbb{Q}(\lambda)$. As $(F^\delta)^*$ is invertible, the first term on the right vanishes at $\lambda=\infty$. Thus $-f(0)$ is the constant term of the expansion of $\xi$ in powers of $\lambda^{-1}$. It follows that $f(0)=\operatorname{str}(D_u^*)$ is a rational number and is the same for both primes. By Proposition~\ref{s3:action}\textup{(i)} it belongs to $\mathbb{Z}_\ell$ for every prime $\ell\ne p$, and hence to $\mathbb{Z}[1/p]$.
\end{proof}

Let $r\ge1$ be an integer with $r\equiv1\pmod{\delta}$. As $\phi^\delta=1$, we have $\phi^r=\phi$. Hence $F^r$ acts on $X_*(\mathbf{T})\otimes\mathbb{R}$ as $q^r\phi$, and $(F^r)^\delta=(F^\delta)^r$ is a split Frobenius endomorphism for $\mathbb{F}_{q^{r\delta}}$. Therefore Hypothesis~\ref{s3:group} holds for $F^r$ with $q^r$ in place of $q$ and with the same $\delta$, $S$ and $\phi$. The category $\mathcal{P}$ is the same for $F$ and for $F^r$. The homomorphism $u\mapsto\dot{u}$ can be used for both isogenies, since $F^r(\dot{u})$ is the image of $\phi^r(u)=\phi(u)$ for $u\in B$.

Assume Hypothesis~\ref{s3:periodic}, and let $r=1+d\delta j$ with $j\geq0$. By periodicity we have $b^{(d\delta j)}=\Pi_I^{k\delta j}$, and therefore $b^{(r)}=\Pi_I^{k\delta j}b$, since $\phi^\delta=1$. Hence $b^{(r)}\phi$ has the same centraliser as $b\phi$ in $\mathcal{C}(I,I)$, since $\Pi_I$ is central in this group by~\eqref{s2:morphisms}. Since $\Pi_I$ commutes with $b\phi$, we have $(b^{(r)}\phi)^d=\Pi_I^{kr}\phi^d$. Thus Hypothesis~\ref{s3:periodic} holds with $F^r$, $q^r$, $b^{(r)}$ and $kr$ in place of $F$, $q$, $b$ and $k$.

\begin{definition}\label{s3:deft}
Assume Hypothesis~\ref{s3:periodic}. Let $\ell\ne p$ be a prime, let $K=\overline{\mathbb{Q}}_\ell$, and let $X=X(I,b\phi)$ as in Definition~\ref{s3:defXY}. Let $\operatorname{str}$ denote the alternating trace, and let $P=\operatorname{str}(1\mid\mathrm{H}_c^*(X,K))$ be the Euler characteristic of $X$. For $u\in C_{\mathcal{C}}(b\phi)$ let $D_u^*$ be the operator on $\mathrm{H}_c^*(X,K)$ in Proposition~\ref{s3:action}. For $P\ne0$ let
\begin{equation*}
 t(u)=P^{-1}\operatorname{str}(D_u^*\mid\mathrm{H}_c^*(X,K))\qquad(u\in C_{\mathcal{C}}(b\phi)).
\end{equation*}
For integers $r\ge1$ with $r\equiv1\pmod{d\delta}$ let $G_r=\mathbf{G}^{F^r}$ and let $X_r$ be the variety $X(I,b^{(r)}\phi)$ for $F^r$, where $b^{(r)}$ is as in~\eqref{s2:bj}. Let $P_r$ be the Euler characteristic of $X_r$. For $P_r\ne0$ let
\begin{equation*}
 t_r(u)=P_r^{-1}\operatorname{str}(D_u^*\mid\mathrm{H}_c^*(X_r,K))\qquad(u\in C_{\mathcal{C}}(b\phi)),
\end{equation*}
where $D_u^*$ is the operator of Proposition~\ref{s3:action} for $F^r$ and $b^{(r)}$.
\end{definition}

By Lemma~\ref{s3:traces} for $F$ and $F^r$ the numbers $P$ and $P_r$ do not depend on $\ell$. The same holds for $t(u)$ if $P\ne0$ and for $t_r(u)$ if $P_r\ne0$.

\begin{lemma}\label{s3:congruence}
Assume Hypothesis~\textup{\ref{s3:periodic}}. Let $r\neq p$ be a prime with $r\equiv1\pmod{d\delta}$, and let $X$, $P$, $t$, $X_r$, $P_r$ and $t_r$ be as in Definition~\textup{\ref{s3:deft}}. Suppose that $r$ does not divide $P$. Then $P_r\neq0$, and $t_r(u)-t(u)\in r\mathbb{Z}_r$ for all $u\in C_{\mathcal{C}}(b\phi)$.
\end{lemma}

\begin{proof}
For $b^{(r)}$ as in~\eqref{s2:bj} we have $b\leq b^{(r)}$ and $b\phi(b^{(r)})=b^{(r)}\phi^r(b)$. Hence~\eqref{s3:Du} for $F^r$ defines a map $D_b\colon X_r\to X(\phi(I),\phi(b^{(r)})\phi)$, and $\gamma=F^{-1}D_b$ is a map from the set of points of $X_r$ to itself. By~\eqref{s3:unique} every point of $X_r$ is in exactly one way a composite $a_0\cdots a_{r-1}$ of morphisms $a_i$ of types $\phi^i(b)$. By~\eqref{s3:Du} the map $\gamma$ takes it to
\begin{equation*}
 F^{-1}(a_1)\cdots F^{-1}(a_{r-1})F^{r-1}(a_0).
\end{equation*}
Thus $\gamma^r=1$. At a fixed point we have $a_i=F^i(a_0)$, and the target of $a_0$ is the image of its source under $F$. Hence the fixed points of $\gamma$ are the composites $a^{(r)}=aF(a)\cdots F^{r-1}(a)$ with $a\in X$, each occurring once.

Let $v$ be a ribbon in $C_{\mathcal{C}}(b\phi)$. We show that $\gamma$ commutes with $D_v$ on $X_r$ and that $D_v(a^{(r)})=D_v(a)^{(r)}$ for $a\in X$. By Lemma~\ref{s3:points}(i) for $F^r$ we have $D_bD_v=D_{vb}=D_{b\phi(v)}=D_{\phi(v)}D_b$. We also have $FD_v=D_{\phi(v)}F$, as we see by applying $F$ to~\eqref{s3:Du} for $F^r$. This proves the first assertion. Now let $a\in X$. The morphisms $a^{(r)}F^r(a^{(r)})\cdots F^{r(m-1)}(a^{(r)})$ with $m\geq1$ are the morphisms $a^{(rm)}$. Hence $a_v$ is also the morphism of type $v$ in~\eqref{s3:Du} for $a^{(r)}$ and $F^r$, and the second assertion follows from~\eqref{s3:Dun} for $j=r$. Therefore $\gamma$ permutes the fixed points of $D_v$ on $X_r$, and those that are fixed by $\gamma$ correspond to the fixed points of $D_v$ on $X$. If these sets are finite, then the numbers of fixed points of $D_v$ on $X_r$ and on $X$ are congruent modulo $r$.

To pass from this congruence to one for alternating traces we use large powers of Frobenius that act trivially modulo $r$ on the lattices of Proposition~\ref{s3:action}(i). Let $u\in C_{\mathcal{C}}(b\phi)$, let $\ell=r$, and let $j\geq0$ be an integer such that $u_+=\Pi_I^{kr\delta j}u$ is a ribbon. For $m\geq j$ let $v=\Pi_I^{kr\delta m}u$. By Lemma~\ref{s3:points}(i) and~(iii) we have $D_v=F^{rd\delta(m-j)}D_{u_+}$ on $X$ and on $X_r$. Hence for large $m$ the alternating traces of $D_u^*(F^{rd\delta m})^*$ on the cohomology of $X$ and of $X_r$ are the numbers of fixed points of $D_v$ on these varieties by Lemma~\ref{s3:traces}. We apply this lemma to $X$ with $n=rdm$ and with $rj$ in place of $j$, and to $X_r$ with $n=dm$. Thus the two alternating traces are congruent modulo $r$. On the lattices in Proposition~\ref{s3:action}(i) for $X$ and $X_r$ the operator $(F^{rd\delta})^*$ induces automorphisms, and their reductions modulo $r$ have finite order. Therefore there are arbitrarily large integers $m$ such that $(F^{rd\delta m})^*$ is the identity modulo $r$ on these lattices. Since $D_u^*$ also preserves the lattices, its alternating traces for $X$ and $X_r$ are congruent modulo $r$. By Lemma~\ref{s3:traces} they do not depend on $\ell$. For $u=1$ we obtain $P_r\equiv P\pmod{r}$. Hence $P_r\neq0$, both $P$ and $P_r$ are units of $\mathbb{Z}_r$, and the assertion follows.
\end{proof}

\section{The endomorphism algebra of the cohomology}

In this section we determine the endomorphism algebra of $\mathrm{H}_c^*(X(I,b\phi),K)$ for a non-extendable periodic element $b\phi$, and we prove integrality properties of the numbers $t(u)$ in Definition~\ref{s3:deft}. The main results are Theorems~\ref{s4:disjoint} and~\ref{s4:gram}.

By Theorem~\ref{s2:eigenvector}\textup{(iii)}, Lemma~\ref{s2:conjugation}\textup{(i)} and Proposition~\ref{s3:action}\textup{(iii)} we may assume Hypothesis~\ref{s3:nonext}. The proofs of the two theorems use $\mathbf{G}$-equivariant complexes on $\mathcal{B}^2$ with $\mathcal{B}=\mathbf{G}/\mathbf{B}$. Let $\Lambda$ be $\mathbb{Z}_\ell$ or $\mathbb{F}_\ell$, and let $\mathscr{X}=\mathrm{R}\Gamma_c(X(b\phi),\Lambda)$. Deligne and Lusztig~\cite[6.6]{DL76} used a filtration by relative position. As in the work of Eteve~\cite[Lemma~4.3.2]{EteveTr} and~\cite[Lemmas~2.3.1 to~2.3.3]{EteveDisj}, we filter $\operatorname{RHom}_{\Lambda G}(\mathscr{X},\mathscr{X})$ by the relative position of two Borel subgroups. Eteve~\cite[Sections~3.4 and~3.5]{EteveDisj} used this filtration for periodic elements. We compare the subquotients with spaces of homomorphisms in the Hecke category and show that the cohomology of each subquotient is zero in all negative degrees and free of rank at most $1$ in degree $0$.

It follows that $\mathscr{X}$ has no nonzero endomorphisms of negative degree, and we obtain a basis of the algebra $\operatorname{End}_{\Lambda G}(\mathscr{X})$. For $\Lambda=\mathbb{Z}_\ell$ we deduce by a duality argument that a multiple of the alternating trace defines a perfect bilinear form on this algebra. Let $G_I$, $T_b$ and $U_b$ be the groups in Definition~\ref{s3:defXY}. If $I\ne\varnothing$, then the $\Lambda G_I$-endomorphisms of the permutation module $\Lambda[G_I/T_bU_b]$ induce endomorphisms of $\mathscr{X}$ that come from the terms of the filtration for the elements of $W_I$. Over $K$ the projection onto the constant functions then leads to the two theorems.

\subsection{Sheaves on quotient stacks}\label{s4:stacks}

We assume Hypothesis~\ref{s3:group} throughout this section. Let $\ell\ne p$ be a prime, let $K=\overline{\mathbb{Q}}_\ell$, and let $\Lambda$ be $\mathbb{Z}_\ell$ or $\mathbb{F}_\ell$. We choose a generator of $\mathbb{Z}_\ell(1)$ and omit Tate twists.

For a linear algebraic group $\mathbf{H}$ that acts on a variety $Z$ let $D(\mathbf{H}\backslash Z)=D^b_c(\mathbf{H}\backslash Z,\Lambda)$, where $\mathbf{H}\backslash Z$ is the quotient stack. Tensor products of complexes of sheaves are derived tensor products over $\Lambda$. Let $\mathrm{pt}$ be a point. If $\Gamma$ is a finite group, then $D(\Gamma\backslash\mathrm{pt})$ is the bounded derived category of finitely generated $\Lambda\Gamma$-modules. We use inverse images under arbitrary morphisms of quotient stacks and direct images only under representable morphisms. We need the following facts.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{s4:S1} By~\cite[Corollaries~0.1.2 and~0.1.3]{LiuZheng12} and~\cite[Theorem~1.3.10(2),(3)]{LiuZheng14}, base change and the projection formula hold for direct image with compact support. If $h$ is smooth of relative dimension $n$, then $h^!=h^*[2n]$ by~\cite[Theorem~0.1.4(2)]{LiuZheng12} and~\cite[Theorem~1.3.9(2)]{LiuZheng14}. In Cartesian squares $h^*$ then commutes with the functors $j_*$ for representable morphisms $j$ by~\cite[Corollary~0.1.5]{LiuZheng12} and~\cite[Proposition~1.2.3]{LiuZheng14}. By the formula for $h^!$ it also commutes with the functors $j^!$ for all morphisms $j$. The isomorphisms $h^!=h^*[2n]$ are compatible with composition and with base change, see~\cite[Remark~4.1.6]{LiuZheng12}. If $h$ is proper, then $h_*=h_!$. An open substack and its complement define the usual distinguished triangles. The last two facts follow from the case of varieties by base change along the map $Z\to\mathbf{H}\backslash Z$.
\item\label{s4:S2} Let $\mathbf{H}\to\mathbf{H}'$ be a homomorphism and $h\colon Z\to Z'$ a map compatible with it, and let both be universal homeomorphisms. Then $h^*\colon D(\mathbf{H}'\backslash Z')\to D(\mathbf{H}\backslash Z)$ is an equivalence, because this holds for the varieties $\mathbf{H}^n\times Z\to\mathbf{H}'^n\times Z'$ with $n\ge0$. If $\mathbf{H}\to\mathbf{H}'$ is the identity, then $h_!=h_*$, the unit $\operatorname{id}\to h_*h^*$ is an isomorphism, and we take $h^!=h^*$ with the inverse of the unit as the counit $h_!h^!\to\operatorname{id}$. The first assertion applies to the maps that $F$ defines on $\mathbf{G}$ and on $\mathcal{B}^m$ for $m\ge1$.
\item\label{s4:S3} Let $\mathbf{H}_1\subseteq\mathbf{H}$ be a closed subgroup. The morphism $h\colon\mathbf{H}_1\backslash Z\to\mathbf{H}\backslash Z$ is smooth, and its fibres are isomorphic to $\mathbf{H}/\mathbf{H}_1$. If $\mathbf{H}/\mathbf{H}_1$ is isomorphic to an affine space, then by base change along $Z\to\mathbf{H}\backslash Z$ the unit $\operatorname{id}\to h_*h^*$ is an isomorphism, and $h^*$ is fully faithful.
\item\label{s4:S4} Let $\mathbf{H}$ be connected. Then $D(\mathbf{H}\backslash\mathrm{pt})$ is generated by $\Lambda$ as a triangulated category. Indeed the cohomology sheaves of an object are constant, and every finitely generated $\Lambda$-module has a finite resolution by finitely generated free modules. If $\mathbf{H}=\mathbf{T}'\ltimes\mathbf{U}'$ with a torus $\mathbf{T}'$ and a connected unipotent group $\mathbf{U}'$, then $\mathrm{H}^*(\mathbf{H}\backslash\mathrm{pt},\Lambda)$ is the symmetric algebra of $X^*(\mathbf{T}')\otimes\Lambda$, where the character group $X^*(\mathbf{T}')$ of $\mathbf{T}'$ is placed in degree $2$ by the first Chern class. Indeed by~\ref{s4:S3} we may assume that $\mathbf{H}=\mathbf{T}'$, and for a torus this is well known.
\end{enumerate}

For coefficients in $K$ we use the categories that are obtained from those for the rings of integers of the finite extensions of $\mathbb{Q}_\ell$ in $K$ by extension of scalars to $K$ in the groups of morphisms. The proofs of \ref{s4:S1} to~\ref{s4:S4} apply to these rings of integers and give the corresponding statements for $K$ by extension of scalars.

For objects $\mathscr{K},\mathscr{K}'$ of a triangulated category let $\operatorname{Hom}^*(\mathscr{K},\mathscr{K}')=\bigoplus_i\operatorname{Hom}(\mathscr{K},\mathscr{K}'[i])$, and let $\langle\mathscr{K}\rangle$ be the triangulated subcategory generated by $\mathscr{K}$.

\subsection{The Hecke category}\label{s4:heckesec}

For $w\in W$ let $\mathcal{O}_w=\mathcal{O}(\varnothing,\mathbf{w})$ be the orbit of $(\mathbf{B},\dot{w}\mathbf{B})$ in $\mathcal{B}^2$, and let $j_w\colon\mathbf{G}\backslash\mathcal{O}_w\to\mathbf{G}\backslash\mathcal{B}^2$ be the inclusion. For $m\ge3$ and $1\le i<j\le m$ let $\operatorname{pr}_{ij}\colon\mathbf{G}\backslash\mathcal{B}^m\to\mathbf{G}\backslash\mathcal{B}^2$ be the projection to the $i$th and the $j$th coordinate. The \emph{Hecke category} is the category $\mathcal{H}=D(\mathbf{G}\backslash\mathcal{B}^2)$ with the convolution product
\begin{equation}\label{s4:conv}
 \mathscr{K}*\mathscr{K}'=\operatorname{pr}_{13!}(\operatorname{pr}_{12}^*\mathscr{K}\otimes\operatorname{pr}_{23}^*\mathscr{K}')
\end{equation}
and with the unit $\mathbf{1}=\operatorname{diag}_!\Lambda$ for the diagonal $\operatorname{diag}\colon\mathbf{G}\backslash\mathcal{B}\to\mathbf{G}\backslash\mathcal{B}^2$. We often omit the symbol $*$. By~\ref{s4:S2} the functor $F^*$ is an equivalence of $\mathcal{H}$. Consider the square for $F$ and $\operatorname{pr}_{13}$. After pullback to $\mathcal{B}^2$ the map to the fibre product sends $(x_1,x_2,x_3)$ to $(x_1,F(x_2),x_3)$. It is a universal homeomorphism. Thus base change and~\ref{s4:S2} give compatibility with convolution. For $\operatorname{pr}_{14}$ the corresponding map sends $(x_1,x_2,x_3,x_4)$ to $(x_1,F(x_2),F(x_3),x_4)$. By functoriality of base change both ways of associating three factors give the isomorphism for $\operatorname{pr}_{14}$. The inverse image of the diagonal under $F$ on $\mathcal{B}^2$ has the diagonal as its reduction. By~\ref{s4:S2} base change thus gives compatibility with the unit as well. Let $F_*$ be the inverse of $F^*$.

In this section $\langle\phi\rangle$ is an infinite cyclic group, and the cosets $W\phi^n$ with $n\in\mathbb{Z}$ are subsets of $W\rtimes\langle\phi\rangle$. This group acts on $E$. The length and the Bruhat order are extended by $l(w\phi^n)=l(w)$, and by $w\phi^n\le w'\phi^n$ if and only if $w\le w'$. Let $\mathcal{H}\phi^n$ be the category with the objects $\mathscr{K}\phi^n$ for $\mathscr{K}\in\mathcal{H}$ and with $\operatorname{Hom}(\mathscr{K}\phi^n,\mathscr{K}'\phi^n)=\operatorname{Hom}(\mathscr{K},\mathscr{K}')$. We define products by
\begin{equation*}
 (\mathscr{K}\phi^m)(\mathscr{K}'\phi^n)=(\mathscr{K}*F_*^m\mathscr{K}')\phi^{m+n}.
\end{equation*}
For $x=w\phi^n$ with $w\in W$ let $\mathcal{O}_x=\mathcal{O}_w$ and $j_x=j_w$, and let
\begin{equation}\label{s4:standard}
 \Delta_x=(j_{w!}\Lambda[l(w)])\phi^n,\qquad\nabla_x=(j_{w*}\Lambda[l(w)])\phi^n,\qquad\operatorname{can}_x\colon\Delta_x\to\nabla_x ,
\end{equation}
where $\operatorname{can}_x$ is the unique map whose restriction to $\mathcal{O}_x$ is the identity. The objects $\Delta_x$ and $\nabla_x$ are called \emph{standard} and \emph{costandard objects}. As $F_*\Delta_w\cong\Delta_{\phi(w)}$ and $F_*\nabla_w\cong\nabla_{\phi(w)}$, it is enough to prove statements on products of these objects for elements of $W$.

\begin{hypothesis}\label{s4:hecke}
Assume Hypothesis~\ref{s3:group}. Let $\mathcal{B}=\mathbf{G}/\mathbf{B}$, and let $B$ and $B^+$ be the braid group and the monoid of positive braids in Section~\ref{s2:ribbons}. For a prime $\ell\ne p$ let $\Lambda$ be $\mathbb{Z}_\ell$ or $\mathbb{F}_\ell$, and let $\mathcal{H}$ be the category $D(\mathbf{G}\backslash\mathcal{B}^2)$ with coefficients in $\Lambda$, the product~\eqref{s4:conv} and the unit $\mathbf{1}$, where $\mathbf{G}$ acts diagonally on $\mathcal{B}^2$. We use the coordinate projections $\operatorname{pr}_{ij}$, the inverse $F_*$ of $F^*$, the infinite cyclic group $\langle\phi\rangle$ and the categories $\mathcal{H}\phi^n$ with their products as in Section~\ref{s4:heckesec}. For $n\in\mathbb{Z}$ and $x=w\phi^n$ with $w\in W$ let $\mathcal{O}_x$ be the $\mathbf{G}$-orbit of $(\mathbf{B},\dot{w}\mathbf{B})$ in $\mathcal{B}^2$, and let $\Delta_x$, $\nabla_x$ and $\operatorname{can}_x$ be as in~\eqref{s4:standard}. For $\Omega\subseteq W\phi^n$ let $\langle\Omega\rangle$ be the triangulated subcategory of $\mathcal{H}\phi^n$ generated by the objects $\Delta_x$ with $x\in\Omega$.
\end{hypothesis}

Parts \textup{(i)} and \textup{(ii)} of the next lemma are well known. For coefficients of characteristic $0$ see~\cite[Section~1.1]{BDR20} and, for products of standard objects,~\cite[Lemma~3.2.2]{BY13}. We give the proof for the coefficients $\mathbb{Z}_\ell$ and $\mathbb{F}_\ell$.

\begin{lemma}\label{s4:inv}
Assume Hypothesis~\textup{\ref{s4:hecke}}. Let $z\in W$, let $\mathcal{E}_z\subseteq\mathbf{G}\backslash\mathcal{B}^3$ be the substack of triples $(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_3)$ with $(\mathbf{B}_1,\mathbf{B}_2)\in\mathcal{O}_z$, and let $\lambda,\mu\colon\mathcal{E}_z\to\mathbf{G}\backslash\mathcal{B}^2$ be the maps to $(\mathbf{B}_1,\mathbf{B}_3)$ and to $(\mathbf{B}_2,\mathbf{B}_3)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $m,n\in\mathbb{Z}$, and let $x\in W\phi^m$ and $y\in W\phi^n$ with $l(xy)=l(x)+l(y)$. Then $\Delta_x\Delta_y\cong\Delta_{xy}$.
\item For $s\in S$ we have $\Delta_s\nabla_s\cong\mathbf{1}\cong\nabla_s\Delta_s$. The object $\Delta_x$ is invertible for all $x\in W\phi^n$ and $n\in\mathbb{Z}$.
\item We have $\mu_!\lambda^*[l(z)]=\Delta_{z^{-1}}*-$. The functor $\Psi_z=\lambda_*\mu^*[l(z)]$ is right adjoint and inverse to it, and $\Psi_z(\mathbf{1})\cong\nabla_z$. In particular $\nabla_x\cong\Delta_{x^{-1}}^{-1}$ for all $x\in W\phi^n$ and $n\in\mathbb{Z}$.
\item Let $\mathscr{K}\in\mathcal{H}$ be invertible, and let $\mathscr{N}=\operatorname{pr}_{12}^*\nabla_z\otimes\operatorname{pr}_{23}^*\mathscr{K}$. Then the restriction of $\mathscr{N}$ to $\mathcal{E}_z$ is $\mu^*\mathscr{K}[l(z)]$, and the natural map $\nabla_z*\mathscr{K}=\operatorname{pr}_{13*}\mathscr{N}\to\lambda_*(\mathscr{N}|_{\mathcal{E}_z})=\Psi_z(\mathscr{K})$ is an isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Let $x,y\in W$. By base change $\Delta_x\Delta_y$ is the direct image with compact support of $\Lambda[l(x)+l(y)]$ under the map $\mathcal{O}_x\times_{\mathcal{B}}\mathcal{O}_y\to\mathcal{B}^2$. Since $l(xy)=l(x)+l(y)$, this map is an isomorphism onto $\mathcal{O}_{xy}$, as shown in Section~\ref{s3:pathsec}.

\textup{(ii)} Let $\overline{\mathcal{O}}_s$ be the closure of $\mathcal{O}_s$. Both projections $\overline{\mathcal{O}}_s\to\mathcal{B}$ are bundles with fibre $\mathbb{P}^1$, and the diagonal is a section. The complex $\Delta_s\nabla_s$ is supported on $\overline{\mathcal{O}}_s$. Let $(\mathbf{B}_1,\mathbf{B}_3)\in\overline{\mathcal{O}}_s$, let $Z\cong\mathbb{P}^1$ be the set of all $\mathbf{B}_2$ with $(\mathbf{B}_1,\mathbf{B}_2)\in\overline{\mathcal{O}}_s$, and let $i\colon Z\setminus\{\mathbf{B}_3\}\to Z$ be the inclusion. The set $\overline{\mathcal{O}}_s$ is an equivalence relation on $\mathcal{B}$, and hence $Z$ is also the set of all $\mathbf{B}_2$ with $(\mathbf{B}_2,\mathbf{B}_3)\in\overline{\mathcal{O}}_s$. The map $Z\to\mathbf{G}\backslash\overline{\mathcal{O}}_s$ with $\mathbf{B}_2\mapsto(\mathbf{B}_2,\mathbf{B}_3)$ is smooth, since it is the quotient by the stabiliser of $\mathbf{B}_3$ in $\mathbf{G}$. By~\ref{s4:S1} the inverse image of $\nabla_s$ under this map is $i_*\Lambda[1]$. Hence the stalk of $\Delta_s\nabla_s$ at $(\mathbf{B}_1,\mathbf{B}_3)$ is $\mathrm{R}\Gamma_c(Z\setminus\{\mathbf{B}_1\},i_*\Lambda)[2]$. If $\mathbf{B}_1=\mathbf{B}_3$, then this is $\mathrm{R}\Gamma_c(\mathbb{A}^1,\Lambda)[2]=\Lambda$. If $\mathbf{B}_1\ne\mathbf{B}_3$, then it is zero, since it is a shift of the cone of the isomorphism $\mathrm{R}\Gamma(Z,i_*\Lambda)=\mathrm{R}\Gamma(\mathbb{A}^1,\Lambda)\to(i_*\Lambda)_{\mathbf{B}_1}=\Lambda$. Therefore $\Delta_s\nabla_s$ is the direct image under the diagonal of a $\mathbf{G}$-equivariant sheaf on $\mathcal{B}$ with stalks $\Lambda$. This is a sheaf on $\mathbf{B}\backslash\mathrm{pt}$, and it is constant, since $\mathbf{B}$ is connected. Hence $\Delta_s\nabla_s\cong\mathbf{1}$. The exchange of the two factors of $\mathcal{B}^2$ is an anti-automorphism of $\mathcal{H}$ that fixes $\Delta_s$ and $\nabla_s$, and we obtain $\nabla_s\Delta_s\cong\mathbf{1}$. For $n\in\mathbb{Z}$ the inverse of $\Delta_{\phi^n}=\mathbf{1}\phi^n$ is $\mathbf{1}\phi^{-n}$. Thus by \textup{(i)} every $\Delta_x$ is a product of invertible objects.

\textup{(iii)} The first assertion follows from base change. The map $\mu$ is smooth of relative dimension $l(z)$. Hence $\mu^!=\mu^*[2l(z)]$, and the right adjoint of $\mu_!\lambda^*[l(z)]$ is $\lambda_*\mu^![-l(z)]=\Psi_z$. It is the inverse, because $\Delta_{z^{-1}}$ is invertible. The complex $\mu^*\mathbf{1}$ is the constant sheaf on the closed subset of triples $(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_2)$, which $\lambda$ maps isomorphically onto $\mathcal{O}_z$. Therefore $\Psi_z(\mathbf{1})\cong\nabla_z$. This proves $\nabla_z\cong\Delta_{z^{-1}}^{-1}$, and the case of $x=z\phi^n$ follows from $x^{-1}=\phi^{-n}z^{-1}$.

\textup{(iv)} The first assertion follows from the definition of $\nabla_z$. For a $\mathbf{G}$-variety $Z$ let $\mathscr{K}$ act on $D(\mathbf{G}\backslash(Z\times\mathcal{B}))$ by convolution from the right in the last coordinate. This functor is an equivalence, since $\mathscr{K}$ is invertible. By base change and the projection formula it commutes with inverse images and with direct images with compact support under the maps $Z'\times\mathcal{B}\to Z\times\mathcal{B}$ for $\mathbf{G}$-maps $Z'\to Z$, and with tensor products with complexes on $Z$. Hence it commutes with the right adjoints of these functors and with the units and counits. The maps $\operatorname{pr}_{13}$, $\lambda$, $\mu$ and the inclusion of $\mathcal{E}_z$ do not change the coordinate $\mathbf{B}_3$, and $\mathscr{N}$ is obtained from the complex for $\mathbf{1}$ by the action of $\mathscr{K}$. We may therefore assume that $\mathscr{K}=\mathbf{1}$. Then $\mathscr{N}$ is supported on the closed subset $\mathbf{B}_2=\mathbf{B}_3$, on which $\operatorname{pr}_{12}$ and $\operatorname{pr}_{13}$ agree and are isomorphisms onto $\mathbf{G}\backslash\mathcal{B}^2$. There $\mathscr{N}$ corresponds to $\nabla_z=j_{z*}\Lambda[l(z)]$. It follows that $\mathscr{N}$ is the direct image of its restriction to $\mathcal{E}_z$, which proves the second assertion.
\end{proof}

\begin{definition}\label{s4:braidobj}
Assume Hypothesis~\ref{s4:hecke}. For $\beta\in B\rtimes\langle\phi\rangle$ we choose an expression $\beta=\mathbf{s}_1^{\varepsilon_1}\cdots\mathbf{s}_n^{\varepsilon_n}\phi^m$ with $s_i\in S$, $\varepsilon_i\in\{1,-1\}$ and $m\in\mathbb{Z}$, and let $\Delta_\beta=\Delta_{s_1}^{\varepsilon_1}\cdots\Delta_{s_n}^{\varepsilon_n}\phi^m$, where $\Delta_s^{-1}=\nabla_s$ for $s\in S$.
\end{definition}

The two sides of a braid relation are reduced expressions of the same element of $W$. Hence by Lemma~\ref{s4:inv} the object $\Delta_\beta$ is invertible and does not depend, up to isomorphism, on the chosen expression, see~\cite[Section~1.2]{BDR20}. We have $\Delta_{\beta}\Delta_{\beta'}\cong\Delta_{\beta\beta'}$ for all $\beta,\beta'\in B\rtimes\langle\phi\rangle$, and for $n\in\mathbb{Z}$, $w\in W$ and $v=w^{-1}$ we have $\Delta_{\mathbf{w}\phi^n}\cong\Delta_{w\phi^n}$ and $\Delta_{\mathbf{v}^{-1}\phi^n}\cong\nabla_{w\phi^n}$. Since $\Delta_\beta$ is invertible,
\begin{equation}\label{s4:endone}
 \operatorname{End}(\Delta_\beta)=\operatorname{End}(\mathbf{1})=\mathrm{H}^0(\mathbf{B}\backslash\mathrm{pt},\Lambda)=\Lambda .
\end{equation}
Consequently an isomorphism between two products of such objects is unique up to a factor in $\Lambda^\times$.

We have $\mathbf{G}\backslash\mathcal{O}_w=(\mathbf{B}\cap\dot{w}\mathbf{B}\dot{w}^{-1})\backslash\mathrm{pt}$, and the group $\mathbf{B}\cap\dot{w}\mathbf{B}\dot{w}^{-1}$ is connected. By~\ref{s4:S4} and excision an object $\mathscr{K}$ of $\mathcal{H}\phi^n$ belongs to $\langle\Omega\rangle$ if and only if its restriction to $\mathcal{O}_x$ is zero for all $x\in W\phi^n\setminus\Omega$. A subset $\Omega$ of $W\phi^n$ is called a \emph{lower set} if $v\in\Omega$ and $v'\le v$ imply that $v'\in\Omega$.

For the free monodromic Hecke category parts \textup{(i)} and \textup{(ii)} of the next lemma are due to Eteve~\cite[Lemmas~3.3.1 and~3.3.6]{EteveDisj}. The bound $v\ge xy$ in \textup{(i)} is the analogue of a lemma of Digne and Michel~\cite[Lemma~8.9]{DM06} on products in the Hecke algebra of $W$.

\begin{lemma}\label{s4:supp}
Assume Hypothesis~\textup{\ref{s4:hecke}}. Let $m,n\in\mathbb{Z}$, $x\in W\phi^m$ and $y\in W\phi^n$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The object $\Delta_x\Delta_y$ belongs to $\langle\{v\in W\phi^{m+n}\mid v\ge xy\}\rangle$, and its restriction to $\mathcal{O}_{xy}$ is $\Lambda[l(xy)]$.
\item The objects $\nabla_x\Delta_y$ and $\Delta_x\nabla_y$ belong to $\langle\{v\in W\phi^{m+n}\mid v\le xy\}\rangle$, and their restrictions to $\mathcal{O}_{xy}$ are $\Lambda[l(xy)]$.
\item Let $\mathscr{K}\in\langle\{v\mid v\ge y\}\rangle$ and $\mathscr{K}'\in\langle\{v\mid v\le y\}\rangle$ in $\mathcal{H}\phi^n$. Then the restriction $\operatorname{RHom}(\mathscr{K},\mathscr{K}')\to\operatorname{RHom}(\mathscr{K}|_{\mathcal{O}_y},\mathscr{K}'|_{\mathcal{O}_y})$ is an isomorphism.
\item Let $\Omega\subseteq W\phi^n$ be a lower set, $\mathscr{K}\in\langle W\phi^n\setminus\Omega\rangle$ and $\mathscr{K}'\in\langle\Omega\rangle$. Then $\operatorname{RHom}(\mathscr{K},\mathscr{K}')=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
In \textup{(i)} and \textup{(ii)} we may assume that $x,y\in W$. We use the following fact. If $x's>x'$ and $sy'>y'$ with $x',y'\in W$ and $s\in S$, then $x'sy'>x'y'$. Indeed let $\alpha=y'^{-1}\alpha_s$. Then $\alpha\in\Phi^+$ and $x'y'\alpha=x'\alpha_s\in\Phi^+$, and $x'sy'$ is the product of $x'y'$ and the reflection in $\alpha$. Let $\mathscr{C}_s$ be the cone of $\operatorname{can}_s$. It is supported on the diagonal and belongs to $\langle\{1\}\rangle$. We prove \textup{(i)} and the assertion on $\nabla_x\Delta_y$ in \textup{(ii)} by induction on $l(x)$. The case $x=1$ is clear. Let $x=x's>x'$ with $x'\in W$ and $s\in S$.

\textup{(i)} If $sy>y$, then $\Delta_x\Delta_y\cong\Delta_{x'}\Delta_{sy}$, and the assertion holds by induction. Let $y=sy'>y'$. From $\nabla_s\Delta_s\cong\mathbf{1}$ we obtain a distinguished triangle
\begin{equation*}
 \Delta_{x'}\Delta_s\Delta_y\to\Delta_{x'}\nabla_s\Delta_s\Delta_{y'}\cong\Delta_{x'}\Delta_{y'}\to\Delta_{x'}\mathscr{C}_s\Delta_y\to .
\end{equation*}
The assertion holds for the second term, since $x'y'=xy$. The third term belongs to $\langle\Delta_{x'}\Delta_y\rangle\subseteq\langle\{v\mid v\ge x'y\}\rangle$, and $x'y=x'sy'>x'y'=xy$.

\textup{(ii)} By Lemma~\ref{s4:inv} we have $\nabla_x\cong\nabla_{x'}\nabla_s$. If $y=sy'>y'$, then $\nabla_x\Delta_y\cong\nabla_{x'}\Delta_{y'}$ and $x'y'=xy$. If $sy>y$, then there is a distinguished triangle
\begin{equation*}
 \nabla_{x'}\Delta_{sy}\to\nabla_x\Delta_y\to\nabla_{x'}\mathscr{C}_s\Delta_y\to .
\end{equation*}
The assertion holds for the first term, since $x'sy=xy$, and the third term belongs to $\langle\{v\mid v\le x'y\}\rangle$ with $x'y<x'sy=xy$. The exchange of the two factors of $\mathcal{B}^2$ maps $\nabla_{y^{-1}}\Delta_{x^{-1}}$ to $\Delta_x\nabla_y$ and $\mathcal{O}_v$ to $\mathcal{O}_{v^{-1}}$. This proves the assertion on $\Delta_x\nabla_y$.

\textup{(iii), (iv)} In \textup{(iii)} let $\Omega=\{v\in W\phi^n\mid v\le y\}$. The union of the orbits $\mathcal{O}_v$ with $v\in\Omega$ is closed, and $\mathscr{K}'$ is supported on it. Let $i$ be the inclusion of this union. By adjunction $i^*$ defines an isomorphism from $\operatorname{RHom}(\mathscr{K},\mathscr{K}')$ onto $\operatorname{RHom}(i^*\mathscr{K},i^*\mathscr{K}')$. In \textup{(iv)} we have $i^*\mathscr{K}=0$. In \textup{(iii)} the restrictions of $\mathscr{K}$ to the orbits $\mathcal{O}_v$ with $v<y$ are zero. Hence $i^*\mathscr{K}$ is the extension by zero of its restriction to the open orbit $\mathcal{O}_y$, and the assertion follows by adjunction.
\end{proof}

Let $z\in W$, and let $u\in B$ be a square-free braid with image $z$, as defined in Section~\ref{s2:straightsec}. By the definition there are a reduced expression $z=s_1\cdots s_n$ with $s_i\in S$ and signs $\varepsilon_i\in\{1,-1\}$ such that $u=\mathbf{s}_1^{\varepsilon_1}\cdots\mathbf{s}_n^{\varepsilon_n}$. We may use such an expression for $\Delta_u$ in Definition~\ref{s4:braidobj}.

Let $(\mathbf{B}_0,\dots,\mathbf{B}_n)\in\mathcal{B}^{n+1}$ be such that $(\mathbf{B}_{i-1},\mathbf{B}_i)$ belongs to the closure of $\mathcal{O}_{s_i}$ for $1\le i\le n$. Then the relative position $v$ of $\mathbf{B}_0$ and $\mathbf{B}_n$ is the product of a subsequence of $s_1,\dots,s_n$, and hence $v\le z$. By the definition of the product~\eqref{s4:conv} the complex $\Delta_u$ is therefore supported on the union of the orbits $\mathcal{O}_v$ with $v\le z$. Now suppose that $(\mathbf{B}_0,\mathbf{B}_n)\in\mathcal{O}_z$. If $\mathbf{B}_{i-1}=\mathbf{B}_i$ for some $i$, then the relative position of $\mathbf{B}_0$ and $\mathbf{B}_n$ has length less than $n=l(z)$, which is impossible. Hence $(\mathbf{B}_{i-1},\mathbf{B}_i)\in\mathcal{O}_{s_i}$ for all $i$. For every pair $(\mathbf{B}_0,\mathbf{B}_n)\in\mathcal{O}_z$ there is exactly one such sequence, since the fibre product of the orbits $\mathcal{O}_{s_i}$ over $\mathcal{B}$ is mapped isomorphically onto $\mathcal{O}_z$. For $s\in S$ the restrictions of $\Delta_s$ and $\nabla_s$ to $\mathcal{O}_s$ are $\Lambda[1]$. By base change it follows that $\Delta_u|_{\mathcal{O}_z}=\Lambda[l(z)]$.

\subsection{Cyclicity and the operators \texorpdfstring{$D_u^*$}{D\_u*}}\label{s4:cycsec}

\begin{definition}\label{s4:chdef}
Assume Hypothesis~\ref{s4:hecke}. Let $f\colon G\backslash\mathcal{B}\to\mathbf{G}\backslash\mathcal{B}^2$ be the map $\mathbf{B}_1\mapsto(\mathbf{B}_1,F(\mathbf{B}_1))$, and let $\operatorname{pr}\colon G\backslash\mathcal{B}\to G\backslash\mathrm{pt}$ be the projection. For $\mathscr{K}\in\mathcal{H}$ let
\begin{equation*}
 \operatorname{ch}(\mathscr{K}\phi)=\operatorname{pr}_!f^*\mathscr{K}\in D(G\backslash\mathrm{pt}).
\end{equation*}
For $\mathscr{L},\mathscr{K}\in\mathcal{H}$ let $\mathscr{N}(\mathscr{L},\mathscr{K})$ be the inverse image of $\operatorname{pr}_{12}^*\mathscr{L}\otimes\operatorname{pr}_{23}^*\mathscr{K}$ under the map $f_3\colon G\backslash\mathcal{B}^2\to\mathbf{G}\backslash\mathcal{B}^3$ with $f_3(\mathbf{B}_1,\mathbf{B}_2)=(\mathbf{B}_1,\mathbf{B}_2,F(\mathbf{B}_1))$.
\end{definition}

The projection $\operatorname{pr}$ is proper. By the Lang--Steinberg theorem the map $x\mapsto x^{-1}F(x)$ induces an isomorphism $G\backslash\mathbf{G}\cong\mathbf{G}$. Hence
\begin{equation}\label{s4:lang}
 G\backslash\mathcal{B}=\mathbf{B}\backslash\mathbf{G},\qquad\mathbf{G}\backslash\mathcal{B}^2=(\mathbf{B}\times\mathbf{B})\backslash\mathbf{G} ,
\end{equation}
where $h\in\mathbf{B}$ acts on $\mathbf{G}$ by $g\mapsto hgF(h)^{-1}$ and $(h,h')\in\mathbf{B}\times\mathbf{B}$ acts on $\mathbf{G}$ by $g\mapsto hgh'^{-1}$. The point $x\mathbf{B}$ has the coordinate $x^{-1}F(x)$, and the point $(x\mathbf{B},y\mathbf{B})$ has the coordinate $x^{-1}y$. The map $f$ corresponds to the homomorphism $h\mapsto(h,F(h))$ from $\mathbf{B}$ to $\mathbf{B}\times\mathbf{B}$. By~\ref{s4:S3} the map $f$ is smooth, and its base change $f_3$ along $\operatorname{pr}_{13}$ is smooth as well.

Let $b\in B^+$, and let $\varrho\colon\mathbf{G}\backslash\mathcal{O}(\varnothing,b)\to\mathbf{G}\backslash\mathcal{B}^2$ be the map given by the source and the target of a morphism of type $b$. Choose an expression $b=\mathbf{s}_1\cdots\mathbf{s}_n$ with $s_i\in S$ and an isomorphism of $\Delta_b$ with the corresponding product of standard objects. By convolution and base change we obtain
\begin{equation}\label{s4:chX}
 \Delta_b\cong \varrho_!\Lambda[l(b)],\qquad\operatorname{ch}(\Delta_b\phi)\cong \mathrm{R}\Gamma_c(X(b\phi),\Lambda)[l(b)].
\end{equation}

We write $\mathscr{K}(\mathbf{B}_1,\mathbf{B}_2)$ for the stalk of $\mathscr{K}$ at $(\mathbf{B}_1,\mathbf{B}_2)$. The stalk of $\mathscr{N}(\mathscr{L},\mathscr{K})$ at this point is $\mathscr{L}(\mathbf{B}_1,\mathbf{B}_2)\otimes\mathscr{K}(\mathbf{B}_2,F(\mathbf{B}_1))$. The projection $\operatorname{pr}_1\colon G\backslash\mathcal{B}^2\to G\backslash\mathcal{B}$ is the base change of $\operatorname{pr}_{13}$ along $f$, and therefore $\operatorname{pr}_{1!}\mathscr{N}(\mathscr{L},\mathscr{K})=f^*(\mathscr{L}*\mathscr{K})$. The map $\kappa(\mathbf{B}_1,\mathbf{B}_2)=(\mathbf{B}_2,F(\mathbf{B}_1))$ of $G\backslash\mathcal{B}^2$ to itself is a universal homeomorphism with $\operatorname{pr}_1\kappa=\operatorname{pr}_2$. We have $\operatorname{pr}_{12}f_3\kappa=\operatorname{pr}_{23}f_3$ and $\operatorname{pr}_{23}f_3\kappa=F\operatorname{pr}_{12}f_3$. As $F^*F_*\mathscr{L}\cong\mathscr{L}$, the symmetry of the tensor product defines an isomorphism
\begin{equation}\label{s4:kappa}
 \mathscr{N}(\mathscr{L},\mathscr{K})\cong\kappa^*\mathscr{N}(\mathscr{K},F_*\mathscr{L}).
\end{equation}
By~\ref{s4:S2} we have $\kappa_!\kappa^*=\operatorname{id}$. Since $\operatorname{pr}_2=\operatorname{pr}_1\kappa$, it follows that $\operatorname{pr}_{2!}\mathscr{N}(\mathscr{L},\mathscr{K})=f^*(\mathscr{K}*F_*\mathscr{L})$. In $\mathcal{H}\phi$ we have $(\mathscr{K}\phi)\mathscr{L}=(\mathscr{K}*F_*\mathscr{L})\phi$. Since $\operatorname{pr}\operatorname{pr}_1=\operatorname{pr}\operatorname{pr}_2$, we obtain the \emph{cyclicity isomorphism}
\begin{equation}\label{s4:cyc}
 \operatorname{cyc}_{\mathscr{L},\mathscr{K}\phi}\colon\ \operatorname{ch}(\mathscr{L}\mathscr{K}\phi)=\operatorname{pr}_!\operatorname{pr}_{1!}\mathscr{N}(\mathscr{L},\mathscr{K})=\operatorname{pr}_!\operatorname{pr}_{2!}\mathscr{N}(\mathscr{L},\mathscr{K})=\operatorname{ch}(\mathscr{K}\phi\mathscr{L}),
\end{equation}
which is natural in $\mathscr{L}$ and $\mathscr{K}$. The construction follows Bonnaf\'e, Dudas and Rouquier~\cite[Proposition~2.4]{BDR20}. Cyclicity isomorphisms of this kind were also used by Eteve~\cite[Remark~2.2.7]{EteveDisj}. If $\mathscr{L}'$ is another object of $\mathcal{H}$, then
\begin{equation}\label{s4:cyctrans}
 \operatorname{cyc}_{\mathscr{L}\mathscr{L}',\mathscr{K}\phi}=\operatorname{cyc}_{\mathscr{L}',\mathscr{K}\phi\mathscr{L}}\circ\operatorname{cyc}_{\mathscr{L},\mathscr{L}'\mathscr{K}\phi}.
\end{equation}
Indeed let $\mathscr{N}_3$ be the inverse image of $\operatorname{pr}_{12}^*\mathscr{L}\otimes\operatorname{pr}_{23}^*\mathscr{L}'\otimes\operatorname{pr}_{34}^*\mathscr{K}$ under the map $G\backslash\mathcal{B}^3\to\mathbf{G}\backslash\mathcal{B}^4$ with $(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_3)\mapsto(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_3,F(\mathbf{B}_1))$. By base change and~\eqref{s4:kappa} the direct image of $\mathscr{N}_3$ to $(\mathbf{B}_1,\mathbf{B}_2)$ is $\mathscr{N}(\mathscr{L},\mathscr{L}'\mathscr{K})$, the direct image to $(\mathbf{B}_2,\mathbf{B}_3)$ is $\mathscr{N}(\mathscr{L}',\mathscr{K}F_*\mathscr{L})$ and the direct image to $(\mathbf{B}_1,\mathbf{B}_3)$ is $\mathscr{N}(\mathscr{L}\mathscr{L}',\mathscr{K})$. By~\eqref{s4:cyc} these three complexes define the isomorphisms in~\eqref{s4:cyctrans}. We compute the direct image of $\mathscr{N}_3$ to $G\backslash\mathrm{pt}$ through each of the three coordinates. Through $\mathbf{B}_1$ we obtain $\operatorname{ch}(\mathscr{L}\mathscr{L}'\mathscr{K}\phi)$, through $\mathbf{B}_2$ we obtain $\operatorname{ch}(\mathscr{L}'\mathscr{K}\phi\mathscr{L})$ and through $\mathbf{B}_3$ we obtain $\operatorname{ch}(\mathscr{K}\phi\mathscr{L}\mathscr{L}')$. Each of these coordinates belongs to two of the three pairs. Both descriptions of the direct image of $\mathscr{N}_3$ to this coordinate permute the three factors of $\mathscr{N}_3$ in the same way by the associativity and symmetry isomorphisms of the tensor product. Hence the descriptions agree.

The definitions of the product~\eqref{s4:conv}, of $\operatorname{ch}$ and of $\operatorname{cyc}$ and the relation~\eqref{s4:cyctrans} are the same for coefficients in $K$, since we have only used base change, the projection formula and~\ref{s4:S2}.

\begin{definition}\label{s4:theta}
Assume Hypothesis~\ref{s4:hecke}. Let $\beta\in B\phi$, $u\in B$ and $\beta'=u^{-1}\beta u$. We use the objects of Definition~\ref{s4:braidobj}, the functor $\operatorname{ch}$ of Definition~\ref{s4:chdef} and the cyclicity isomorphism~\eqref{s4:cyc}. Let $\theta_u^\beta$ be the composite
\begin{equation*}
 \theta_u^\beta\colon\ \operatorname{ch}(\Delta_\beta)\cong\operatorname{ch}(\Delta_u(\Delta_u^{-1}\Delta_\beta))\xrightarrow{\operatorname{cyc}}\operatorname{ch}((\Delta_u^{-1}\Delta_\beta)\Delta_u)\cong\operatorname{ch}(\Delta_{\beta'}).
\end{equation*}
This is an isomorphism, which is defined up to a factor in $\Lambda^\times$. If $\beta=b\phi$ and $\beta'=b'\phi$ with $b,b'\in B^+$, then $l(b)=l(b')$, and we also regard $\theta_u^\beta$ as an isomorphism from $\mathrm{R}\Gamma_c(X(b\phi),\Lambda)$ to $\mathrm{R}\Gamma_c(X(b'\phi),\Lambda)$ by omitting the shift by $l(b)$ in~\eqref{s4:chX}. If $u$ commutes with $\beta$, then we write $\theta_u=\theta_u^\beta$.
\end{definition}

For morphisms $h,h'$ between the same objects of a $\Lambda$-linear category we write $h\doteq h'$ if $h'=rh$ with $r\in\Lambda^\times$. By~\eqref{s4:cyctrans} for the objects $\Delta_u$, $\Delta_v$ and $\Delta_v^{-1}\Delta_u^{-1}\Delta_\beta$ we have
\begin{equation}\label{s4:thetamult}
 \theta_{uv}^\beta\doteq\theta_v^{u^{-1}\beta u}\circ\theta_u^\beta\qquad(u,v\in B).
\end{equation}
Part \textup{(i)} of the next proposition is due to Eteve~\cite[Lemma~2.2.9(2)]{EteveDisj} for the free monodromic Hecke category and for elements $u\le b$ of $B^+$ that commute with $b\phi$.

\begin{proposition}\label{s4:operators}
Assume Hypothesis~\textup{\ref{s4:hecke}}. For $\beta\in B\phi$ and $u\in B$ let $\theta_u^\beta$ be as in Definition~\textup{\ref{s4:theta}}, and let $\doteq$ denote equality up to a factor in $\Lambda^\times$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $b,b'\in B^+$, and let $u$ be an element of the set $\mathcal{D}(b,b')$ of Definition~\textup{\ref{s3:defD}} for $I=J=\varnothing$. Then the inverse image $D_u^*\colon\mathrm{R}\Gamma_c(X(b'\phi),\Lambda)\to\mathrm{R}\Gamma_c(X(b\phi),\Lambda)$ under the map $D_u\colon X(b\phi)\to X(b'\phi)$ defined after~\eqref{s3:Du} satisfies $D_u^*\doteq(\theta_u^{b\phi})^{-1}$.
\item Let $I$ and $b\phi$ be as in Hypothesis~\textup{\ref{s3:periodic}}, and let $u\in C_{\mathcal{C}}(b\phi)$. Then the operator $D_u^*$ on $\mathrm{R}\Gamma_c(X(\varnothing,b\phi),\Lambda)$ in Proposition~\textup{\ref{s3:action}} satisfies $D_u^*\doteq\theta_u^{-1}\doteq\theta_{u^{-1}}$, where $\theta_u=\theta_u^{b\phi}$ and $\theta_{u^{-1}}=\theta_{u^{-1}}^{b\phi}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(i)} By Lemma~\ref{s2:factorisation}, Lemma~\ref{s3:points}\textup{(i)} and~\eqref{s4:thetamult} we may assume that $u\le b$. Let $b=uv$. Then $b'=v\phi(u)$, and $D_u(\gamma_1\gamma_2)=\gamma_2F(\gamma_1)$ for a composite $\gamma_1\gamma_2\in X(b\phi)$ of morphisms $\gamma_1$ of type $u$ and $\gamma_2$ of type $v$. Let $\varrho_1\colon G\backslash X(b\phi)\to G\backslash\mathcal{B}^2$ and $\varrho_2\colon G\backslash X(b'\phi)\to G\backslash\mathcal{B}^2$ send a morphism to the pair consisting of the source and target of its first factor, of type $u$ for $\varrho_1$ and of type $v$ for $\varrho_2$. Then $\varrho_2D_u=\kappa\varrho_1$, and $D_u$ is a universal homeomorphism by Lemma~\ref{s3:degree}. The map from the source of $D_u$ to the fibre product of $\kappa$ and $\varrho_2$ is also a universal homeomorphism, since $\kappa$ and $D_u$ are. Hence base change holds for this square by~\ref{s4:S2}. By base change we have $\mathscr{N}(\Delta_u,\Delta_v)=\varrho_{1!}\Lambda[l(b)]$, and with the isomorphism $F_*\Delta_u\cong\Delta_{\phi(u)}$ that is defined by $F$ we have $\mathscr{N}(\Delta_v,F_*\Delta_u)\cong\varrho_{2!}\Lambda[l(b)]$. Under these isomorphisms~\eqref{s4:kappa} is the base change isomorphism $\varrho_{1!}D_u^*\Lambda[l(b)]\cong\kappa^*\varrho_{2!}\Lambda[l(b)]$, up to the sign $(-1)^{l(u)l(v)}$ of the exchange of $\Lambda[l(u)]$ and $\Lambda[l(v)]$. We have $\operatorname{pr}_2\varrho_1=\operatorname{pr}_1\kappa\varrho_1=\operatorname{pr}_1\varrho_2D_u$. Therefore the isomorphism $\operatorname{pr}_{2!}\mathscr{N}(\Delta_u,\Delta_v)\cong f^*(\Delta_vF_*\Delta_u)$ is, up to a factor in $\Lambda^\times$, induced by the counit $D_{u!}D_u^*\Lambda\to\Lambda$ on $X(b'\phi)$. By~\ref{s4:S2} this is the inverse of the unit $\Lambda\to D_{u*}D_u^*\Lambda$, which induces $D_u^*$ on cohomology. We have $\Delta_u^{-1}\Delta_{b\phi}\cong\Delta_v\phi$. Since $\operatorname{cyc}$ is natural, it follows by~\eqref{s4:endone} that $\theta_u^{b\phi}$ corresponds to $\operatorname{cyc}_{\Delta_u,\Delta_v\phi}$ up to a factor in $\Lambda^\times$. Hence $\theta_u^{b\phi}\doteq(D_u^*)^{-1}$.

\textup{(ii)} If $u$ is a ribbon, then $u\in\mathcal{D}(b,b)$, and this also holds if $b$ and $u$ are regarded as ribbons $\varnothing\to\varnothing$. Hence the first relation is contained in \textup{(i)}. By Proposition~\ref{s3:action}\textup{(i)} and~\eqref{s4:thetamult} both $u\mapsto D_u^*$ and $u\mapsto\theta_u^{-1}$ are compatible with products up to factors in $\Lambda^\times$. As $u\Pi_I^j$ is a ribbon for large $j$, the relation holds for all $u\in C_{\mathcal{C}}(b\phi)$. The second relation follows from $\theta_1\theta_1\doteq\theta_1$ and $\theta_{u^{-1}}\theta_u\doteq\theta_1$, since these maps are isomorphisms.
\end{proof}

\subsection{The filtration by relative position}

Let $\mathscr{M},\mathscr{M}'\in D(G\backslash\mathcal{B})$. Since $\operatorname{pr}$ is proper, adjunction and base change show that
\begin{equation}\label{s4:adjunction}
 \operatorname{RHom}(\operatorname{pr}_!\mathscr{M},\operatorname{pr}_!\mathscr{M}')=\operatorname{RHom}(\mathscr{M},\operatorname{pr}^!\operatorname{pr}_*\mathscr{M}')=\operatorname{RHom}_{G\backslash\mathcal{B}^2}(\operatorname{pr}_1^*\mathscr{M},\operatorname{pr}_2^!\mathscr{M}').
\end{equation}
Under~\eqref{s4:adjunction} a morphism $h\colon\operatorname{pr}_1^*\mathscr{M}\to\operatorname{pr}_2^!\mathscr{M}'$ corresponds to the composite
\begin{equation}\label{s4:composite}
 \operatorname{pr}_!\mathscr{M}\to\operatorname{pr}_!\operatorname{pr}_{1*}\operatorname{pr}_1^*\mathscr{M}\xrightarrow{\ h\ }\operatorname{pr}_!\operatorname{pr}_{1*}\operatorname{pr}_2^!\mathscr{M}'=\operatorname{pr}_!\operatorname{pr}_{2!}\operatorname{pr}_2^!\mathscr{M}'\to\operatorname{pr}_!\mathscr{M}'
\end{equation}
of $h$ with a unit and a counit. Indeed the base change isomorphism $\operatorname{pr}_{1*}\operatorname{pr}_2^!\cong\operatorname{pr}^!\operatorname{pr}_*$ is by definition the adjoint of the map $\operatorname{pr}_!\operatorname{pr}_{1*}\operatorname{pr}_2^!=\operatorname{pr}_!\operatorname{pr}_{2!}\operatorname{pr}_2^!\to\operatorname{pr}_!$ given by the counit.

Let $\mathscr{N}\in D(G\backslash\mathcal{B}^2)$, and let $h_{\mathscr{N}}\colon\operatorname{pr}_1^*\operatorname{pr}_{1*}\mathscr{N}\to\mathscr{N}\to\operatorname{pr}_2^!\operatorname{pr}_{2!}\mathscr{N}$ be the composite of the counit and the unit. By the triangle identities for the two adjunctions the composite~\eqref{s4:composite} for $\mathscr{M}=\operatorname{pr}_{1*}\mathscr{N}$, $\mathscr{M}'=\operatorname{pr}_{2!}\mathscr{N}$ and $h=h_{\mathscr{N}}$ is the isomorphism $\operatorname{pr}_!\operatorname{pr}_{1!}\mathscr{N}=\operatorname{pr}_!\operatorname{pr}_{2!}\mathscr{N}$. In particular $h_{\mathscr{N}}$ corresponds to $\operatorname{cyc}_{\mathscr{L},\mathscr{K}\phi}$ if $\mathscr{N}=\mathscr{N}(\mathscr{L},\mathscr{K})$. Let $\beta\in B\phi$, and let $u$ be a square-free braid with image $z\in W$. Suppose that $u$ commutes with $\beta$. In the proof of Theorem~\ref{s4:main} we use the filtration in the next definition to show that $\theta_u$ comes from the term for the elements $v\le z$ of $W$ and to compute its image in the subquotient for $z$.

\begin{definition}\label{s4:fildef}
Assume Hypothesis~\ref{s4:hecke}, and let $\mathscr{M},\mathscr{M}'\in D(G\backslash\mathcal{B})$. Let $\operatorname{pr}$ be the projection of Definition~\ref{s4:chdef}, and let $\operatorname{pr}_i\colon G\backslash\mathcal{B}^2\to G\backslash\mathcal{B}$ be the projection to the $i$th coordinate for $i=1,2$. For a lower set $\Omega\subseteq W$ let $i_\Omega$ be the inclusion of the closed substack of $G\backslash\mathcal{B}^2$ that is the union of the substacks $G\backslash\mathcal{O}_v$ with $v\in\Omega$, and let
\begin{equation*}
 \mathcal{F}_\Omega(\mathscr{M},\mathscr{M}')=\operatorname{RHom}(\operatorname{pr}_1^*\mathscr{M},i_{\Omega*}i_\Omega^!\operatorname{pr}_2^!\mathscr{M}').
\end{equation*}
Let $z\in W$. We also write $j_z$ for the inclusion $G\backslash\mathcal{O}_z\to G\backslash\mathcal{B}^2$. Let $\operatorname{pr}_{z,i}=\operatorname{pr}_ij_z$ for $i=1,2$, and let
\begin{equation*}
 \operatorname{gr}_z(\mathscr{M},\mathscr{M}')=\operatorname{RHom}_{G\backslash\mathcal{O}_z}(\operatorname{pr}_{z,1}^*\mathscr{M},\operatorname{pr}_{z,2}^!\mathscr{M}').
\end{equation*}
A \emph{lift for $z$} of a morphism $h\colon\operatorname{pr}_!\mathscr{M}\to\operatorname{pr}_!\mathscr{M}'$ is an element of $\mathrm{H}^0(\mathcal{F}_\Omega(\mathscr{M},\mathscr{M}'))$ with $\Omega=\{v\in W\mid v\le z\}$ whose image in $\mathrm{H}^0(\mathcal{F}_W(\mathscr{M},\mathscr{M}'))$ corresponds to $h$ under~\eqref{s4:adjunction}. The \emph{class} of the lift is its image in $\mathrm{H}^0(\operatorname{gr}_z(\mathscr{M},\mathscr{M}'))$ under the restriction $j_z^*$.
\end{definition}

For $\Omega=\{v\in W\mid v\le z\}$ the substack $G\backslash\mathcal{O}_z$ is open in the union of the substacks $G\backslash\mathcal{O}_v$ with $v\in\Omega$. Therefore $j_z^*i_{\Omega*}i_\Omega^!=j_z^!$, and the class of a lift for $z$ is defined. We have $\mathcal{F}_\varnothing=0$, and $\mathcal{F}_W$ is the complex~\eqref{s4:adjunction}. If $\Omega$ and $\Omega\cup\{z\}$ are lower sets and $z\notin\Omega$, then there is a distinguished triangle
\begin{equation}\label{s4:fil}
 \mathcal{F}_\Omega(\mathscr{M},\mathscr{M}')\to\mathcal{F}_{\Omega\cup\{z\}}(\mathscr{M},\mathscr{M}')\to\operatorname{gr}_z(\mathscr{M},\mathscr{M}')\to ,
\end{equation}
which is natural in $\mathscr{M}$ and $\mathscr{M}'$. Its second map is given by the restriction $j_z^*$, since $G\backslash\mathcal{O}_z$ is open in the union of the substacks $G\backslash\mathcal{O}_v$ with $v\in\Omega\cup\{z\}$. The lower set $\Omega\cup\{z\}$ contains all $v\le z$. Hence the second map takes the image of a lift for $z$ in $\mathrm{H}^0(\mathcal{F}_{\Omega\cup\{z\}}(\mathscr{M},\mathscr{M}'))$ to the class of the lift.

Let $\Omega=\{v\in W\mid v\le z\}$, and let $\mathscr{N}\in D(G\backslash\mathcal{B}^2)$ be supported on the union of the substacks $G\backslash\mathcal{O}_v$ with $v\in\Omega$. Then $\mathscr{N}=i_{\Omega*}i_\Omega^!\mathscr{N}$, and therefore the unit $\mathscr{N}\to\operatorname{pr}_2^!\operatorname{pr}_{2!}\mathscr{N}$ factors through $i_{\Omega*}i_\Omega^!\operatorname{pr}_2^!\operatorname{pr}_{2!}\mathscr{N}$. In this way $h_{\mathscr{N}}$ defines a lift for $z$ of the isomorphism $\operatorname{pr}_!\operatorname{pr}_{1!}\mathscr{N}=\operatorname{pr}_!\operatorname{pr}_{2!}\mathscr{N}$. As $j_z^*\mathscr{N}=j_z^!\mathscr{N}$, its class is the composite
\begin{equation}\label{s4:classmap}
 \operatorname{pr}_{z,1}^*\operatorname{pr}_{1*}\mathscr{N}\to j_z^*\mathscr{N}=j_z^!\mathscr{N}\to\operatorname{pr}_{z,2}^!\operatorname{pr}_{2!}\mathscr{N} .
\end{equation}
Let $g\colon\mathscr{M}\to\operatorname{pr}_{1*}\mathscr{N}$ and $g'\colon\operatorname{pr}_{2!}\mathscr{N}\to\mathscr{M}'$ be morphisms. The composite of this lift with $g$ and $g'$ is a lift for $z$ of the corresponding composite $\operatorname{pr}_!\mathscr{M}\to\operatorname{pr}_!\mathscr{M}'$, and its class is the composite of $\operatorname{pr}_{z,1}^*g$, of~\eqref{s4:classmap} and of $\operatorname{pr}_{z,2}^!g'$.

\begin{definition}\label{s4:zdef}
Assume Hypothesis~\ref{s4:hecke}, and let $z\in W$. Let $\mathcal{Z}_z$ be the quotient by the diagonal action of $\mathbf{G}$ on the variety of all $(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_3,\mathbf{B}_4)\in\mathcal{B}^4$ with $(\mathbf{B}_1,\mathbf{B}_2)\in\mathcal{O}_z$ and $(\mathbf{B}_3,\mathbf{B}_4)\in\mathcal{O}_{\phi(z)}$. Let $\lambda_z,\mu_z\colon\mathcal{Z}_z\to\mathbf{G}\backslash\mathcal{B}^2$ be the maps to $(\mathbf{B}_1,\mathbf{B}_3)$ and to $(\mathbf{B}_2,\mathbf{B}_4)$. The map $f_z\colon G\backslash\mathcal{O}_z\to\mathcal{Z}_z$ is given by $(\mathbf{B}_1,\mathbf{B}_2)\mapsto(\mathbf{B}_1,\mathbf{B}_2,F(\mathbf{B}_1),F(\mathbf{B}_2))$. For $\mathscr{K}\in\mathcal{H}$ let $\mathscr{K}^z=\Delta_{z^{-1}}*\mathscr{K}*F_*\Delta_z$.
\end{definition}

We have $\mathscr{K}^z\phi=\Delta_{z^{-1}}(\mathscr{K}\phi)\Delta_z$. By base change we have $\mathscr{K}^z=\mu_{z!}\lambda_z^*\mathscr{K}[2l(z)]$. The map $\mu_z$ is smooth of relative dimension $2l(z)$. Hence for $\mathscr{K},\mathscr{K}'\in\mathcal{H}$ we have
\begin{equation}\label{s4:adj}
 \operatorname{RHom}_{\mathcal{H}}(\mathscr{K}^z,\mathscr{K}')=\operatorname{RHom}_{\mathcal{Z}_z}(\lambda_z^*\mathscr{K},\mu_z^*\mathscr{K}'[2l(z)]).
\end{equation}
Let $\mathcal{E}'_z\subseteq\mathbf{G}\backslash\mathcal{B}^3$ be the substack of triples $(\mathbf{B}_2,\mathbf{B}_3,\mathbf{B}_4)$ with $(\mathbf{B}_3,\mathbf{B}_4)\in\mathcal{O}_{\phi(z)}$, let $\lambda',\mu'\colon\mathcal{E}'_z\to\mathbf{G}\backslash\mathcal{B}^2$ be the maps to $(\mathbf{B}_2,\mathbf{B}_3)$ and to $(\mathbf{B}_2,\mathbf{B}_4)$, and let $\operatorname{pr}_{234}\colon\mathcal{Z}_z\to\mathcal{E}'_z$ be the map to $(\mathbf{B}_2,\mathbf{B}_3,\mathbf{B}_4)$. We use these maps to show that $\operatorname{pr}_{z,2}^!f^*\mathscr{K}'$ is the inverse image of $\mu_z^*\mathscr{K}'[2l(z)]$ under $f_z$. We have $\lambda_zf_z=f\operatorname{pr}_{z,1}$ and $\mu_z=\mu'\operatorname{pr}_{234}$. The maps $\operatorname{pr}_{z,2}$ and $\operatorname{pr}_{234}f_z$ define a map from $G\backslash\mathcal{O}_z$ to the fibre product of $f$ and $\mu'$. This map is a universal homeomorphism, since $F$ is a universal homeomorphism of $\mathcal{B}$ and maps $\mathcal{O}_z$ onto $\mathcal{O}_{\phi(z)}$. Hence $\operatorname{pr}_{z,2!}(\operatorname{pr}_{234}f_z)^*=f^*\mu'_!$ by~\ref{s4:S1} and~\ref{s4:S2}, and the counit $\mu'_!\mu'^!\to\operatorname{id}$ defines by adjunction a map
\begin{equation}\label{s4:basechange}
 (\operatorname{pr}_{234}f_z)^*\mu'^!\to\operatorname{pr}_{z,2}^!f^* .
\end{equation}
It is an isomorphism by~\ref{s4:S1} and~\ref{s4:S2}, since $f$ is smooth. As $\mu'$ is smooth of relative dimension $l(z)$, we have $\operatorname{pr}_{z,2}^!f^*\mathscr{K}'=f_z^*\mu_z^*\mathscr{K}'[2l(z)]$, and the inverse image under $f_z$ is a map
\begin{equation}\label{s4:cz}
 f_z^*\colon\ \operatorname{RHom}_{\mathcal{H}}(\mathscr{K}^z,\mathscr{K}')\to\operatorname{gr}_z(f^*\mathscr{K},f^*\mathscr{K}').
\end{equation}

\begin{proposition}\label{s4:class}
Assume Hypothesis~\textup{\ref{s4:hecke}}, and let $z\in W$. Suppose that $\mathscr{L}\in\mathcal{H}$ is supported on the union of the orbits $\mathcal{O}_v$ with $v\le z$ and that an isomorphism $\mathscr{L}|_{\mathcal{O}_z}\cong\Lambda[l(z)]$ is given. Let $a_{\mathscr{L}}\colon\Delta_z\to\mathscr{L}$ and $b_{\mathscr{L}}\colon\mathscr{L}\to\nabla_z$ be the maps that correspond to it by adjunction. Suppose that $\mathscr{K}\in\mathcal{H}$ is invertible. Let $f$ and $f_z$ be the maps in Definitions~\textup{\ref{s4:chdef}} and~\textup{\ref{s4:zdef}}, respectively, and let $\operatorname{cyc}_{\mathscr{L},\mathscr{K}\phi}$ be the isomorphism~\eqref{s4:cyc}. Then $\operatorname{cyc}_{\mathscr{L},\mathscr{K}\phi}$ has a lift for $z$ in the sense of Definition~\textup{\ref{s4:fildef}} whose class in $\mathrm{H}^0(\operatorname{gr}_z(f^*(\mathscr{L}\mathscr{K}),f^*(\mathscr{K}F_*\mathscr{L})))$ is, up to a factor in $\Lambda^\times$, the image under the map $f_z^*$ in~\eqref{s4:cz} of the composite
\begin{equation*}
 \Delta_{z^{-1}}\mathscr{L}\mathscr{K}F_*\Delta_z\xrightarrow{\ b_{\mathscr{L}}\ }\Delta_{z^{-1}}\nabla_z\mathscr{K}F_*\Delta_z\cong\mathscr{K}F_*\Delta_z\xrightarrow{\ F_*a_{\mathscr{L}}\ }\mathscr{K}F_*\mathscr{L} .
\end{equation*}
\end{proposition}

\begin{proof}
Let $\mathscr{N}=\mathscr{N}(\mathscr{L},\mathscr{K})$ and let $f_3$ be the map in Definition~\ref{s4:chdef}. By the assumption on $\mathscr{L}$ this complex is supported on the union of the substacks $G\backslash\mathcal{O}_v$ with $v\le z$. We consider the lift for $z$ that is defined by $h_{\mathscr{N}}$. Its class is the composite~\eqref{s4:classmap} of a counit and a unit. In Steps~1 and~2 we show that these two maps are inverse images under $f_z$ of maps on $\mathcal{Z}_z$. The maps on $\mathcal{Z}_z$ are obtained from a counit for the projection $\operatorname{pr}_{13}$ of $\mathbf{G}\backslash\mathcal{B}^3$ and a unit for the map $\mu'$ in~\eqref{s4:basechange}.

\emph{Step 1. The first map in~\eqref{s4:classmap} is the inverse image under $f_z$ of a map on $\mathcal{Z}_z$.} Since $\operatorname{pr}_1$ is the base change of the proper map $\operatorname{pr}_{13}$ along $f$, the counit $\operatorname{pr}_1^*\operatorname{pr}_{1*}\mathscr{N}\to\mathscr{N}$ is the inverse image under $f_3$ of the counit of $\operatorname{pr}_{13}$ for $\operatorname{pr}_{12}^*\mathscr{L}\otimes\operatorname{pr}_{23}^*\mathscr{K}$. With $\mathcal{E}_z$, $\lambda$ and $\mu$ as in Lemma~\ref{s4:inv} the restriction of this counit to $\mathcal{E}_z$ is, by the given isomorphism $\mathscr{L}|_{\mathcal{O}_z}\cong\Lambda[l(z)]$, a map $\eta_{\mathscr{L}}\colon\lambda^*(\mathscr{L}\mathscr{K})\to\mu^*\mathscr{K}[l(z)]$. Let $\operatorname{pr}_{123}\colon\mathcal{Z}_z\to\mathcal{E}_z$ be the map to $(\mathbf{B}_1,\mathbf{B}_2,\mathbf{B}_3)$. The composite of $\operatorname{pr}_{123}f_z$ and the inclusion of $\mathcal{E}_z$ in $\mathbf{G}\backslash\mathcal{B}^3$ is $f_3j_z$. Hence the first map in~\eqref{s4:classmap} is $f_z^*\operatorname{pr}_{123}^*\eta_{\mathscr{L}}$.

\emph{Step 2. The second map in~\eqref{s4:classmap} is the inverse image under $f_z$ of a map on $\mathcal{Z}_z$.} Let $\lambda'$, $\mu'$ and $\operatorname{pr}_{234}$ be the maps in the definition of~\eqref{s4:cz}. By base change $\mu'_!\lambda'^*\mathscr{K}[l(z)]=\mathscr{K}F_*\Delta_z$. Let $\eta'_{\Delta_z}\colon\lambda'^*\mathscr{K}[l(z)]\to\mu'^!(\mathscr{K}F_*\Delta_z)$ be the unit of the adjunction between $\mu'_!$ and $\mu'^!$, and let $\eta'_{\mathscr{L}}=\mu'^!(\mathscr{K}F_*a_{\mathscr{L}})\circ\eta'_{\Delta_z}$. We show that the second map in~\eqref{s4:classmap} is the composite of $f_z^*\operatorname{pr}_{234}^*\eta'_{\mathscr{L}}$ and the isomorphism~\eqref{s4:basechange}.

The map $a_{\mathscr{L}}$ is an isomorphism over $\mathcal{O}_z$. By the naturality of units the second map in~\eqref{s4:classmap} is therefore the composite of the corresponding map for $\Delta_z$ in place of $\mathscr{L}$ and of $\operatorname{pr}_{z,2}^!f^*(\mathscr{K}F_*a_{\mathscr{L}})$. As~\eqref{s4:basechange} is natural, we may assume that $\mathscr{L}=\Delta_z$. Then $\mathscr{N}=j_{z!}j_z^*\mathscr{N}$, and the second map in~\eqref{s4:classmap} is the unit $j_z^*\mathscr{N}\to\operatorname{pr}_{z,2}^!\operatorname{pr}_{z,2!}j_z^*\mathscr{N}$. By~\eqref{s4:kappa} the complex $j_z^*\mathscr{N}$ is the inverse image of $\lambda'^*\mathscr{K}[l(z)]$ under $\operatorname{pr}_{234}f_z$, and by base change $\operatorname{pr}_{z,2!}j_z^*\mathscr{N}=f^*(\mathscr{K}F_*\Delta_z)$. By the definition of~\eqref{s4:basechange} and the triangle identities for $\mu'_!$ and $\mu'^!$ this unit is the composite of $(\operatorname{pr}_{234}f_z)^*\eta'_{\Delta_z}$ and~\eqref{s4:basechange}.

\emph{Step 3. The proposition holds if the map $\psi$ defined in this step is an isomorphism.} By Steps~1 and~2 the class is equal to $f_z^*(\psi_{\mathscr{L}})$, where $f_z^*$ is the map~\eqref{s4:cz} and
\begin{equation*}
 \psi_{\mathscr{L}}=\operatorname{pr}_{234}^*\eta'_{\mathscr{L}}\circ\operatorname{pr}_{123}^*\eta_{\mathscr{L}}\colon\ \lambda_z^*(\mathscr{L}\mathscr{K})\to\mu_z^*(\mathscr{K}F_*\mathscr{L})[2l(z)].
\end{equation*}
By the naturality of counits we have $\eta_{\mathscr{L}}=\eta_{\nabla_z}\circ\lambda^*(b_{\mathscr{L}}\mathscr{K})$, and $\eta'_{\mathscr{L}}=\mu'^!(\mathscr{K}F_*a_{\mathscr{L}})\circ\eta'_{\Delta_z}$ by definition. Let $\psi\colon\Delta_{z^{-1}}\nabla_z\mathscr{K}F_*\Delta_z\to\mathscr{K}F_*\Delta_z$ be the map that corresponds to $\operatorname{pr}_{234}^*\eta'_{\Delta_z}\circ\operatorname{pr}_{123}^*\eta_{\nabla_z}$ by~\eqref{s4:adj}. The isomorphism~\eqref{s4:adj} is natural in both variables. Therefore $\psi_{\mathscr{L}}$ corresponds to the composite in the proposition with $\psi$ as the middle map. The object $\mathscr{K}F_*\Delta_z$ is invertible, and its automorphisms are the elements of $\Lambda^\times$ as in~\eqref{s4:endone}. Hence the proposition holds if $\psi$ is an isomorphism.

\emph{Step 4. The map $\psi$ is an isomorphism.} We have $\mu_z=\mu'\operatorname{pr}_{234}$, the map $\operatorname{pr}_{234}$ is the base change of $\mu$ along $\lambda'$, and $\mu'_!\lambda'^*[l(z)]$ is the functor $-*F_*\Delta_z$. By~\ref{s4:S1} we have $\operatorname{pr}_{234!}\operatorname{pr}_{123}^*=\lambda'^*\mu_!$, and the counit $\operatorname{pr}_{234!}\operatorname{pr}_{234}^!\lambda'^*\mathscr{K}\to\lambda'^*\mathscr{K}$ is the inverse image under $\lambda'$ of the counit $\mu_!\mu^!\mathscr{K}\to\mathscr{K}$. Therefore $\psi$ is the composite of the map $\psi'*F_*\Delta_z$, where
\begin{equation*}
 \psi'\colon\ \mu_!\lambda^*(\nabla_z\mathscr{K})[l(z)]\xrightarrow{\ \eta_{\nabla_z}\ }\mu_!\mu^*\mathscr{K}[2l(z)]=\mu_!\mu^!\mathscr{K}\to\mathscr{K} ,
\end{equation*}
and of the adjoint $\mu'_!\lambda'^*\mathscr{K}[l(z)]\to\mathscr{K}F_*\Delta_z$ of $\eta'_{\Delta_z}$. By Lemma~\ref{s4:inv}\textup{(iv)} the map $\eta_{\nabla_z}$ is the counit $\lambda^*\lambda_*\mu^*\mathscr{K}[l(z)]\to\mu^*\mathscr{K}[l(z)]$, up to the isomorphism $\nabla_z\mathscr{K}\cong\Psi_z(\mathscr{K})$. It follows that $\psi'$ is the counit of the adjunction between $\mu_!\lambda^*[l(z)]$ and $\Psi_z$. By Lemma~\ref{s4:inv}\textup{(iii)} it is an isomorphism. The adjoint of the unit $\eta'_{\Delta_z}$ is the identity.
\end{proof}

\begin{proposition}\label{s4:pieces}
Assume Hypothesis~\textup{\ref{s4:hecke}}. Let $z\in W$ and $\mathscr{K},\mathscr{K}'\in\mathcal{H}$, and let $f$, $\operatorname{gr}_z$, $f_z$ and $\mathscr{K}^z$ be as in Definitions~\textup{\ref{s4:chdef}}, \textup{\ref{s4:fildef}} and~\textup{\ref{s4:zdef}}. Suppose that $\operatorname{Hom}(\mathscr{K}^z,\mathscr{K}'[i])=0$ for all $i<0$. Then $\mathrm{H}^i(\operatorname{gr}_z(f^*\mathscr{K},f^*\mathscr{K}'))=0$ for all $i<0$, and the map~\eqref{s4:cz} induces an isomorphism from $\operatorname{Hom}(\mathscr{K}^z,\mathscr{K}')$ onto $\mathrm{H}^0(\operatorname{gr}_z(f^*\mathscr{K},f^*\mathscr{K}'))$.
\end{proposition}

\begin{proof}
Let $\mathscr{J}=f_{z!}f_z^!\Lambda$. We complete the counit to a distinguished triangle $\mathscr{J}'\to\mathscr{J}\to\Lambda\to$. By adjunction the effect of $f_z^*$ in nonpositive degrees will depend on the shifts occurring in $\mathscr{J}'$.

\emph{Step 1. The map $f_z$ is smooth, and $\mathscr{J}'$ is an iterated extension of objects $\Lambda[i]$ with $i\ge1$.} Let $\mathbf{H}_1=\mathbf{B}\cap\dot{z}\mathbf{B}\dot{z}^{-1}$ and $\mathbf{H}_2=F(\mathbf{H}_1)$. A point of $\mathcal{O}_z$ has the form $(x\mathbf{B},x\dot{z}\mathbf{B})$, where $x\in\mathbf{G}$ is unique up to multiplication from the right by elements of $\mathbf{H}_1$. As in~\eqref{s4:lang} the Lang--Steinberg theorem implies that
\begin{equation*}
 G\backslash\mathcal{O}_z=\mathbf{H}_1\backslash\mathbf{G},\qquad\mathcal{Z}_z=(\mathbf{H}_1\times\mathbf{H}_2)\backslash\mathbf{G} ,
\end{equation*}
where the point $(x\mathbf{B},x\dot{z}\mathbf{B})$ has the coordinate $x^{-1}F(x)$ and the point $(x\mathbf{B},x\dot{z}\mathbf{B},y\mathbf{B},yF(\dot{z})\mathbf{B})$ has the coordinate $x^{-1}y$. The map $f_z$ corresponds to the homomorphism $h\mapsto(h,F(h))$ from $\mathbf{H}_1$ to $\mathbf{H}_1\times\mathbf{H}_2$. Hence it is the base change of the map $\varpi\colon\mathbf{H}_1\backslash\mathrm{pt}\to(\mathbf{H}_1\times\mathbf{H}_2)\backslash\mathrm{pt}$ that is defined by this homomorphism. By~\ref{s4:S3} the map $\varpi$ is smooth, and its fibres are isomorphic to $\mathbf{H}_2$ by means of $(h_1,h_2)\mapsto h_2F(h_1)^{-1}$. We have $\mathbf{H}_2=\mathbf{B}\cap F(\dot{z})\mathbf{B}F(\dot{z})^{-1}$. As a variety this group is the product of $\mathbf{T}$ and an affine space. Let $n$ be its dimension.

The map from $(\mathbf{H}_1\times\mathbf{H}_2)\backslash\mathbf{G}$ to $(\mathbf{H}_1\times\mathbf{H}_2)\backslash\mathrm{pt}$ is smooth. By~\ref{s4:S1} its inverse image takes $\varpi_!\varpi^!\Lambda$ and the counit to $\mathscr{J}$ and the counit. Hence it is enough to prove the assertion for $\varpi$ in place of $f_z$. The group $\mathbf{H}_1\times\mathbf{H}_2$ is connected. Therefore the cohomology sheaves of $\varpi_!\varpi^!\Lambda=\varpi_!\Lambda[2n]$ are constant, and the stalk of this complex is $\mathrm{R}\Gamma_c(\mathbf{H}_2,\Lambda)[2n]$. The cohomology of the stalk is a free $\Lambda$-module of finite rank, and it is zero in positive degrees. Since $\mathbf{H}_2$ is connected, the counit is an isomorphism from the cohomology in degree $0$ onto $\Lambda$. The assertion holds with the truncation of $\varpi_!\varpi^!\Lambda$ to negative degrees in place of $\mathscr{J}'$.

\emph{Step 2. We compute the map induced by $f_z^*$ by adjunction.} For $\mathscr{M},\mathscr{M}'\in D(\mathcal{Z}_z)$ we have
\begin{equation*}
 \operatorname{RHom}(f_z^*\mathscr{M},f_z^*\mathscr{M}')\cong\operatorname{RHom}(\mathscr{M}\otimes\mathscr{J},\mathscr{M}').
\end{equation*}
Under this isomorphism $f_z^*$ on $\operatorname{RHom}(\mathscr{M},\mathscr{M}')$ corresponds to composition with the counit $\mathscr{M}\otimes\mathscr{J}\to\mathscr{M}$. Since $f_z^!=f_z^*[2n]$, we can replace $f_z^*$ by $f_z^!$. By the adjunction between $f_{z!}$ and $f_z^!$ the map given by $f_z^!$ corresponds to the composition with the counit $f_{z!}f_z^!\mathscr{M}\to\mathscr{M}$. By the projection formula $f_{z!}f_z^!\mathscr{M}=\mathscr{M}\otimes\mathscr{J}$, and this isomorphism is compatible with the counits.

\emph{Step 3. The cone of the map~\eqref{s4:cz} has zero cohomology in all degrees $\le0$.} Let $\mathscr{M}=\lambda_z^*\mathscr{K}$ and $\mathscr{M}'=\mu_z^*\mathscr{K}'[2l(z)]$. By~\eqref{s4:adj} we have $\operatorname{RHom}(\mathscr{M},\mathscr{M}')=\operatorname{RHom}_{\mathcal{H}}(\mathscr{K}^z,\mathscr{K}')$, and $f_z^*$ is the map~\eqref{s4:cz}. By Steps~1 and~2 the cone of this map is isomorphic to $\operatorname{RHom}(\mathscr{M}\otimes\mathscr{J}',\mathscr{M}')$. This is an iterated extension of complexes $\operatorname{RHom}_{\mathcal{H}}(\mathscr{K}^z,\mathscr{K}')[-i]$ with $i\ge1$. By the assumption its cohomology is zero in all degrees $\le0$, and the long exact cohomology sequence proves the proposition.
\end{proof}

\subsection{Cohomology of the subquotients in nonpositive degrees}

In this subsection we assume Hypotheses~\ref{s3:nonext} and~\ref{s4:hecke}. By Theorem~\ref{s2:nonextthm}\textup{(iii)} we have $C_W(V)=W_I$, and $V$ is maximal among the spaces $\ker(g-\zeta)$ with $g\in W\phi$. By~\eqref{s2:morphisms} we have $c\alpha_I=\alpha_I$. Let $x_0=\operatorname{Re}x\in\mathfrak{C}_I$. Let $w=c\phi^{-1}$ and $v=w^{-1}$, and let $c_1=\mathbf{w}\phi$ and $c_{-1}=\mathbf{v}^{-1}\phi$. Then $\Delta_{c_1}\cong\Delta_c$ and $\Delta_{c_{-1}}\cong\nabla_c$. By~\eqref{s2:shape} there are $j\in\mathbb{Z}$ and $\varepsilon\in\{1,-1\}$ with $b\phi=\Pi_I^jc_\varepsilon$. By~\eqref{s2:morphisms} the element $b\phi$ commutes with $\Pi_I$. Hence
\begin{equation}\label{s4:shape}
 b\phi=c_\varepsilon\Pi_I^j=\Pi_I^jc_\varepsilon .
\end{equation}
We determine the elements $z\in W$ for which the complex $\operatorname{RHom}(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta)$ with $\beta=b\phi$ is not zero. In the proof of Theorem~\ref{s4:main} we use this complex and Proposition~\ref{s4:pieces} to compute the cohomology of the subquotient $\operatorname{gr}_z(f^*\Delta_b,f^*\Delta_b)$ in all degrees $\le0$. The proof of Proposition~\ref{s4:contrib} is based on an argument of Eteve~\cite[Lemmas~3.1.11, 3.2.5 and~3.3.7]{EteveDisj}. In the case $I=\varnothing$ and $\Delta_\beta\cong\Delta_c$ the argument is as follows. If the complex is not zero, then $cz\le zc$ by Lemma~\ref{s4:supp}. We multiply both objects by $\nabla_z^{-1}$ from the left and by $\Delta_z^{-1}$ from the right. Then the complex becomes $\operatorname{RHom}(\Delta_{z^{-1}}\Delta_c,\Delta_c\nabla_{z^{-1}})$, and Lemma~\ref{s4:supp} implies that $z^{-1}c\le cz^{-1}$. For the scalar product $(\cdot,\cdot)$ on $E_{\mathbb{R}}$ that is chosen in Section~\ref{s3:setting} the function $y\mapsto(x_0,yx_0)$ is strictly decreasing for the Bruhat order, see Lemma~\ref{s4:bruhat}. We apply it to both inequalities and add the results. Since $c+c^{-1}$ acts on $x_0$ as a scalar, the two sides of the sum are equal. Hence $(x_0,czx_0)=(x_0,zcx_0)$, and this implies that $cz=zc$. For $I\ne\varnothing$ we obtain the equality of $cz$ and $zc$ in this way only up to factors in $W_I$, and we also use that $V$ is maximal. If $z$ commutes with $c$, then we move the factor $\Delta_{\Pi_I^j}$ to the right and cancel it. For $\varepsilon=-1$ we then multiply both objects on the left and on the right by $\Delta_{c^{-1}}$ before restricting to $\mathcal{O}_{zc^\varepsilon}$. In the case $I=\varnothing$ and $\Delta_\beta\cong\Delta_c$ the corresponding result for the free monodromic Hecke category is due to Eteve~\cite[Lemma~3.3.8]{EteveDisj}.

\begin{lemma}\label{s4:NI}
Assume Hypothesis~\textup{\ref{s3:nonext}}. Let $\boldsymbol{\pi}_I$ and $\Pi_I$ be as in Section~\textup{\ref{s2:ribbons}}. Let $j\in\mathbb{Z}$ and $\varepsilon\in\{1,-1\}$ be as in~\eqref{s4:shape}, let $c_\varepsilon=\Pi_I^{-j}b\phi$, and let $x_0=\operatorname{Re}x$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $C_W(c)=C_{W_I}(c)\rtimes C$. For $a\in W_I$ and $z\in C$ we have $l(az)=l(za)=l(a)+l(z)$.
\item For $z\in N_W(V)$ the elements $\mathbf{z}$ and $c_\varepsilon$ commute with $\boldsymbol{\pi}_I$. For $a\in C_{W_I}(c)$ the braid $\mathbf{a}$ commutes with $b\phi$.
\item Let $z\in C$, let $u_z\in C_{\mathcal{C}}(b\phi)$ be the element in Proposition~\textup{\ref{s2:straight}(ii)}, and let $a\in C_{W_I}(c)$. Then $u_z\mathbf{a}$ and $u_z^{-1}\mathbf{a}$ are square-free braids with the images $za$ and $z^{-1}a$, and they commute with $b\phi$ and with $\Pi_I$.
\item The vectors $cx_0$ and $c^{-1}x_0$ are fixed by $W_I$, and $(c+c^{-1})x_0=(\zeta+\zeta^{-1})x_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} An element of $W$ that commutes with $c$ preserves $V$. As explained after Hypothesis~\ref{s2:setting}, every element of $N_W(V)$ has the form $az$ with unique elements $a\in W_I$ and $z\in C$. It commutes with $c$ if and only if $a$ does. The assertion on the lengths holds because $z$ and $z^{-1}$ map $\Phi_I\cap\Phi^+$ to itself.

\textup{(ii)} Let $z\in C$ and $s\in I$. Then $zs=s'z$ with $s'\in I$, and $\mathbf{z}\mathbf{s}=\mathbf{s}'\mathbf{z}$ since the lengths add. Hence conjugation by $\mathbf{z}$ permutes the elements $\mathbf{s}$ with $s\in I$, and $\mathbf{z}$ commutes with $\boldsymbol{\pi}_I$. The braid $\boldsymbol{\pi}_I$ is central in $B_I$. Every element of $N_W(V)$ has the form $az$ with $a\in W_I$ and $z\in C$, and its lift is $\mathbf{a}\mathbf{z}$ by \textup{(i)}. Therefore the lifts of the elements of $N_W(V)$ commute with $\boldsymbol{\pi}_I$. The braid $b$ is a ribbon $I\to\phi(I)$, and $\Pi_I$ commutes with $B_I$. Hence conjugation by $c_\varepsilon=\Pi_I^{-j}b\phi$ maps $\mathbf{s}$ to $\mathbf{s}'$ with $s'=csc^{-1}\in I$ for all $s\in I$. Therefore $c_\varepsilon$ commutes with $\boldsymbol{\pi}_I$, and for $a\in C_{W_I}(c)$ it commutes with $\mathbf{a}$. By~\eqref{s4:shape} the element $b\phi$ then also commutes with $\mathbf{a}$.

\textup{(iii)} By Proposition~\ref{s2:straight}\textup{(ii)} the braid $u_z$ is square-free with image $z$. Reversing the corresponding reduced expression of $z$ and changing the signs, we see that $u_z^{-1}$ is square-free with image $z^{-1}$. Since $l(za)=l(z)+l(a)$ and $l(z^{-1}a)=l(z^{-1})+l(a)$ by \textup{(i)}, the braids $u_z\mathbf{a}$ and $u_z^{-1}\mathbf{a}$ are square-free with the images $za$ and $z^{-1}a$. They commute with $b\phi$, since $u_z\in C_{\mathcal{C}}(b\phi)$ and since $\mathbf{a}$ commutes with $b\phi$ by \textup{(ii)}. By~\eqref{s2:morphisms} the element $u_z\in\mathcal{C}(I,I)$ commutes with $\Pi_I$. Since $\Pi_I$ commutes with $B_I$, it also commutes with $\mathbf{a}$ and hence with both products.

\textup{(iv)} The operator $c$ is real, and therefore $c^{\pm1}x_0=\operatorname{Re}(\zeta^{\pm1}x)$. Both vectors are fixed by $W_I=C_W(V)$. The sum of the two vectors is $\operatorname{Re}((\zeta+\overline{\zeta})x)=(\zeta+\zeta^{-1})x_0$.
\end{proof}

\begin{lemma}\label{s4:bruhat}
Assume Hypothesis~\textup{\ref{s3:group}}, and let $(\cdot,\cdot)$ be the scalar product on $E_{\mathbb{R}}$ that is chosen in Section~\textup{\ref{s3:setting}}. Let $I\subseteq S$, and let $x_0$ be an element of the cone $\mathfrak{C}_I$ in~\eqref{s2:cone}. Suppose that $n\in\mathbb{Z}$ and that $y,y'\in W\phi^n$ satisfy $y\le y'$. Then $(x_0,yx_0)\ge(x_0,y'x_0)$. If equality holds, then $W_IyW_I=W_Iy'W_I$.
\end{lemma}

\begin{proof}
By the definition of the Bruhat order we may assume that $y=w\phi^n$ and $y'=wr\phi^n$, where $r$ is the reflection in a root $\alpha\in\Phi^+$ with $w\alpha\in\Phi^+$. Let $x'=\phi^nx_0$. Then $(x',\alpha)\ge0$ and $(x_0,w\alpha)\ge0$, since $\phi$ permutes the simple roots. The roots have norm $1$, and therefore
\begin{equation*}
 (x_0,yx_0)-(x_0,y'x_0)=(w^{-1}x_0,x'-rx')=2(x',\alpha)(x_0,w\alpha)\ge0 .
\end{equation*}
We have $C_W(x_0)=W_I$. Suppose that the difference is zero. If $(x',\alpha)=0$, then $\phi^{-n}r\phi^n$ fixes $x_0$, and $y'=y\phi^{-n}r\phi^n\in yW_I$. If $(x_0,w\alpha)=0$, then $wrw^{-1}$ fixes $x_0$, and $y'=wrw^{-1}y\in W_Iy$.
\end{proof}

\begin{proposition}\label{s4:contrib}
Assume Hypotheses~\textup{\ref{s3:nonext}} and~\textup{\ref{s4:hecke}}. Let $\beta=b\phi$, and let $\Delta_\beta$ be as in Definition~\textup{\ref{s4:braidobj}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $z\in W\setminus C_W(c)$ we have $\operatorname{RHom}(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta)=0$.
\item Let $z\in C_W(c)$, and let $u$ be a square-free braid with image $z$, as defined in Section~\textup{\ref{s2:straightsec}}. Suppose that $u$ commutes with $\beta$ and with $\Pi_I$. Let $\mathscr{L}=\Delta_u$. Suppose that isomorphisms $\mathscr{L}|_{\mathcal{O}_z}\cong\Lambda[l(z)]$ and $\Delta_\beta\mathscr{L}\cong\mathscr{L}\Delta_\beta$ are given. For the first isomorphism let $a_{\mathscr{L}}\colon\Delta_z\to\mathscr{L}$ and $b_{\mathscr{L}}\colon\mathscr{L}\to\nabla_z$ be the maps that correspond to it by adjunction. For the second isomorphism let $m_u$ be the composite
\begin{equation}\label{s4:mu}
 m_u\colon\ \Delta_\beta\Delta_z\xrightarrow{\ \Delta_\beta a_{\mathscr{L}}\ }\Delta_\beta\mathscr{L}\cong\mathscr{L}\Delta_\beta\xrightarrow{\ b_{\mathscr{L}}\Delta_\beta\ }\nabla_z\Delta_\beta .
\end{equation}
Then $\operatorname{Hom}(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta[i])=0$ for all $i<0$, and $\operatorname{Hom}(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta)$ is a free $\Lambda$-module with basis $m_u$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $j$, $\varepsilon$, $c_\varepsilon$ and $x_0$ be as in Lemma~\ref{s4:NI}.

\emph{Step 1. The complex in \textup{(i)} is isomorphic to a complex that has the same form for $\varepsilon=1$ and for $\varepsilon=-1$.} Let $\xi=\boldsymbol{\pi}_I^{-j}$. Then $\beta=c_\varepsilon\boldsymbol{\pi}^j\xi$, and $c_\varepsilon$ commutes with $\xi$ by Lemma~\ref{s4:NI}\textup{(ii)}. The braid $\boldsymbol{\pi}$ is central, and therefore the factor $\Delta_{\boldsymbol{\pi}^j}$ can be moved to the right in both objects of the complex in \textup{(i)} and cancelled. Let $c'=c^\varepsilon$, $\zeta'=\zeta^\varepsilon$, $\xi'=\xi^\varepsilon$ and $y=z^{-\varepsilon}$. Multiplication by invertible objects from the left and from the right defines an isomorphism from the complex in \textup{(i)} to
\begin{equation}\label{s4:Rcomplex}
 \operatorname{RHom}(\Delta_y\Delta_{c'}\Delta_{\xi'},\Delta_{c'}\Delta_{\xi'}\nabla_y).
\end{equation}
If $\varepsilon=1$, then $\Delta_\beta$ is replaced by $\Delta_c\Delta_\xi$, and we multiply by $\nabla_z^{-1}=\Delta_y$ from the left and by $\Delta_z^{-1}=\nabla_y$ from the right. If $\varepsilon=-1$, then $\Delta_\beta$ is replaced by $\nabla_c\Delta_\xi$, whose inverse is $\Delta_{c'}\Delta_{\xi'}$. In this case we multiply by $\Delta_{c'}\Delta_{\xi'}$ from the left and from the right. In Steps~2 and~3 let $y$ be an arbitrary element of $W$. The space $V=\ker(c'-\zeta')$ is maximal among the spaces $\ker(g-\zeta')$ with $g\in W\phi^\varepsilon$. For $\varepsilon=-1$ this follows by inversion, since $\ker(g^{-1}-\zeta^{-1})=\ker(g-\zeta)$ for $g\in W\phi$.

\emph{Step 2. If~\eqref{s4:Rcomplex} is not zero, then $yV=V$.} The set $W_I$ is a lower set in $W$. The category $\langle W_I\rangle$ consists of the objects that are supported on the pairs of elements of $\mathcal{B}$ contained in the same coset of $\mathbf{P}_I$, and therefore it is closed under products. Since $\xi'\in B_I$, it contains $\Delta_{\xi'}$. Hence $\Delta_{c'}\Delta_{\xi'}$ belongs to the subcategory generated by the objects $\Delta_{c'}\Delta_a$ with $a\in W_I$. Since $c'\alpha_I=\alpha_I$, the lengths add, and $\Delta_{c'}\Delta_a\cong\Delta_{c'a}$ by Lemma~\ref{s4:inv}\textup{(i)}. Suppose that~\eqref{s4:Rcomplex} is not zero. Then there are $a,a'\in W_I$ such that $\operatorname{RHom}(\Delta_y\Delta_{c'a},\Delta_{c'a'}\nabla_y)$ is not zero, and by Lemma~\ref{s4:supp}\textup{(i), (ii)} and \textup{(iv)} we have $yc'a\le c'a'y$. We can also multiply both objects in~\eqref{s4:Rcomplex} by $\Delta_y^{-1}=\nabla_{y^{-1}}$ from the left and by $\nabla_y^{-1}=\Delta_{y^{-1}}$ from the right. Then the complex is $\operatorname{RHom}(\Delta_{c'}\Delta_{\xi'}\Delta_{y^{-1}},\nabla_{y^{-1}}\Delta_{c'}\Delta_{\xi'})$, and by Lemma~\ref{s4:supp} there are $a_1,a_1'\in W_I$ with $c'a_1y^{-1}\le y^{-1}c'a_1'$.

Let $(\cdot,\cdot)$ be the scalar product in Lemma~\ref{s4:bruhat}. The vectors $x_0$, $c'x_0$ and $c'^{-1}x_0$ are fixed by $W_I$. By Lemma~\ref{s4:bruhat} the two inequalities imply that
\begin{equation*}
 (y^{-1}x_0,c'x_0)\ge(c'^{-1}x_0,yx_0),\qquad(c'^{-1}x_0,y^{-1}x_0)\ge(yx_0,c'x_0).
\end{equation*}
By Lemma~\ref{s4:NI}\textup{(iv)} the sum of the two left sides is $(\zeta+\zeta^{-1})(x_0,y^{-1}x_0)$, and the sum of the two right sides is $(\zeta+\zeta^{-1})(x_0,yx_0)$. These numbers are equal. Hence both inequalities are equalities. By Lemma~\ref{s4:bruhat} we have $W_Iyc'W_I=W_Ic'yW_I$, since $c'$ normalises $W_I$. Therefore $y(c'a_2)y^{-1}=a_3c'$ with $a_2,a_3\in W_I$. The spaces $\ker(c'a_2-\zeta')$ and $\ker(a_3c'-\zeta')$ contain $V$, because $W_I$ acts trivially on $V$. By the maximality of $V$ both are equal to $V$, and $y$ maps the first space to the second one.

\emph{Step 3. If~\eqref{s4:Rcomplex} is not zero, then $y\in C_W(c)$.} By Step~2 we may assume that $y\in N_W(V)$. By Lemma~\ref{s4:NI}\textup{(ii)} the braid $\xi'$ commutes with the lifts of $y$ and of $y^{-1}$. Hence $\Delta_{\xi'}$ commutes with $\Delta_y$ and with $\nabla_y=\Delta_{y^{-1}}^{-1}$. Therefore it can be moved to the right and cancelled, and~\eqref{s4:Rcomplex} is isomorphic to $\operatorname{RHom}(\Delta_y\Delta_{c'},\Delta_{c'}\nabla_y)$. If this complex is not zero, then $yc'\le c'y$ by Lemma~\ref{s4:supp}. Let $y=az_0$ with $a\in W_I$ and $z_0\in C$. Then $yc'=az_0c'$ and $c'y=(c'ac'^{-1})z_0c'$, and $z_0c'$ preserves $\alpha_I$. Consequently $yc'$ and $c'y$ have the same length $l(a)+l(z_0c')$, and it follows that $yc'=c'y$. Hence $y\in C_W(c')=C_W(c)$, and the case $y=z^{-\varepsilon}$ proves \textup{(i)}.

\emph{Step 4. Let $z\in C_W(c)$ and let $\mathscr{D}$ be an object of $\mathcal{H}$ supported on the union of the orbits $\mathcal{O}_v$ with $v<z$. Then the restrictions of $\Delta_{c'}\mathscr{D}$ and $\mathscr{D}\Delta_{c'}$ to $\mathcal{O}_{zc'}$ are zero.} Let $A$ be the set of all products of fewer than $l(z)$ elements of $S$. We have $\mathbf{B}\dot{g}\mathbf{B}\dot{s}\mathbf{B}\subseteq\mathbf{B}\dot{g}\mathbf{B}\cup\mathbf{B}\dot{g}\dot{s}\mathbf{B}$ for all $g\in W$ and $s\in S$. By induction on $l(v)$ it follows for all $g,v\in W$ with $v<z$ that $\mathbf{B}\dot{g}\mathbf{B}\dot{v}\mathbf{B}$ is contained in the union of the double cosets $\mathbf{B}\dot{g}\dot{a}\mathbf{B}$ with $a\in A$. Applying this inclusion to $g^{-1},v^{-1}$ and $z^{-1}$ and taking inverses, we see that $\mathbf{B}\dot{v}\mathbf{B}\dot{g}\mathbf{B}$ is contained in the union of the double cosets $\mathbf{B}\dot{a}\dot{g}\mathbf{B}$ with $a\in A$. Let $w\in W\phi^\varepsilon$. Since $\phi$ permutes $S$, by~\eqref{s4:conv} the restriction of $\Delta_{c'}\mathscr{D}$ to $\mathcal{O}_w$ is zero unless $w=c'a$ for some $a\in A$. The inclusion for the products in the other order shows that the restriction of $\mathscr{D}\Delta_{c'}$ to $\mathcal{O}_w$ is zero unless $w=ac'$ for some $a\in A$. Since $c'z=zc'$ and $l(a)<l(z)$ for every $a\in A$, both restrictions to $\mathcal{O}_{zc'}$ are zero.

\emph{Step 5. Assertion \textup{(ii)} holds.} Let $u$, $\mathscr{L}$, $a_{\mathscr{L}}$ and $b_{\mathscr{L}}$ be as in~\textup{(ii)}. Since $\beta u=u\beta$, there is an isomorphism $\Delta_\beta\mathscr{L}\cong\mathscr{L}\Delta_\beta$ as in~\eqref{s4:mu}, and it is unique up to a factor in $\Lambda^\times$ by~\eqref{s4:endone}. The maps $a_{\mathscr{L}}$ and $b_{\mathscr{L}}$ are isomorphisms over $\mathcal{O}_z$, since they correspond by adjunction to an isomorphism $\mathscr{L}|_{\mathcal{O}_z}\cong\Lambda[l(z)]$. The complexes $\Delta_z$ and $\nabla_z$ are supported on the closure of $\mathcal{O}_z$. As shown at the end of Section~\ref{s4:heckesec}, this is also true for $\mathscr{L}$. Hence the cones of $a_{\mathscr{L}}$ and $b_{\mathscr{L}}$ are supported on the union of the orbits $\mathcal{O}_v$ with $v<z$. Moreover $\operatorname{Hom}(\Delta_z,\mathscr{L})$ is a free $\Lambda$-module with basis $a_{\mathscr{L}}$. Indeed $\mathcal{O}_z$ is open in its closure. By adjunction the restriction to $\mathcal{O}_z$ is therefore an isomorphism from this module onto the endomorphism ring $\Lambda$ of the complex $\Lambda[l(z)]$ on $\mathbf{G}\backslash\mathcal{O}_z$, and it takes $a_{\mathscr{L}}$ to an isomorphism.

Let $\mathscr{P}=\Delta_{\Pi_I^j}$. Then $\Delta_\beta\cong\Delta_{c_\varepsilon}\mathscr{P}$ by~\eqref{s4:shape}. As $z$ commutes with $c$, it preserves $V$. By Lemma~\ref{s4:NI}\textup{(ii)} the braid $\mathbf{z}$ commutes with $\boldsymbol{\pi}_I$, and hence it commutes with $\Pi_I=\boldsymbol{\pi}\boldsymbol{\pi}_I^{-1}$. It follows that $\mathscr{P}\Delta_z\cong\Delta_z\mathscr{P}$, and by the assumption on $u$ we have $\mathscr{P}\mathscr{L}\cong\mathscr{L}\mathscr{P}$. Under these isomorphisms the maps $\mathscr{P} a_{\mathscr{L}}$ and $a_{\mathscr{L}}\mathscr{P}$ are equal up to a factor in $\Lambda^\times$. Indeed multiplication by $\mathscr{P}$ on either side is an equivalence. Hence each of the two maps generates the same free $\Lambda$-module of rank $1$. Thus we can move $\mathscr{P}$ to the right in~\eqref{s4:mu} and cancel it. The first map becomes $\Delta_{c_\varepsilon}a_{\mathscr{L}}$ up to a factor in $\Lambda^\times$, the middle map remains an isomorphism, and the last map becomes $b_{\mathscr{L}}\Delta_{c_\varepsilon}$.

If $\varepsilon=1$, then the resulting map is, up to a factor in $\Lambda^\times$,
\begin{equation*}
 \Delta_{c'}\Delta_z\xrightarrow{\ \Delta_{c'}a_{\mathscr{L}}\ }\Delta_{c'}\mathscr{L}\cong\mathscr{L}\Delta_{c'}\xrightarrow{\ b_{\mathscr{L}}\Delta_{c'}\ }\nabla_z\Delta_{c'} .
\end{equation*}
If $\varepsilon=-1$, then $\Delta_{c_\varepsilon}\cong\nabla_c\cong\Delta_{c'}^{-1}$ by Lemma~\ref{s4:inv}\textup{(iii)}. We multiply by $\Delta_{c'}$ from the left and from the right and obtain, up to a factor in $\Lambda^\times$,
\begin{equation*}
 \Delta_z\Delta_{c'}\xrightarrow{\ a_{\mathscr{L}}\Delta_{c'}\ }\mathscr{L}\Delta_{c'}\cong\Delta_{c'}\mathscr{L}\xrightarrow{\ \Delta_{c'}b_{\mathscr{L}}\ }\Delta_{c'}\nabla_z .
\end{equation*}
In both cases all maps are isomorphisms over $\mathcal{O}_{zc'}$ by Step~4 for the cones of $a_{\mathscr{L}}$ and $b_{\mathscr{L}}$. Let $\mathscr{K}$ and $\mathscr{K}'$ be the first and the last object of the composite. By Lemma~\ref{s4:supp}\textup{(i)--(iii)} the restrictions of $\mathscr{K}$ and $\mathscr{K}'$ to $\mathcal{O}_{zc'}$ are $\Lambda[l(zc')]$, and the restriction to $\mathcal{O}_{zc'}$ is an isomorphism from $\operatorname{Hom}^*(\mathscr{K},\mathscr{K}')$ onto $\mathrm{H}^*(\mathbf{G}\backslash\mathcal{O}_{zc'},\Lambda)$. This cohomology is zero in all negative degrees, and it is $\Lambda$ in degree $0$, since $\mathbf{G}\backslash\mathcal{O}_{zc'}$ is the classifying stack of a connected group. The restriction of the composite is an isomorphism. Hence the composite is a basis of $\operatorname{Hom}(\mathscr{K},\mathscr{K}')$. The multiplications used in this step are equivalences. They define an isomorphism from $\operatorname{Hom}^*(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta)$ onto $\operatorname{Hom}^*(\mathscr{K},\mathscr{K}')$ that takes $m_u$ to the composite up to a factor in $\Lambda^\times$. This proves~\textup{(ii)}.
\end{proof}

\subsection{Lusztig induction}

Let $I\subseteq S$, let $b\colon I\to\phi(I)$ be a ribbon, and let $G_I$, $T_b$ and $U_b$ be the groups of Definition~\ref{s3:defXY}. An element $m\in G_I$ acts on $\mathrm{R}\Gamma_c(Y(I,b\phi),\Lambda)$ from the right by the inverse image under $y\mapsto ym^{-1}$. For a bounded complex $N$ of finitely generated $\Lambda G_I$-modules let
\begin{equation}\label{s4:Rb}
 R_b(N)=\mathrm{R}\Gamma_c(Y(I,b\phi),\Lambda)\otimes^{\mathrm{L}}_{\Lambda G_I}N .
\end{equation}
This is a form of Lusztig induction, see~\cite[Section~9.1]{DM20}. Let $\rho\colon Y(I,b\phi)\to X(I,b\phi)$ be the torsor of Lemma~\ref{s3:torsor}\textup{(i)}. For a finitely generated $\Lambda G_I$-module $N$ let $\mathscr{L}_N=\rho_*\Lambda\otimes_{\Lambda G_I}N$. This is a local system on $X(I,b\phi)$, since $\rho_*\Lambda$ is locally free of rank $1$ as a right $\Lambda G_I$-module. The projection formula gives a natural map
\begin{equation*}
 R_b(N)\longrightarrow \mathrm{R}\Gamma_c(X(I,b\phi),\mathscr{L}_N).
\end{equation*}
It is an isomorphism for free modules of finite rank. A resolution by such modules gives the general case, since the functor $N\mapsto\mathscr{L}_N$ is exact and cohomology with compact support has finite cohomological dimension. Bonnaf\'e and Rouquier~\cite[Section~2.2 and Lemme~3.2]{BR03} proved the corresponding formula for the coefficient rings of that paper. For a finite set $Z$ on which $G_I$ acts from the left, let $\Lambda[Z]$ be the module of functions $Z\to\Lambda$. Then $\mathscr{L}_{\Lambda[Z]}$ is the direct image of the constant sheaf $\Lambda$ under the map $Y(I,b\phi)\times^{G_I}Z\to X(I,b\phi)$ induced by $\rho$. Hence $R_b(\Lambda[Z])=\mathrm{R}\Gamma_c(Y(I,b\phi)\times^{G_I}Z,\Lambda)$. By Lemma~\ref{s3:torsor}\textup{(ii)} we have
\begin{equation}\label{s4:Rbvalues}
 R_b(\Lambda)=\mathrm{R}\Gamma_c(X(I,b\phi),\Lambda),\qquad R_b(\Lambda[G_I/T_bU_b])=\mathrm{R}\Gamma_c(X(b\phi),\Lambda).
\end{equation}
For complexes of $KG_I$-modules we define $R_b(N)$ by~\eqref{s4:Rb} with $K$ in place of $\Lambda$. We have $R_b(N\otimes_{\mathbb{Z}_\ell}K)=R_b(N)\otimes_{\mathbb{Z}_\ell}K$ for every finitely generated $\mathbb{Z}_\ell G_I$-module $N$, and hence the formulas~\eqref{s4:Rbvalues} also hold for $K$ in place of $\Lambda$.

\begin{lemma}\label{s4:euler}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $I\subseteq S$, let $b\colon I\to\phi(I)$ be a ribbon, and let $G_I$ and $T_b$ be the groups in Definition~\textup{\ref{s3:defXY}}. For a prime $\ell\ne p$ let $K=\overline{\mathbb{Q}}_\ell$, and let $R_b$ be the functor~\eqref{s4:Rb} for $KG_I$-modules. For a finitely generated $KG_I$-module $N$ let $\chi_N$ be the alternating sum of the characters of $G$ on the cohomology groups of $R_b(N)$. For a positive integer $n$ let $n_{p'}$ be the largest divisor of $n$ that is prime to $p$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\chi_N(1)=\pm\bigl(|G|_{p'}/|G_I|_{p'}\bigr)\dim N$, where the sign does not depend on $N$. In particular the Euler characteristic of $X(I,b\phi)$ is not zero, and its product with $|G_I|/|G|$ is up to sign an integral power of $p$.
\item Let $I=\varnothing$, let $N$ be a nontrivial simple $KT_b$-module, and let $K$ also denote the trivial $KT_b$-module. Then the virtual characters $\chi_N$ and $\chi_K$ are orthogonal.
\item Let $I=\varnothing$ and $b=\mathbf{w}$ with $w\in W$. Then $\chi_N$ for the trivial module $N=K$ is the Deligne--Lusztig character $R_{\mathbf{T}_w}^{\mathbf{G}}(1)$ of an $F$-stable maximal torus $\mathbf{T}_w$ of type $w$ with respect to $\mathbf{T}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{s2:ribbonlemma}\textup{(iv)} we have $b=\mathbf{w}_1\cdots\mathbf{w}_r$ with $r\ge1$ and with ribbons $\mathbf{w}_i\colon I_{i-1}\to I_i$ such that $w_i\in W$, $I_0=I$ and $I_r=\phi(I)$. If $b=1$, then we take $r=1$ and $w_1=1$. We number the coordinates in $\mathbf{G}^r$ by $0,\dots,r-1$. Let $F'$ be the isogeny of $\mathbf{G}^r$ with
\begin{equation*}
 F'(g_0,\dots,g_{r-1})=(g_1,\dots,g_{r-1},F(g_0)).
\end{equation*}
The map $F'^{r\delta}$ is the Frobenius endomorphism $F^\delta$ in each coordinate, the groups $\mathbf{T}^r$ and $\mathbf{B}^r$ are $F'$-stable, and $g\mapsto(g,\dots,g)$ is an isomorphism from $G$ onto the group of fixed points of $F'$. Let $\mathbf{U}'=\mathbf{U}_{I_0}\times\cdots\times\mathbf{U}_{I_{r-1}}$ and $\mathbf{L}'=\mathbf{L}_{I_0}\times\cdots\times\mathbf{L}_{I_{r-1}}$, and let $\dot{w}=(\dot{w}_1,\dots,\dot{w}_r)$. By~\cite[(7.9) and Proposition~7.17]{DM14} there is an isomorphism from $Y(I,b\phi)$ onto the variety $Y'$ of all cosets $y\mathbf{U}'$ in $\mathbf{G}^r$ with $y^{-1}F'(y)\in\mathbf{U}'\dot{w}F'(\mathbf{U}')$. It takes $(a,g\mathbf{U}_I)$ to $(g_0,\dots,g_{r-1})\mathbf{U}'$, where the $g_i\mathbf{U}_{I_i}$ are the cosets in Lemma~\ref{s3:cosets}\textup{(i)} with $g_0\mathbf{U}_I=g\mathbf{U}_I$. By Lemma~\ref{s3:cosets}\textup{(ii)} the action of $m\in G_I$ corresponds to the right multiplication by $(m_0,\dots,m_{r-1})$ with $m_0=m$ and $m_i=\dot{w}_i^{-1}m_{i-1}\dot{w}_i$ for $1\le i<r$. These elements form the group of fixed points of the endomorphism $m'\mapsto\dot{w}F'(m')\dot{w}^{-1}$ of $\mathbf{L}'$.

By the Lang--Steinberg theorem there is $x\in\mathbf{G}^r$ with $x^{-1}F'(x)=\dot{w}$. The group $x\mathbf{L}'x^{-1}$ is $F'$-stable, and $m'\mapsto xm'x^{-1}$ takes the endomorphism $m'\mapsto\dot{w}F'(m')\dot{w}^{-1}$ of $\mathbf{L}'$ to $F'$. The map $y\mathbf{U}'\mapsto yx^{-1}(x\mathbf{U}'x^{-1})$ is an isomorphism from $Y'$ onto the variety in~\cite[Definition~9.1.1]{DM20} for $\mathbf{G}^r$, $F'$ and the parabolic subgroup with the unipotent radical $x\mathbf{U}'x^{-1}$ and the Levi subgroup $x\mathbf{L}'x^{-1}$. This map is compatible with the actions of $G$ and $G_I$. Hence the cohomology of $R_b(N)$ defines the Lusztig induction of $N$ in~\cite[Definition~9.1.3]{DM20}. If $N$ is simple, then the formula in \textup{(i)} holds by~\cite[Proposition~10.2.9]{DM20}. The sign is the product of the signs of $\mathbf{G}^r$ and $x\mathbf{L}'x^{-1}$ in~\cite[Definition~7.1.5]{DM20}. This sign does not depend on $N$. Every finitely generated $KG_I$-module is a direct sum of simple modules, and hence the formula in \textup{(i)} holds for all $N$. For the trivial module $N=K$ the number $\chi_N(1)$ is the Euler characteristic of $X(I,b\phi)$ by~\eqref{s4:Rbvalues}, and this proves \textup{(i)}.

\textup{(ii)} Let $I=\varnothing$. Then $x\mathbf{L}'x^{-1}$ is the torus $x\mathbf{T}^rx^{-1}$, and $\chi_N$ and $\chi_K$ are the Deligne--Lusztig characters of $\mathbf{G}^r$ and $F'$ for this torus and for a nontrivial and the trivial character of its group of fixed points. Since the trivial and the nontrivial characters are not conjugate under the normaliser of the torus in the group of fixed points of $F'$, we obtain~\textup{(ii)} by~\cite[Corollary~9.3.1(i)]{DM20}.

\textup{(iii)} For $b=\mathbf{w}$ we take $r=1$. Then $F'=F$, and $\chi_N$ for $N=K$ is the Deligne--Lusztig character of the torus $x\mathbf{T}x^{-1}$ for its trivial character. This torus is of type $w$ with respect to $\mathbf{T}$, since $x^{-1}F(x)=\dot{w}$.
\end{proof}

\subsection{The endomorphisms of \texorpdfstring{$\mathrm{R}\Gamma_c(X(b\phi),\Lambda)$}{the cohomology of X(b phi)}}

\begin{theorem}\label{s4:main}
Assume Hypotheses~\textup{\ref{s3:nonext}} and~\textup{\ref{s4:hecke}}, and let $\varepsilon'\in\{1,-1\}$. Let $X(b\phi)=X(\varnothing,b\phi)$, and let $G_I$, $T_b$ and $U_b$ be as in Definition~\textup{\ref{s3:defXY}}. We regard $\mathscr{X}=\mathrm{R}\Gamma_c(X(b\phi),\Lambda)$ as an object of the derived category of $\Lambda G$-modules as in Section~\textup{\ref{s3:operators}}. For $z\in C$ let $u_z\in C_{\mathcal{C}}(b\phi)$ be the element in Proposition~\textup{\ref{s2:straight}(ii)}. Let $\theta_{\mathbf{a}}$ with $a\in C_{W_I}(c)$ and $\theta_{u_z^{\varepsilon'}}$ be the automorphisms of $\mathscr{X}$ in Definition~\textup{\ref{s4:theta}} for $\beta=b\phi$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\operatorname{Hom}_{\Lambda G}(\mathscr{X},\mathscr{X}[i])=0$ for all $i<0$, and the maps $\theta_{\mathbf{a}}\theta_{u_z^{\varepsilon'}}$ with $z\in C$ and $a\in C_{W_I}(c)$ form a basis of the $\Lambda$-module $\operatorname{End}_{\Lambda G}(\mathscr{X})$.
\item Let $h$ be an endomorphism of the $\Lambda G_I$-module $\Lambda[G_I/T_bU_b]$. Then the endomorphism $R_b(h)$ of $\mathscr{X}$ that is defined by~\eqref{s4:Rb} and~\eqref{s4:Rbvalues} is a linear combination of the maps $\theta_{\mathbf{a}}$ with $a\in C_{W_I}(c)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(i)} Let $\mathscr{M}=f^*\Delta_b$ with $\Delta_b$ and $f$ as in Definitions~\ref{s4:braidobj} and~\ref{s4:chdef}. By~\eqref{s4:chX} we have $\operatorname{pr}_!\mathscr{M}=\mathscr{X}[l(b)]$. We use the filtration of $\operatorname{RHom}_{\Lambda G}(\mathscr{X},\mathscr{X})$ by the complexes $\mathcal{F}_\Omega(\mathscr{M},\mathscr{M})$ of Definition~\ref{s4:fildef}. For each $z\in C_W(c)$ we use the cyclicity isomorphism to lift a generator of the cohomology in degree $0$ of the subquotient for $z$. Let $\beta=b\phi$ and $z\in W$, and let $\Delta_b^z$ be as in Definition~\ref{s4:zdef}. Multiplying both arguments on the right by $\phi$ and then on the left by $\nabla_z$, we obtain
\begin{equation*}
 \operatorname{RHom}_{\mathcal{H}}(\Delta_b^z,\Delta_b)\cong\operatorname{RHom}(\Delta_\beta\Delta_z,\nabla_z\Delta_\beta).
\end{equation*}
If $z\notin C_W(c)$, then this complex is zero by Proposition~\ref{s4:contrib}\textup{(i)}. Hence $\mathrm{H}^i(\operatorname{gr}_z(\mathscr{M},\mathscr{M}))=0$ for all $i\le0$ by Proposition~\ref{s4:pieces}.

Now let $z\in C_W(c)$. By Lemma~\ref{s4:NI}\textup{(i)} and \textup{(iii)} there is exactly one braid $u=u_{z'}^{\varepsilon'}\mathbf{a}$ with $z'\in C$, $a\in C_{W_I}(c)$ and image $z$. The braid $u$ is square-free and commutes with $\beta$ and with $\Pi_I$. Moreover we have $\theta_u\doteq\theta_{\mathbf{a}}\theta_{u_{z'}^{\varepsilon'}}$ by~\eqref{s4:thetamult}. Let $\mathscr{L}=\Delta_u$ and $\mathscr{K}\phi=\Delta_u^{-1}\Delta_\beta$. As shown at the end of Section~\ref{s4:heckesec}, the complex $\mathscr{L}$ is supported on the union of the orbits $\mathcal{O}_v$ with $v\le z$, and there is an isomorphism $\mathscr{L}|_{\mathcal{O}_z}\cong\Lambda[l(z)]$. We choose such an isomorphism and let $a_{\mathscr{L}}$ and $b_{\mathscr{L}}$ be the maps that correspond to it by adjunction. Since $\mathscr{K}$ is invertible, Proposition~\ref{s4:class} applies to $\mathscr{L}$ and $\mathscr{K}$. By Definition~\ref{s4:theta} the map $\theta_u$ is $\operatorname{cyc}_{\mathscr{L},\mathscr{K}\phi}$ up to the isomorphisms $\Delta_\beta\cong\mathscr{L}\mathscr{K}\phi$ and $\mathscr{K}\phi\mathscr{L}\cong\Delta_\beta$. Let $\psi_u\colon\Delta_b^z\to\Delta_b$ be the map that corresponds under these two isomorphisms to the composite in Proposition~\ref{s4:class}. The map~\eqref{s4:cz} is natural in both variables. By Proposition~\ref{s4:class} and the assertion on composites after~\eqref{s4:classmap} it follows that $\theta_u$ has a lift for $z$ whose class is $f_z^*(\psi_u)$ up to a factor in $\Lambda^\times$.

After multiplication on the right by $\phi$ and on the left by $\nabla_z$, the map $\psi_u$ corresponds, up to a factor in $\Lambda^\times$, to the composite
\begin{equation*}
 \Delta_\beta\Delta_z\cong\mathscr{L}\mathscr{K}\phi\Delta_z\xrightarrow{\ b_{\mathscr{L}}\ }\nabla_z\mathscr{K}\phi\Delta_z\xrightarrow{\ a_{\mathscr{L}}\ }\nabla_z\mathscr{K}\phi\mathscr{L}\cong\nabla_z\Delta_\beta .
\end{equation*}
The maps $b_{\mathscr{L}}$ and $a_{\mathscr{L}}$ act on different factors and can be exchanged. We obtain the composite of $\Delta_\beta a_{\mathscr{L}}$, of an isomorphism $\Delta_\beta\mathscr{L}\cong\mathscr{L}\mathscr{K}\phi\mathscr{L}\cong\mathscr{L}\Delta_\beta$ and of $b_{\mathscr{L}}\Delta_\beta$. By~\eqref{s4:endone} this isomorphism is unique up to a factor in $\Lambda^\times$. Thus $\psi_u$ corresponds to the map $m_u$ in~\eqref{s4:mu} up to a factor in $\Lambda^\times$. By Proposition~\ref{s4:contrib}\textup{(ii)} we have $\operatorname{Hom}(\Delta_b^z,\Delta_b[i])=0$ for all $i<0$, and $\operatorname{Hom}(\Delta_b^z,\Delta_b)$ is a free $\Lambda$-module with basis $\psi_u$. By Proposition~\ref{s4:pieces} it follows that $\mathrm{H}^i(\operatorname{gr}_z(\mathscr{M},\mathscr{M}))=0$ for all $i<0$ and that $\mathrm{H}^0(\operatorname{gr}_z(\mathscr{M},\mathscr{M}))$ is a free $\Lambda$-module with basis $f_z^*(\psi_u)$.

For each $z\in C_W(c)$ we fix a lift for $z$ of the corresponding map $\theta_u$ whose class is $f_z^*(\psi_u)$ up to a factor in $\Lambda^\times$. Let $\Omega\subseteq W$ be a lower set. We show by induction on $|\Omega|$ that the cohomology of $\mathcal{F}_\Omega(\mathscr{M},\mathscr{M})$ is zero in all negative degrees and that the images of the lifts for the elements of $\Omega\cap C_W(c)$ form a basis of the $\Lambda$-module $\mathrm{H}^0(\mathcal{F}_\Omega(\mathscr{M},\mathscr{M}))$. This holds for $\Omega=\varnothing$, since $\mathcal{F}_\varnothing=0$. Let $\Omega\ne\varnothing$, and let $z$ be a maximal element of $\Omega$. Then $\Omega'=\Omega\setminus\{z\}$ is a lower set, and we use the triangle~\eqref{s4:fil} for $\Omega'$ and $z$. The cohomology of $\operatorname{gr}_z(\mathscr{M},\mathscr{M})$ is zero in all negative degrees. In degree $0$ it is zero if $z\notin C_W(c)$, and it is a free $\Lambda$-module with the class of the lift for $z$ as a basis if $z\in C_W(c)$. Hence the second map in~\eqref{s4:fil} induces a surjection on $\mathrm{H}^0$, and the assertion for $\Omega$ follows from the assertion for $\Omega'$ by the long exact cohomology sequence.

Let $z'\in C$ and $a\in C_{W_I}(c)$. The image in $\operatorname{End}_{\Lambda G}(\mathscr{X})$ of the lift for $z'^{\varepsilon'}a$ is $\theta_{\mathbf{a}}\theta_{u_{z'}^{\varepsilon'}}$ up to a factor in $\Lambda^\times$. For $\Omega=W$ this proves \textup{(i)}.

\textup{(ii)} We have $C\cap W_I=\{1\}$ and $u_1=1$. Hence by the induction in the proof of \textup{(i)} for $\Omega=W_I$ the image of $\mathrm{H}^0(\mathcal{F}_{W_I}(\mathscr{M},\mathscr{M}))$ in $\operatorname{End}_{\Lambda G}(\mathscr{X})$ is generated by the maps $\theta_{\mathbf{a}}$ with $a\in C_{W_I}(c)$. It is enough to show that $R_b(h)$ belongs to this image. Let $\operatorname{pr}_I\colon G\backslash\mathcal{B}\to G\backslash(\mathbf{G}/\mathbf{P}_I)$ and $\operatorname{pr}'_I\colon G\backslash(\mathbf{G}/\mathbf{P}_I)\to G\backslash\mathrm{pt}$ be the projections. The relative position of two elements of $\mathcal{B}$ belongs to $W_I$ if and only if the two elements are contained in the same coset of $\mathbf{P}_I$. Therefore the closed substack of $G\backslash\mathcal{B}^2$ for the lower set $W_I$ is the fibre product of $\operatorname{pr}_I$ with itself. Since $\operatorname{pr}_I$ is proper, adjunction and base change show that
\begin{equation*}
 \mathcal{F}_{W_I}(\mathscr{M},\mathscr{M})=\operatorname{RHom}(\operatorname{pr}_{I!}\mathscr{M},\operatorname{pr}_{I!}\mathscr{M}).
\end{equation*}
The unit for $\operatorname{pr}_1i_{W_I}$ is the composite of the units for $\operatorname{pr}_1$ and for the inclusion $i_{W_I}$ of this substack. The counit for $\operatorname{pr}_2i_{W_I}$ is the composite of the counits for $i_{W_I}$ and for $\operatorname{pr}_2$. We have $\operatorname{pr}=\operatorname{pr}'_I\operatorname{pr}_I$. Hence for $h'\in\mathrm{H}^0(\mathcal{F}_{W_I}(\mathscr{M},\mathscr{M}))$ the composite~\eqref{s4:composite} for the image of $h'$ in $\mathrm{H}^0(\mathcal{F}_W(\mathscr{M},\mathscr{M}))$ is obtained by applying the functor $\operatorname{pr}'_{I!}$ to the corresponding composite for $h'$ and $\operatorname{pr}_I$. Therefore the natural map from $\mathrm{H}^0(\mathcal{F}_{W_I}(\mathscr{M},\mathscr{M}))$ to $\operatorname{End}_{\Lambda G}(\mathscr{X})$ is induced by the functor $\operatorname{pr}'_{I!}$.

Let $N$ be a finitely generated $\Lambda G_I$-module. The group $G$ acts on the local system $\mathscr{L}_N$ defined after~\eqref{s4:Rb}, since its action on $Y(I,b\phi)$ commutes with the action of $G_I$. Therefore we regard $\mathscr{L}_N$ also as a local system on $G\backslash X(I,b\phi)$. Let $\sigma\colon G\backslash X(I,b\phi)\to G\backslash(\mathbf{G}/\mathbf{P}_I)$ be the map given by the source. Then $R_b(N)=\operatorname{pr}'_{I!}\sigma_!\mathscr{L}_N$, and this isomorphism is natural in $N$. By Lemma~\ref{s3:torsor}\textup{(ii)} the complex $\sigma_!\mathscr{L}_N[l(b)]$ is equal to $\operatorname{pr}_{I!}\mathscr{M}$ for $N=\Lambda[G_I/T_bU_b]$. Hence $R_b(h)$ is the image of the element of $\mathrm{H}^0(\mathcal{F}_{W_I}(\mathscr{M},\mathscr{M}))$ given by the endomorphism of $\sigma_!\mathscr{L}_N[l(b)]$ that $h$ induces.
\end{proof}

\subsection{A perfect bilinear form}

\begin{lemma}\label{s4:perfect}
Assume Hypothesis~\textup{\ref{s3:group}}. Let $\ell\ne p$ be a prime, and let $K=\overline{\mathbb{Q}}_\ell$. For a bounded complex $\mathscr{M}$ of finitely generated $\mathbb{Z}_\ell G$-modules and an endomorphism $h$ of $\mathscr{M}$ in the derived category let $\operatorname{str}(h)$ be the alternating trace of $h$ on the cohomology of $\mathscr{M}\otimes K$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $I\subseteq S$, let $b\colon I\to\phi(I)$ be a ribbon, let $G_I$ be the group in Definition~\textup{\ref{s3:defXY}}, and let $G\times G_I$ act on $Y(I,b\phi)$ by $(g,m)y=gym^{-1}$. Then $\mathrm{R}\Gamma_c(Y(I,b\phi),\mathbb{Z}_\ell)$ is isomorphic in the derived category of $\mathbb{Z}_\ell[G\times G_I]$-modules to a bounded complex of finitely generated modules that are projective over $\mathbb{Z}_\ell G$ and over $\mathbb{Z}_\ell G_I$.
\item Let $\mathscr{M}$ be a perfect complex of $\mathbb{Z}_\ell G$-modules. Then $\operatorname{str}(h)\in|G|\,\mathbb{Z}_\ell$ for all $h\in\operatorname{End}_{\mathbb{Z}_\ell G}(\mathscr{M})$.
\item Let $\mathscr{M}$ be a perfect complex of $\mathbb{Z}_\ell G$-modules, and let $\mathscr{M}'$ be a bounded complex of $\mathbb{Z}_\ell G$-modules that are free of finite rank over $\mathbb{Z}_\ell$. Then there is an isomorphism from $\operatorname{RHom}_{\mathbb{Z}_\ell G}(\mathscr{M}',\mathscr{M})$ onto the $\mathbb{Z}_\ell$-dual of $\operatorname{RHom}_{\mathbb{Z}_\ell G}(\mathscr{M},\mathscr{M}')$. The induced pairing in degree $0$ sends $h'\in\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{M}',\mathscr{M})$ and $h\in\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{M},\mathscr{M}')$ to $|G|^{-1}\operatorname{str}(h'h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Let $H$ be the stabiliser in $G\times G_I$ of a point $(a,g\mathbf{U}_I)$ of the quasi-projective variety $Y(I,b\phi)$. The group $H\cap G$ is contained in $g\mathbf{U}_Ig^{-1}$ and is therefore a $p$-group, and $H\cap G_I=1$ by Lemma~\ref{s3:torsor}\textup{(i)}. By~\cite[Theorem~3.2 and the proof of Theorem~3.5]{Rickard94} the complex is isomorphic to a bounded complex whose terms are direct summands of finite direct sums of permutation modules $\mathbb{Z}_\ell[(G\times G_I)/H]$ with such stabilisers $H$. Indeed we can take the direct sum of these modules for Rickard's permutation module $M$, since for every integer $n\ge1$ each stalk of the direct image of $\mathbb{Z}/\ell^n\mathbb{Z}$ under the quotient map is a direct summand of $M/\ell^nM$. The groups $G$ and $G_I$ are normal in $G\times G_I$. Hence the restriction of such a permutation module to $G$ is a direct sum of modules $\mathbb{Z}_\ell[G/H']$ with $p$-groups $H'$. These modules are projective, since $\ell\ne p$, and the restriction to $G_I$ is free. Therefore the terms of the complex are projective over $\mathbb{Z}_\ell G$ and over $\mathbb{Z}_\ell G_I$.

\textup{(ii), (iii)} Let $N$ be a finitely generated projective $\mathbb{Z}_\ell G$-module, and let $N'$ be a $\mathbb{Z}_\ell G$-module that is free of finite rank over $\mathbb{Z}_\ell$. We first show that $(h,h')\mapsto|G|^{-1}\operatorname{Tr}(h'h\mid N)$ is a perfect pairing of $\operatorname{Hom}_{\mathbb{Z}_\ell G}(N,N')$ and $\operatorname{Hom}_{\mathbb{Z}_\ell G}(N',N)$ with values in $\mathbb{Z}_\ell$. If $N=N_1\oplus N_2$, then the pairing for $N$ is the orthogonal sum of the pairings for $N_1$ and $N_2$. As every finitely generated projective module is a direct summand of a free module of finite rank, we may assume that $N=\mathbb{Z}_\ell G$. Then $h$ corresponds to the element $n=h(1)$ of $N'$, and $h'$ to the linear form $\lambda$ on $N'$ with $h'(n')=\sum_{g\in G}\lambda(g^{-1}n')g$. The map $h'h$ is the right multiplication by $h'(n)$, and its trace is $|G|\lambda(n)$. Hence the pairing is $(n,\lambda)\mapsto\lambda(n)$, which is perfect.

In \textup{(ii)} and \textup{(iii)} we may assume that $\mathscr{M}$ is a bounded complex of finitely generated projective modules $N^i$. Every endomorphism of $\mathscr{M}$ is given by an endomorphism $h$ of this complex, and $\operatorname{Tr}(h\mid N^i)\in|G|\,\mathbb{Z}_\ell$ for all $i$ by the assertion on the pairing for $N=N'=N^i$ and $h'=1$. Since $\operatorname{str}(h)$ is the alternating sum of these traces, this proves \textup{(ii)}. Let $i>0$, and let $N$ and $N'$ be modules as in the assertion on the pairing. Then $\operatorname{Ext}^i_{\mathbb{Z}_\ell G}(N',N)=0$, because this holds for $N=\mathbb{Z}_\ell G$ by the isomorphism $\operatorname{Ext}^i_{\mathbb{Z}_\ell G}(N',\mathbb{Z}_\ell G)\cong\operatorname{Ext}^i_{\mathbb{Z}_\ell}(N',\mathbb{Z}_\ell)$. Hence the two complexes in \textup{(iii)} are the complexes of homomorphisms between $\mathscr{M}$ and $\mathscr{M}'$. For a graded endomorphism $h$ of degree $0$ of $\mathscr{M}$ let $\tau(h)=\sum_j(-1)^j\operatorname{Tr}(h\mid N^j)$. If $h$ is an endomorphism of the complex $\mathscr{M}$, then $\tau(h)=\operatorname{str}(h)$. By cyclicity of the trace $\tau$ is zero on the graded commutators with the differential of $\mathscr{M}$. Therefore $(h',h)\mapsto|G|^{-1}\tau(h'h)$ is a map of complexes from the tensor product of the two complexes to $\mathbb{Z}_\ell$. By the assertion on the pairing the terms of degrees $i$ and $-i$ are in perfect duality for every $i$. This gives the isomorphism.
\end{proof}

Eteve~\cite[Lemma~3.5.1]{EteveDisj} proved that the endomorphism complex of the cohomology of a cover of a Deligne--Lusztig variety is self-dual. In~\cite[proof of Theorem~3.5.2]{EteveDisj} the concentration of this complex in degree $0$ is deduced from this duality and the vanishing of its cohomology in all positive degrees. We use the same idea for the homomorphisms between the cohomology of a cover and the cohomology of $X(b\phi)$. In this way we obtain a perfect bilinear form on the endomorphism algebra of the cohomology of $X(b\phi)$ itself.

\begin{proposition}\label{s4:selfdual}
Assume Hypotheses~\textup{\ref{s3:nonext}} and~\textup{\ref{s4:hecke}} with $\Lambda=\mathbb{Z}_\ell$. Let $\mathscr{X}=\mathrm{R}\Gamma_c(X(b\phi),\mathbb{Z}_\ell)$ as in Theorem~\textup{\ref{s4:main}}, and let $\mathscr{E}=\operatorname{End}_{\mathbb{Z}_\ell G}(\mathscr{X})$. Let $|T_b|_\ell$ be the largest power of $\ell$ that divides the order of the group $T_b$ in Definition~\textup{\ref{s3:defXY}}, and let $\operatorname{str}$ be the alternating trace in Lemma~\textup{\ref{s4:perfect}}. Then
\begin{equation}\label{s4:form}
 (h,h')\mapsto\langle h,h'\rangle=|T_b|_\ell\,|G|^{-1}\operatorname{str}(hh')
\end{equation}
is a symmetric perfect $\mathbb{Z}_\ell$-bilinear form on $\mathscr{E}$ with values in $\mathbb{Z}_\ell$.
\end{proposition}

\begin{proof}
Let $T_{\ell'}$ be the largest subgroup of $T_b$ whose order is prime to $\ell$. Then $T_b/T_{\ell'}$ is an $\ell$-group of order $|T_b|_\ell$. Let $R_b$ be the functor~\eqref{s4:Rb} for the empty subset of $S$, and let $\mathscr{Y}=R_b(\mathbb{Z}_\ell[T_b/T_{\ell'}])$. By~\eqref{s4:Rbvalues} we have $\mathscr{X}=R_b(\mathbb{Z}_\ell)$. Let $\iota\colon\mathscr{X}\to\mathscr{Y}$ and $\nu\colon\mathscr{Y}\to\mathscr{X}$ be the images under $R_b$ of the inclusion of the constant functions in $\mathbb{Z}_\ell[T_b/T_{\ell'}]$ and of the map that takes a function to the sum of its values. Then $\nu\iota=|T_b|_\ell$. By Lemma~\ref{s4:perfect}\textup{(i)} the complex $R_b(\mathbb{Z}_\ell[T_b])=\mathrm{R}\Gamma_c(Y(b\phi),\mathbb{Z}_\ell)$ is isomorphic to a bounded complex of finitely generated $\mathbb{Z}_\ell[G\times T_b]$-modules that are projective over $\mathbb{Z}_\ell G$ and over $\mathbb{Z}_\ell T_b$. By~\eqref{s4:Rb} for the trivial module $\mathbb{Z}_\ell$ it follows that $\mathscr{X}$ is isomorphic to a bounded complex of $\mathbb{Z}_\ell G$-modules that are free of finite rank over $\mathbb{Z}_\ell$. As the order of $T_{\ell'}$ is prime to $\ell$, the $\mathbb{Z}_\ell T_b$-module $\mathbb{Z}_\ell[T_b/T_{\ell'}]$ is a direct summand of $\mathbb{Z}_\ell[T_b]$, and therefore $\mathscr{Y}$ is perfect over $\mathbb{Z}_\ell G$.

\emph{Step 1. The complexes $\mathscr{R}=\operatorname{RHom}_{\mathbb{Z}_\ell G}(\mathscr{Y},\mathscr{X})$ and $\mathscr{R}'=\operatorname{RHom}_{\mathbb{Z}_\ell G}(\mathscr{X},\mathscr{Y})$ are concentrated in degree $0$, and their cohomology is free of finite rank over $\mathbb{Z}_\ell$.} Let $\overline{\mathscr{X}}=R_b(\mathbb{F}_\ell)$ and $\overline{\mathscr{Y}}=R_b(\mathbb{F}_\ell[T_b/T_{\ell'}])$ be the reductions of $\mathscr{X}$ and $\mathscr{Y}$ modulo $\ell$, and let $N$ be a finitely generated $\mathbb{F}_\ell[T_b/T_{\ell'}]$-module. Since $T_b/T_{\ell'}$ is an $\ell$-group, all composition factors of $N$ are trivial. The functor $R_b$ takes short exact sequences to distinguished triangles. Hence Theorem~\ref{s4:main}\textup{(i)} for $\Lambda=\mathbb{F}_\ell$ and induction on the dimension of $N$ show that
\begin{equation}\label{s4:negative}
 \operatorname{Hom}_{\mathbb{F}_\ell G}(R_b(N),\overline{\mathscr{X}}[i])=0=\operatorname{Hom}_{\mathbb{F}_\ell G}(\overline{\mathscr{X}},R_b(N)[i])\qquad(i<0).
\end{equation}
The complexes $\mathscr{R}\otimes^{\mathrm{L}}\mathbb{F}_\ell$ and $\mathscr{R}'\otimes^{\mathrm{L}}\mathbb{F}_\ell$ are the cones of the multiplication by $\ell$. By adjunction they are therefore isomorphic to $\operatorname{RHom}_{\mathbb{F}_\ell G}(\overline{\mathscr{Y}},\overline{\mathscr{X}})$ and to $\operatorname{RHom}_{\mathbb{F}_\ell G}(\overline{\mathscr{X}},\overline{\mathscr{Y}})$, and by~\eqref{s4:negative} their cohomology is zero in all negative degrees. Since $\mathscr{Y}$ is perfect, $\mathscr{R}$ is a perfect complex of $\mathbb{Z}_\ell$-modules, and by Lemma~\ref{s4:perfect}\textup{(iii)} its $\mathbb{Z}_\ell$-dual is isomorphic to $\mathscr{R}'$. Hence $\mathrm{H}^i(\mathscr{R}'\otimes^{\mathrm{L}}\mathbb{F}_\ell)$ is dual to $\mathrm{H}^{-i}(\mathscr{R}\otimes^{\mathrm{L}}\mathbb{F}_\ell)$ for all $i$, and both complexes are concentrated in degree $0$. The assertion follows from the universal coefficient theorem and Nakayama's lemma.

\emph{Step 2. The maps $h\mapsto h\nu$ and $h'\mapsto\iota h'$ are isomorphisms from $\mathscr{E}$ onto $\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{Y},\mathscr{X})$ and onto $\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{X},\mathscr{Y})$.} By Theorem~\ref{s4:main}\textup{(i)} the $\mathbb{Z}_\ell$-module $\mathscr{E}$ is free of finite rank. Let $K=\overline{\mathbb{Q}}_\ell$. The complex $\mathscr{Y}\otimes K$ is the direct sum of the complexes $R_b(N)$ for the simple $KT_b$-modules $N$ on which $T_{\ell'}$ acts trivially, and $R_b(K)=\mathscr{X}\otimes K$. By Step~1 the complex $\operatorname{RHom}_{KG}(R_b(N),\mathscr{X}\otimes K)$ is concentrated in degree $0$. Hence the dimension of its cohomology is the scalar product of the virtual characters $\chi_N$ and $\chi_K$ in Lemma~\ref{s4:euler}\textup{(ii)}, which is $0$ if $N$ is nontrivial. Therefore $\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{Y},\mathscr{X})$ and its dual $\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{X},\mathscr{Y})$ have the same rank as $\mathscr{E}$. It is now enough to show that the reductions modulo $\ell$ of the two maps are injective. Let $\overline{\nu}$ and $\overline{\iota}$ be the reductions of $\nu$ and $\iota$. Let $N_1$ be the kernel of the map $\mathbb{F}_\ell[T_b/T_{\ell'}]\to\mathbb{F}_\ell$ that takes a function to the sum of its values. Write $N_2$ for the quotient of $\mathbb{F}_\ell[T_b/T_{\ell'}]$ by the constant functions. Then the cones of $\overline{\nu}$ and $\overline{\iota}$ are $R_b(N_1)[1]$ and $R_b(N_2)$, respectively. By~\eqref{s4:negative} for $i=-1$ the maps $h\mapsto h\overline{\nu}$ and $h'\mapsto\overline{\iota} h'$ are injective on $\operatorname{End}_{\mathbb{F}_\ell G}(\overline{\mathscr{X}})$. By the universal coefficient theorem $\mathscr{E}/\ell\mathscr{E}$ is a subspace of this algebra, and this proves the assertion.

By Steps~1 and~2 and Lemma~\ref{s4:perfect}\textup{(iii)} the numbers
\begin{equation*}
 |G|^{-1}\operatorname{str}(\iota h'\,h\nu)=|G|^{-1}\operatorname{str}(h\,\nu\iota\,h')=|T_b|_\ell\,|G|^{-1}\operatorname{str}(hh')
\end{equation*}
define a perfect bilinear form on $\mathscr{E}$. It is symmetric, since $\operatorname{str}(hh')=\operatorname{str}(h'h)$.
\end{proof}

\begin{example}\label{s4:sltwo}
Let $\mathbf{G}=\mathrm{SL}_2$ with a split Frobenius endomorphism $F$ for $\mathbb{F}_q$ of characteristic $p$, let $G=\mathbf{G}^F$ and let $\ell\ne p$ be a prime with $K=\overline{\mathbb{Q}}_\ell$. For the Coxeter system $(W,S)$ of $\mathbf{G}$ let $\phi$ act trivially on $S=\{s\}$ and let $I=\varnothing$, $b=\mathbf{s}$, $d=2$ and $k=1$. Then the group $C$ of Hypothesis~\ref{s2:setting} is $W$, and the group $T_b$ of Definition~\ref{s3:defXY} is cyclic of order $q+1$. We have $D_{\mathbf{s}}=F$ by Lemma~\ref{s3:points}\textup{(iii)}, and $1$ and $F^*$ form a basis of the algebra $\mathscr{E}$ in Proposition~\ref{s4:selfdual} by Theorem~\ref{s4:main}\textup{(i)} and Proposition~\ref{s4:operators}\textup{(ii)}. The variety $X(b\phi)=X(\varnothing,b\phi)$ is the complement of the $q+1$ rational points in the projective line. Therefore the operator $F^*$ acts as $1$ on $\mathrm{H}_c^1(X(b\phi),K)$, which has dimension $q$, and as $q$ on the line $\mathrm{H}_c^2(X(b\phi),K)$. Hence the alternating trace is $\operatorname{str}((F^*)^j)=q^j-q$ for all $j\in\mathbb{Z}$. The form $(h,h')\mapsto(q+1)|G|^{-1}\operatorname{str}(hh')$ is the product of~\eqref{s4:form} and a unit of $\mathbb{Z}_\ell$. As $|G|=q(q^2-1)$, its matrix in the basis $1$, $F^*$ is diagonal with the entries $-q^{-1}$ and $1$.
\end{example}

\subsection{The cohomology of \texorpdfstring{$X(I,b\phi)$}{X(I,b phi)}}

In this subsection we assume Hypotheses~\ref{s3:nonext} and~\ref{s4:hecke} with $\Lambda=\mathbb{Z}_\ell$, and $\mathscr{X}$, $\mathscr{E}$ and the form $\langle\cdot,\cdot\rangle$ are as in Proposition~\ref{s4:selfdual}. Let $\mathscr{Y}_I=\mathrm{R}\Gamma_c(Y(I,b\phi),\mathbb{Z}_\ell)$. For $m\in G_I$ let $m^*$ be the inverse image under $y\mapsto ym$ on $Y(I,b\phi)$. Thus $m^*$ is the action of $m^{-1}$ on the right module in~\eqref{s4:Rb}. By Lemma~\ref{s3:points}\textup{(iv)} the relation
\begin{equation}\label{s4:normalise}
 D_u^*m^*=(\dot{u}m\dot{u}^{-1})^*D_u^*\qquad(u\in C_{\mathcal{C}}(b\phi),\ m\in G_I)
\end{equation}
holds on $\mathscr{Y}_I$ if $u$ is a ribbon. Since $u\mapsto D_u^*$ and $u\mapsto\dot{u}$ are homomorphisms and $\Pi_I^i$ and $u\Pi_I^i$ are ribbons for large $i$, it holds for all $u\in C_{\mathcal{C}}(b\phi)$.

\begin{lemma}\label{s4:projection}
Assume Hypotheses~\textup{\ref{s3:nonext}} and~\textup{\ref{s4:hecke}} with $\Lambda=\mathbb{Z}_\ell$. Let $\mathscr{X}$, $\mathscr{E}$ and the form $\langle\cdot,\cdot\rangle$ be as in Proposition~\textup{\ref{s4:selfdual}}, let $G_I$, $T_b$ and $U_b$ be the groups in Definition~\textup{\ref{s3:defXY}}, and let $n_0=|G_I:T_bU_b|$. On the $\mathbb{Z}_\ell G_I$-module $\mathbb{Z}_\ell[G_I/T_bU_b]$ let $e_1$ be the endomorphism that takes a function $f$ to the constant function with value $\sum_{x\in G_I/T_bU_b}f(x)$. For the functor $R_b$ in~\eqref{s4:Rb} let $e=R_b(e_1)$ be the endomorphism of $\mathscr{X}$ given by~\eqref{s4:Rbvalues}, and let $\mathscr{E}_0$ be the submodule of $\mathscr{E}$ with the basis $\theta_{\mathbf{a}}$, $a\in C_{W_I}(c)$, in Theorem~\textup{\ref{s4:main}}. Let $K=\overline{\mathbb{Q}}_\ell$. For $u\in C_{\mathcal{C}}(b\phi)$ let $D_u^*$ denote both the automorphism of $\mathscr{X}\otimes K$ and that of $\mathrm{R}\Gamma_c(X(I,b\phi),K)$ in Proposition~\textup{\ref{s3:action}(i)}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The inverse image under the map $X(b\phi)\to X(I,b\phi)$ in~\eqref{s3:chain} is an isomorphism from $\mathrm{R}\Gamma_c(X(I,b\phi),K)$ onto a direct summand of $\mathscr{X}\otimes K$, and the operator $n_0^{-1}e$ on $\mathscr{X}\otimes K$ is a projection onto this summand. This operator commutes with $D_u^*$ for all $u\in C_{\mathcal{C}}(b\phi)$, and under this isomorphism the restriction of $D_u^*$ to this summand corresponds to the operator $D_u^*$ on $\mathrm{R}\Gamma_c(X(I,b\phi),K)$.
\item The elements $1$ and $e$ of $\mathscr{E}$ belong to $\mathscr{E}_0$, and $\langle e,1\rangle$ is a unit of $\mathbb{Z}_\ell$. For every $h\in\mathscr{E}_0$ there is a number $r\in\mathbb{Z}_\ell$ with $he=eh=re$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} We have $R_b(K[G_I])=\mathscr{Y}_I\otimes K$, and the functor $R_b$ takes the inclusions $K\subseteq K[G_I/T_bU_b]\subseteq K[G_I]$ to the inverse images under the maps~\eqref{s3:chain}. For $m,g\in G_I$ the inverse image under right translation by $m$ takes the characteristic function of $\{g\}$ to that of $\{gm^{-1}\}$. Thus $R_b$ takes this inverse image to $m^*$. On $K[G_I]$ the mean of these inverse images is the projection onto the constant functions, and its restriction to $K[G_I/T_bU_b]$ is $n_0^{-1}e_1$. Therefore $n_0^{-1}e$ is the restriction to $\mathscr{X}\otimes K$ of the operator $|G_I|^{-1}\sum_{m\in G_I}m^*$ on $\mathscr{Y}_I\otimes K$. By Lemma~\ref{s3:torsor}\textup{(i)} this operator is the projection onto $\mathrm{R}\Gamma_c(X(I,b\phi),K)$, and by~\eqref{s4:normalise} it commutes with $D_u^*$. By Proposition~\ref{s3:action}\textup{(i)} the operators $D_u^*$ on $\mathscr{X}\otimes K$ and on $\mathrm{R}\Gamma_c(X(I,b\phi),K)$ are the restrictions of the operator $D_u^*$ on $\mathscr{Y}_I\otimes K$. This proves \textup{(i)}.

\textup{(ii)} Let $\mathscr{E}_I$ be the algebra of endomorphisms of the $\mathbb{Z}_\ell G_I$-module $\mathbb{Z}_\ell[G_I/T_bU_b]$. By~\eqref{s4:Rbvalues} the functor $R_b$ defines a homomorphism of algebras from $\mathscr{E}_I$ to $\mathscr{E}$, and its image is contained in $\mathscr{E}_0$ by Theorem~\ref{s4:main}\textup{(ii)}. Hence $1$ and $e$ belong to $\mathscr{E}_0$. Let $P$ be the Euler characteristic of $X(I,b\phi)$. By \textup{(i)} we have
\begin{equation}\label{s4:unit}
 \langle e,1\rangle=|T_b|_\ell\,|G|^{-1}n_0P=\frac{|T_b|_\ell}{|T_b|\,|U_b|}\cdot\frac{|G_I|\,P}{|G|} .
\end{equation}
This is a unit of $\mathbb{Z}_\ell$ by Lemma~\ref{s4:euler}\textup{(i)}, since $U_b$ is a $p$-group. The form has values in $\mathbb{Z}_\ell$. It follows that $e$ is not divisible by $\ell$ in the free $\mathbb{Z}_\ell$-module $\mathscr{E}$, and $Ke\cap\mathscr{E}=\mathbb{Z}_\ell e$.

We show that $R_b(\mathscr{E}_I\otimes K)=\mathscr{E}_0\otimes K$. By Lemma~\ref{s4:levigroup} the endomorphism $F_I$ acts on $W_I$ as conjugation by $c$. By the Bruhat decomposition~\cite[Proposition~4.4.1(ii)]{DM20} the number of double cosets of $T_bU_b$ in $G_I$ is $|C_{W_I}(c)|$. This number is the dimension of $\mathscr{E}_I\otimes K$ and of $\mathscr{E}_0\otimes K$. Hence it is enough to show that $R_b$ is injective on $\mathscr{E}_I\otimes K$. The kernel of $R_b$ is an ideal of this semisimple algebra. If it is not zero, then it contains a projection onto a simple submodule $N$ of $K[G_I/T_bU_b]$, and $R_b(N)=0$. This contradicts Lemma~\ref{s4:euler}\textup{(i)}.

The elements of $K[G_I/T_bU_b]$ that are fixed by $G_I$ are the constant functions, and the $G_I$-invariant linear forms on $K[G_I/T_bU_b]$ are the multiples of the sum of the values. Let $h\in\mathscr{E}_0$. Since $R_b(\mathscr{E}_I\otimes K)=\mathscr{E}_0\otimes K$, there is an element $h'\in\mathscr{E}_I\otimes K$ with $R_b(h')=h$. Thus $h'e_1=re_1$ and $e_1h'=r'e_1$ for some $r,r'\in K$. As $e_1h'e_1=n_0re_1=n_0r'e_1$, we have $r=r'$. Applying $R_b$ gives $he=eh=re$. Since $h,e\in\mathscr{E}$, we have $re\in Ke\cap\mathscr{E}=\mathbb{Z}_\ell e$.
\end{proof}

Let $\mathscr{E}$, $\mathscr{E}_0$, $e$ and $n_0$ be as in Lemma~\ref{s4:projection}. By Theorem~\ref{s4:main}\textup{(i)} and Proposition~\ref{s4:operators}\textup{(ii)} we have
\begin{equation}\label{s4:direct}
 \mathscr{E}=\bigoplus_{z\in C}\mathscr{E}_0\,(D_{u_z}^*)^{\varepsilon'}\qquad(\varepsilon'\in\{1,-1\}).
\end{equation}

\begin{theorem}\label{s4:disjoint}
Assume Hypothesis~\textup{\ref{s3:nonext}}. For a prime $\ell\ne p$ let $K=\overline{\mathbb{Q}}_\ell$. Let $G$ act by conjugation on the variety $X=X(I,b\phi)$ of Definition~\textup{\ref{s3:defXY}}. For $u\in C_{\mathcal{C}}(b\phi)$ let $D_u^*$ be the operator on $\mathrm{H}_c^*(X,K)$ in Proposition~\textup{\ref{s3:action}}, and for $z\in C$ let $u_z\in C_{\mathcal{C}}(b\phi)$ be the element in Proposition~\textup{\ref{s2:straight}(ii)}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For distinct integers $i$ and $i'$ the $KG$-modules $\mathrm{H}_c^i(X,K)$ and $\mathrm{H}_c^{i'}(X,K)$ have no common constituent.
\item The operators $D_{u_z}^*$ with $z\in C$ form a basis of the $K$-algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X,K))$. In particular this algebra is spanned by the operators $D_u^*$ with $u\in C_{\mathcal{C}}(b\phi)$, and its dimension is $|C|$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(i)} By Lemma~\ref{s4:projection}\textup{(i)} the complex $\mathrm{R}\Gamma_c(X,K)$ is a direct summand of $\mathscr{X}\otimes K$. Since $\mathscr{X}$ is isomorphic to a bounded above complex of finitely generated projective $\mathbb{Z}_\ell G$-modules and $K$ is flat over $\mathbb{Z}_\ell$, we have $\operatorname{Hom}_{KG}(\mathscr{X}\otimes K,(\mathscr{X}\otimes K)[i])=\operatorname{Hom}_{\mathbb{Z}_\ell G}(\mathscr{X},\mathscr{X}[i])\otimes K$ for all $i$. For $i<0$ this space is zero by Theorem~\ref{s4:main}\textup{(i)}. Therefore $\mathrm{R}\Gamma_c(X,K)$ has no nonzero endomorphisms of negative degree. Since $KG$ is semisimple, we have $\operatorname{Hom}_{KG}(\mathrm{H}_c^i(X,K),\mathrm{H}_c^{i'}(X,K))=0$ for $i'<i$. Hence no two distinct degrees have a common constituent.

\textup{(ii)} By \textup{(i)} the algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X,K))$ is the endomorphism algebra of the complex $\mathrm{R}\Gamma_c(X,K)$. By Lemma~\ref{s4:projection}\textup{(i)} it is isomorphic to $e(\mathscr{E}\otimes K)e$. By~\eqref{s4:direct} and Lemma~\ref{s4:projection} we have
\begin{equation*}
 e(\mathscr{E}\otimes K)e=\sum_{z\in C}e(\mathscr{E}_0\otimes K)e\,D_{u_z}^*=\bigoplus_{z\in C}K\,e\,D_{u_z}^* .
\end{equation*}
The sum is direct and its terms are not zero, since $e$ is a nonzero element of $\mathscr{E}_0$. On $\mathrm{H}_c^*(X,K)$ the operator $eD_{u_z}^*$ is equal to $n_0D_{u_z}^*$, and this proves \textup{(ii)}.
\end{proof}

\begin{remark}
Assertion~\textup{(i)} of Theorem~\ref{s4:disjoint} does not follow from the two conditions on $V$ in Theorem~\ref{s2:nonextthm}\textup{(iii)} alone. Assume Hypothesis~\ref{s3:group} with $\mathbf{G}=\mathrm{GL}_3$ and with $F$ a split Frobenius endomorphism. Let $K=\overline{\mathbb{Q}}_\ell$ for a prime $\ell\ne p$. For the corresponding Coxeter system $(W,S)$ with $\phi$ acting trivially on $S$ let $\zeta=-1$, $I=\varnothing$, $b=\mathbf{s}$ and $c=s\phi$ with $s\in S$. Let $d,k\ge1$ be integers with $\exp(2\pi ik/d)=\zeta$. Then $2k/d$ is an odd integer, and therefore $l(\mathbf{s}^d)=d\le2k<6k=l(\boldsymbol{\pi}^k)$. Hence $b\phi$ is not $(d,2k)$-periodic at $I$, and Hypothesis~\ref{s3:nonext} does not hold. As $-1\notin W$ and no root is orthogonal to $\alpha_s$, the line $V=\ker(c-\zeta)=\mathbb{C}\alpha_s$ in the plane $E$ is maximal, and $C_W(V)=1=W_I$. The fibres of the natural map $\mathcal{B}\to\mathbf{G}/\mathbf{P}$ with $\mathbf{P}=\mathbf{P}_{\{s\}}$ are projective lines. By~\eqref{s3:explicit} the variety $X(\mathbf{s}\phi)$ is the complement of $G/\mathbf{B}^F$ in the inverse image of $G/\mathbf{P}^F$. Therefore $\mathrm{H}_c^2(X(\mathbf{s}\phi),K)$ has the character $\operatorname{Ind}_{\mathbf{P}^F}^G(1)$, and $\mathrm{H}_c^1(X(\mathbf{s}\phi),K)$ has the character $\operatorname{Ind}_{\mathbf{B}^F}^G(1)-\operatorname{Ind}_{\mathbf{P}^F}^G(1)$. By the Bruhat decomposition $\mathbf{B}^F$ has three orbits on $G/\mathbf{P}^F$, and $\mathbf{P}^F$ has two. Hence the two characters have the scalar product $3-2=1$ and a common constituent.
\end{remark}

\begin{theorem}\label{s4:gram}
Assume Hypothesis~\textup{\ref{s3:nonext}}. Let $P$ and $t$ be as in Definition~\textup{\ref{s3:deft}}, and for $z\in C$ let $u_z\in C_{\mathcal{C}}(b\phi)$ be the element in Proposition~\textup{\ref{s2:straight}(ii)}. Then $P\ne0$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $t(u)\in\mathbb{Z}[1/p]$ for all $u\in C_{\mathcal{C}}(b\phi)$.
\item The matrix $\bigl(t(u_zu_{z'}^{-1})\bigr)_{z,z'\in C}$ is invertible over $\mathbb{Z}[1/p]$.
\item Let $\mathbf{L}_I$ be the standard Levi subgroup of type $I$, let $\mathbf{Z}$ be its connected centre and let $F_I$ be as in Definition~\textup{\ref{s3:defXY}}. For $u\in C_{\mathcal{C}}(b\phi)$ let $z=\overline{u}$ be its image in $W$, and let $n$ be the order of the group $\{m_1\,z(m_1)^{-1}\mid m_1\in\mathbf{Z}^{F_I}\}$, where $W$ acts on $\mathbf{T}$ by conjugation. Then $t(u)\in n\,\mathbb{Z}[1/p]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\ell\ne p$ be a prime. We first show the corresponding assertions with $\mathbb{Z}_\ell$ in place of $\mathbb{Z}[1/p]$. By Lemma~\ref{s4:euler}\textup{(i)} we have $P\ne0$, and $|G_I||G|^{-1}P$ is a unit of $\mathbb{Z}_\ell$. Hypothesis~\ref{s4:hecke} holds with $\Lambda=\mathbb{Z}_\ell$, and we use the notation of Lemma~\ref{s4:projection} and~\eqref{s4:normalise}. Thus $\mathscr{Y}_I=\mathrm{R}\Gamma_c(Y(I,b\phi),\mathbb{Z}_\ell)$, and $m^*$ denotes inverse image under $y\mapsto ym$ for $m\in G_I$.

\textup{(i), (iii)} Let $u\in C_{\mathcal{C}}(b\phi)$. The inverse image under the torsor in Lemma~\ref{s3:torsor}\textup{(i)} is an isomorphism from $\mathrm{H}_c^*(X(I,b\phi),K)$ onto the space of fixed points of $G_I$ on the cohomology of $\mathscr{Y}_I\otimes K$. By Proposition~\ref{s3:action}\textup{(i)} it intertwines the two actions of $C_{\mathcal{C}}(b\phi)$. Hence
\begin{equation}\label{s4:mean}
 P\,t(u)=|G_I|^{-1}\sum_{m\in G_I}\operatorname{str}(m^*D_u^*).
\end{equation}
By Lemma~\ref{s4:perfect}\textup{(i)} and \textup{(ii)} all summands belong to $|G|\,\mathbb{Z}_\ell$. This proves \textup{(i)}. Now let $m_1\in\mathbf{Z}^{F_I}$ and $m\in G_I$. The element $\dot{u}$ normalises $\mathbf{L}_I$ and $G_I$, and therefore $z(m_1)=\dot{u}m_1\dot{u}^{-1}$ also belongs to $\mathbf{Z}^{F_I}$. As $m_1$ and $z(m_1)$ are central in $G_I$, we obtain from~\eqref{s4:normalise}
\begin{equation*}
 m_1^*(m^*D_u^*)(m_1^*)^{-1}=\bigl(m\,m_1\,z(m_1)^{-1}\bigr)^*D_u^* .
\end{equation*}
Hence the function $m\mapsto\operatorname{str}(m^*D_u^*)$ is constant on the cosets of the subgroup $\{m_1\,z(m_1)^{-1}\mid m_1\in\mathbf{Z}^{F_I}\}$ of $G_I$. The sum in~\eqref{s4:mean} belongs to $n|G|\,\mathbb{Z}_\ell$, and this proves \textup{(iii)}.

\textup{(ii)} By Lemma~\ref{s4:projection} the element $e$ commutes with $\mathscr{E}_0$ and, after extension of scalars to $K$, with the operators $D_{u_z}^*$. Since $\mathscr{E}$ is free over $\mathbb{Z}_\ell$ by Theorem~\ref{s4:main}\textup{(i)}, we have $eD_{u_z}^*=D_{u_z}^*e$ in $\mathscr{E}$ for every $z\in C$. Hence $e$ is central in $\mathscr{E}$ by~\eqref{s4:direct}, and $(h,h')\mapsto\langle h,eh'\rangle=\langle eh,h'\rangle$ is a symmetric bilinear form on $\mathscr{E}$. By Proposition~\ref{s4:selfdual} the radical of its reduction modulo $\ell$ is the kernel of the multiplication by $e$ on $\mathscr{E}/\ell\mathscr{E}$. By Lemma~\ref{s4:projection}\textup{(ii)} we have $e\mathscr{E}_0=\mathbb{Z}_\ell e$, and $e\notin\ell\mathscr{E}_0$, since $\langle e,1\rangle$ is a unit of $\mathbb{Z}_\ell$. For $\varepsilon'\in\{1,-1\}$ it follows from~\eqref{s4:direct} that the images of the elements $e(D_{u_z}^*)^{\varepsilon'}$ with $z\in C$ form a basis of $e(\mathscr{E}/\ell\mathscr{E})$. Hence the images of the elements $(D_{u_z}^*)^{\varepsilon'}$ form a basis of the quotient of $\mathscr{E}/\ell\mathscr{E}$ by the radical. The reduction modulo $\ell$ of the matrix with entries
\begin{equation*}
 \bigl\langle D_{u_z}^*,e(D_{u_{z'}}^*)^{-1}\bigr\rangle=|T_b|_\ell\,|G|^{-1}\operatorname{str}\bigl(e\,D_{u_zu_{z'}^{-1}}^*\bigr)=\langle e,1\rangle\,t(u_zu_{z'}^{-1})
\end{equation*}
is the matrix of the induced nondegenerate form on this quotient, with the basis for $\varepsilon'=1$ in the first variable and the basis for $\varepsilon'=-1$ in the second. Hence the matrix with these entries is invertible over $\mathbb{Z}_\ell$. The last equation holds by Lemma~\ref{s4:projection}\textup{(i)} and~\eqref{s4:unit}. As $\langle e,1\rangle$ is a unit of $\mathbb{Z}_\ell$, this proves \textup{(ii)}.

It remains to replace the rings $\mathbb{Z}_\ell$ by $\mathbb{Z}[1/p]$. By Lemma~\ref{s3:traces} the numbers $t(u)$ are rational and do not depend on $\ell$. A rational number that belongs to $n\,\mathbb{Z}_\ell$ for all primes $\ell\ne p$ belongs to $n\,\mathbb{Z}[1/p]$, and a rational number that is a unit of $\mathbb{Z}_\ell$ for all primes $\ell\ne p$ is a unit of $\mathbb{Z}[1/p]$. We apply the second fact to the determinant of the matrix in \textup{(ii)}.
\end{proof}

\section{The cyclotomic Hecke algebra and its trace}\label{s5:section}

In this section we prove Theorem~\ref{thm:end}. Throughout this section and Section~\ref{s6:section} let $\overline{\mathbb{Q}}$ be the algebraic closure of $\mathbb{Q}$ in $\mathbb{C}$, and let $y$ be an indeterminate. For a suitable integer $a\geq1$ we use primes $r$ such that $q^{r/a}\equiv q^{1/a}$ modulo a prime ideal over $r$. In Section~\ref{s5:relsec} we prove relations of the form~\eqref{s1:relations} for $F^r$ and $b^{(r)}$, where $r$ runs over infinitely many such primes. In Section~\ref{s5:formsec} we show that on an infinite subset of these primes the values $t_r(u)$ in Definition~\ref{s3:deft} are given, for each $u\in B(C)$, by a single Laurent polynomial in $q^{r/a}$. We compare the resulting trace with the canonical symmetrising trace. In Section~\ref{s5:mainsec} we deduce the theorem for $F$ by Lemma~\ref{s3:congruence}.

\begin{hypothesis}\label{s5:setting}
Assume Hypothesis~\ref{s3:nonext}, and let $\Pi_I$ and $l\colon B\to\mathbb{Z}$ be as in Section~\ref{s2:ribbons}. Write $\Pi=\Pi_I$ and $N=l(\Pi)$. Let $\ell\neq p$ be a prime, and let $K=\overline{\mathbb{Q}}_\ell$ with a fixed embedding of $\overline{\mathbb{Q}}$ in $K$. For a variety $Z$ we write $\mathrm{H}_c^*(Z)$ for the space $\mathrm{H}_c^*(Z,K)$ of Section~\ref{s3:passage}. Let $X=X(I,b\phi)$. We regard $C_{\mathcal{C}}(b\phi)$ as the braid group $B(C)$ by means of the isomorphism of Theorem~\ref{s2:conjthm}(ii) for the point $(x,f_x)$ with $f_x$ as in Definition~\ref{s2:coverings}. For $u\in B(C)$ let $\overline{u}\in C$ be its image in $W$. For $z\in C$ let $u_z\in B(C)$ be the element of Proposition~\ref{s2:straight}(ii), and for a reflecting hyperplane $H$ of $C$ in $V$ let $e_H$ be the order of its pointwise stabiliser in $C$. Let $P$, $t$, $G_r$, $X_r$, $P_r$ and $t_r$ be as in Definition~\ref{s3:deft}, where $r$ runs over the integers $r\geq1$ with $r\equiv1\pmod{d\delta}$. We let $B(C)$ act on $\mathrm{H}_c^*(X)$ and $\mathrm{H}_c^*(X_r)$ by the operators $D_u^*$ of Proposition~\ref{s3:action}(i) for $F$ and $b\phi$ and for $F^r$ and $b^{(r)}\phi$, respectively.
\end{hypothesis}

Under this hypothesis we have $P\neq0$ by Lemma~\ref{s4:euler}(i) and $d\,l(b)=kN$ by~\eqref{s3:length}. Let $r\geq1$ be an integer with $r\equiv1\pmod{d\delta}$. As shown before Definition~\ref{s3:deft}, Hypothesis~\ref{s3:periodic} holds with $F^r$, $q^r$, $b^{(r)}$ and $kr$ in place of $F$, $q$, $b$ and $k$. We have $\overline{b^{(r)}}\phi=c$ and $\zeta^r=\zeta$, since $\overline{\Pi_I}=1$ and $r\equiv1\pmod{d}$. Thus $b^{(r)}\phi$ is non-extendable by Theorem~\ref{s2:nonextthm}. By~\eqref{s2:star} and~\eqref{s2:fulltwist} we have
\begin{equation*}
 R_{-r\vartheta}(b^{(r)}\phi)_*=R_{-\vartheta}(b\phi)_*=T ,
\end{equation*}
since $b^{(r)}=\Pi_I^{k(r-1)/d}b$. Thus $T$ fixes $(x,f_x)$, and $b^{(r)}\phi$ is the rotation through $r\vartheta$ at $x$. Hence Hypothesis~\ref{s5:setting} holds with these replacements. Since $V$, $T$ and $(x,f_x)$ are the same as for $b\phi$, the groups $C$ and $B(C)$, the isomorphism in Theorem~\ref{s2:conjthm}(ii), the braid reflections and the elements $u_z$ are unchanged. By Lemma~\ref{s4:euler}(i) we have $P_r\neq0$.

\subsection{Degrees of unipotent characters and eigenvalues of Frobenius}

\begin{definition}\label{s5:degdef}
Assume Hypothesis~\ref{s3:group}. Let $y$ be an indeterminate, let $|\mathbf{G}|(y)$ be the order polynomial of the complete root datum of $\mathbf{G}$ and $F$ in~\cite[Definition~1.6.10 and Example~1.6.11]{GM20}, and let $N_0$ be the number of positive roots of $\mathbf{G}$. For $w\in W$ let $\mathbf{T}_w$ be an $F$-stable maximal torus of type $w$ with respect to $\mathbf{T}$, let $R_w=R_{\mathbf{T}_w}^{\mathbf{G}}(1)$ be its Deligne--Lusztig character, and let
\begin{equation*}
 \operatorname{Deg}_w(y)=\frac{(-1)^{l(w)}\,y^{-N_0}\,|\mathbf{G}|(y)}{\det\bigl(y-w\phi\mid X_*(\mathbf{T})\otimes\mathbb{R}\bigr)} .
\end{equation*}
The \emph{degree polynomial} of a unipotent character $\rho$ of $G$ is
\begin{equation*}
 \operatorname{Deg}_\rho(y)=\frac{1}{|W|}\sum_{w\in W}\langle\rho,R_w\rangle\operatorname{Deg}_w(y).
\end{equation*}
Let $a_\rho$ be the order of vanishing of $\operatorname{Deg}_\rho$ at $0$, and let $A_\rho$ be its degree.
\end{definition}

This is the degree polynomial in~\cite[Definition~2.3.25]{GM20}. The sum there runs over the characters $\theta$ of all groups $\mathbf{T}_w^F$, and by~\cite[Theorem~2.3.2]{GM20} the terms with $\theta\neq1$ are zero if $\rho$ is unipotent. The operators $w\phi$ are replaced there by their transposes on $X^*(\mathbf{T})\otimes\mathbb{R}$, which have the same characteristic polynomials. In particular $\operatorname{Deg}_\rho$ is a nonzero polynomial with real coefficients. The function $|\mathbf{G}|(y)$ depends only on $N_0$ and on the action of $W$ and $\phi$ on $X_*(\mathbf{T})\otimes\mathbb{R}$. If $r\geq1$ is an integer with $r\equiv1\pmod{\delta}$, then $F^r$ acts on this space as $q^r\phi$. Therefore the functions $\operatorname{Deg}_w$ are the same for $F^r$ as for $F$.

\begin{lemma}\label{s5:degrees}
Assume Hypothesis~\textup{\ref{s3:group}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\rho$ be a unipotent character of $G$, and let $\operatorname{Deg}_\rho$ be its degree polynomial in Definition~\textup{\ref{s5:degdef}}. Then $\operatorname{Deg}_\rho(q)=\rho(1)$.
\item There is a finite subset of $\overline{\mathbb{Q}}[y]$ that contains the degree polynomials of all unipotent characters of the groups $\mathbf{G}^{F^r}$ for all integers $r\geq1$ with $r\equiv1\pmod{\delta}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) holds by~\cite[Definition~2.3.25]{GM20}. By~\cite[Corollary~9.3.2]{DM20} we have $\langle R_w,R_w\rangle\leq|W|$, and therefore $|\langle\rho,R_w\rangle|\leq|W|$ for all $w\in W$. The operators $w\phi$ have finite order, and thus $\operatorname{Deg}_w\in\overline{\mathbb{Q}}(y)$ by the definition of $|\mathbf{G}|(y)$. Since the functions $\operatorname{Deg}_w$ are the same for all $F^r$ with $r\equiv1\pmod{\delta}$, the degree polynomials in~(ii) are of the form $|W|^{-1}\sum_wn_w\operatorname{Deg}_w$ with integers $n_w$ such that $|n_w|\leq|W|$. This proves~(ii).
\end{proof}

The formula in part~\textup{(ii)} of the next lemma is due to Digne and Michel~\cite[Corollary~9.5]{DM14}, under the assumption that the conjectures in~\cite[Conjectures~9.1]{DM14} hold. It was deduced there from a formula for the numbers $|X^{gF^{\delta n}}|$ with $X=X(I,b\phi)$, $g\in G$ and $n\geq1$, see~\cite[Proposition~9.4]{DM14}. The proof of the fixed point formula uses the description of Shintani descent in~\cite[III, Th\'eor\`eme~2.3(ii)]{DM85}. Digne and Michel~\cite[p.~67]{DM85} expressly exclude the Suzuki and Ree groups. Our proof applies to all $F$, and it uses Theorem~\ref{s4:disjoint} in place of the conjectures. As in the proof of~\cite[III, Th\'eor\`eme~2.3]{DM85}, we compare the numbers of fixed points for infinitely many $n$ by means of algebraic integers that are bounded independently of $n$.

\begin{lemma}\label{s5:eigen}
Assume Hypothesis~\textup{\ref{s5:setting}}, and let $\rho$ be an irreducible constituent of the character of $G$ on $\mathrm{H}_c^*(X)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The character $\rho$ is unipotent, and it occurs in $\mathrm{H}_c^i(X,K)$ for exactly one $i$.
\item The operator $(F^\delta)^*$ acts on the $\rho$-isotypic part of $\mathrm{H}_c^*(X)$ as a scalar, which is the product of a root of unity and $q^{\delta(k/d)(N-a_\rho-A_\rho)}$ with $a_\rho$ and $A_\rho$ as in Definition~\textup{\ref{s5:degdef}}. Moreover $a_\rho+A_\rho\leq N$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Theorem~\ref{s4:disjoint} the character $\rho$ occurs in exactly one degree $i(\rho)$, and the operators $D_u^*$ with $u\in B(C)$ span the algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X))$. The operator $(F^\delta)^*$ commutes with $G$, since $F$ fixes the elements of $G$, and with all $D_u^*$ by Proposition~\ref{s3:action}(i). It therefore lies in the centre of this algebra and acts on the $\rho$-isotypic part as a scalar $\alpha_\rho$. Let $m(\rho)$ be the multiplicity of $\rho$ in $\mathrm{H}_c^*(X)$.

Let $g\in G$, and let $n\geq1$ be an integer. Since $g$ commutes with $F^\delta$, we have $(g^{-1}F^{\delta n})^{|g|}=(F^{\delta n})^{|g|}$, where $|g|$ is the order of $g$. Thus $g^{-1}F^{\delta n}$ is a Frobenius endomorphism of $X$ by~\cite[Proposition~4.1.11(ii), (iv)]{DM20}. By the convention in Section~\ref{s3:operators} the inverse image under $g^{-1}$ acts as $g$. By the Lefschetz trace formula the number of fixed points of $g^{-1}F^{\delta n}$ is the alternating trace of $g(F^{\delta n})^*$ on $\mathrm{H}_c^*(X)$. Hence
\begin{equation}\label{s5:points}
 |X^{g^{-1}F^{\delta n}}|=\sum_{\rho'}(-1)^{i(\rho')}m(\rho')\,\alpha_{\rho'}^{\,n}\,\rho'(g),
\end{equation}
where $\rho'$ runs over the irreducible constituents of the character of $G$ on $\mathrm{H}_c^*(X)$, and $i(\rho')$, $m(\rho')$ and $\alpha_{\rho'}$ are defined as for $\rho$. For $n=j!$ with $j$ sufficiently large we compare~\eqref{s5:points} with a second expression for the number of fixed points, a sum of terms $q^{\delta ns_\kappa}c_\kappa(g)$. Both the exponents $s_\kappa\in\mathbb{Q}$ and the linear combinations $c_\kappa$ of Deligne--Lusztig characters are independent of $n$.

Let $N_0$ and $R_w$ with $w\in W$ be as in Definition~\ref{s5:degdef}. Let $w_0$ and $w_I$ be the longest elements of $W$ and $W_I$, respectively. Then $N_0=l(w_0)$. Let $\mathscr{H}_W$ be the Hecke algebra of $W$ over $\mathbb{Q}(y)$ with the basis $T_w$, $w\in W$, and the relations $(T_s+1)(T_s-y)=0$ for $s\in S$.

\emph{Step 1. The eigenvalues of $T_{w_0}^2$ on the simple modules of $\mathscr{H}_W$ are powers $y^\kappa$ with integers $\kappa$, and the projections $E_\kappa$ onto the eigenspaces can be specialised at $y=1$.} For $v\in B^+$ let $T_v$ be the corresponding product of the elements $T_s$. Then $T_{\boldsymbol{\pi}}=T_{w_0}^2$, and this element is central. The structure constants of the basis $(T_w)$ are polynomials in $y$. Hence elements of $\mathscr{H}_W$ whose coefficients are defined at a rational number $y_1\geq1$ can be specialised at $y=y_1$. For $y_1=1$ we obtain elements of the group algebra $\mathbb{Q}W$, and $T_v$ becomes $\overline{v}$.

Let $\chi_W\in\operatorname{Irr}(W)$, and let $\chi_{W,y}$ be the irreducible character of $\mathscr{H}_W$ over an algebraic closure of $\mathbb{Q}(y)$ that corresponds to $\chi_W$ under the specialisation at $y=1$. We denote by $a_{\chi_W}$ and $A_{\chi_W}$ the order of vanishing at $0$ and the degree of the generic degree of $\chi_W$. Let $\kappa_{\chi_W}=2N_0-a_{\chi_W}-A_{\chi_W}$. By the formula of Lusztig~\cite[(5.12.2)]{Lusztig84} for $T_{\mathbf{w}_0}$, the element $T_{\boldsymbol{\pi}}$ acts on a simple module with the character $\chi_{W,y}$ as the scalar $y^{\kappa_{\chi_W}}$. Since $0\leq a_{\chi_W}\leq A_{\chi_W}\leq N_0$ by~\cite[Remark~4.1.21]{GM20}, we have $0\leq\kappa_{\chi_W}\leq2N_0$. For an integer $\kappa$ with $0\leq\kappa\leq2N_0$ let
\begin{equation*}
 E_\kappa=\prod_{\kappa'\ne\kappa}\frac{T_{\boldsymbol{\pi}}-y^{\kappa'}}{y^\kappa-y^{\kappa'}},
\end{equation*}
where $\kappa'$ runs over the other integers with $0\leq\kappa'\leq2N_0$. This element acts on a simple module with the character $\chi_{W,y}$ as $1$ if $\kappa_{\chi_W}=\kappa$ and as $0$ otherwise. As $\mathscr{H}_W$ is semisimple over an algebraic closure of $\mathbb{Q}(y)$, the elements $E_\kappa$ are central idempotents with sum $1$, and $T_{\boldsymbol{\pi}}E_\kappa=y^\kappa E_\kappa$. Their coefficients are defined at all rational numbers $y_1>1$. At $y=1$ the element $T_{\boldsymbol{\pi}}$ becomes $w_0^2=1$. Hence the coefficients of $T_{\boldsymbol{\pi}}-y^{\kappa'}$ are divisible by $y-1$ in $\mathbb{Q}[y]$. The value of $(y^\kappa-y^{\kappa'})/(y-1)$ at $y=1$ is $\kappa-\kappa'\ne0$. Therefore the coefficients of $E_\kappa$ are also defined at $y=1$, and the specialisation $E_\kappa(1)$ is a central idempotent of $\mathbb{Q}W$. As $\chi_{W,y}$ specialises to $\chi_W$, the element $E_\kappa(1)$ acts on a module with the character $\chi_W$ as $1$ if $\kappa_{\chi_W}=\kappa$ and as $0$ otherwise.

\emph{Step 2. Let $n=j!$ with $j\geq d$, let $Q=q^{\delta n}$, and let $s_\kappa=(k/d)(\kappa-2l(w_I))$ for $0\leq\kappa\leq2N_0$. Then for each $g\in G$ there are integers $c_{\kappa,n}(g)$ such that}
\begin{equation}\label{s5:powers}
 |X^{g^{-1}F^{\delta n}}|=\sum_{\kappa}Q^{s_\kappa}c_{\kappa,n}(g),\qquad|c_{\kappa,n}(g)|^2\leq|C_G(g)|\,|W| .
\end{equation}
Let $\Gamma=\mathbf{G}^{F^{\delta n}}$, and let $M$ be the permutation module of $\Gamma$ over $\mathbb{Q}$ on $\mathcal{B}^{F^{\delta n}}$. Since $F^{\delta n}$ is a split Frobenius endomorphism for $\mathbb{F}_Q$, the specialisation of $\mathscr{H}_W$ at $y=Q$ is the algebra $\operatorname{End}_{\mathbb{Q}\Gamma}(M)$, where $T_w$ takes $\mathbf{B}'$ to the sum of all $\mathbf{B}''$ with $(\mathbf{B}'',\mathbf{B}')\in\mathcal{O}_w$ for the orbit $\mathcal{O}_w$ of Hypothesis~\ref{s4:hecke}. We write $T_w$, $T_v$ and $E_\kappa$ also for the corresponding operators on $M$. The isogeny $F$ permutes $\mathcal{B}^{F^{\delta n}}$, and on $M$ we have $FT_wF^{-1}=T_{\phi(w)}$ for $w\in W$. For $J\subseteq S$ let
\begin{equation*}
 e_J=\Bigl(\sum_{w\in W_J}y^{l(w)}\Bigr)^{-1}\sum_{w\in W_J}T_w .
\end{equation*}
This is an idempotent of $\mathscr{H}_W$, and its coefficients are defined at all rational numbers $y_1\geq1$. The space $e_IM$ is isomorphic to the permutation module on $(\mathbf{G}/\mathbf{P}_I)^{F^{\delta n}}$. Since $b$ is a ribbon, we have $T_be_{\phi(I)}=e_IT_b$. Hence $T_bF$ preserves $e_IM$.

By the Lang--Steinberg theorem there is $x_g\in\mathbf{G}$ with $x_g^{-1}F^{\delta n}(x_g)=g^{-1}$. Since $F(g)=g$, the element $h=x_gF(x_g)^{-1}$ belongs to $\Gamma$. By~\cite[Proposition~7.29]{DM14} we have
\begin{equation}\label{s5:shintani}
 |X^{g^{-1}F^{\delta n}}|=\operatorname{Tr}(hT_bF\mid e_IM).
\end{equation}
The operators $E_\kappa$ commute with $\Gamma$, $e_I$ and $T_b$, and also with $F$, since $\phi(w_0)=w_0$. Hence $e_IM$ is the direct sum of the subspaces $M_\kappa=E_\kappa e_IM$, and these are preserved by $\Gamma$ and by $T_bF$. For $w\in W_I$ we have $T_we_I=Q^{l(w)}e_I$ on $M$, and therefore $T_{\boldsymbol{\pi}_I}$ acts on $e_IM$ as $Q^{2l(w_I)}$. As $\Pi_I\boldsymbol{\pi}_I=\boldsymbol{\pi}$, the operator $T_{\Pi_I}$ acts on $M_\kappa$ as $Q^{\kappa-2l(w_I)}$. Since $(b\phi)^d=\Pi_I^k\phi^d$, we obtain
\begin{equation*}
 (T_bF)^d=T_{\Pi_I}^{\,k}F^d=Q^{ds_\kappa}F^d\qquad\text{on }M_\kappa .
\end{equation*}
The number $q^\delta$ is an integer, and $d$ divides $n$. Hence $Q^{s_\kappa}=(q^\delta)^{ns_\kappa}$ is rational. Let $\psi_\kappa$ be the operator $Q^{-s_\kappa}T_bF$ on $M_\kappa$. Then $\psi_\kappa^d=F^d$, and $\psi_\kappa$ has finite order, since $F$ has finite order on $M$. Moreover $\psi_\kappa h'=F(h')\psi_\kappa$ for all $h'\in\Gamma$. Hence $\psi_\kappa$ normalises the image of $\Gamma$ in the group of automorphisms of $M_\kappa$, and $\psi_\kappa$ and this image generate a finite group. Therefore the rational number $c_{\kappa,n}(g)=\operatorname{Tr}(h\psi_\kappa\mid M_\kappa)$ is a sum of roots of unity, and thus it is an integer. The first formula in~\eqref{s5:powers} follows from~\eqref{s5:shintani}.

To prove the bound, let $\operatorname{Ad}(\psi)$ be the conjugation by $\psi$ on $\operatorname{End}_{\mathbb{Q}}(M_\kappa)$ for each automorphism $\psi$ of the vector space $M_\kappa$. If $\psi$ has finite order, then the trace of $\operatorname{Ad}(\psi)$ is $\operatorname{Tr}(\psi)\operatorname{Tr}(\psi^{-1})=|\operatorname{Tr}(\psi)|^2$. The mean of the operators $\operatorname{Ad}(h')$ with $h'\in\Gamma$ is a projection onto $\operatorname{End}_{\mathbb{Q}\Gamma}(M_\kappa)$, and $\operatorname{Ad}(\psi_\kappa)$ preserves this space, since $\psi_\kappa$ normalises the image of $\Gamma$. Hence
\begin{equation*}
 \frac{1}{|\Gamma|}\sum_{h'\in\Gamma}|\operatorname{Tr}(h'\psi_\kappa\mid M_\kappa)|^2
 =\operatorname{Tr}\bigl(\operatorname{Ad}(\psi_\kappa)\mid\operatorname{End}_{\mathbb{Q}\Gamma}(M_\kappa)\bigr)
 \leq\dim\operatorname{End}_{\mathbb{Q}\Gamma}(M)=|W|,
\end{equation*}
since $\operatorname{Ad}(\psi_\kappa)$ has finite order and $M_\kappa$ is a direct summand of $M$. For $h_1\in\Gamma$ we have $h_1hF(h_1)^{-1}\psi_\kappa=h_1h\psi_\kappa h_1^{-1}$. Hence the summand for $h'=h_1hF(h_1)^{-1}$ is $|c_{\kappa,n}(g)|^2$. For $h_1\in\mathbf{G}$ we have $h_1h=hF(h_1)$ if and only if $x_g^{-1}h_1x_g$ is fixed by $F$. In this case $F^{\delta n}(h_1)=x_gg^{-1}(x_g^{-1}h_1x_g)gx_g^{-1}$. Thus the map $h_1\mapsto x_g^{-1}h_1x_g$ is a bijection from $\{h_1\in\Gamma\mid h_1hF(h_1)^{-1}=h\}$ onto $C_G(g)$. Therefore the number of these elements $h'$ is $|\Gamma|/|C_G(g)|$, and the bound follows.

\emph{Step 3. Let $n=j!$. If $j$ is sufficiently large, then the integers $c_{\kappa,n}(g)$ constructed in Step~2 do not depend on $n$. Let $c_\kappa(g)$ be their common value. Then the function $c_\kappa$ on $G$ is a linear combination of the functions}
\begin{equation*}
 R_{\widetilde{\chi}_W}=\frac{1}{|W|}\sum_{w\in W}\widetilde{\chi}_W(w\phi)R_w ,
\end{equation*}
\emph{where $\chi_W$ runs over the irreducible characters of $W$ with $\chi_W\circ\phi=\chi_W$ and $\kappa_{\chi_W}=\kappa$. The number $\widetilde{\chi}_W(w\phi)$ is the value at $w$ of a real-valued $\phi$-extension of $\chi_W$ in the sense of~\cite[2.1.7]{GM20}.} Such an extension exists by a theorem of Lusztig~\cite[3.2 and~14.2]{Lusztig84} in the form of~\cite[Proposition~2.1.14]{GM20}. Let $E_\kappa e_IT_b=\sum_{w\in W}f_wT_w$ in $\mathscr{H}_W$ with $f_w\in\mathbb{Q}(y)$. The functions $f_w$ do not depend on $n$, and they are defined at all rational numbers $y_1\geq1$. On $M$ the operator $E_\kappa e_I$ is a projection onto $M_\kappa$, and $h$ and $T_bF$ preserve this space. The formula~\eqref{s5:shintani} holds for all ribbons by~\cite[Proposition~7.29]{DM14}. For $\varnothing$ and $\mathbf{w}$ in place of $I$ and $b$ it gives
\begin{equation*}
 Q^{s_\kappa}c_{\kappa,n}(g)=\operatorname{Tr}(hE_\kappa e_IT_bF\mid M)=\sum_{w\in W}f_w(Q)\,|X(\mathbf{w}\phi)^{g^{-1}F^{\delta n}}| .
\end{equation*}
We take the limits in $\mathbb{Q}_\ell$ as $j$ tends to infinity. Every positive integer divides $j!$ for large $j$, and $q^\delta$ is a unit of $\mathbb{Z}_\ell$. Hence $Q=(q^\delta)^n$ and $Q^{s_\kappa}=(q^\delta)^{ns_\kappa}$ tend to $1$, and $f_w(Q)$ tends to $f_w(1)$. The number $|X(\mathbf{w}\phi)^{g^{-1}F^{\delta n}}|$ is the alternating trace of $g(F^{\delta n})^*$ on $\mathrm{H}_c^*(X(\mathbf{w}\phi))$ by~\cite[Proposition~4.1.11(ii), (iv)]{DM20} and the Lefschetz trace formula. Since the Frobenius endomorphism $F^\delta$ of $X(\mathbf{w}\phi)$ is a finite universal homeomorphism, it induces an automorphism of the quotient of $\mathrm{H}_c^i(X(\mathbf{w}\phi),\mathbb{Z}_\ell)$ by its torsion subgroup. This quotient is a free $\mathbb{Z}_\ell$-module of finite rank. Therefore $(F^{\delta n})^*$ tends to the identity, and the number of fixed points tends to the alternating trace of $g$. By Lemma~\ref{s4:euler}(iii) this trace is $R_w(g)$. Thus $c_{\kappa,n}(g)$ tends to $\sum_{w\in W}f_w(1)R_w(g)$. The integers $c_{\kappa,n}(g)$ are bounded by Step~2, and a nonzero integer of bounded absolute value is not divisible by a high power of $\ell$. Hence $c_{\kappa,n}(g)$ does not depend on $n$ if $j$ is sufficiently large, and $c_\kappa=\sum_{w\in W}f_w(1)R_w$.

The character $R_w$ depends only on the conjugacy class of $w\phi$ under $W$. By the orthogonality relations for the coset $W\phi$, see~\cite[2.1.10 and Remark~2.4.17]{GM20}, we have $R_w=\sum_{\chi_W}\widetilde{\chi}_W(w\phi)R_{\widetilde{\chi}_W}$, where $\chi_W$ runs over the irreducible characters of $W$ with $\chi_W\circ\phi=\chi_W$. At $y=1$ the definition of the functions $f_w$ gives $\sum_wf_w(1)w=E_\kappa(1)e_I(1)\overline{b}$ in $\mathbb{Q}W$. We extend $\widetilde{\chi}_W$ linearly to the span of $W\phi$ and obtain $c_\kappa=\sum_{\chi_W}\widetilde{\chi}_W(E_\kappa(1)e_I(1)\overline{b}\phi)R_{\widetilde{\chi}_W}$. By Step~1 the summands with $\kappa_{\chi_W}\ne\kappa$ are zero, and this proves Step~3.

\emph{Step 4. The assertions \textup{(i)} and \textup{(ii)} hold.} Let $n=j!$ with $j$ sufficiently large. By~\eqref{s5:points}, \eqref{s5:powers} and Step~3 the coefficient of $\rho$ in the class function $g\mapsto|X^{g^{-1}F^{\delta n}}|$ is
\begin{equation*}
 (-1)^{i(\rho)}m(\rho)\,\alpha_\rho^{\,n}=\sum_\kappa q^{\delta ns_\kappa}\langle c_\kappa,\rho\rangle .
\end{equation*}
This number is not zero, since $(F^\delta)^*$ is invertible. Hence there is a character $\chi_W$ as in Step~3 with $\langle R_{\widetilde{\chi}_W},\rho\rangle\ne0$. Therefore $\rho$ is unipotent, and this proves~\textup{(i)}. For every such $\chi_W$ we have $a_{\chi_W}=a_\rho$ and $A_{\chi_W}=A_\rho$ by~\cite[pp.~286--288]{GM20}. The proof of~\cite[Proposition~4.2.7]{GM20} uses that $\rho$ has nonzero multiplicity in the almost character for the special character of its family. For the Suzuki and Ree groups this holds by~\cite[4.2.24 and Theorem~4.2.25(F4)]{GM20}. Thus $\kappa_{\chi_W}=2N_0-a_\rho-A_\rho$, and by Step~3 only the summand for this integer $\kappa$ is not zero. Since $N=l(\Pi_I)=2N_0-2l(w_I)$, we have $s_\kappa=(k/d)(N-a_\rho-A_\rho)$. The number
\begin{equation*}
 \bigl(\alpha_\rho\,q^{-\delta s_\kappa}\bigr)^n=(-1)^{i(\rho)}m(\rho)^{-1}\langle c_\kappa,\rho\rangle
\end{equation*}
is not zero, and it is the same for all $n=j!$ with $j$ sufficiently large. For two of these integers $n<n'$ we obtain $(\alpha_\rho q^{-\delta s_\kappa})^{n'-n}=1$. Therefore $\alpha_\rho$ is the product of a root of unity and $q^{\delta s_\kappa}$. By~\eqref{s5:points} and character orthogonality the number $|G|m(\rho)\alpha_\rho^n$ is an algebraic integer, since the values of $\rho$ are algebraic integers. For $n=j!$ with $j$ sufficiently large we have $(\alpha_\rho q^{-\delta s_\kappa})^n=1$. Thus $|G|m(\rho)\alpha_\rho^n=|G|m(\rho)q^{\delta n s_\kappa}$ is rational by Step~2 and hence a nonzero integer. If $s_\kappa<0$, then these integers tend to $0$ as $j$ tends to infinity, which is impossible. Thus $s_\kappa\geq0$, and this proves~\textup{(ii)}.
\end{proof}

\subsection{Rational functions and Laurent polynomials}

\begin{lemma}\label{s5:laurent}
Let $p$ be a prime, let $y_0>1$ be a real number such that $y_0^m$ is a power of $p$ for some integer $m\geq1$, and let $g\in\overline{\mathbb{Q}}(y)$. Suppose that for infinitely many positive integers $r$ the function $g$ is defined at $y_0^r$ and the number $g(y_0^r)$ is integral over $\mathbb{Z}[1/p]$. Then $g\in\overline{\mathbb{Q}}[y,y^{-1}]$.
\end{lemma}

\begin{proof}
By the partial fraction expansion of $g$ we have $g=g_0+h$ with $g_0\in\overline{\mathbb{Q}}[y,y^{-1}]$ and a function $h\in\overline{\mathbb{Q}}(y)$ that is defined at $0$ and vanishes at infinity. Let $\mathfrak{k}$ be a number field that contains $y_0$ and the coefficients of $g_0$ and $h$, and let $\mathfrak{o}$ be its ring of integers. Let $n$ be a positive integer such that $nh(0)$ and the coefficients of $ng_0$ belong to $\mathfrak{o}$. Since $y_0^m$ is a power of $p$, the number $y_0$ is a unit of $\mathfrak{o}[1/p]$, its valuation at every prime ideal of $\mathfrak{o}$ over $p$ is positive, and $|\tau(y_0)|=y_0>1$ for every embedding $\tau$ of $\mathfrak{k}$ in $\mathbb{C}$. From now on $r$ runs over the given integers. The number $g(y_0^r)$ lies in $\mathfrak{k}$ and is integral over $\mathbb{Z}[1/p]$. Hence $g(y_0^r)$ and $nh(y_0^r)=ng(y_0^r)-ng_0(y_0^r)$ belong to $\mathfrak{o}[1/p]$. Since $h$ is defined at $0$, the valuation of $nh(y_0^r)-nh(0)$ at every prime ideal over $p$ is positive if $r$ is large. Therefore $nh(y_0^r)\in\mathfrak{o}$ for all sufficiently large $r$. Since $h$ vanishes at infinity, the numbers $\tau(h(y_0^r))$ tend to $0$ for every $\tau$ as $r$ tends to infinity. For all sufficiently large $r$ the norm of $nh(y_0^r)$ is therefore an integer of absolute value less than $1$. Thus $h(y_0^r)=0$. Since $h$ has infinitely many zeros, we obtain $h=0$ and $g=g_0$.
\end{proof}

Lemma~\ref{s5:laurent} applies to $y_0=q^{1/a}$ for every integer $a\geq1$, since $y_0^{a\delta}=q^\delta$ is a power of $p$ by Hypothesis~\ref{s3:group}.

\begin{lemma}\label{s5:vanish}
Assume Hypothesis~\textup{\ref{s5:setting}}. Let $a\geq1$ be an integer, let $y_0=q^{1/a}>1$, let $\eta\in\overline{\mathbb{Q}}$ with $\eta^a=\zeta$, let $U$ be a nonempty finite subset of $B(C)$, and let $f\in\overline{\mathbb{Q}}(y)$. Suppose that for infinitely many positive integers $r\equiv1\pmod{d\delta}$ the function $f$ is defined at $y_0^r$ and $f(y_0^r)$ is a linear combination of the numbers $t_r(u)$, $u\in U$, with coefficients integral over $\mathbb{Z}[1/p]$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $f\in\overline{\mathbb{Q}}[y,y^{-1}]$.
\item If $\overline{u}\neq1$ for all $u\in U$, then $f(\eta)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} By Theorem~\ref{s4:gram}(i) for $F^r$ the numbers $t_r(u)$ belong to $\mathbb{Z}[1/p]$. Thus $f(y_0^r)$ is integral over $\mathbb{Z}[1/p]$ for each of the given integers $r$, and $f\in\overline{\mathbb{Q}}[y,y^{-1}]$ by Lemma~\ref{s5:laurent}.

\textup{(ii)} Suppose that $\overline{u}\neq1$ for all $u\in U$. Let $u\in U$, let $z=\overline{u}$, let $\mathbf{Z}$ be the connected centre of $\mathbf{L}_I$, and let $r$ be one of the given integers. By Lemma~\ref{s4:levigroup} the isogeny $F_I$ of $\mathbf{L}_I$ in Definition~\ref{s3:defXY} acts on $X_*(\mathbf{T})\otimes\mathbb{R}$ as $qc$. For $F^r$ and $b^{(r)}$ the corresponding isogeny is $F_I^r$, since the representative of $b^{(r)}$ is $\dot{b}F(\dot{b})\cdots F^{r-1}(\dot{b})$. It acts on this space as $q^rc$, since $c^{d\delta}=1$ by~\eqref{s3:length} and $r\equiv1\pmod{d\delta}$. We have $z\alpha_I=\alpha_I$ and $zc=cz$. Hence $z$ acts on $\mathbf{Z}$, and this action commutes with $F_I$. Let $1-z$ denote the endomorphism $m_1\mapsto m_1\,z(m_1)^{-1}$ of $\mathbf{Z}$, let $\mathbf{Z}^z$ be its kernel, let $\mathbf{Z}_1$ be the identity component of $\mathbf{Z}^z$, and let $n=|\mathbf{Z}^z/\mathbf{Z}_1|$.

The kernel of $1-z$ on $\mathbf{Z}^{F_I^r}$ is $(\mathbf{Z}^z)^{F_I^r}$. Let $n_r$ be the index of $\mathbf{Z}_1^{F_I^r}$ in $(\mathbf{Z}^z)^{F_I^r}$. Since $(\mathbf{Z}^z)^{F_I^r}/\mathbf{Z}_1^{F_I^r}$ embeds in $\mathbf{Z}^z/\mathbf{Z}_1$, the integer $n_r$ divides $n$. The image of a one-parameter subgroup is connected. Hence the kernel of $1-z$ on $X_*(\mathbf{Z})\otimes\mathbb{R}$ is $X_*(\mathbf{Z}_1)\otimes\mathbb{R}$. The quotient by this kernel is isomorphic to the image of $1-z$, and the isomorphism commutes with $c$, since $zc=cz$. With~\cite[Proposition~11.1.7(ii)]{DM20} for $\mathbf{Z}$ and $\mathbf{Z}_1$ we obtain
\begin{equation*}
 \bigl|(1-z)(\mathbf{Z}^{F_I^r})\bigr|=\frac{|\mathbf{Z}^{F_I^r}|}{n_r\,|\mathbf{Z}_1^{F_I^r}|}=\frac{|\Theta_z(q^r)|}{n_r},\qquad
 \Theta_z(y)=\det\bigl(yc-1\mid(1-z)(X_*(\mathbf{Z})\otimes\mathbb{R})\bigr).
\end{equation*}
By Theorem~\ref{s4:gram}(iii) for $F^r$ the number $t_r(u)$ is divisible in $\mathbb{Z}[1/p]$ by the order of $(1-z)(\mathbf{Z}^{F_I^r})$. Since $n_r$ divides $n$, it follows that $n\,t_r(u)/\Theta_z(q^r)$ belongs to $\mathbb{Z}[1/p]$.

We show that $\Theta_z(\zeta)=0$. The common kernel of the roots of $\mathbf{L}_I$ in $X_*(\mathbf{T})\otimes\mathbb{C}$ is $X_*(\mathbf{Z})\otimes\mathbb{C}$. Since $W_I$ fixes $V$ pointwise, $V\subseteq X_*(\mathbf{Z})\otimes\mathbb{C}$. The space $(1-z)V$ is nonzero because $z\ne1$ and $C$ acts faithfully on $V$. It is contained in $(1-z)(X_*(\mathbf{Z})\otimes\mathbb{C})$, and $c$ acts on it as $\zeta$. The operator $c$ is real, and thus $\overline{\zeta}=\zeta^{-1}$ is also an eigenvalue of $c$ on $(1-z)(X_*(\mathbf{Z})\otimes\mathbb{C})$. Hence $\Theta_z(\zeta)=0$. Since $c$ has finite order, the coefficients of $\Theta_z$ are algebraic integers. As $\eta^a=\zeta$, division of $\Theta_z(y^a)$ by the monic polynomial $y-\eta$ gives a polynomial whose coefficients are algebraic integers. The number $y_0$ is an algebraic integer since $y_0^{a\delta}$ is a power of $p$. Hence $n\,t_r(u)/(y_0^r-\eta)$ is integral over $\mathbb{Z}[1/p]$.

Let $m$ be the product of the integers $n$ for $u\in U$. Then $m\,f(y_0^r)/(y_0^r-\eta)$ is integral over $\mathbb{Z}[1/p]$ for each of the given integers $r$. By Lemma~\ref{s5:laurent} we have $m\,f(y)/(y-\eta)\in\overline{\mathbb{Q}}[y,y^{-1}]$, and therefore $f(\eta)=0$.
\end{proof}

\subsection{The cyclotomic Hecke algebra}

\begin{definition}\label{s5:algebra}
Assume Hypothesis~\ref{s2:setting}. We regard the centraliser $C_{\mathcal{C}}(b\phi)$ in Definition~\ref{s2:periodicdef} as the braid group $B(C)$ by means of the isomorphism of Theorem~\ref{s2:conjthm}(ii) for a point of $\widetilde{M}_I^T$. For a reflecting hyperplane $H$ of $C$ in $V$ let $e_H$ be the order of its pointwise stabiliser in $C$. Let $a\geq1$ be an integer, and for each $H$ and $0\leq j<e_H$ let $n_{H,j}\geq0$ be an integer depending only on $j$ and the $C$-orbit of $H$. Let $A=\overline{\mathbb{Q}}[y,y^{-1}]$ be the ring of Laurent polynomials in $y$, let $\eta=\exp(2\pi ik/(ad))$, and let
\begin{equation}\label{s5:U}
 U_{H,j}(y)=\exp\Bigl(\frac{2\pi ij}{e_H}\Bigr)\Bigl(\frac{y}{\eta}\Bigr)^{n_{H,j}} .
\end{equation}
The \emph{cyclotomic Hecke algebra} $\mathscr{H}$ defined by $a$ and the integers $n_{H,j}$ is the quotient of the group algebra $A[B(C)]$ by the relations
\begin{equation}\label{s5:relH}
 \prod_{j=0}^{e_H-1}\bigl(\sigma-U_{H,j}(y)\bigr)=0
\end{equation}
for all $H$ and all braid reflections $\sigma$ around $H$ as in Definition~\ref{s2:braidreflection}. Let $T_u$ be the image of $u\in B(C)$ in $\mathscr{H}$. For $y_1\in\overline{\mathbb{Q}}^\times$ let $\mathscr{H}_{y_1}$ be the $\overline{\mathbb{Q}}$-algebra obtained from $\mathscr{H}$ by the specialisation $y\mapsto y_1$.
\end{definition}

Let $a'\geq1$ be an integer. If $a$ and $n_{H,j}$ are replaced by $aa'$ and $a'n_{H,j}$, then $\eta$ is replaced by $\eta'=\exp(2\pi ik/(aa'd))$. We write $y'$ for the new variable, and we regard $A$ as a subring of $\overline{\mathbb{Q}}[y',y'^{-1}]$ by means of the equation $y=y'^{a'}$. Since $\eta=\eta'^{a'}$, this inclusion takes $U_{H,j}(y)$ to $\exp(2\pi ij/e_H)(y'/\eta')^{a'n_{H,j}}$, and $\mathscr{H}$ is replaced by $\overline{\mathbb{Q}}[y',y'^{-1}]\otimes_A\mathscr{H}$.

Let $\mathbb{Z}[u_{H,j}^{\pm1}]$ be the ring of Laurent polynomials in variables $u_{H,j}$ with $0\leq j<e_H$, which depend only on $j$ and on the $C$-orbit of $H$. The generic Hecke algebra $\mathscr{H}^{\mathrm{gen}}$ of $C$ is the quotient of the group algebra of $B(C)$ over this ring by the relations $\prod_j(\sigma-u_{H,j})=0$ for all $H$ and all braid reflections $\sigma$ around $H$, see~\cite[Definition~4.21]{BMR98}. There the relations are stated for the generators of the monodromy around the image of $H$ in $V/C$, which are the braid reflections in Lemma~\ref{s2:reflections}(ii). Since loops are multiplied in the other order in~\cite[(2.13)]{BMR98}, the resulting algebra is the opposite algebra of $\mathscr{H}^{\mathrm{gen}}$. Brou\'e, Malle and Rouquier~\cite[Section~4.C]{BMR98} conjectured that $\mathscr{H}^{\mathrm{gen}}$ is a free module of rank $|C|$. This was proved by several authors, see~\cite[Section~2.2]{CCPP26}. For the Coxeter groups and the infinite series see~\cite[Theorem~4.24]{BMR98}, and for the exceptional groups see~\cite[Theorem~4.10]{CCPP26}. Etingof~\cite[Theorem~1.3]{Etingof17} gave a proof in characteristic~$0$.

\begin{lemma}\label{s5:eta}
Let $C$, $B(C)$, $\mathscr{H}$, $A$ and $\eta$ be as in Definition~\textup{\ref{s5:algebra}}. Then $\mathscr{H}$ is a free $A$-module of rank $|C|$, and the homomorphism $B(C)\to C$ which sends $u$ to its image $\overline{u}$ in $W$ induces an isomorphism $\mathscr{H}_\eta\cong\overline{\mathbb{Q}}[C]$.
\end{lemma}

\begin{proof}
The functions $U_{H,j}$ are units of $A$. Therefore $\mathscr{H}$ is obtained from $\mathscr{H}^{\mathrm{gen}}$ by the extension of scalars $u_{H,j}\mapsto U_{H,j}(y)$, and it is a free $A$-module of rank $|C|$. At $y=\eta$ the relation~\eqref{s5:relH} is $\sigma^{e_H}=1$, and the element $\overline{\sigma}$ of $C$ has order $e_H$. Hence $u\mapsto\overline{u}$ induces a surjective homomorphism from $\mathscr{H}_\eta$ to $\overline{\mathbb{Q}}[C]$. Both algebras have dimension $|C|$.
\end{proof}

For the proof of the next lemma we apply the argument of Opdam~\cite[proof of Theorem~6.7]{Opdam98} for the generic algebra to its specialisations in one variable. It uses the monodromy representation of Brou\'e, Malle and Rouquier~\cite[Section~4.B]{BMR98}. In place of the assumptions in~\cite[Hypothesis~6.5]{Opdam98} we use Lemma~\ref{s5:eta}.

\begin{lemma}\label{s5:irr}
Assume Hypothesis~\textup{\ref{s2:setting}}, and let $a\geq1$ and $n_{H,j}\geq0$ be integers as in Definition~\textup{\ref{s5:algebra}}. Let $a'$ be the least common multiple of $1,\ldots,|C|$. For the integers $aa'$ and $a'n_{H,j}$ in place of $a$ and $n_{H,j}$ let $A$, $\eta$ and $\mathscr{H}$ be as in Definition~\textup{\ref{s5:algebra}}. Then there is a finite set $\operatorname{Irr}(\mathscr{H})$ of $A$-linear maps $\chi\colon\mathscr{H}\to A$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $K'$ be a field that contains $A$. Then the algebra $K'\otimes_A\mathscr{H}$ is semisimple. If it is split, then its irreducible characters are the linear extensions of the maps $\chi\in\operatorname{Irr}(\mathscr{H})$.
\item Let $y_1\in\overline{\mathbb{Q}}^\times$ be such that $\mathscr{H}_{y_1}$ is semisimple. Then the specialisation $\chi\mapsto\chi_{y_1}$ at $y=y_1$ is a bijection from $\operatorname{Irr}(\mathscr{H})$ onto the set of irreducible characters of $\mathscr{H}_{y_1}$. In particular this holds for $y_1=\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Until we make the substitution $y=y'^{a'}$, the symbols $A$, $\eta$ and $\mathscr{H}$ refer to the original integers $a$ and $n_{H,j}$. Let $\mathcal{E}$ be the ring of entire functions of a complex variable $\theta$, and let $\mathcal{L}$ be its field of fractions. We embed $A$ in $\mathcal{E}$ by $y\mapsto\eta e^\theta$. Then $U_{H,j}$ becomes the function $\exp(2\pi ij/e_H)\,e^{n_{H,j}\theta}$. To see why the exponent $a'$ suffices we bound the lengths of the cycles of the permutation of irreducible characters induced by $\theta\mapsto\theta+2\pi i$. For $\theta\in\mathbb{C}$ the monodromy associated with the $C$-stable differential form on $V^{\mathrm{reg}}$ in~\cite[Section~4.B]{BMR98} with the parameters $-e_Hn_{H,j}\theta$ is a homomorphism from $B(C)$ to the group of units of $\mathbb{C}[C]$. In~\cite[4.9]{BMR98} loops are multiplied in the other order, and the homomorphism is defined on the opposite group, which is our group $B(C)$. By~\cite[Theorem~4.12]{BMR98} it depends holomorphically on $\theta$, and the images of the braid reflections satisfy the relations~\eqref{s5:relH} at $y=\eta e^\theta$, since the parameter $-e_Hn_{H,j}\theta$ gives the root $\exp(2\pi ij/e_H)\,e^{n_{H,j}\theta}$. Hence the monodromy defines a homomorphism of $\mathcal{E}$-algebras $\mathcal{S}\colon\mathcal{E}\otimes_A\mathscr{H}\to\mathcal{E}[C]$. At $\theta=0$ the parameters are $0$, and hence the differential form is $0$. By the definition of the monodromy~\cite[4.9]{BMR98} the image of $u\in B(C)$ is then $\overline{u}$, and the specialisation of $\mathcal{S}$ at $\theta=0$ is the isomorphism of Lemma~\ref{s5:eta} with complex coefficients. Both sides are free $\mathcal{E}$-modules of rank $|C|$. Therefore the determinant of $\mathcal{S}$ does not vanish at $0$, and $\mathcal{S}$ becomes an isomorphism over $\mathcal{L}$. It follows that $\mathcal{L}\otimes_A\mathscr{H}$ is split semisimple and that its irreducible characters are the maps $\lambda\circ\mathcal{S}$ for the irreducible characters $\lambda$ of $C$. They take $\mathscr{H}$ to $\mathcal{E}$.

The substitution $\theta\mapsto\theta+2\pi i$ is an automorphism of $\mathcal{L}$ that fixes $A$. Hence it permutes the irreducible characters $\chi$ of $\mathcal{L}\otimes_A\mathscr{H}$. By the isomorphism with $\mathcal{L}[C]$ there are at most $|C|$ such characters. Thus the length of each cycle of this permutation divides $a'$, and $\chi(h)$ is invariant under $\theta\mapsto\theta+2\pi ia'$ for all $\chi$ and all $h\in\mathscr{H}$. Therefore $\chi(h)$ is a holomorphic function of $y'=\exp(2\pi ik/(aa'd))\,e^{\theta/a'}\in\mathbb{C}^\times$, and $y'^{a'}=y$. Since $\mathscr{H}$ is a finitely generated $A$-module, each $h\in\mathscr{H}$ is a zero of a monic polynomial with coefficients in $A$. At each $\theta\in\mathbb{C}$ the map $\mathcal{S}$ specialises to a homomorphism of algebras. Hence the value of $\chi(h)$ at $\theta$ is a sum of $\chi(1)$ zeros of the specialisation of this polynomial at $y=\eta e^\theta$. The absolute value of a zero of a monic polynomial is at most the sum of the absolute values of all coefficients. Therefore $\chi(h)$ is bounded by a constant times a power of $|y'|+|y'|^{-1}$, and its Laurent series in $y'$ is finite. If $y'$ is an algebraic number, then the zeros and the value of $\chi(h)$ are also algebraic. By Lagrange interpolation the coefficients of $\chi(h)$ are algebraic, and thus $\chi(h)\in\overline{\mathbb{Q}}[y',y'^{-1}]$.

We replace $a$ and $n_{H,j}$ by $aa'$ and $a'n_{H,j}$, and from now on we write $y$ for $y'$. The new ring $A$ is the subring $\overline{\mathbb{Q}}[y,y^{-1}]$ of $\mathcal{E}$, and we take for $\operatorname{Irr}(\mathscr{H})$ the set of restrictions to $\mathscr{H}$ of the irreducible characters of $\mathcal{L}\otimes_A\mathscr{H}$. Let $K'$ be a field that contains $A$. Since $\mathcal{L}\otimes_A\mathscr{H}$ is semisimple, the algebra $\overline{\mathbb{Q}}(y)\otimes_A\mathscr{H}$ is semisimple. This is also true for $K'\otimes_A\mathscr{H}$, because the characteristic is $0$. If $K'\otimes_A\mathscr{H}$ is split, then its irreducible characters and those of $\mathcal{L}\otimes_A\mathscr{H}$ have the same restrictions to $\mathscr{H}$, by extension of scalars to a common field over $\overline{\mathbb{Q}}(y)$. This proves~(i). Part~(ii) follows from~(i) and Tits' deformation theorem~\cite[Chapter~IV, Section~2, Exercises~26 and~27]{Bourbaki68} in the form of~\cite[Theorem~6.2.9(iii)]{DM20} for the homomorphism $A\to\overline{\mathbb{Q}}$ with $y\mapsto y_1$, since $\overline{\mathbb{Q}}$ is algebraically closed. By Lemma~\ref{s5:eta} it applies to $y_1=\eta$.
\end{proof}

\Needspace{7\baselineskip}\subsection{The relations for the braid reflections}\label{s5:relsec}

\begin{lemma}\label{s5:positive}
Assume the hypotheses of Theorem~\textup{\ref{thm:end}}. We use its notation with $l\colon B\to\mathbb{Z}$ as in part~\textup{(ii)}. For $u\in B(C)=C_{\mathcal{C}}(b\phi)$ let $D_u^*$ be the operator on $\mathrm{H}_c^*(X,K)$ of Proposition~\textup{\ref{s3:action}(i)}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The variety $X$ is smooth of pure dimension $l(b)$. For a fixed isomorphism $K(1)\cong K$ the trace map $\operatorname{tr}\colon\mathrm{H}_c^{2l(b)}(X,K)\to K$ is not zero, and we have
\begin{equation*}
 \operatorname{tr}(D_u^*\beta)=q^{l(u)}\operatorname{tr}(\beta)
 \qquad(u\in B(C),\ \beta\in\mathrm{H}_c^{2l(b)}(X,K)).
\end{equation*}
\item Let $H$ be a reflecting hyperplane of $C$ in $V$, and let $\sigma$, $J$, $I'$, $\mathbf{z}$, $b_1$, $b'$, $v$ and $\psi$ be as in Theorem~\textup{\ref{s2:localform}} for $H$. For the $F$-stable pair $(\mathbf{T},\mathbf{B})$ defining $(W,S)$ let $\mathbf{L}=\mathbf{L}_{I'}$ be the standard Levi subgroup of type $I'$. With $\dot{b}'$ as in Section~\textup{\ref{s3:setting}} let $F'(m)=\dot{b}'F(m)\dot{b}'^{-1}$ for $m\in\mathbf{L}$. For $\mathbf{L}$ and $F'$ let $X'$ be the variety $X(J,v\psi)$ of Definition~\textup{\ref{s3:defXY}}, and let $D_{\mathbf{z}}^*$ be the inverse image on $\mathrm{H}_c^*(X',K)$ under the map $D_{\mathbf{z}}$ defined after~\eqref{s3:Du}. Then the minimal polynomial of $D_\sigma^*$ on $\mathrm{H}_c^*(X,K)$ divides the minimal polynomial of $D_{\mathbf{z}}^*$ on $\mathrm{H}_c^*(X',K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. The variety $X$ is smooth of pure dimension $l(b)$, and $G$ acts transitively on its connected components.} Let $b=\mathbf{w}_1\cdots\mathbf{w}_n$ with $n\geq1$ and $w_i\in W$, where $w_1=1$ if $b=1$. Let $\mathbf{H}=\mathbf{G}^n$, $\mathbf{B}'=\mathbf{B}^n$ and $\dot{w}=(\dot{w}_1,\dots,\dot{w}_n)$, and let $F_1$ be the isogeny of $\mathbf{H}$ with $F_1(g_1,\dots,g_n)=(g_2,\dots,g_n,F(g_1))$. Since $F_1^{n\delta}$ is a Frobenius endomorphism, the Lang map $g\mapsto g^{-1}F_1(g)$ of $\mathbf{H}$ is surjective and \'etale, as shown in Section~\ref{s3:setting}. Its fibres are the orbits of the diagonal copy of $G$. The double coset $\mathbf{B}'\dot{w}\mathbf{B}'$ is smooth and irreducible of dimension $\dim\mathbf{B}'+l(b)$ by~\eqref{s3:cell}. Thus its inverse image is smooth of this dimension, and $G$ acts transitively on the connected components. Indeed distinct orbits of components would have disjoint nonempty open images in the double coset. By~\eqref{s3:explicit} this inverse image is also the inverse image of $X(b\phi)$ under the projection $\mathbf{H}\to\mathbf{H}/\mathbf{B}'$, where the last Borel subgroup $F(\mathbf{B}_0)$ of a point of $X(b\phi)$ is omitted. Since the projection is a $\mathbf{B}'$-torsor, the assertions hold for $X(b\phi)$. They follow for $X$ by the finite \'etale surjection~\eqref{s3:chain}.

By Poincar\'e duality the space of $G$-invariant linear forms on $\mathrm{H}_c^{2l(b)}(X,K)$ is therefore spanned by the nonzero trace map. Thus $\operatorname{tr}\circ D_u^*=\omega(u)\operatorname{tr}$ for a homomorphism $\omega\colon B(C)\to K^\times$. For a ribbon $u$ the morphism $D_u$ is a finite universal homeomorphism by Lemma~\ref{s3:degree}. It is flat by miracle flatness, since $X$ is smooth of pure dimension $l(b)$ and the fibres are finite. Its degree $m$ is constant, since $D_u$ commutes with $G$ and $G$ acts transitively on the connected components. For coefficients in $\mathbb{Z}/\ell^j\mathbb{Z}$ with $j\geq1$ it follows from~\cite[Th\'eor\`eme~2.9, (Var~4)(I)]{Deligne73} that inverse image followed by the trace for the finite locally free morphism $D_u$ is multiplication by $m$. Passing to the limit and extending scalars to $K$ gives the same formula. By transitivity of the trace for $D_u$ and the structure morphism of $X$ we have $\operatorname{tr}\circ D_u^*=m\operatorname{tr}$, see~\cite[Th\'eor\`eme~2.9, (Var~3)]{Deligne73}. Thus $\omega(u)=m$. Since ribbons generate $B(C)$ by Theorem~\ref{s2:conjthm}(iii), all values of $\omega$ are positive rational numbers.

\emph{Step 2. Assertion \textup{(ii)} holds.} By Lemma~\ref{s4:levigroup} and Theorem~\ref{s2:localform}(iii) the assumptions of Theorem~\ref{thm:end} hold for $\mathbf{L}$, $F'$, $J$ and $v\psi$. By Proposition~\ref{s3:action}(iii) the operator $D_\sigma^*$ corresponds to $D_{\mathbf{z}}^*$ for $J$ and $b_1=vb'$. By~\cite[Proposition~7.19(ii)]{DM14} there is an isomorphism
\begin{equation*}
 Y\times^{\mathbf{L}^{F'}} X'\ \longrightarrow\ X(J,b_1\phi),\qquad Y=Y(I',b'\phi).
\end{equation*}
Under this isomorphism $D_{\mathbf{z}}$ corresponds to the map induced by $1\times D_{\mathbf{z}}$. Indeed $\mathbf{z}$ is a ribbon that commutes with $v\psi$. By Lemma~\ref{s2:factorisation} for $(W_{I'},I')$ and $\psi$ it is a product of ribbons that define successive cyclic conjugations from $v\psi$ to itself, as explained after Hypothesis~\ref{s3:periodic}. The elements in this sequence are of the form $v_i\psi$ with ribbons $v_i\colon J_i\to\psi(J_i)$ in $B_{I'}^+$ and $J_i\subseteq I'$. For each $i$ the braid $b'$ is also a ribbon $\psi(J_i)\to\phi(J_i)$, since $b'\phi(u')=\psi(u')b'$ for $u'\in B_{I'}$ and no element $\mathbf{s}$ with $s\in I'$ divides $b'$ on the left. Thus each conjugation by a ribbon $u'$ that takes $v_i\psi$ to $v_{i+1}\psi$ also takes $v_ib'\phi$ to $v_{i+1}b'\phi$, and $u'\leq v_i\leq v_ib'$. By~\cite[Corollary~7.25]{DM14} for each of these conjugations and by Lemma~\ref{s3:points}(i) the assertion follows.

By Lemma~\ref{s3:torsor}(i) the map $Y\times X'\to Y\times^{\mathbf{L}^{F'}}X'$ is finite and \'etale and is a torsor under $\mathbf{L}^{F'}$. The inverse image on cohomology with compact support is injective, since the trace composed with inverse image is multiplication by $|\mathbf{L}^{F'}|$ on a $K$-space. By the K\"unneth formula the operator on the covering variety is $1\otimes D_{\mathbf{z}}^*$. Since the inverse image is injective, the minimal polynomial of $D_{\mathbf{z}}^*$ on $\mathrm{H}_c^*(X^{\prime},K)$ annihilates the operator on $\mathrm{H}_c^*(X(J,b_1\phi),K)$.

\emph{Step 3. We have $\omega(u)=q^{l(u)}$ for every $u\in B(C)$.} It suffices to prove this for $\sigma$ as in~(ii) for each orbit of reflecting hyperplanes, by Lemma~\ref{s2:reflections}(ii) and~\cite[Theorem~2.17(1)]{BMR98}. Let $e=e_H$ and choose $\delta'$ for $F'$ as in Lemma~\ref{s4:levigroup}. By Theorem~\ref{s2:localform}(ii) and since $v\psi$ is $(d,2k)$-periodic, we have $\mathbf{z}^{ek\delta'}=v^{(d\delta')}$, where $v^{(d\delta')}$ is as in~\eqref{s2:bj} for $\psi$. Thus by Lemma~\ref{s3:points}(i) and (iii) we have $D_{\mathbf{z}}^{ek\delta'}=F'^{\,d\delta'}$ on $X'$. This Frobenius endomorphism has degree $q^{d\delta' l(v)}$ since $X'$ is smooth of pure dimension $l(v)$ by Step~1. Its product with the identity of $Y$ has the same degree and by Step~2 it induces $D_{\mathbf{z}}^{ek\delta'}$ on $X(J,b_1\phi)$. Cancelling the constant degree $|\mathbf{L}^{F'}|$ of the covering in the two composites gives degree $q^{d\delta' l(v)}$ on $X(J,b_1\phi)$.

The isomorphism of Proposition~\ref{s3:action}(iii) preserves cohomological degrees and commutes with $G$. Thus the scalar on the line of $G$-invariant linear forms in Step~1 is the same for $D_\sigma^*$ on $X$ and $D_{\mathbf{z}}^*$ on $X(J,b_1\phi)$. Hence
\begin{equation*}
 \omega(\sigma)^{ek\delta'}=q^{d\delta' l(v)}=q^{ek\delta' l(\sigma)},
\end{equation*}
where the second equality follows from the periodicity of $v\psi$ and $l(\mathbf{z}^e)=e\,l(\sigma)$. Since $\omega(\sigma)>0$, the assertion follows.
\end{proof}

\begin{proposition}\label{s5:relations}
Assume Hypothesis~\textup{\ref{s5:setting}}. Let $\mathcal{R}_0$ be an infinite set of primes $r\ne p$ with $r\equiv1\pmod{d\delta}$, let $a$ be a positive common multiple of the numbers $e_H$, and let $y_0=q^{1/a}>1$. Then there are integers $n_{H,j}\geq0$ as in Definition~\textup{\ref{s5:algebra}} and an infinite subset $\mathcal{R}$ of $\mathcal{R}_0$ such that the following hold for all reflecting hyperplanes $H$ of $C$ in $V$ and all braid reflections $\sigma$ around~$H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $n_{H,j}\leq a\,l(\sigma)$ for $0\leq j<e_H$.
\item Let $r\in\mathcal{R}$, and let $U_{H,j}$ be the functions in~\eqref{s5:U} for $a$, $n_{H,j}$ and the integer $k$ of Hypothesis~\textup{\ref{s5:setting}}. Then
\begin{equation*}
 \prod_{j=0}^{e_H-1}\bigl(D_\sigma^*-U_{H,j}(y_0^r)\bigr)=0\qquad\text{on }\mathrm{H}_c^*(X_r).
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\eta=\exp(2\pi ik/(ad))$. We use the same $\eta$ for all $r$, since the algebra in Definition~\ref{s5:algebra} is defined with the original $k$. For each $C$-orbit $\Omega$ of reflecting hyperplanes we choose a representative $H$ and a braid reflection $\sigma_\Omega$ around $H$. Let $e_\Omega=e_H$. We write $\sigma=\sigma_\Omega$ and $e=e_\Omega$ when $\Omega$ is fixed. If $C=1$, then we may take $\mathcal{R}=\mathcal{R}_0$.

\emph{Step 1. Let $r\in\mathcal{R}_0$. A monic polynomial over $\mathbb{Q}$ of degree $e$ annihilates $D_\sigma^*$ on $\mathrm{H}_c^*(X_r)$.} We apply Theorem~\ref{s2:localform} to $b^{(r)}\phi$ with $kr$ in place of $k$. By Lemma~\ref{s2:reflections}(ii) we may replace $\sigma$ by the braid reflection in Theorem~\ref{s2:localform}, since the two operators are conjugate. We use the notation of Lemma~\ref{s5:positive}(ii) for $F^r$ and $b^{(r)}\phi$. Thus $F'$ on $\mathbf{L}$ is $m\mapsto\dot{b}'F^r(m)\dot{b}'^{-1}$. By Lemma~\ref{s4:levigroup} and Theorem~\ref{s2:localform}(iii) we have Hypothesis~\ref{s5:setting} for $\mathbf{L}$, $F'$, $J$ and $v\psi$, with $q^r$ and $kr$ in place of $q$ and $k$ and some multiple $\delta'$ of $\delta$. Let $t'$ be the function $t$ of Definition~\ref{s3:deft} for $X'$, and let $C'$ be the group of order $e$ in Theorem~\ref{s2:localform}(iii). By Theorem~\ref{s4:disjoint}(ii) the operators $D_{u_g}^*$ with $g\in C'$ form a basis of the algebra $\operatorname{End}_{K\mathbf{L}^{F'}}(\mathrm{H}_c^*(X'))$.

The matrix of left multiplication by $D_{\mathbf{z}}^*$ in this basis has rational entries. Indeed for $g'\in C'$ the coefficients $\nu_g$ of $D_{\mathbf{z}u_{g'}}^*$ satisfy
\begin{equation*}
 \sum_{g\in C'}\nu_g\,t'(u_gu_{g''}^{-1})=t'(\mathbf{z}u_{g'}u_{g''}^{-1})\qquad(g''\in C').
\end{equation*}
By Theorem~\ref{s4:gram}(i) the entries $t'(u_gu_{g''}^{-1})$ of the matrix and the right sides are rational. The matrix is invertible by Theorem~\ref{s4:gram}(ii). Hence $\nu_g\in\mathbb{Q}$ for all $g\in C'$. By the Cayley--Hamilton theorem the characteristic polynomial of left multiplication by $D_{\mathbf{z}}^*$ annihilates $D_{\mathbf{z}}^*$ itself. Hence by Lemma~\ref{s5:positive}(ii) it annihilates $D_\sigma^*$ on $\mathrm{H}_c^*(X_r)$.

\emph{Step 2. There is an infinite subset $\mathcal{R}$ of $\mathcal{R}_0$ such that for each orbit the roots of the polynomial in Step~1 are values at $y_0^r$ of monomials independent of $r\in\mathcal{R}$.} Let $\mu$ be a root of the polynomial in Step~1. Then $\mu$ is an eigenvalue of $D_{\mathbf{z}}^*$ on $\mathrm{H}_c^*(X')$, since otherwise $D_{\mathbf{z}}^*-\mu$ would be invertible in the endomorphism algebra. By Theorem~\ref{s2:localform}(ii) the element $\Pi_J$ for the Coxeter system $(W_{I'},I')$ is $\mathbf{z}^e$, and its length is $e\,l(\sigma)$. Hence $(D_{\mathbf{z}}^*)^{ekr\delta'}=(F'^{\,d\delta'})^*$ by~\eqref{s3:frob}. By Lemma~\ref{s5:eigen} for $\mathbf{L}$ and $F'$ with $kr$ in place of $k$ there are a unipotent character $\rho$ of $\mathbf{L}^{F'}$ and a root of unity $\xi$ with
\begin{equation*}
 \mu=\xi(q^r)^h,\qquad h=l(\sigma)-\frac{a_\rho+A_\rho}{e},\qquad 0\leq h\leq l(\sigma).
\end{equation*}
Since $eh$ is an integer and $0\leq h\leq l(\sigma)$, there are only finitely many possibilities for $h$.

By Step~1 the degree of $\mu$ over $\mathbb{Q}$ is at most $e$. Since the numbers $q^h$ belong to a fixed number field, the degree of $\xi=\mu/(q^h)^r$ is bounded independently of $r$. Hence there are only finitely many possibilities for $\xi$. By Lemma~\ref{s5:positive}(i) the number $(q^r)^{l(\sigma)}$ is an eigenvalue of $D_\sigma^*$ and therefore a root of the polynomial in Step~1. As there are finitely many orbits, we may choose an infinite set $\mathcal{R}$ such that for each orbit the $e$ pairs $(\xi_m,h_m)$ for its roots, counted with multiplicities, are independent of $r\in\mathcal{R}$, with $(\xi_1,h_1)=(1,l(\sigma))$. For each orbit let $U_m(y)=\xi_m y^{ah_m}$ for $1\leq m\leq e$. Each $\xi_m$ is a root of unity, $0\leq h_m\leq l(\sigma)$ and $eh_m$ is an integer. Since $e$ divides $a$, the exponents $ah_m$ are integers. We have $U_1(y)=y^{a\,l(\sigma)}$, and for every $r\in\mathcal{R}$ the polynomial $\prod_{m=1}^e(\lambda-U_m(y_0^r))$ annihilates $D_\sigma^*$.

\emph{Step 3. The numbers $U_1(\eta),\dots,U_e(\eta)$ are the $e$th roots of unity, each occurring once.} We define the polynomials $\gamma_j$ by
\begin{equation*}
 \prod_{m=1}^e\bigl(\lambda-U_m(y)\bigr)=\sum_{j=0}^e\gamma_j(y)\lambda^j .
\end{equation*}
For $r\in\mathcal{R}$ the polynomial on the left at $y=y_0^r$ annihilates $D_\sigma^*$ by Step~2. Let $0<j_0<e$. We multiply the relation by $(D_\sigma^*)^{-j_0}$, take the alternating trace and divide by the Euler characteristic $P_r$ of $X_r$. Since $t_r(1)=1$, we obtain
\begin{equation*}
 \gamma_{j_0}\bigl(y_0^r\bigr)=-\sum_{0\leq j\leq e,\ j\neq j_0}\gamma_j\bigl(y_0^r\bigr)\,t_r(\sigma^{j-j_0}).
\end{equation*}
The numbers $\gamma_j(y_0^r)$ are algebraic integers, since $y_0$ is an algebraic integer, each $\xi_m$ is a root of unity and the integers $ah_m$ are nonnegative by Step~2. For each $j$ in this sum we have $0<|j-j_0|<e$, and hence $\overline{\sigma}^{\,j-j_0}\neq1$. By Lemma~\ref{s5:vanish}(ii) we have $\gamma_{j_0}(\eta)=0$. Thus the polynomial at $y=\eta$ is $\lambda^e+\gamma_0(\eta)$. One root is $U_1(\eta)=\zeta^{l(\sigma)}$, whose $e$th power is $1$ by Theorem~\ref{s2:localform}(ii). Hence $\gamma_0(\eta)=-1$, and the polynomial is $\lambda^e-1$. This proves Step~3.

For each $j$ with $0\leq j<e$ there is exactly one $m$ with $U_m(\eta)=\exp(2\pi ij/e)$. Let $n_{H',j}=ah_m$ for every $H'\in\Omega$. Then $0\leq n_{H',j}\leq a\,l(\sigma)$ by Step~2, and $U_m(y)=U_{H',j}(y)$ by~\eqref{s5:U}, since the two monomials have the same degree and the same value at $\eta$. This gives~(i) and~(ii) for $\sigma$. By Lemma~\ref{s2:reflections}(ii) all braid reflections around the hyperplanes in $\Omega$ are conjugate to $\sigma$. Hence they have the same length and satisfy the same relation.
\end{proof}

\subsection{The canonical symmetrising trace}\label{s5:formsec}

Let $R$ be a commutative ring, and let $\mathcal{A}$ be an $R$-algebra that is a free $R$-module of finite rank. An $R$-linear form $f\colon\mathcal{A}\to R$ with $f(hh')=f(h'h)$ for all $h,h'\in\mathcal{A}$ is called \emph{symmetrising} if $h\mapsto f(h\,\cdot)$ is an isomorphism from $\mathcal{A}$ onto $\operatorname{Hom}_R(\mathcal{A},R)$. This property is preserved by extensions of scalars. Let $\tau_C\colon\overline{\mathbb{Q}}[C]\to\overline{\mathbb{Q}}$ be the canonical trace, that is, the symmetrising form with $\tau_C(1)=1$ and $\tau_C(z)=0$ for $1\neq z\in C$. By means of the isomorphism of Lemma~\ref{s5:eta} we regard $\tau_C$ also as a linear form on $\mathscr{H}_\eta$, where $\mathscr{H}$ is the algebra in Definition~\ref{s5:algebra}.

Let $T_u$ also denote the image of $u\in B(C)$ in $\mathscr{H}^{\mathrm{gen}}$, and let $\vee$ be the automorphism of the ring $\mathbb{Z}[u_{H,j}^{\pm1}]$ with $u_{H,j}^\vee=u_{H,j}^{-1}$. The canonical symmetrising trace $\tau^{\mathrm{gen}}$ is the symmetrising form on $\mathscr{H}^{\mathrm{gen}}$ that specialises to $\tau_C$ under $u_{H,j}\mapsto\exp(2\pi ij/e_H)$ and satisfies
\begin{equation}\label{s5:gentrace}
 \tau^{\mathrm{gen}}(T_{u^{-1}})^\vee\,\tau^{\mathrm{gen}}(T_\Pi)=\tau^{\mathrm{gen}}(T_{u\Pi})\qquad(u\in B(C)).
\end{equation}
In this equation $\Pi$ is the class in $B(C)=\pi_1(V^{\mathrm{reg}}/C,Cx)$ of the image of the loop $\lambda\mapsto e^{i\lambda}x$ with $0\leq\lambda\leq2\pi$, where $x\in V^{\mathrm{reg}}$, and it belongs to the centre of $B(C)$. The specialisation to $\tau_C$ and the equation~\eqref{s5:gentrace} are the two conditions of Brou\'e, Malle and Michel~\cite[2.1(1)]{BMM99}. They do not depend on the order in which loops are multiplied, since $\Pi$ is central. Under Hypothesis~\ref{s5:setting} the letter $\Pi$ also denotes the element $\Pi_I$, and the two definitions of $\Pi$ agree by Theorem~\ref{s2:conjthm}(ii). The form exists for every complex reflection group $C$ by~\cite[Theorem~1.2]{CCPP26}. It is unique by~\cite[Proposition~2.2]{BMM99}. In~\cite[p.~5]{CCPP26} the algebra is considered over the subring that is generated by the elementary symmetric polynomials in the variables $u_{H,0},\dots,u_{H,e_H-1}$ for all $H$ and by the inverses of the products $\prod_ju_{H,j}$. We extend the scalars, and the automorphism in~\cite[Conjecture~2.5(3)]{CCPP26} is the restriction of $\vee$. We do not use uniqueness.

For $g=\sum_ng_ny^n\in A$ let $g^\vee=\sum_n\overline{g_n}\,y^{-n}$, where the bar denotes complex conjugation. This is an automorphism of the ring $A$, and we extend it to $\overline{\mathbb{Q}}(y)$. Since $\overline{\eta}=\eta^{-1}$, we have
\begin{equation}\label{s5:star}
 g^\vee(\eta)=\overline{g(\eta)}\quad(g\in A),\qquad(y/\eta)^\vee=(y/\eta)^{-1},\qquad U_{H,j}^\vee=U_{H,j}^{-1} .
\end{equation}

\begin{lemma}\label{s5:central}
Let $\mathscr{H}$, $A$ and $\eta$ be as in Definition~\textup{\ref{s5:algebra}}, and suppose that $\mathscr{H}$ has a set $\operatorname{Irr}(\mathscr{H})$ as in Lemma~\textup{\ref{s5:irr}}. For a central element $h$ of $\mathscr{H}$ and $\chi\in\operatorname{Irr}(\mathscr{H})$ let $\omega_\chi(h)=\chi(h)/\chi(1)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\omega_\chi(h)\in A$. If $K'$ is an algebraically closed field that contains $A$, then $h$ acts as the scalar $\omega_\chi(h)$ on every simple module of $K'\otimes_A\mathscr{H}$ with the character $\chi$.
\item If $h$ is invertible and $h$ and $1$ have the same image in $\mathscr{H}_\eta$, then $\omega_\chi(h)=(y/\eta)^m$ for an integer $m$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Let $K'$ be an algebraically closed field that contains $A$. Then the algebra $K'\otimes_A\mathscr{H}$ is split, and by Lemma~\ref{s5:irr}(i) it has a simple module with the character $\chi$. Since $\chi(h)\in A$ and $\chi(1)$ is a unit of $A$, we have $\omega_\chi(h)\in A$. By Schur's lemma $h$ acts on every such module as a scalar, which is $\omega_\chi(h)$ by taking traces.

\textup{(ii)} The element $h^{-1}$ is also central. By~(i) for $h$ and $h^{-1}$ we have $\omega_\chi(h)\,\omega_\chi(h^{-1})=1$. Hence $\omega_\chi(h)$ is a unit of $A$, and it has the form $c\,y^m$ with $c\in\overline{\mathbb{Q}}^\times$ and $m\in\mathbb{Z}$. Since $h$ and $1$ have the same image in $\mathscr{H}_\eta$, the value of $\chi(h)$ at $\eta$ is $\chi(1)$. Hence $\omega_\chi(h)$ has the value $1$ at $\eta$, and $c=\eta^{-m}$.
\end{proof}

\begin{proposition}\label{s5:form}
Assume Hypothesis~\textup{\ref{s5:setting}}. Let $\mathcal{R}_0$, $a$, $y_0$, $n_{H,j}$ and $\mathcal{R}$ be as in Proposition~\textup{\ref{s5:relations}}. For $a$ and $n_{H,j}$ let $\mathscr{H}$, $A$, $\eta$ and the images $T_u$ of $u\in B(C)$ be as in Definition~\textup{\ref{s5:algebra}}. Suppose that $\mathscr{H}$ has a set $\operatorname{Irr}(\mathscr{H})$ as in Lemma~\textup{\ref{s5:irr}}. Then there are an infinite subset $\mathcal{R}'$ of $\mathcal{R}$ and an $A$-linear form $f\colon\mathscr{H}\to A$ with $f(hh')=f(h'h)$ for all $h,h'\in\mathscr{H}$ such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $f(T_u)(y_0^r)=t_r(u)$ for all $u\in B(C)$ and all $r\in\mathcal{R}'$. Moreover $f(1)=1$, and the specialisation of $f$ at $y=\eta$ is the canonical trace $\tau_C$ on $\mathscr{H}_\eta\cong\overline{\mathbb{Q}}[C]$, where $\tau_C$ takes an element of the group algebra to the coefficient of $1$.
\item The form $f$ is symmetrising. For the generic Hecke algebra $\mathscr{H}^{\mathrm{gen}}$ of $C$ with parameters $u_{H,j}$ let $\tau^{\mathrm{gen}}$ be the canonical symmetrising trace of Section~\textup{\ref{s5:formsec}}. Let $\tau'$ be a symmetrising form on $\mathscr{H}^{\mathrm{gen}}$ that specialises to $\tau_C$ under $u_{H,j}\mapsto\exp(2\pi ij/e_H)$ and satisfies~\eqref{s5:gentrace} with $\tau'$ in place of $\tau^{\mathrm{gen}}$. Then $f$ is obtained from $\tau'$ by the extension of scalars $u_{H,j}\mapsto U_{H,j}(y)$ with the functions $U_{H,j}$ in~\eqref{s5:U}. In particular $f$ is obtained in this way from $\tau^{\mathrm{gen}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(i)} Let $r\in\mathcal{R}$. By Proposition~\ref{s5:relations}(ii) the map $T_u\mapsto D_u^*$ induces a homomorphism from $K\otimes_{\overline{\mathbb{Q}}}\mathscr{H}_{y_0^r}$ to $\operatorname{End}_{KG_r}(\mathrm{H}_c^*(X_r))$. By Theorem~\ref{s4:disjoint}(ii) it is surjective and the target has dimension $|C|$. The source has dimension $|C|$ by Lemma~\ref{s5:eta}. Hence the homomorphism is bijective. The target is semisimple, since $KG_r$ is semisimple, and therefore $\mathscr{H}_{y_0^r}$ is semisimple. By Lemma~\ref{s5:irr}(ii) and the double centraliser theorem there is a decomposition $\mathrm{H}_c^*(X_r)\cong\bigoplus_\chi S_{\chi,r}\otimes\rho_{\chi,r}$ with $\chi\in\operatorname{Irr}(\mathscr{H})$, where $S_{\chi,r}$ is a simple module with the character $\chi_{y_0^r}$ and the $\rho_{\chi,r}$ are pairwise nonisomorphic simple $KG_r$-modules. By Lemma~\ref{s5:eigen}(i) for $F^r$ their characters are unipotent, and each of them occurs in exactly one degree $i$. By Lemma~\ref{s5:degrees}(ii) there is an infinite subset $\mathcal{R}'$ of $\mathcal{R}$ such that the sign $\varepsilon_\chi=(-1)^i$ and the degree polynomial $\operatorname{Deg}_\chi$ of $\rho_{\chi,r}$ do not depend on $r\in\mathcal{R}'$, for all $\chi$. The polynomials $\operatorname{Deg}_\chi$ are not $0$. Let
\begin{equation*}
 \operatorname{Deg}_X(y)=\sum_\chi\varepsilon_\chi\,\chi(1)\operatorname{Deg}_\chi(y).
\end{equation*}
By Lemma~\ref{s5:degrees}(i) for $F^r$ the alternating trace of $D_u^*$ on $\mathrm{H}_c^*(X_r)$ is $\sum_\chi\varepsilon_\chi\operatorname{Deg}_\chi(q^r)\,\chi(T_u)(y_0^r)$ for all $r\in\mathcal{R}'$ and $u\in B(C)$. For $u=1$ this shows that $\operatorname{Deg}_X(q^r)=P_r\neq0$. Hence $\operatorname{Deg}_X\neq0$, and we can define
\begin{equation*}
 f=\sum_\chi f_\chi\,\chi,\qquad f_\chi=\frac{\varepsilon_\chi\operatorname{Deg}_\chi(y^a)}{\operatorname{Deg}_X(y^a)}\in\overline{\mathbb{Q}}(y)^\times.
\end{equation*}
This is an $A$-linear map from $\mathscr{H}$ to $\overline{\mathbb{Q}}(y)$ with $f(hh')=f(h'h)$ for all $h,h'\in\mathscr{H}$ and $f(1)=1$. Since $y_0^a=q$, we have $f(T_u)(y_0^r)=t_r(u)$ for all $u\in B(C)$ and $r\in\mathcal{R}'$. By Lemma~\ref{s5:vanish} we have $f(T_u)\in A$ for all $u\in B(C)$, and $f(T_u)(\eta)=0$ if $\overline{u}\neq1$. The elements $T_u$ generate the $A$-module $\mathscr{H}$, and hence $f$ has values in $A$. If $\overline{u}=1$, then $T_u$ and $1$ have the same image in $\mathscr{H}_\eta$, and therefore $f(T_u)(\eta)=f(1)(\eta)=1$. Hence the specialisation of $f$ at $y=\eta$ is $\tau_C$.

\textup{(ii)} We first show that $f$ is symmetrising. Let $g\in A$ be the determinant of the matrix $\bigl(f(T_{u_z}T_{u_{z'}}^{-1})\bigr)_{z,z'\in C}$. By~(i) and Theorem~\ref{s4:gram}(ii) for $F^r$ the numbers $g(y_0^r)$ with $r\in\mathcal{R}'$ are units of $\mathbb{Z}[1/p]$. Hence $g\neq0$, and $g^{-1}\in A$ by Lemma~\ref{s5:laurent}. Let $(h_i)$ be a basis of the $A$-module $\mathscr{H}$. By Lemma~\ref{s5:eta} it has $|C|$ elements. We express the elements $T_{u_z}$ and $T_{u_{z'}}^{-1}$ in this basis. Then $g$ is the product of $\det\bigl(f(h_ih_j)\bigr)_{i,j}$ and two elements of $A$. Since $g$ is a unit of $A$, all three factors are units of $A$, and $f$ is symmetrising.

Let $f'$ be the form on $\mathscr{H}$ that is obtained from $\tau'$ by the extension of scalars in~(ii). It is symmetrising, and its specialisation at $y=\eta$ is $\tau_C$, since $U_{H,j}(\eta)=\exp(2\pi ij/e_H)$. The extension of scalars is compatible with $\vee$ by~\eqref{s5:star}. Therefore
\begin{equation}\label{s5:invu}
 f'(T_{u^{-1}})^\vee\,f'(T_\Pi)=f'(T_{u\Pi})\qquad(u\in B(C)).
\end{equation}
We have $f'(T_\Pi)(\eta)=1$, since $\overline{\Pi}=1$. Hence $f'(T_\Pi)\neq0$, and~\eqref{s5:invu} for $u=1$ shows that $f'(1)=1$. The normalisation $f'(1)=1$ and the arguments in Steps~1 and~2 are due to Brou\'e, Malle and Michel~\cite[Lemma~1.29 and Proposition~2.2]{BMM99}. For a central element $h$ of $\mathscr{H}$ and $\chi\in\operatorname{Irr}(\mathscr{H})$ let $\omega_\chi(h)=\chi(h)/\chi(1)$ be as in Lemma~\ref{s5:central}. We shall use the action of $T_\Pi$ and the orders at $0$ in~\eqref{s5:invu} to show that the ratios of corresponding coefficients of the irreducible characters in $f$ and $f'$ are all equal.

\emph{Step 1. There are integers $m_\chi$ with $f'=\sum_\chi(y/\eta)^{m_\chi}f_\chi\,\chi$.} Since $f$ is symmetrising, there is a unique $\gamma\in\mathscr{H}$ with $f'(h)=f(\gamma h)$ for all $h\in\mathscr{H}$. The map $h\mapsto\gamma h$ is an isomorphism, since $h\mapsto f'(h\,\cdot)$ and $h\mapsto f(h\,\cdot)$ are isomorphisms. Hence $\gamma$ is invertible. It is central, since $f((\gamma h-h\gamma)h')=f'(hh')-f'(h'h)=0$ for all $h,h'\in\mathscr{H}$. The forms $f$ and $f'$ have the same specialisation $\tau_C$ at $\eta$, and $\tau_C$ is symmetrising. Hence $\gamma$ and $1$ have the same image in $\mathscr{H}_\eta$, and by Lemma~\ref{s5:central}(ii) we have $\omega_\chi(\gamma)=(y/\eta)^{m_\chi}$ for an integer $m_\chi$. By Lemma~\ref{s5:central}(i) we have $\chi(\gamma h)=\omega_\chi(\gamma)\chi(h)$ for all $h\in\mathscr{H}$. The assertion follows, since $f'(h)=f(\gamma h)$.

\emph{Step 2. We have $\chi(T_{u^{-1}})^\vee=\chi(T_u)$ for all $\chi\in\operatorname{Irr}(\mathscr{H})$ and $u\in B(C)$.} Let $K'$ be an algebraic closure of $\overline{\mathbb{Q}}(y)$. We extend $\vee$ to an automorphism of $K'$. Let $\varrho$ be a matrix representation of $\mathscr{H}$ over $K'$ with the character $\chi$. By~\eqref{s5:relH} and the last equation in~\eqref{s5:star} there is a representation $\varrho'$ of $\mathscr{H}$ such that $\varrho'(T_u)$ is obtained from the transposed matrix of $\varrho(T_u)^{-1}$ by applying $\vee$ to its entries. The representation $\varrho'$ is irreducible, since $\varrho$ is irreducible. By Lemma~\ref{s5:irr}(i) its character $\chi'$ belongs to $\operatorname{Irr}(\mathscr{H})$, and $\chi'(T_u)=\chi(T_{u^{-1}})^\vee$ for all $u\in B(C)$. By the first equation in~\eqref{s5:star} we have $\chi'_\eta=\chi_\eta$, since $\overline{\lambda(z^{-1})}=\lambda(z)$ for every character $\lambda$ of $C$ and $z\in C$. Hence $\chi'=\chi$ by Lemma~\ref{s5:irr}(ii).

Let $a_\chi$ be the order of vanishing of $\operatorname{Deg}_\chi$ at $0$, and let $A_\chi$ be its degree.

\emph{Step 3. We have $\omega_\chi(T_\Pi)=(y/\eta)^{a(N-a_\chi-A_\chi)}$.} By Lemma~\ref{s5:central}(ii) we have $\omega_\chi(T_\Pi)=(y/\eta)^n$ for an integer $n$, since $\Pi$ is central and $\overline{\Pi}=1$. Let $r\in\mathcal{R}'$. By~\eqref{s3:frob} for $F^r$ the element $\Pi^{kr\delta}$ acts on $\mathrm{H}_c^*(X_r)$ as the $d$th power of $(F^{r\delta})^*$. By Schur's lemma $T_\Pi$ acts as the scalar $\omega_\chi(T_\Pi)(y_0^r)$ on the summand $S_{\chi,r}\otimes\rho_{\chi,r}$ in the proof of~(i), and the degree polynomial of $\rho_{\chi,r}$ is $\operatorname{Deg}_\chi$. Hence by Lemma~\ref{s5:eigen}(ii) for $F^r$ and $b^{(r)}\phi$ the absolute value of $\omega_\chi(T_\Pi)(y_0^r)^{kr\delta}$ is $(q^r)^{\delta kr(N-a_\chi-A_\chi)}$. Since $|\eta|=1$ and $q=y_0^a$, it follows that $n=a(N-a_\chi-A_\chi)$.

\emph{Step 4. We have $f'=f$.} The elements $T_u$ generate the $A$-module $\mathscr{H}$, and the characters $\chi$ are linearly independent. By Steps~1 and~2 and Lemma~\ref{s5:central}(i) the equation~\eqref{s5:invu} for all $u$ is therefore equivalent to
\begin{equation*}
 (y/\eta)^{-m_\chi}f_\chi^\vee\,f'(T_\Pi)=(y/\eta)^{m_\chi}\omega_\chi(T_\Pi)\,f_\chi\qquad(\chi\in\operatorname{Irr}(\mathscr{H})).
\end{equation*}
Let $a_X$ be the order of vanishing of $\operatorname{Deg}_X$ at $0$, let $A_X$ be its degree, and let $m'$ be the order of $f'(T_\Pi)$ at $0$. We compare the orders at $0$ of the two sides. The order of $f_\chi$ is $a(a_\chi-a_X)$. The order of $f_\chi^\vee$ is $a(A_X-A_\chi)$, since $\vee$ replaces $y$ by $y^{-1}$. By Step~3 we obtain
\begin{equation*}
 2m_\chi=m'+a(A_X-A_\chi)-a(a_\chi-a_X)-a(N-a_\chi-A_\chi)=m'+a(a_X+A_X-N) .
\end{equation*}
Hence $m_\chi=m$ does not depend on $\chi$, and $f'=(y/\eta)^mf$. Since $f'(1)=f(1)=1$, we have $m=0$ and $f'=f$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:end}}{1.2}}\label{s5:mainsec}

\begin{proof}
\emph{Step 1. We may assume Hypothesis~\textup{\ref{s5:setting}}, and \textup{(i)} holds.} By Theorem~\ref{s2:eigenvector}\textup{(iii)} and Lemma~\ref{s2:conjugation}\textup{(i)} there is a ribbon $u_0\colon I\to J$ such that $u_0^{-1}(b\phi)u_0=b'\phi$ satisfies Hypothesis~\ref{s3:nonext}. By Proposition~\ref{s3:action}(iii) the operator $D_{u_0}^*$ is an isomorphism of $KG$-modules from $\mathrm{H}_c^*(X(J,b'\phi))$ onto $\mathrm{H}_c^*(X)$ that preserves the degrees, and it takes the action of $u_0^{-1}uu_0\in C_{\mathcal{C}}(b'\phi)$ to the action of $u\in C_{\mathcal{C}}(b\phi)$.

Let $V'$ and $C'$ be the eigenspace and the complex reflection group defined by $b'\phi$. By Lemma~\ref{s2:conjugation}(i) we have $V'=\overline{u_0}^{\,-1}V$ and $C'=\overline{u_0}^{\,-1}C\,\overline{u_0}$, and $\kappa\colon u\mapsto u_0^{-1}uu_0$ is an isomorphism from $B(C)=C_{\mathcal{C}}(b\phi)$ onto $B(C')=C_{\mathcal{C}}(b'\phi)$. It preserves the length, and $\overline{\kappa(u)}=\overline{u_0}^{\,-1}\,\overline{u}\,\overline{u_0}$. Let $H$ be a reflecting hyperplane of $C$ in $V$. By Lemma~\ref{s2:reflections}(i), applied to $u_0$ and to $u_0^{-1}$, the isomorphism $\kappa$ maps the set of braid reflections around $H$ onto the set of braid reflections around $H'=\overline{u_0}^{\,-1}H$. If assertion~(ii) holds for $b'\phi$ with the integers $n_{H',j}$, then we take $n_{H,j}=n_{H',j}$ for $b\phi$, and $\kappa$ induces an isomorphism from $\mathcal{H}_q(C)$ onto $\mathcal{H}_q(C')$.

The group $C_{\mathcal{C}}(b\phi)$ is regarded as $B(C)$ by means of the isomorphism of Theorem~\ref{s2:conjthm}(ii) for a point $\widetilde{x}$ of $\widetilde{M}_I^T$, where $T$ is the homeomorphism in Hypothesis~\ref{s2:setting} for $b\phi$. By this theorem the element $\Pi$ in~\eqref{s5:gentrace} is $\Pi_I$ for every choice of $\widetilde{x}$, and for $b'\phi$ it is $\Pi_J$. We have $\kappa(\Pi_I)=\Pi_J$ by~\eqref{s2:morphisms}. Consider the isomorphism of the generic Hecke algebras of $C$ and $C'$ that is induced by $\kappa$ and by $u_{H,j}\mapsto u_{H',j}$. Under $u_{H,j}\mapsto\exp(2\pi ij/e_H)$ it specialises to the isomorphism of the group algebras of $C$ and $C'$ with $z\mapsto\overline{u_0}^{\,-1}z\,\overline{u_0}$, which takes $\tau_C$ to $\tau_{C'}$. The map $u_{H,j}\mapsto u_{H',j}$ commutes with $\vee$. Hence the isomorphism takes the symmetrising forms on the generic Hecke algebra of $C$ that satisfy the two conditions in Section~\ref{s5:formsec} to those on the generic Hecke algebra of $C'$. We prove~(iii) for the specialisation $\tau$ of every symmetrising form that satisfies these conditions. Therefore the assertions for $b'\phi$ imply those for $b\phi$. Under Hypothesis~\ref{s5:setting} assertion~(i) holds by Theorem~\ref{s4:disjoint}(i), and $P\neq0$ by Lemma~\ref{s4:euler}(i).

\emph{Step 2. For a suitable choice of $a$ and $n_{H,j}$ in Definition~\textup{\ref{s5:algebra}} we have $t(u)=f(T_u)(q^{1/a})$ for all $u\in B(C)$, where $T_u$ is the image of $u$ in $\mathscr{H}$ and $f$ is the form in Proposition~\textup{\ref{s5:form}}.} Let $a_0$ be the integer that is denoted by $a$ in~(ii), and let $a'$ be as in Lemma~\ref{s5:irr}. From now on let $a=a_0a'$ and $y_0=q^{1/a}$. Let $L_0=\mathbb{Q}(y_0,\exp(2\pi i/(d\delta)))$. For infinitely many primes $r$ not dividing $pd\delta$ the ring of integers of $L_0$ has a prime ideal of residue degree $1$ over $r$. Indeed let $\beta$ be an algebraic integer with $L_0=\mathbb{Q}(\beta)$, and let $g$ be its minimal polynomial. By Schur's theorem on prime divisors of polynomial values, $g$ has a root modulo $r$ for infinitely many primes $r$. If $r$ does not divide the discriminant of $g$, then the index of $\mathbb{Z}[\beta]$ in the ring of integers of $L_0$ is prime to $r$. In this case a root of $g$ modulo $r$ gives a prime ideal of residue degree $1$ over $r$.

Let $\mathcal{R}_0$ be the set of these primes. For each $r\in\mathcal{R}_0$ choose such a prime ideal $\mathfrak{r}_0$. Since the $d\delta$th roots of unity remain distinct in the residue field, $r\equiv1\pmod{d\delta}$. Also $y_0$ is integral since $q^\delta$ is a power of $p$, and $y_0^r\equiv y_0$ modulo $\mathfrak{r}_0$. Let $\mathcal{R}$ and $n^0_{H,j}$ be the set of primes and the integers in Proposition~\ref{s5:relations} for $\mathcal{R}_0$ and $a_0$, and let $n_{H,j}=a'n^0_{H,j}$. The multiplication of $a_0$ and $n^0_{H,j}$ by $a'$ leaves $U_{H,j}(q^{r/a})$ unchanged for every $r\geq1$. Hence the assertions of Proposition~\ref{s5:relations}(i) and~(ii) hold for $a$, $y_0$ and $n_{H,j}$ with the same $\mathcal{R}$. For $r=1$ we see that the relations~\eqref{s1:relations} and the specialisation of a symmetrising form are the same for $a_0,n^0_{H,j}$ and for $a,n_{H,j}$. For Theorem~\ref{thm:end}\textup{(ii)} we take the integers $n^0_{H,j}$. They satisfy $n^0_{H,j}\leq a_0\,l(\sigma)$, and it is enough to prove the isomorphism in~(ii) and the formula in~(iii) with $a$ and $n_{H,j}$ in place of $a_0$ and $n^0_{H,j}$. By Lemma~\ref{s5:irr} for $a_0$ and $n^0_{H,j}$ the algebra $\mathscr{H}$ for $a$ and $n_{H,j}$ has the required set $\operatorname{Irr}(\mathscr{H})$. Let $f$ and $\mathcal{R}'$ be as in Proposition~\ref{s5:form}. We show that
\begin{equation}\label{s5:atq}
 t(u)=f(T_u)(y_0)\qquad(u\in B(C)).
\end{equation}
Let $u\in B(C)$, and let $L$ be a number field that contains $L_0$ and the coefficients of $f(T_u)$. Let $r\in\mathcal{R}'$ be so large that $r$ does not divide $P$ and that the coefficients of $f(T_u)$ are integral at all prime ideals of $L$ over $r$. Since $\mathcal{R}'\subseteq\mathcal{R}_0$, we can choose a prime ideal $\mathfrak{r}$ of $L$ above $\mathfrak{r}_0$. Then $y_0^r\equiv y_0\pmod{\mathfrak{r}}$. As $y_0^{a\delta}$ is a power of $p$ and $r\neq p$, the number $y_0$ is a unit at $\mathfrak{r}$. Thus by Proposition~\ref{s5:form}(i) and Lemma~\ref{s3:congruence} we have
\begin{equation*}
 f(T_u)(y_0)\equiv f(T_u)(y_0^r)=t_r(u)\equiv t(u)\pmod{\mathfrak{r}}.
\end{equation*}
By Lemma~\ref{s3:traces} the numbers $t(u)$ and $t_r(u)$ are rational. A nonzero element of $L$ has positive valuation at only finitely many prime ideals. As $\mathcal{R}'$ is infinite, this proves~\eqref{s5:atq}.

\emph{Step 3. The assertions \textup{(ii)} and \textup{(iii)} hold.} By~\eqref{s1:relations} and~\eqref{s5:U} we have $\mathcal{H}_q(C)=K\otimes_{\overline{\mathbb{Q}}}\mathscr{H}_{y_0}$. Let $h\in K[B(C)]$ be an element whose image in $\mathcal{H}_q(C)$ is $0$. The linear extension of~\eqref{s5:atq} shows that the alternating trace of $hh'$ on $\mathrm{H}_c^*(X)$ is $0$ for all $h'\in K[B(C)]$. By Theorem~\ref{s4:disjoint} the operators $D_u^*$ span the algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X))$, which is semisimple, and each simple $KG$-module occurs in at most one degree. Hence the alternating trace is a linear combination of the irreducible characters of this algebra with nonzero coefficients. If the corresponding simple $KG$-module $M$ occurs in degree $n$, then the coefficient is $(-1)^n\dim_K M$. Thus the alternating trace defines a nondegenerate bilinear form on the algebra. It follows that $h$ acts on $\mathrm{H}_c^*(X)$ as $0$. Therefore the map in~(ii) is defined and surjective. Both algebras have dimension $|C|$ by Theorem~\ref{s4:disjoint}(ii) and Lemma~\ref{s5:eta}. This proves~(ii). Let $\tau$ be the specialisation to $\mathcal{H}_q(C)$ of a symmetrising form on the generic Hecke algebra of $C$ that satisfies the two conditions in Section~\ref{s5:formsec}. Since $\mathcal{H}_q(C)=K\otimes_{\overline{\mathbb{Q}}}\mathscr{H}_{y_0}$, we have $\tau(u)=f(T_u)(y_0)$ for all $u\in B(C)$ by Proposition~\ref{s5:form}(ii), and~(iii) follows from~\eqref{s5:atq}.
\end{proof}

\begin{remark}\label{s5:comparison}
Assume the hypotheses of Theorem~\ref{thm:conj}, and let $V=\ker(\overline{b}\phi-\exp(2\pi ik/d))$. The conjectures of Digne and Michel~\cite[Conjectures~8.9 and~9.1(i)]{DM14} hold by Theorem~\ref{thm:conj}. Indeed $N_W(W_I\overline{b}\phi)=N_W(V)$ by~\cite[Lemma~8.7(i)]{DM14}. For the assertions on cohomology we assume the hypotheses and use the notation of Theorem~\ref{thm:end}. The conjectures in~\cite[Conjectures~9.1(ii) and~(iii)]{DM14} hold by Theorem~\ref{thm:end}. In~\cite[Conjecture~9.1(ii)]{DM14} we take the special representation to be the virtual representation on $\sum_n(-1)^n\mathrm{H}_c^n(X,K)$, as in~\cite[Section~2]{DM06}. In~\cite[Conjecture~2.5(i)]{DM06} a virtual character of the Hecke algebra is attached to every simple $KG$-module by means of its multiplicity spaces in this alternating sum. It is zero for the modules which do not occur in the cohomology, and irreducibility up to sign concerns the nonzero virtual characters.

Digne and Michel~\cite[Section~5.1, p.~159]{DM14} conjectured that two periodic elements of $B^+\phi$ of the same period are cyclically conjugate when $\phi\ne1$. Suppose that $(b_i\phi)^{d_i}=\mathbf{w}_0^{m_i}\phi^{d_i}$ for $i=1,2$, where $d_i$ and $m_i$ are positive integers. By~\cite[Definition~3.10]{DM14} equality of the periods means that $d_1/m_1=d_2/m_2$. Take $d=2d_1d_2$ and $k=m_1d_2=m_2d_1$. Since $\phi$ fixes $\mathbf{w}_0$ and $\mathbf{w}_0^2=\boldsymbol{\pi}$, raising the two equalities to the powers $d/d_i$ gives $(b_i\phi)^d=\boldsymbol{\pi}^k\phi^d$ for $i=1,2$. Both elements are non-extendable at $\varnothing$ by Theorem~\ref{s2:nonextthm}\textup{(ii)}, so the assertion follows from Theorem~\ref{thm:conj}\textup{(i)}.

Suppose that $I=\varnothing$ and $k=1$. Then $C_{\mathcal{C}}(b\phi)$ is the full centraliser in $B$. By Theorem~\ref{s2:conjthm}\textup{(iii)} each element of this group has the form $u\boldsymbol{\pi}^{-m}$ with a positive braid $u$ in the group and $m\ge0$. Both $u$ and $\boldsymbol{\pi}$ are products of braids that define successive cyclic conjugations from $b\phi$ to itself. By Theorem~\ref{thm:conj}\textup{(i)} any two $d$th roots of $\boldsymbol{\pi}$ are related by successive cyclic conjugations. These are the conjectures of Digne and Michel~\cite[Conjectures~2.1 and~2.2]{DM06}. The assertion on the centraliser was already proved in~\cite[Section~5.2.1]{DM14}. Digne and Michel~\cite[Conjecture~2.3]{DM06} conjectured that the homomorphism from $B(C)$ to the centraliser of $b\phi$ in $B$ defined in~\cite[Section~3]{DM06} is an isomorphism. This conjecture is due to Bessis, Digne and Michel~\cite[Conjecture~0.1]{BDM02} for $\phi=1$ and $W$ irreducible. By Remark~\ref{s2:dmhom} this homomorphism is the isomorphism $B(C)\cong C_{\mathcal{C}}(b\phi)$ of Theorem~\ref{s2:conjthm}\textup{(ii)}. For $\phi=1$ this also proves the equality in~\cite[Conjectures~5.7(2)]{BM97}. Indeed the subgroup in~\cite[Proposition~5.6(2)]{BM97} is generated by the products of braids which define successive cyclic conjugations from $b$ to itself.

By Theorem~\ref{thm:end}\textup{(ii)} the action factors through a specialised cyclotomic Hecke algebra as conjectured in~\cite[Conjecture~2.4]{DM06}. Let $\rho$ run over representatives of the isomorphism classes of simple $KG$-modules occurring in the cohomology, and let $S_\rho$ be the multiplicity space of $\rho$. By Schur's lemma the algebra $\operatorname{End}_{KG}(\bigoplus_n\mathrm{H}_c^n(X,K))$ is the product of the algebras $\operatorname{End}_K(S_\rho)$. Thus the spaces $S_\rho$ are the simple $\mathcal{H}_q(C)$-modules, up to isomorphism and without repetition. By Theorem~\ref{thm:end}\textup{(i)} each simple constituent of the cohomology occurs in only one degree. Hence the nonzero virtual characters of $\mathcal{H}_q(C)$ obtained from the multiplicity spaces in the alternating sum are, up to sign, its irreducible characters, each occurring once. This proves the assertions in~\cite[Conjectures~2.5(i) and~2.6]{DM06} with the convention on nonzero virtual characters. The trace formula of Theorem~\ref{thm:end}\textup{(iii)} proves the assertion in~\cite[Conjecture~2.5(ii)]{DM06}.

For $b=\boldsymbol{\pi}$ the flag module in~\eqref{s1:flags} uses the specialisation denoted by $f'$ in~\cite[p.~58]{DM06}. Their variable $x^{1/2}$ has the opposite sign to $v$ in the convention of~\cite[Section~5.3]{DMR07}. The specialisations $f'$ and $f$ are interchanged by the change of sign in either convention. Thus Theorem~\ref{thm:full} gives exactly the pairing of $\rho_\chi$ with $(\chi^\natural)_q$ in~\cite[Conjecture~7.3]{DM06}.
\end{remark}

\begin{remark}\label{s5:twistedG}
We give one consequence of Theorem~\ref{thm:end}\textup{(i)} in twisted type $\mathsf{G}_2$. In the notation of Digne, Michel and Rouquier~\cite[Th\'eor\`eme~4.4.4]{DMR07} we have $\varepsilon_n=-1$ for every $n\ge0$. Indeed let $(W,S)$ be of type $\mathsf{G}_2$ with $S=\{s,t\}$ and $\phi(s)=t$. For the longest element $w_0$ of $W$ we have $\mathbf{w}_0=(\mathbf{s}\mathbf{t})^3$ and $\boldsymbol{\pi}=\mathbf{w}_0^2$. Let $b=\mathbf{s}\mathbf{t}\mathbf{s}\,\mathbf{w}_0^n$. Since $\mathbf{w}_0$ is central and fixed by $\phi$, we have $(b\phi)^2=\mathbf{w}_0^{2n+1}\phi^2$ and $(b\phi)^4=\boldsymbol{\pi}^{2n+1}\phi^4$. We take $I=\varnothing$, $d=4$ and $k=2n+1$ in Theorem~\ref{thm:end}. Let $\zeta_{12}=\exp(2\pi i/12)$. The sums of characters denoted by $A$ and $B$ in the table of~\cite[Th\'eor\`eme~4.4.4]{DMR07} have exactly two common constituents, $\rho_{\zeta_{12}^5}$ and $\rho_{\zeta_{12}^7}$, each with multiplicity $1$ in both sums. Since the Ennola involution interchanges these sums, it permutes their common constituents. Hence by the row for $\mathbf{s}\mathbf{t}\mathbf{s}$ each of these characters has multiplicity $1+\varepsilon_n$ in each of the degrees $7n+3$ and $7n+4$. By Theorem~\ref{thm:end}\textup{(i)} this multiplicity is zero.
\end{remark}

\begin{example}\label{s5:sltwo}
Let $\mathbf{G}$, $F$, $q$, $G$, $\ell$, $K$, $W$, $S$, $s$, $\phi$, $I$, $b$, $d$, $k$ and $C$ be as in Example~\ref{s4:sltwo}, and let $X=X(b\phi)$. Then $C=W$, the only reflecting hyperplane is $H=\{0\}$, and its pointwise stabiliser has order $e_H=2$. Let $B$ be the braid group of $W$. The group $B(C)=B$ is generated by $\mathbf{s}$, which is the braid reflection around $H$ by Theorem~\ref{s2:localform}(ii), since $B$ is abelian. By Example~\ref{s4:sltwo} the operator $D_{\mathbf{s}}^*$ acts as $1$ on $\mathrm{H}_c^1(X,K)$, which has dimension $q$, and as $q$ on the line $\mathrm{H}_c^2(X,K)$. In Theorem~\ref{thm:end} we have $a=2$, and $\eta=i$ in Definition~\ref{s5:algebra}. By Theorem~\ref{thm:end}(ii) the functions $U_{H,0}(y)=(y/i)^{n_{H,0}}$ and $U_{H,1}(y)=-(y/i)^{n_{H,1}}$ have the values $1$ and $q$ at $y=\sqrt{q}$, in some order. The absolute values show that one of the integers $n_{H,0}$ and $n_{H,1}$ is $0$ and the other one is $2$. If $n_{H,0}=2$, then $U_{H,0}(\sqrt{q})=-q$. Hence $n_{H,0}=0$ and $n_{H,1}=2$ for every $q$, and the relation~\eqref{s5:relH} is $(\mathbf{s}-1)(\mathbf{s}-y^2)=0$. Let $\mathscr{H}$ and $T_u$ for $u\in B(C)$ be as in Definition~\ref{s5:algebra} for these integers. Let $f$ be the form on $\mathscr{H}$ obtained from the canonical symmetrising trace $\tau^{\mathrm{gen}}$ of Section~\ref{s5:formsec} by the substitution $u_{H,j}\mapsto U_{H,j}(y)$ for $j=0,1$. The Euler characteristic of $X$ is $P=1-q$. By Theorem~\ref{thm:end}(iii) for each $j\in\mathbb{Z}$ the function $(1-y^2)f(T_{\mathbf{s}^j})$ has the value $q^j-q$ at $y=\sqrt{q}$ for every prime power $q$. A Laurent polynomial is determined by its values at infinitely many points. Therefore
\begin{equation*}
 f(T_{\mathbf{s}^j})=\frac{y^{2j}-y^2}{1-y^2}\qquad(j\in\mathbb{Z}).
\end{equation*}
At $y=i$ this function has the value $1$ if $j$ is even and $0$ if $j$ is odd. The characters of $\mathscr{H}$ with the values $1$ and $y^2$ at $T_{\mathbf{s}}$ specialise at $y=i$ to the trivial and to the nontrivial character of $C$. At $y=\sqrt{q}$ the simple modules with these characters occur in $\mathrm{H}_c^1(X,K)$ and in $\mathrm{H}_c^2(X,K)$, respectively.
\end{example}

\section{The degrees of cohomology}\label{s6:section}

In this section we prove Theorem~\ref{thm:degree}, and in Section~\ref{s6:ordsec} we deduce results on ordinary cohomology. With the notation of Theorem~\ref{thm:degree}(i) we use complexes of Soergel bimodules to determine the degrees of cohomology in the following way. Let $b_+=\mathbf{w}_Ib$, where $w_I$ is the longest element of $W_I$. The eigenspace of $(D_{\mathbf{w}_I}^*)^2$ for $q^{2l(w_I)}$ on $\mathrm{H}_c^*(X(b_+\phi),K)$ is isomorphic to the cohomology with compact support of $X(I,b\phi)$ with degrees and weights increased by $2l(w_I)$. Thus the difference between degree and weight is unchanged. The compactification in~\cite[2.3.4]{DMR07} leads to a complex whose terms are direct sums of cohomology groups of smooth projective varieties, see~\eqref{s6:ss}. The part of weight~$j$ of its $c$th cohomology group is canonically isomorphic to the part of weight~$j$ of $\mathrm{H}_c^{c+j}(X(b_+\phi),K)$. For each simple $\mathcal{H}_q(C)$-module we compute the weight from the action of the braid $\Pi_I$ of Section~\ref{s2:ribbons}. To find the index $c$ we construct from Soergel bimodules a complex of modules over $\overline{\mathbb{Q}}[x,x^{-1}]$. This complex depends only on the Coxeter system, on $\phi$, on a word for $b_+$ and on the choice of a reduced word for each element of $W$. Let $(\mathbf{G},F)$ be any pair as in Theorem~\ref{thm:degree}(i) with $\mathbf{G}$ semisimple. After extension of scalars to $K$ the fibre at $x=q$ is obtained by applying $\operatorname{Hom}_{KG}(\mathcal{V},-)$ to the complex $\bigoplus_j E_1^{\bullet,j}$ in~\eqref{s6:ss}, where $\mathcal{V}$ is a $KG$-module containing every irreducible constituent of $\mathrm{H}_c^*(X(b_+\phi),K)$. By Theorem~\ref{thm:end}(i) the cohomology groups with compact support of $X(I,b\phi)$ in different degrees have no common constituent. Therefore traces on the cohomology of the complex over $\overline{\mathbb{Q}}[x,x^{-1}]$ determine the index $c$ of each constituent of $\mathrm{H}_c^*(X(I,b\phi),K)$. In this section the letter $c$ denotes such an index, and not the element $\overline{b}\phi$ of $W\phi$ as in Sections~\ref{s2:sec} to~\ref{s5:section}.

\subsection{Pairs of the same type and the main theorem}\label{s6:statement}

\begin{definition}\label{s6:type}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$. A \emph{pair of type} $(W,S,\phi)$ consists of $\mathbf{G}$ and $F$ with $p$, $\mathbf{T}$, $\mathbf{B}$, $\delta$ and $q$ as in Hypothesis~\ref{s3:group}, together with an isomorphism from $(W,S)$ onto the Coxeter system of $\mathbf{G}$ that takes $\phi$ to the automorphism induced by $F$. We denote the pair by $(\mathbf{G},F)$, and we regard $(W,S)$ as the Coxeter system of $\mathbf{G}$ by means of the isomorphism. If $\mathbf{G}$ and $F$ are taken with two different isomorphisms, then we obtain two different pairs.
\end{definition}

Let $(\mathbf{G},F)$ be a pair of type $(W,S,\phi)$, and let $i\geq0$ be an integer. Since $\phi^\delta=1$, we obtain a pair $(\mathbf{G},F^{1+i\delta})$ of the same type with $q^{1+i\delta}$ in place of $q$ and with the same $p$, $\mathbf{T}$, $\mathbf{B}$, $\delta$ and the same isomorphism. A pair of type $(W,S,\phi)$ does not always exist. For example there is none if $W$ is a dihedral group of order $10$.

\begin{hypothesis}\label{s6:setting}
Assume Hypothesis~\ref{s2:setting}, and suppose that there is a pair of type $(W,S,\phi)$ as in Definition~\ref{s6:type}. Let $\Pi_I$ be as in Section~\ref{s2:ribbons} and let $l\colon B\to\mathbb{Z}$ be the homomorphism with $l(\mathbf{s})=1$ for $s\in S$. We regard the centraliser $C_{\mathcal{C}}(b\phi)$ of Definition~\ref{s2:periodicdef} as the braid group $B(C)$ by means of the isomorphism of Theorem~\ref{s2:conjthm}(ii) for a point of $\widetilde{M}_I^T$.
\end{hypothesis}

The scalar products of the vectors $\alpha_s\in E$ with $s\in S$ are determined by the orders of the products of two elements of $S$, and $\phi$ permutes these vectors. Hence $V$, $C$, $B(C)$, the orders $e_H$ of the pointwise stabilisers in $C$ of the reflecting hyperplanes $H$ of $C$, and the braid reflections depend only on $(W,S)$, $\phi$, $I$, $b$, $d$ and $k$.

\begin{theorem}\label{s6:main}
Assume Hypothesis~\textup{\ref{s6:setting}}. Then there are integers $a\geq1$ and $n_{H,j}\geq0$ as in Definition~\textup{\ref{s5:algebra}} such that $n_{H,j}\leq a\,l(\sigma)$ for all $H$, all $j$ and all braid reflections $\sigma$ around $H$. For these integers let $\mathscr{H}$, the images $T_u$ of $u\in B(C)$ and the specialisations $\mathscr{H}_{y_0}$ for $y_0\in\overline{\mathbb{Q}}^\times$ be as in Definition~\textup{\ref{s5:algebra}}. The algebra $\mathscr{H}$ over $A=\overline{\mathbb{Q}}[y,y^{-1}]$ has a set $\operatorname{Irr}(\mathscr{H})$ as in Lemma~\textup{\ref{s5:irr}}. For these integers and this set the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $(\mathbf{G},F)$ be a pair of type $(W,S,\phi)$ with $p$ and $q$ as in Definition~\textup{\ref{s6:type}}. For a prime $\ell\neq p$ let $K=\overline{\mathbb{Q}}_\ell$ with an embedding of $\overline{\mathbb{Q}}$. For the integers $a$ and $n_{H,j}$ let $\mathcal{H}_q(C)$ be the quotient of $K[B(C)]$ by the relations~\eqref{s1:relations}. Let $G=\mathbf{G}^F$ and $X=X(I,b\phi)$ with $G$ acting by conjugation. For $u\in B(C)$ let $D_u^*$ be the operator on $\bigoplus_n\mathrm{H}_c^n(X,K)$ of Proposition~\textup{\ref{s3:action}(i)}. Then $u\mapsto D_u^*$ induces an isomorphism from $\mathcal{H}_q(C)$ onto $\operatorname{End}_{KG}\bigl(\bigoplus_n\mathrm{H}_c^n(X,K)\bigr)$.
\item Let $\chi\in\operatorname{Irr}(\mathscr{H})$. Then there is an integer $n_\chi$ such that for all $(\mathbf{G},F)$, $\ell$ and $K$ as in \textup{(i)} and every integer $n$, with $y_0=q^{1/a}>1$, the simple module of $K\otimes_{\overline{\mathbb{Q}}}\mathscr{H}_{y_0}=\mathcal{H}_q(C)$ with the character $\chi_{y_0}$ occurs in $\mathrm{H}_c^n(X(I,b\phi),K)$ if and only if $n=n_\chi$.
\item Let $\chi$ and $n_\chi$ be as in \textup{(ii)}, and let $\eta=\exp(2\pi ik/(ad))$. Then there is an integer $e_\chi$ with
\begin{equation*}
 \frac{\chi(T_{\Pi_I})}{\chi(1)}=\Bigl(\frac{y}{\eta}\Bigr)^{e_\chi}.
\end{equation*}
Moreover $j_\chi=2k\,e_\chi/(ad)$ is an integer, and $0\leq n_\chi-j_\chi\leq l(b)$.
\end{enumerate}
\end{theorem}

We deduce Theorem~\ref{thm:degree} from Theorem~\ref{s6:main}. Suppose first that there is a pair of type $(W,S,\phi)$. By Lemma~\ref{s5:irr}(i) the elements of $\operatorname{Irr}(\mathscr{H})$ are the restrictions to $\mathscr{H}$ of the irreducible characters of $\mathscr{H}$ over an algebraic closure of $\overline{\mathbb{Q}}(y)$, and they have values in $\overline{\mathbb{Q}}[y,y^{-1}]$. The specialisation at $y=\eta$ is a bijection from $\operatorname{Irr}(\mathscr{H})$ onto the set of irreducible characters of $C$ by Lemma~\ref{s5:eta} and Lemma~\ref{s5:irr}(ii). For $\chi$ and $\widetilde{\chi}$ as in Theorem~\ref{thm:degree}(ii) we have $\widetilde{\chi}_\eta=\chi$, and we may take for $n_\chi$ the integer $n_{\widetilde{\chi}}$ in Theorem~\ref{s6:main}(ii). Hence Theorem~\ref{thm:degree} follows in this case. Now suppose that there is no pair of type $(W,S,\phi)$. Then assertion~(i) of Theorem~\ref{thm:degree} is empty, and in assertion~(ii) every integer can be taken for $n_\chi$. Let $a=1$ and $n_{H,j}=0$ for all $H$ and $j$. The relations~\eqref{s5:relH} are then $\sigma^{e_H}=1$ and do not involve $y$. Therefore $\mathscr{H}$ is the group algebra of $C$ over $\overline{\mathbb{Q}}[y,y^{-1}]$ by Lemma~\ref{s5:eta}. The irreducible characters of $\mathscr{H}$ over an algebraic closure of $\overline{\mathbb{Q}}(y)$ are the linear extensions of the irreducible characters of $C$, which have values in $\overline{\mathbb{Q}}$. Hence Theorem~\ref{thm:degree} holds.

It is enough to prove Theorem~\ref{s6:main} for the pairs $(\mathbf{G},F)$ such that $\mathbf{G}$ is semisimple. Indeed let $\mathbf{Z}$ be the connected centre of $\mathbf{G}$. With the isogeny induced by $F$ the semisimple group $\mathbf{G}/\mathbf{Z}$ defines a pair of the same type with the same $q$. Since every parabolic subgroup of $\mathbf{G}$ contains $\mathbf{Z}$, the two pairs define the same varieties $\mathcal{B}$ and $X(I,b\phi)$ and the same maps $D_u$. By the Lang--Steinberg theorem for $\mathbf{Z}$ the homomorphism $G\to(\mathbf{G}/\mathbf{Z})^F$ is surjective. Therefore the algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X(I,b\phi),K))$ is the same.

\subsection{Bimodules and the Hecke category}\label{s6:bimodules}

Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$. For $s\in S$ let $\alpha_s\in E$ be the simple root of norm $1$ as in Section~\ref{s2:ribbons}. Let $R$ be the ring of polynomial functions on the $\overline{\mathbb{Q}}$-span of the $\alpha_s$, graded such that linear functions have degree $2$. The group $W$ and the map $\phi$ act on this space. For $w\in W$ and $f\in R$ let $w(f)=f\circ w^{-1}$ and $\phi^*f=f\circ\phi$. For $s\in S$ let $R^s$ be the subring of elements of $R$ that are fixed by $s$, and let $\lambda_s\in R$ be the linear function $(\alpha_s,\cdot)$. We have $R=R^s\oplus R^s\lambda_s$. All bimodules are graded $R$-bimodules. We write $MM'$ for $M\otimes_RM'$ and $\operatorname{Hom}^n(M,M')$ for the space of homomorphisms of degree $n$. For homomorphisms $\alpha\colon M\to M'$ and $\alpha'\colon N\to N'$ we write $\alpha1\colon MN\to M'N$ and $1\alpha'\colon MN\to MN'$ for $\alpha\otimes\operatorname{id}_N$ and $\operatorname{id}_M\otimes\alpha'$, with an index at $1$ if it is needed. Composites of homomorphisms are written from right to left.

A \emph{word} is a finite sequence $\underline{v}=(s_1,\dots,s_r)$ of elements of $S$, and $r$ is its length. For $w\in W$ we fix a reduced word $\underline{w}$ of $w$. We define
\begin{equation*}
 \Theta_s=R\otimes_{R^s}R,\qquad\Theta_{\underline{v}}=\Theta_{s_1}\Theta_{s_2}\cdots\Theta_{s_r},\qquad\Theta_\varnothing=R .
\end{equation*}
For $j\in\mathbb{Z}$ let $M[j]$ be the bimodule $M$ with the grading $M[j]^i=M^{i+j}$. The bimodules $\Theta_{\underline{v}}$ are called Bott--Samelson bimodules, and the direct summands of finite direct sums of their shifts are the Soergel bimodules~\cite[Lemma~5.13 and Satz~6.14]{Soergel07}. Let $\mathfrak{B}$ be the category of finite direct sums of bimodules $\Theta_{\underline{v}}[2n]$ for words $\underline{v}$ and $n\in\mathbb{Z}$, with the graded spaces of morphisms $\operatorname{Hom}^*(M,M')=\bigoplus_n\operatorname{Hom}^n(M,M')$ for $M,M'\in\mathfrak{B}$.

\begin{lemma}\label{s6:modules}
Let $(W,S)$ be a finite Coxeter system, and let $R$, the graded $R$-bimodules $\Theta_{\underline{v}}$ for words $\underline{v}$ in $S$ and the category $\mathfrak{B}$ be as in Section~\textup{\ref{s6:bimodules}}. For each $w\in W$ let $\underline{w}$ be a reduced word of $w$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M,M'\in\mathfrak{B}$ and $n\in\mathbb{Z}$. Then the space $\operatorname{Hom}^n(M,M')$ of homomorphisms of degree $n$ has finite dimension, and it is zero if $n$ is odd.
\item Let $M_0=\bigoplus_{w\in W}\Theta_{\underline{w}}$ and $Q\in\mathfrak{B}$. Then there are an integer $m\geq0$, integers $r_1,\dots,r_m$ and, for $1\leq i\leq m$, homomorphisms $\alpha_i\colon Q\to M_0$ of degree $2r_i$ and $\beta_i\colon M_0\to Q$ of degree $-2r_i$ such that $\sum_i\beta_i\alpha_i=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each $\Theta_s$ with $s\in S$ is free of rank $2$ as a left $R$-module, with basis $1\otimes1$ and $1\otimes\lambda_s$. Hence $M$ and $M'$ are finitely generated left $R$-modules, their homogeneous parts have finite dimension, and their parts of odd degree are zero. A homomorphism $M\to M'$ of degree $n$ is determined by the images of finitely many homogeneous generators of $M$, and these images are zero if $n$ is odd. This proves~(i).

(ii) If the assertion holds for two bimodules, then it holds for their direct sum, and shifting $Q$ by an even integer only changes the integers $r_i$. Therefore we may assume that $Q=\Theta_{\underline{v}}$ for a word $\underline{v}$. The representation of $W$ on the $\overline{\mathbb{Q}}$-span of the vectors $\alpha_s$ is faithful, and the elements of $W$ whose space of fixed vectors has codimension $1$ are the reflections. Hence it satisfies the conditions of~\cite[Definition~1.5]{Soergel07}, which are assumed in the results that we use. By~\cite[Lemma~5.13 and the proof of Satz~6.14]{Soergel07} every indecomposable direct summand $N$ of $\Theta_{\underline{v}}$ is isomorphic to a shift of an indecomposable direct summand $N_w$ of $\Theta_{\underline{w}}$ for some $w\in W$. Since both $N$ and $N_w$ are concentrated in even degrees, the shift is even. Hence there is an isomorphism $N\to N_w$ of degree $2r$ for some integer $r$. Since $N_w$ is a direct summand of $M_0$, this isomorphism and its inverse define homomorphisms $\Theta_{\underline{v}}\to M_0$ of degree $2r$ and $M_0\to\Theta_{\underline{v}}$ of degree $-2r$ whose composite is the projection of $\Theta_{\underline{v}}$ onto $N$. We take these two homomorphisms as $\alpha_i$ and $\beta_i$ for each summand $N$ in a decomposition of $\Theta_{\underline{v}}$ into indecomposable direct summands. Then $\sum_i\beta_i\alpha_i=1$, which proves~(ii).
\end{proof}

Let $x$ be an indeterminate of degree $0$, let $R_x=R\otimes\overline{\mathbb{Q}}[x,x^{-1}]$, and let $\mathfrak{B}_x$ be the category with the objects of $\mathfrak{B}$ and the spaces of morphisms $\operatorname{Hom}^*(M,M')\otimes\overline{\mathbb{Q}}[x,x^{-1}]$. Let $\phi_x$ be the automorphism of the $\overline{\mathbb{Q}}[x,x^{-1}]$-algebra $R_x$ with $\phi_x(f)=x^r\phi^*f$ for $f\in R^{2r}$. For a bimodule $M$ let $M^\phi$ be the space $M\otimes\overline{\mathbb{Q}}[x,x^{-1}]$ on which $f\otimes f'\in R\otimes R$ acts as $\phi_x(f)\otimes\phi_x(f')$, and for a homomorphism $\alpha$ let $\alpha^\phi=\alpha\otimes1$. Then $(MM')^\phi=M^\phi M'^\phi$, where the second product is over $R_x$. Since $\phi_x$ maps $(R_x)^{\phi(s)}$ onto $(R_x)^s$, there is an isomorphism
\begin{equation}\label{s6:twist}
 \Theta_{\phi(s)}\otimes\overline{\mathbb{Q}}[x,x^{-1}]\cong\Theta_s^\phi,\qquad f\otimes f'\mapsto\phi_x(f)\otimes\phi_x(f') .
\end{equation}
The map $\phi_x\colon R_x\to R^\phi$ is also an isomorphism. Therefore we regard $M\mapsto M^\phi$ as a functor from $\mathfrak{B}$ to $\mathfrak{B}_x$ with $R^\phi=R$ and $\Theta_s^\phi=\Theta_{\phi(s)}$.

For $g\in R$ let $\partial_s(g)=(g-s(g))/\lambda_s\in R^s$. We define homomorphisms of bimodules by
\begin{equation*}\begin{aligned}[c]
 \operatorname{ev}_s&\colon\Theta_s\Theta_s=R\otimes_{R^s}R\otimes_{R^s}R\to R, & f\otimes g\otimes f'&\mapsto f\partial_s(g)f',\\
 \operatorname{coev}_s&\colon R\to\Theta_s\Theta_s, & 1&\mapsto\tfrac{1}{2}(\lambda_s\otimes1\otimes1+1\otimes1\otimes\lambda_s).
\end{aligned}\end{equation*}
They have degrees $-2$ and $2$. The map $\operatorname{coev}_s$ is well defined, because $\lambda_s^2\in R^s$. Since $\partial_s(1)=0$ and $\partial_s(\lambda_s)=2$, we have $(\operatorname{ev}_s1)(1\operatorname{coev}_s)=1$ and $(1\operatorname{ev}_s)(\operatorname{coev}_s1)=1$ on $\Theta_s$. For a word $\underline{v}=(s_1,\dots,s_r)$ let $\Theta_{\underline{v}}^\vee=\Theta_{\underline{v}'}[2r]$, where $\underline{v}'=(s_r,\dots,s_1)$, and let $(\Theta_{\underline{v}}[2n])^\vee=\Theta_{\underline{v}}^\vee[-2n]$. For a product $Q'Q$ we have $(Q'Q)^\vee=Q^\vee Q'^\vee$, and we take $\operatorname{ev}_{Q'Q}=\operatorname{ev}_{Q'}(1\operatorname{ev}_Q1)$ and $\operatorname{coev}_{Q'Q}=(1\operatorname{coev}_{Q'}1)\operatorname{coev}_Q$. For each $Q\in\mathfrak{B}$ we thus obtain a bimodule $Q^\vee\in\mathfrak{B}$ by taking products, shifts and direct sums. From $\operatorname{ev}_s$ and $\operatorname{coev}_s$ we obtain by these operations homomorphisms $\operatorname{ev}_Q\colon QQ^\vee\to R$ and $\operatorname{coev}_Q\colon R\to Q^\vee Q$ of degree $0$ with
\begin{equation}\label{s6:dual}
 (\operatorname{ev}_Q1)(1\operatorname{coev}_Q)=1\text{ on }Q,\qquad(1\operatorname{ev}_Q)(\operatorname{coev}_Q1)=1\text{ on }Q^\vee .
\end{equation}
By these equations there is for every $\alpha\in\operatorname{Hom}^*(Q,Q')$ exactly one homomorphism $\alpha^\vee\colon Q'^\vee\to Q^\vee$ with $(\alpha^\vee1)\operatorname{coev}_{Q'}=(1\alpha)\operatorname{coev}_Q$. The map $\alpha\mapsto\alpha^\vee$ is an isomorphism of graded vector spaces. For $Q''\in\mathfrak{B}$ and $\beta\in\operatorname{Hom}^*(Q'',Q)$ we have $(\alpha\beta)^\vee=\beta^\vee\alpha^\vee$.

\begin{hypothesis}\label{s6:pair}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, and let $(\mathbf{G},F)$ be a pair of type $(W,S,\phi)$ with $p$, $\mathbf{T}$, $\mathbf{B}$, $\delta$ and $q$ as in Definition~\ref{s6:type}. Suppose that $\mathbf{G}$ is semisimple. For a prime $\ell\neq p$ let $K=\overline{\mathbb{Q}}_\ell$ with a fixed embedding of $\overline{\mathbb{Q}}$. Let $G=\mathbf{G}^F$, $\mathcal{B}=\mathbf{G}/\mathbf{B}$, $\mathcal{X}=\mathbf{G}\backslash\mathcal{B}^2$, $F_0=F^\delta$ and $q_0=q^\delta$. We regard the points of $\mathcal{B}$ as Borel subgroups, with $\mathbf{G}$ and $G$ acting on tuples by simultaneous conjugation. We use the notation of Sections~\ref{s4:stacks} and~\ref{s4:heckesec} with coefficients in $K$ and with Tate twists, in particular $D(\mathcal{X})$, convolution $*$, its unit $\mathbf{1}$ and the functor $F_*$.
\end{hypothesis}

We assume Hypothesis~\ref{s6:pair} in the rest of this subsection. In particular $h^!=h^*[2n](n)$ for a smooth map $h$ of relative dimension $n$ in~\ref{s4:S1}. The scalar product in Section~\ref{s3:setting} can be chosen with algebraic values on $X_*(\mathbf{T})$, since $W$ and $\phi$ generate a finite group whose elements have algebraic matrix entries with respect to a basis of $X_*(\mathbf{T})$. As $\mathbf{G}$ is semisimple, $X_*(\mathbf{T})\otimes\overline{\mathbb{Q}}$ is then the $\overline{\mathbb{Q}}$-span of the vectors $\alpha_s$, and $F$ acts on it as $q\phi$. We use the isomorphism $K(1)\cong K$ of vector spaces given by the generator of $\mathbb{Z}_\ell(1)$ chosen in Section~\ref{s4:stacks}. By~\ref{s4:S4} the ring $\mathrm{H}^*(\mathbf{G}\backslash\mathcal{B},K)=\mathrm{H}^*(\mathbf{B}\backslash\mathrm{pt},K)$ is then the symmetric algebra of $X^*(\mathbf{T})\otimes K$, where $X^*(\mathbf{T})$ is placed in degree $2$ by the first Chern class. Since this class is functorial, $F^*$ acts on $X^*(\mathbf{T})\otimes K$ by $\lambda\mapsto\lambda\circ F$. Hence
\begin{equation}\label{s6:FR}
 \mathrm{H}^*(\mathbf{G}\backslash\mathcal{B},K)=K\otimes_{\overline{\mathbb{Q}}}R,\qquad F^*f=q^r\phi^*f\quad(f\in R^{2r}).
\end{equation}

\begin{definition}\label{s6:words}
Assume Hypothesis~\ref{s6:pair}, and let $\underline{v}=(s_1,\dots,s_r)$ be a word in $S$. Let $\overline{\mathcal{O}}(\underline{v})$ be the variety of sequences $(\mathbf{B}_0,\dots,\mathbf{B}_r)$ in $\mathcal{B}$ such that $\mathbf{B}_{i-1}$ and $\mathbf{B}_i$ are equal or in relative position $s_i$ for $1\leq i\leq r$, and let $\mathcal{O}(\underline{v})$ be the open subset on which $\mathbf{B}_{i-1}\neq\mathbf{B}_i$ for all $i$. We denote by $\overline{X}(\underline{v})$ and $X(\underline{v})$ the closed subvarieties of $\overline{\mathcal{O}}(\underline{v})$ and of $\mathcal{O}(\underline{v})$ that are defined by the equation $\mathbf{B}_r=F(\mathbf{B}_0)$. Let $\mathcal{F}_{\underline{v}}\in D(\mathcal{X})$ be the direct image of the constant sheaf $K$ on $\mathbf{G}\backslash\overline{\mathcal{O}}(\underline{v})$ under the proper map $(\mathbf{B}_0,\dots,\mathbf{B}_r)\mapsto(\mathbf{B}_0,\mathbf{B}_r)$.
\end{definition}

By base change we have $\mathcal{F}_{\underline{v}}=\mathcal{F}_{s_1}*\cdots*\mathcal{F}_{s_r}$. For the empty word the map in Definition~\ref{s6:words} is the diagonal. Thus the direct image of the constant sheaf is $\mathbf{1}$. The two projections $\mathcal{X}\to\mathbf{G}\backslash\mathcal{B}$ make $\mathrm{H}^*(\mathcal{X},\mathcal{K})$ a bimodule over $K\otimes R$ for every $\mathcal{K}\in D(\mathcal{X})$.

An \emph{$F_0$-structure} on a complex $\mathcal{K}$ is an isomorphism $F_0^*\mathcal{K}\cong\mathcal{K}$. If $\mathcal{K}$ and $\mathcal{K}'$ have $F_0$-structures, then $F_0$ acts on the spaces $\operatorname{Hom}^n(\mathcal{K},\mathcal{K}')=\operatorname{Hom}(\mathcal{K},\mathcal{K}'[n])$. The complexes $\mathcal{F}_{\underline{v}}$ have $F_0$-structures, since they are direct images of constant sheaves under maps that commute with $F_0$. An \emph{$F_0$-module} is a finite-dimensional vector space over $K$ with an automorphism, which is denoted by $F_0$. It is \emph{pure of weight} $n$ if the eigenvalues of $F_0$ are algebraic numbers all of whose complex conjugates have absolute value $q_0^{n/2}$. The $m$th Tate twist $(m)$ multiplies the operator $F_0$ on cohomology by $q_0^{-m}$.

\begin{lemma}\label{s6:P}
Assume Hypothesis~\textup{\ref{s6:pair}}. Let $\underline{u}$ and $\underline{v}$ be words in $S$, let $\mathcal{F}_{\underline{u}}$ and $\mathcal{F}_{\underline{v}}$ be the complexes in Definition~\textup{\ref{s6:words}}, and let $\Theta_{\underline{u}}$ and $\Theta_{\underline{v}}$ be the corresponding graded $R$-bimodules in Lemma~\textup{\ref{s6:modules}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\mathrm{H}^*(\mathcal{X},\mathcal{F}_{\underline{v}})=K\otimes\Theta_{\underline{v}}$. For every $n\in\mathbb{Z}$ the functor $\mathrm{H}^*(\mathcal{X},\cdot)$ induces an isomorphism from $\operatorname{Hom}^n(\mathcal{F}_{\underline{u}},\mathcal{F}_{\underline{v}})$ onto $K\otimes\operatorname{Hom}^n(\Theta_{\underline{u}},\Theta_{\underline{v}})$. Moreover this functor takes convolutions of the complexes $\mathcal{F}_{\underline{v}}$ to tensor products over $K\otimes R$.
\item For every $r\in\mathbb{Z}$ the operator $F_0$ acts on $\operatorname{Hom}^{2r}(\mathcal{F}_{\underline{u}},\mathcal{F}_{\underline{v}})$ as the scalar $q_0^r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We apply the results of Bezrukavnikov and Yun~\cite[Section~3]{BY13} to $\mathbf{G}$ with the split Frobenius endomorphism $F_0$. The results of that section hold for every root datum. Indeed a root datum is fixed in~\cite[Section~5.1]{BY13}, and the results are used for the corresponding group in~\cite[(5.5) and~(5.8)]{BY13}. By~\cite[Section~1.3]{BY13} the spaces $\operatorname{Ext}^n$ are the $\operatorname{Ext}$ groups over an algebraic closure of the finite field. Hence they are the spaces $\operatorname{Hom}^n$ in the lemma, with the action of $F_0$. The map $\mathbf{B}'\mapsto(\mathbf{B},\mathbf{B}')$ induces an isomorphism $\mathbf{B}\backslash\mathcal{B}\cong\mathcal{X}$ of stacks. Let $s\in S$. Since $\overline{\mathcal{O}}(s)$ is smooth and closed in $\mathcal{B}^2$, the complex $\mathcal{F}_s$ is pure of weight $0$ for the split Frobenius endomorphism $F_0$. Hence the complexes $\mathcal{F}_{\underline{v}}$ are very pure of weight $0$ in the sense of~\cite[Definition~3.1.2]{BY13} by~\cite[Lemma~3.1.3 and Proposition~3.2.3]{BY13}. By~\cite[Proposition~3.1.6]{BY13} the functor $\mathrm{H}^*(\mathcal{X},\cdot)$ is fully faithful on these complexes. Let $R_K=K\otimes R$. By~\cite[Proposition~3.2.1]{BY13} the functor takes convolutions to derived tensor products over $R_K$, and the isomorphisms commute with $F_0$. These are tensor products, since the values of the functor on the complexes $\mathcal{F}_{\underline{v}}$ are free left $R_K$-modules by~\cite[Lemma~3.1.5(1)]{BY13}. Under the isomorphism $\mathbf{B}\backslash\mathcal{B}\cong\mathcal{X}$ the complex $\mathcal{F}_s$ corresponds to the constant sheaf on the Schubert curve for $s$, extended by zero. This curve is smooth of dimension $1$. Hence the intersection cohomology complex of Bezrukavnikov and Yun is this sheaf shifted by $1$ and twisted by $1/2$. After removing the shift and the twist in~\cite[proof of Lemma~3.2.4]{BY13} the bimodule $\mathrm{H}^*(\mathcal{X},\mathcal{F}_s)$ is isomorphic to the image of the homomorphism $R_K\otimes_KR_K\to R_K\oplus R_K$ with $f\otimes g\mapsto(fg,f\,s(g))$. We may assume that $1\in\mathrm{H}^0(\mathcal{X},\mathcal{F}_s)$ corresponds to $(1,1)$, since the parts of degree $0$ have dimension $1$. This homomorphism induces an isomorphism from $K\otimes\Theta_s$ onto its image, since $1\otimes1$ and $1\otimes\lambda_s$ form a basis of the left $R_K$-module $K\otimes\Theta_s$ and since $(1,1)$ and $(\lambda_s,-\lambda_s)$ are linearly independent over $R_K$. The spaces of homomorphisms between finitely generated graded modules over the noetherian ring $R\otimes R$ are compatible with the extension of scalars from $\overline{\mathbb{Q}}$ to $K$.

(ii) By~\eqref{s6:FR} and since $\phi^\delta=1$, the operator $F_0$ acts on $R^{2r}$ as $q_0^r$. The bimodule $\Theta_s$ is generated by the element $1\otimes1$, which is fixed by $F_0$. Therefore $F_0$ acts on the part of degree $2r$ of $K\otimes\Theta_{\underline{v}}$ as $q_0^r$, for all $\underline{v}$ and $r$. With~(i) this proves~(ii).
\end{proof}

From now on we denote the complexes $\mathcal{F}_{\underline{v}}$ and $\mathcal{F}_{\underline{v}}[2n](n)$ also by $\Theta_{\underline{v}}$ and $\Theta_{\underline{v}}[2n]$. In this way every $M\in\mathfrak{B}$ denotes an object of $D(\mathcal{X})$ with an $F_0$-structure. For $M,M'\in\mathfrak{B}$ and $n\in\mathbb{Z}$ the space $\operatorname{Hom}^n(M,M')$ in $D(\mathcal{X})$ is obtained from $\operatorname{Hom}^n(M,M')$ in $\mathfrak{B}$ by extension of scalars to $K$. Lemma~\ref{s6:P}(ii) holds for all objects of $\mathfrak{B}$ because of the Tate twists. The inverse image under $F$ is an isomorphism from the bimodule $\mathrm{H}^*(\mathcal{X},F_*M)$ onto the space $\mathrm{H}^*(\mathcal{X},F^*F_*M)=K\otimes M$ on which $f\otimes f'$ acts as $F^*f\otimes F^*f'$. By~\eqref{s6:FR} this is the bimodule $K\otimes\bigl(M^\phi/(x-q)M^\phi\bigr)$. Hence $F_*M$ and $F_*\alpha$ are the values at $x=q$ of $M^\phi$ and $\alpha^\phi$ for every homomorphism $\alpha$ in $\mathfrak{B}$. At $x=q$ the isomorphism~\eqref{s6:twist} is the isomorphism $\Theta_{\phi(s)}\cong F_*\Theta_s$ that is defined by the map $F\colon\overline{\mathcal{O}}(s)\to\overline{\mathcal{O}}(\phi(s))$. Indeed both isomorphisms take $1\otimes1$ to $1\otimes1$, and the bimodule $\Theta_{\phi(s)}$ is generated by this element.

\begin{definition}\label{s6:chdef}
Assume Hypothesis~\ref{s6:pair}. Let $e\colon G\backslash\mathcal{B}\to\mathcal{X}$ be the map $\mathbf{B}_0\mapsto(\mathbf{B}_0,F(\mathbf{B}_0))$. For $\mathcal{K}\in D(\mathcal{X})$ let $\operatorname{ch}(\mathcal{K})$ be the complex $\mathrm{R}\Gamma(\mathcal{B},e^*\mathcal{K})$ of $KG$-modules. For $\mathcal{Q},\mathcal{K}\in D(\mathcal{X})$ let $\kappa^*_{\mathcal{Q},\mathcal{K}}\colon\operatorname{ch}({\mathcal{K}*F_*\mathcal{Q}})\to\operatorname{ch}({\mathcal{Q}*\mathcal{K}})$ be the inverse of the cyclicity isomorphism~\eqref{s4:cyc} for $\mathcal{Q}$ and $\mathcal{K}\phi$. For complexes $\mathcal{V}$ and $\mathcal{V}'$ of $KG$-modules and $n\in\mathbb{Z}$ let $\operatorname{Hom}^n_G(\mathcal{V},\mathcal{V}')$ be the space of morphisms of degree $n$ from $\mathcal{V}$ to $\mathcal{V}'$ in the derived category of $KG$-modules.
\end{definition}

In Section~\ref{s4:cycsec} the map $e$ is denoted by $f$, and the complex $\operatorname{ch}(\mathcal{K})$ is denoted by $\operatorname{ch}(\mathcal{K}\phi)$. By base change we have $\operatorname{ch}(\Theta_{\underline{v}})=\mathrm{R}\Gamma(\overline{X}(\underline{v}),K)$ for every word $\underline{v}$. The isomorphism $\kappa^*_{\mathcal{Q},\mathcal{K}}$ is the inverse image under the map $\kappa$ in~\eqref{s4:kappa}, and it is natural in $\mathcal{Q}$ and $\mathcal{K}$. By~\eqref{s4:cyctrans} we have
\begin{equation}\label{s6:kappa}
 \kappa^*_{\mathcal{Q}'*\mathcal{Q},\mathcal{K}}=\kappa^*_{\mathcal{Q}',\mathcal{Q}*\mathcal{K}}\,\kappa^*_{\mathcal{Q},\mathcal{K}*F_*\mathcal{Q}'}\qquad(\mathcal{Q},\mathcal{Q}',\mathcal{K}\in D(\mathcal{X})).
\end{equation}
For reduced words $\underline{v}$ Deligne and Lusztig~\cite[9.10 and Lemma~9.11]{DL76} introduced the varieties $\overline{X}(\underline{v})$ and proved that they are smooth. For arbitrary words and for the isogenies in Hypothesis~\ref{s3:group} see~\cite[Propositions~2.3.5 and~2.3.6]{DMR07}.

\begin{lemma}\label{s6:smooth}
Assume Hypothesis~\textup{\ref{s6:pair}}, and let $\underline{v}$ be a word of length $r$ in $S$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $e\colon G\backslash\mathcal{B}\to\mathcal{X}$, $\mathbf{B}_0\mapsto(\mathbf{B}_0,F(\mathbf{B}_0))$, is smooth of relative dimension $\dim\mathbf{B}$.
\item The variety $\overline{X}(\underline{v})$ in Definition~\textup{\ref{s6:words}} is nonempty, smooth, projective and of pure dimension $r$.
\item For every $i\in\mathbb{Z}$ the $F_0$-module $\mathrm{H}^i(\overline{X}(\underline{v}),K)$ is pure of weight $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
As shown after~\eqref{s4:lang}, the map $e$ corresponds to the homomorphism $h\mapsto(h,F(h))$ from $\mathbf{B}$ to $\mathbf{B}^2$, and it is smooth by~\ref{s4:S3}. Its relative dimension is $\dim\mathbf{B}$.

The variety $\overline{\mathcal{O}}(\underline{v})$ is an iterated $\mathbb{P}^1$-bundle over $\mathcal{B}$. The map $G\backslash\overline{X}(\underline{v})\to\mathbf{G}\backslash\overline{\mathcal{O}}(\underline{v})$ is a base change of $e$. Therefore $\overline{X}(\underline{v})$ is smooth of pure dimension $r$. It is projective, since it is closed in $\mathcal{B}^{r+1}$. It contains the point $(\mathbf{B},\dots,\mathbf{B})$, since $\mathbf{B}$ is $F$-stable. The last assertion is the theorem of Deligne~\cite[Th\'eor\`eme~1.6]{Deligne74} on the eigenvalues of Frobenius endomorphisms on the cohomology of smooth projective varieties.
\end{proof}

Let $\underline{v}=(s_1,\dots,s_r)$ be a word. For $J\subseteq\{1,\dots,r\}$ let $\underline{v}_J$ be the word obtained from $\underline{v}$ by omitting the letters $s_i$ with $i\in J$. We regard $\overline{\mathcal{O}}(\underline{v}_J)$ as the closed subvariety of $\overline{\mathcal{O}}(\underline{v})$ on which $\mathbf{B}_{i-1}=\mathbf{B}_i$ for all $i\in J$. These subvarieties are the intersections of the $r$ divisors that form the complement of $\mathcal{O}(\underline{v})$. For a locally closed subvariety $Z$ let $K_Z$ be the constant sheaf on $Z$, extended by zero. For each of the $r$ divisors $Z$ the map $K_{\overline{\mathcal{O}}(\underline{v})}\to K_Z$ is surjective, and its kernel is the constant sheaf on the complement of $Z$, extended by zero. The tensor product of the $r$ complexes $K_{\overline{\mathcal{O}}(\underline{v})}\to K_Z$ therefore defines an exact sequence
\begin{equation}\label{s6:exact}
 0\to K_{\mathcal{O}(\underline{v})}\to\mathcal{J}^0\to\mathcal{J}^1\to\cdots\to\mathcal{J}^r\to0,\qquad\mathcal{J}^c=\bigoplus_{|J|=c}K_{\overline{\mathcal{O}}(\underline{v}_J)}\otimes\textstyle\bigwedge^c(K^J).
\end{equation}
For $i\notin J$ the differential from the summand for $J$ to the summand for $J\cup\{i\}$ is the restriction tensored with the map $\omega\mapsto e_i\wedge\omega$, where $(e_j)_{j\in J\cup\{i\}}$ is the standard basis of $K^{J\cup\{i\}}$. The direct image of $\mathcal{J}^c$ on $\mathcal{X}$ is
\begin{equation}\label{s6:rouquier}
 \Theta_{\underline{v}}^c=\bigoplus_{|J|=c}\Theta_{\underline{v}_J}\otimes\textstyle\bigwedge^c(\overline{\mathbb{Q}}{}^J)\in\mathfrak{B} .
\end{equation}
On cohomology the restriction $K_{\overline{\mathcal{O}}(s)}\to K_{\overline{\mathcal{O}}(\varnothing)}$ to the diagonal induces the homomorphism $\mu_s\colon\Theta_s\to R$ with $\mu_s(f\otimes f')=ff'$. Hence the objects~\eqref{s6:rouquier} form a complex $\Theta_{\underline{v}}^\bullet$ in $\mathfrak{B}$ with differentials of degree $0$, which is the tensor product of the complexes $\Theta_{s_i}\xrightarrow{\mu_{s_i}}R$ for $1\leq i\leq r$. It was defined by Rouquier~\cite[9.2.1 and~9.3.1]{Rouquier06} and depends only on $(W,S)$ and $\underline{v}$.

Let $\Delta_{\underline{v}}=\Delta_{s_1}*\cdots*\Delta_{s_r}$ be the product of the standard objects in~\eqref{s4:standard}. By base change $\Delta_{\underline{v}}[-r]$ is the direct image with compact support of $K$ on $\mathbf{G}\backslash\mathcal{O}(\underline{v})$. By~\eqref{s6:exact} the complex $\Delta_{\underline{v}}[-r]$ is obtained by successive extensions of the objects $\Theta_{\underline{v}}^c[-c]$ with $0\leq c\leq r$. If $\underline{v}$ is a reduced word of $w\in W$, then $\Delta_{\underline{v}}[-r]$ is the constant sheaf on $\mathcal{X}_w=\mathbf{G}\backslash\mathcal{O}_w$, extended by zero.

\subsection{Homomorphisms between the complexes \texorpdfstring{$\operatorname{ch}(M)$}{ch(M)}}

For groups of adjoint type and Frobenius endomorphisms $F$ Lusztig~\cite[Section~4.1 and Theorem~6.3]{Lusztig15} considered a two-sided cell of $W$ fixed by $\phi$. The description of the unipotent representations attached to this cell uses the centre of a monoidal category of sheaves on $\mathcal{B}^2$. The centre is twisted by the action of $F$. The functor $\operatorname{ch}$ was studied by Bonnaf\'e, Dudas and Rouquier~\cite[Section~2]{BDR20}. For groups with connected centre and for Frobenius endomorphisms Eteve~\cite[Definition~1.1.3 and Theorems~1.1.5 and~1.1.6]{EteveGen} defined and studied a category of generic unipotent representations by means of the categorical trace of an endofunctor of the Hecke category. For $M,M'\in\mathfrak{B}$ we define a module $\mathcal{T}(M,M')$ over $\overline{\mathbb{Q}}[x,x^{-1}]$. It is modelled on the spaces of morphisms in such a trace. With the reduced words $\underline{w}$ fixed as in Section~\ref{s6:bimodules}, it depends only on $(W,S)$, $\phi$, $M$ and $M'$. By Theorem~\ref{s6:hom}(i) its fibre at $x=q$ is, after the extension of scalars from $\overline{\mathbb{Q}}$ to $K$, the space of morphisms of all degrees from $\operatorname{ch}(M)$ to $\operatorname{ch}(M')$ for every pair as in Hypothesis~\ref{s6:pair}. Among these pairs are those that define the Suzuki and Ree groups.

\begin{definition}\label{s6:T}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, and let $x$, $\mathfrak{B}$, $\mathfrak{B}_x$ and the functor $M\mapsto M^\phi$ be as in Section~\ref{s6:bimodules}. Let $M_0=\bigoplus_{w\in W}\Theta_{\underline{w}}$ with the reduced words $\underline{w}$ fixed in Section~\ref{s6:bimodules}, and let $\Gamma=\operatorname{Hom}^*(M_0,M_0)$ in $\mathfrak{B}$. For $M,M'\in\mathfrak{B}$ let $\mathcal{M}(M,M')$ be the space $\operatorname{Hom}^*(M_0M,M'M_0^\phi)$ in $\mathfrak{B}_x$ with the structure of a $\Gamma$-bimodule given by
\begin{equation*}
 \alpha f=(1_{M'}\alpha^\phi)f,\qquad f\alpha=f(\alpha1_M)\qquad(\alpha\in\Gamma,\ f\in\mathcal{M}(M,M')).
\end{equation*}
Let $\mathcal{T}(M,M')$ be the quotient of $\mathcal{M}(M,M')$ by the span of all elements $\alpha f-f\alpha$, and for $n\in\mathbb{Z}$ let $\mathcal{T}^n(M,M')$ be its part of degree $n$.
\end{definition}

Let $\Gamma^e=\Gamma\otimes\Gamma^{\mathrm{op}}$, where $\alpha\otimes\beta$ acts on $\mathcal{M}(M,M')$ from the right as $f\mapsto\beta f\alpha$ and on $\Gamma$ from the left as $\gamma\mapsto\alpha\gamma\beta$. Then $\mathcal{T}(M,M')=\mathcal{M}(M,M')\otimes_{\Gamma^e}\Gamma$. For $Q,Q'\in\mathfrak{B}$ the spaces $\operatorname{Hom}^*(Q'M,M'Q^\phi)$ are those of the category $\mathfrak{B}_x$. The space $\mathcal{T}(M,M')$ is a graded $\overline{\mathbb{Q}}[x,x^{-1}]$-module. A morphism $M'\to M''$ of degree $0$ in $\mathfrak{B}_x$ induces a homomorphism from $\mathcal{T}(M,M')$ to $\mathcal{T}(M,M'')$.

\begin{lemma}\label{s6:finite}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, and let $x$, $\mathfrak{B}$, $\mathfrak{B}_x$ and the functor $Q\mapsto Q^\phi$ be as in Section~\textup{\ref{s6:bimodules}}. For $M,M'\in\mathfrak{B}$ let $M_0$, $\mathcal{M}(M,M')$ and $\mathcal{T}(M,M')$ be as in Definition~\textup{\ref{s6:T}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The $\overline{\mathbb{Q}}[x,x^{-1}]$-module $\mathcal{T}^n(M,M')$ is finitely generated for every $n\in\mathbb{Z}$.
\item There is a unique family of $\overline{\mathbb{Q}}[x,x^{-1}]$-linear maps indexed by $Q\in\mathfrak{B}$ from $\operatorname{Hom}^*(QM,M'Q^\phi)$ in $\mathfrak{B}_x$ to $\mathcal{T}(M,M')$ with the following properties. We denote the image of $f$ under the map indexed by $Q$ by $[Q,f]$. For $f\in\mathcal{M}(M,M')$ the element $[M_0,f]$ is the image of $f$ in $\mathcal{T}(M,M')$, and
\begin{equation}\label{s6:relT}
 [Q,f(\alpha1_M)]=[Q',(1_{M'}\alpha^\phi)f]
\end{equation}
for all $Q,Q'\in\mathfrak{B}$, $\alpha\in\operatorname{Hom}^*(Q,Q')$ in $\mathfrak{B}$ and $f\in\operatorname{Hom}^*(Q'M,M'Q^\phi)$ in $\mathfrak{B}_x$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} By~\eqref{s6:twist} and Lemma~\ref{s6:modules}(i) the part of degree $n$ of $\mathcal{M}(M,M')$ is a free $\overline{\mathbb{Q}}[x,x^{-1}]$-module of finite rank. Hence $\mathcal{T}^n(M,M')$ is finitely generated.

\textup{(ii)} Let $Q\in\mathfrak{B}$ and $f\in\operatorname{Hom}^*(QM,M'Q^\phi)$, and let $\alpha_i$ and $\beta_i$ be as in Lemma~\ref{s6:modules}(ii) for $Q$. By~\eqref{s6:relT} for $\alpha_i$ and $f(\beta_i1)$ we must have
\begin{equation}\label{s6:bracketQ}
 [Q,f]=\sum_i[Q,f(\beta_i1)(\alpha_i1)]=\sum_i[M_0,(1\alpha_i^\phi)f(\beta_i1)] .
\end{equation}
This proves the uniqueness, and we take the right side as the definition of $[Q,f]$. Let $Q'$, $\alpha$ and $f$ be as in~\eqref{s6:relT}, let $\alpha'_j$ and $\beta'_j$ be as in Lemma~\ref{s6:modules}(ii) for $Q'$, and let $\gamma_{ij}=\alpha'_j\alpha\beta_i\in\Gamma$. Then $\alpha\beta_i=\sum_j\beta'_j\gamma_{ij}$ and $\sum_i\gamma_{ij}\alpha_i=\alpha'_j\alpha$. The relations for the elements $\gamma_{ij}$ in $\mathcal{T}(M,M')$ show that
\begin{equation*}
 \sum_i[M_0,(1\alpha_i^\phi)f(\alpha\beta_i1)]=\sum_{i,j}[M_0,(1(\gamma_{ij}\alpha_i)^\phi)f(\beta'_j1)]=\sum_j[M_0,(1\alpha'^\phi_j)(1\alpha^\phi)f(\beta'_j1)] .
\end{equation*}
For $Q'=Q$ and $\alpha=1$ this says that the definition does not depend on the choice of $\alpha_i$ and $\beta_i$. For $Q=M_0$ we can choose $\alpha_1=\beta_1=1$. In general we obtain~\eqref{s6:relT}.
\end{proof}

Suppose that elements $\langle Q,f\rangle$ of a $\overline{\mathbb{Q}}[x,x^{-1}]$-module are given for all $Q$ and $f$ as in Lemma~\ref{s6:finite}(ii), that they are $\overline{\mathbb{Q}}[x,x^{-1}]$-linear in $f$ and that they satisfy~\eqref{s6:relT}. Then $[Q,f]\mapsto\langle Q,f\rangle$ defines a homomorphism on $\mathcal{T}(M,M')$. Indeed by~\eqref{s6:relT} for $Q=Q'=M_0$ the linear map $f\mapsto\langle M_0,f\rangle$ vanishes on all $\alpha f-f\alpha$ with $\alpha\in\Gamma$. The value of the induced map on $[Q,f]$ is $\langle Q,f\rangle$, since the elements $\langle Q,f\rangle$ also satisfy~\eqref{s6:bracketQ} by linearity and~\eqref{s6:relT}.

Assume Hypothesis~\ref{s6:pair}, and let $M,M'\in\mathfrak{B}$. Since $KG$ is semisimple, we have
\begin{equation}\label{s6:homG}
 \operatorname{Hom}_G^n(\operatorname{ch}(M),\operatorname{ch}(M'))=\bigoplus_i\operatorname{Hom}_{KG}\bigl(\mathrm{H}^i(\operatorname{ch}(M)),\mathrm{H}^{i+n}(\operatorname{ch}(M'))\bigr).
\end{equation}
For $Q\in\mathfrak{B}$ and $f\in\operatorname{Hom}^n(QM,M'Q^\phi)$ let $f_q\colon QM\to M'F_*Q$ be the value of $f$ at $x=q$, and let
\begin{equation}\label{s6:bracket}
 [Q,f]_q=\operatorname{ch}(1_{M'}F_*\operatorname{ev}_Q)\operatorname{ch}(f_q1)\;\kappa^*_{Q,MF_*Q^\vee}\;\operatorname{ch}(1_MF_*\operatorname{coev}_Q)\in\operatorname{Hom}^n_G(\operatorname{ch}(M),\operatorname{ch}(M')).
\end{equation}

\begin{lemma}\label{s6:kernel}
Assume Hypothesis~\textup{\ref{s6:pair}}. Let $M,M'\in\mathfrak{B}$, regarded as objects of $D(\mathcal{X})$ with $F_0$-structures as in Section~\textup{\ref{s6:bimodules}}. Let $\operatorname{ch}$, $\kappa^*$ and $\operatorname{Hom}^n_G$ be as in Definition~\textup{\ref{s6:chdef}}. For $\mathcal{Y}=\mathbf{G}\backslash\mathcal{B}^3$ let
\begin{equation*}
 \nu\colon\mathcal{Y}\to\mathcal{X}^2,\ (\mathbf{B}_0,\mathbf{B}_1,\mathbf{B}_2)\mapsto((\mathbf{B}_0,\mathbf{B}_2),(\mathbf{B}_1,\mathbf{B}_0)),\qquad\psi\colon\mathcal{Y}\to\mathcal{X},\ (\mathbf{B}_0,\mathbf{B}_1,\mathbf{B}_2)\mapsto(\mathbf{B}_1,\mathbf{B}_2),
\end{equation*}
and let $\Upsilon^n(\mathcal{A})=\operatorname{Hom}^n(\mathbf{1},\psi_*\nu^*\mathcal{A})$ for $\mathcal{A}\in D(\mathcal{X}^2)$ and $n\in\mathbb{Z}$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\mathcal{Q},\mathcal{Q}'\in D(\mathcal{X})$ and $n\in\mathbb{Z}$ we have $\Upsilon^n(\mathcal{Q}\boxtimes\mathcal{Q}')=\operatorname{Hom}^n(\mathbf{1},\mathcal{Q}'*\mathcal{Q})$.
\item There is an object $\mathcal{K}$ of $D(\mathcal{X}^2)$ with an $F_0$-structure such that for every $n\in\mathbb{Z}$ there are isomorphisms
\begin{align}
 \operatorname{Hom}^n(\mathcal{Q}\boxtimes\mathcal{Q}',\mathcal{K})&\cong\operatorname{Hom}^n(\mathcal{Q}*M*F_*\mathcal{Q}',M')\qquad(\mathcal{Q},\mathcal{Q}'\in D(\mathcal{X})),\label{s6:adj}\\
 \Upsilon^n(\mathcal{K})&\cong\operatorname{Hom}^n_G(\operatorname{ch}(M),\operatorname{ch}(M')).\label{s6:Gtwo}
\end{align}
The isomorphism~\eqref{s6:adj} is natural in $\mathcal{Q}$ and $\mathcal{Q}'$ and commutes with $F_0$ if $\mathcal{Q}$ and $\mathcal{Q}'$ have $F_0$-structures. The isomorphism~\eqref{s6:Gtwo} also commutes with $F_0$.
\item The object $\mathcal{K}$ and the isomorphisms in~\textup{(ii)} can be chosen with the following property for all $\mathcal{Q},\mathcal{Q}'\in D(\mathcal{X})$ and $m,n\in\mathbb{Z}$. If $t\in\operatorname{Hom}^n(\mathcal{Q}\boxtimes\mathcal{Q}',\mathcal{K})$ corresponds to $g\in\operatorname{Hom}^n(\mathcal{Q}*M*F_*\mathcal{Q}',M')$ under~\eqref{s6:adj} and if $\gamma\in\Upsilon^m(\mathcal{Q}\boxtimes\mathcal{Q}')$, then the image of $\gamma$ under $t$ in $\Upsilon^{m+n}(\mathcal{K})$ corresponds under~\eqref{s6:Gtwo} to
\begin{equation}\label{s6:comp}
 \operatorname{ch}(g)\;\kappa^*_{\mathcal{Q},M*F_*\mathcal{Q}'}\;\operatorname{ch}(1_MF_*\gamma).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\textup{(i)} holds by the definition of convolution in~\eqref{s4:conv}, since $\psi$ is proper. Let $\xi\colon\mathbf{G}\backslash\mathcal{B}^4\to\mathcal{X}^2$ and $\xi'\colon\mathbf{G}\backslash\mathcal{B}^4\to\mathcal{X}$ be the maps that take $(\mathbf{B}_0,\dots,\mathbf{B}_3)$ to $((\mathbf{B}_0,\mathbf{B}_1),(\mathbf{B}_2,\mathbf{B}_3))$ and to $(\mathbf{B}_0,\mathbf{B}_3)$. Let $M_{12}$ be the inverse image of $M$ under the projection to $(\mathbf{B}_1,\mathbf{B}_2)$. The functor $\mathcal{H}om(M_{12},-)$ is right adjoint to $-\otimes M_{12}$. We take
\begin{equation*}
 \mathcal{K}=(1\times F)^*\xi_*\mathcal{N},\qquad\mathcal{N}=\mathcal{H}om(M_{12},\xi'^!M').
\end{equation*}
Since $(1\times F)^*$ is an equivalence by~\ref{s4:S2}, a map $t\colon\mathcal{Q}\boxtimes\mathcal{Q}'\to\mathcal{K}[n]$ corresponds by adjunction to a map
\begin{equation*}
 \widetilde{t}\colon\mathcal{P}=\xi^*(\mathcal{Q}\boxtimes F_*\mathcal{Q}')\otimes M_{12}\to\xi'^!M'[n].
\end{equation*}
By base change $\xi'_!\mathcal{P}=\mathcal{Q}*M*F_*\mathcal{Q}'$. Thus we obtain~\eqref{s6:adj} by adjunction for $\xi'_!$. These correspondences are natural in $\mathcal{Q}$ and $\mathcal{Q}'$.

\emph{Step 1. The isomorphism~\eqref{s6:Gtwo} exists.} Let $\nu'=(1\times F)\nu$, let $\iota\colon\mathcal{Y}_G=G\backslash\mathcal{B}^3\to\mathcal{Y}$ be the natural map, and let
\begin{equation*}
 \omega\colon\mathcal{Y}_G\to\mathbf{G}\backslash\mathcal{B}^4,\qquad(\mathbf{B}_0,\mathbf{B}_1,\mathbf{B}_2)\mapsto(\mathbf{B}_0,\mathbf{B}_2,F(\mathbf{B}_1),F(\mathbf{B}_0)).
\end{equation*}
The stack $\mathcal{Y}_G$ with the maps $\iota$ and $\omega$ is the fibre product of $\nu'$ and $\xi$. Indeed $\xi$ is the base change of the diagonal of $\mathbf{G}\backslash\mathrm{pt}$, and $\nu'$ induces $g\mapsto(g,F(g))$ on the groups. The fibre product of the diagonal and the map $\mathbf{G}\backslash\mathrm{pt}\to\mathbf{G}^2\backslash\mathrm{pt}$ defined by this homomorphism is $G\backslash\mathrm{pt}$ by the Lang--Steinberg theorem.

The map $\nu'$ is a universal homeomorphism followed by a smooth map. The first map replaces $\mathbf{B}_1$ by $F(\mathbf{B}_1)$, and $g\in\mathbf{G}$ acts on the new coordinate as $F(g)$. The second map is the base change of the graph of $F$ on $\mathbf{G}\backslash\mathcal{B}$ along the projection of $\mathcal{X}^2$ to the first and last coordinates. This graph is smooth by~\ref{s4:S3}, since on $\mathbf{G}\backslash\mathcal{B}=\mathbf{B}\backslash\mathrm{pt}$ it corresponds to the homomorphism $h\mapsto(h,F(h))$ from $\mathbf{B}$ to $\mathbf{B}^2$. Thus $\nu'^*\xi_*\cong\iota_*\omega^*$ by~\ref{s4:S1} and~\ref{s4:S2}. For the universal homeomorphism this follows by adjunction, since its inverse image and the inverse image under its base change are equivalences.

Let $\operatorname{pr}_1\colon\mathcal{Y}_G\to G\backslash\mathcal{B}$ be the projection to $\mathbf{B}_0$, and let $M_{\mathcal{Y}}=\omega^*M_{12}$. Up to the universal homeomorphism $\mathbf{B}_1\mapsto F(\mathbf{B}_1)$, the square $\xi'\omega=e\operatorname{pr}_1$ is Cartesian. Since $e$ is smooth by Lemma~\ref{s6:smooth}, we have
\begin{equation*}
 \omega^*\mathcal{N}\cong\mathcal{H}om(M_{\mathcal{Y}},\omega^*\xi'^!M')\cong\mathcal{H}om(M_{\mathcal{Y}},\operatorname{pr}_1^!e^*M').
\end{equation*}
For the base change of $e$ the first isomorphism follows from the projection formula and the formula for $h^!$ in~\ref{s4:S1}, and the second from base change. For the universal homeomorphism both follow from~\ref{s4:S2}. By adjunction we obtain
\begin{equation*}
 \Upsilon^n(\mathcal{K})=\operatorname{Hom}^n(\psi^*\mathbf{1},\nu'^*\xi_*\mathcal{N})
 \cong\operatorname{Hom}^n\bigl(\operatorname{pr}_{1!}(\iota^*\psi^*\mathbf{1}\otimes M_{\mathcal{Y}}),e^*M'\bigr).
\end{equation*}
The complex $\iota^*\psi^*\mathbf{1}$ is the constant sheaf on $\mathbf{B}_1=\mathbf{B}_2$, extended by zero. On this substack $M_{\mathcal{Y}}$ is the inverse image of $e^*M$ under the projection to $\mathbf{B}_1$. Hence by base change $\operatorname{pr}_{1!}(\iota^*\psi^*\mathbf{1}\otimes M_{\mathcal{Y}})=\operatorname{pr}^*\operatorname{ch}(M)$ for the projection $\operatorname{pr}\colon G\backslash\mathcal{B}\to G\backslash\mathrm{pt}$. This proves~\eqref{s6:Gtwo} by adjunction, since $\operatorname{pr}$ is proper. All the constructions commute with $F_0^*$. Thus $\mathcal{K}$ has an $F_0$-structure and both isomorphisms commute with $F_0$ as in~\textup{(ii)}.

\emph{Step 2. The image of $\gamma$ under $t$ corresponds to~\eqref{s6:comp}.} Let $\gamma^\flat\colon\psi^*\mathbf{1}\to\nu^*(\mathcal{Q}\boxtimes\mathcal{Q}')[m]$ correspond to $\gamma$ by adjunction. We have $\xi\omega=\nu'\iota$, and therefore $\iota^*\nu^*(\mathcal{Q}\boxtimes\mathcal{Q}')\otimes M_{\mathcal{Y}}=\omega^*\mathcal{P}$. Under the base change for $\xi_*$ and the adjunction for tensor products in Step~1 the map $(\nu^*t)\gamma^\flat$ corresponds to
\begin{equation*}
 \iota^*\psi^*\mathbf{1}\otimes M_{\mathcal{Y}}
 \xrightarrow{\ \iota^*\gamma^\flat\otimes1\ }\omega^*\mathcal{P}[m]
 \xrightarrow{\ \omega^*\widetilde{t}\ }\omega^*\xi'^!M'[m+n].
\end{equation*}
Indeed the base change map for $\xi_*$ is defined by the inverse image of the counit, and $\omega^*$ commutes with tensor products. The base change map for $\xi'^!$ is adjoint to the one for $\xi'_!$. Therefore $\omega^*\widetilde{t}$ corresponds after this base change to $e^*g$ under $\operatorname{pr}_{1!}\omega^*\mathcal{P}\cong e^*\xi'_!\mathcal{P}$.

It remains to compute the map from $\operatorname{ch}(M)$ to $\operatorname{ch}(\mathcal{Q}*M*F_*\mathcal{Q}')[m]$ defined by the first arrow and the unit for $\operatorname{pr}^*$. We first take the direct image to $(\mathbf{B}_1,\mathbf{B}_2)$. This projection is a base change of both $\operatorname{pr}$ and $\psi$, and $M_{\mathcal{Y}}$ is the inverse image of $M$ under $(\mathbf{B}_0,\mathbf{B}_1,\mathbf{B}_2)\mapsto(\mathbf{B}_2,F(\mathbf{B}_1))$. Thus by base change and the projection formula we obtain $\mathscr{N}(\gamma,1_M)$ in the notation of Definition~\ref{s4:chdef}. Indeed $\psi_*\gamma^\flat$ composed with the unit $\mathbf{1}\to\psi_*\psi^*\mathbf{1}$ is $\gamma$. The direct image through the coordinate $\mathbf{B}_1$ gives $\operatorname{ch}(\gamma1_M)$ with target $\operatorname{ch}(\mathcal{Q}'*\mathcal{Q}*M)[m]$. The stalk of $\omega^*\mathcal{P}$ at $(\mathbf{B}_0,\mathbf{B}_1,\mathbf{B}_2)$ is $\mathcal{Q}'(\mathbf{B}_1,\mathbf{B}_0)\otimes\mathcal{Q}(\mathbf{B}_0,\mathbf{B}_2)\otimes M(\mathbf{B}_2,F(\mathbf{B}_1))$. Hence $\omega^*\mathcal{P}$ is the complex $\mathscr{N}_3$ defined after~\eqref{s4:cyctrans} for the objects $\mathcal{Q}'$, $\mathcal{Q}$ and $M$ and for the coordinates $(\mathbf{B}_1,\mathbf{B}_0,\mathbf{B}_2)$. As shown there, the isomorphism from this target to the direct image through the coordinate $\mathbf{B}_0$ is $\operatorname{cyc}_{\mathcal{Q}',\mathcal{Q}*M\phi}$. Under $\mathbf{1}*M=M=M*F_*\mathbf{1}$ the isomorphism $\operatorname{cyc}_{\mathbf{1},M\phi}$ is the identity of $\operatorname{ch}(M)$, since $\mathscr{N}(\mathbf{1},M)$ is the direct image of $e^*M$ under the diagonal map and both projections restrict to the identity on the diagonal. By~\eqref{s4:cyctrans} and the naturality of $\operatorname{cyc}$ for $\gamma$ we have
\begin{equation*}
 \operatorname{cyc}_{\mathcal{Q}',\mathcal{Q}*M\phi}\operatorname{ch}(\gamma1_M)
 =\kappa^*_{\mathcal{Q},M*F_*\mathcal{Q}'}\operatorname{ch}(1_MF_*\gamma).
\end{equation*}
Composition with $\operatorname{ch}(g)$ now gives~\eqref{s6:comp}.
\end{proof}

\begin{theorem}\label{s6:hom}
Assume Hypothesis~\textup{\ref{s6:pair}}. Let $x$, $\mathfrak{B}$, $\mathfrak{B}_x$ and the functor $Q\mapsto Q^\phi$ be as in Section~\textup{\ref{s6:bimodules}}, where we also regard objects of $\mathfrak{B}$ as complexes on $\mathcal{X}$. Let $M,M'\in\mathfrak{B}$ and $n\in\mathbb{Z}$, and let $\mathcal{T}(M,M')$ and $\mathcal{T}^n(M,M')$ be as in Definition~\textup{\ref{s6:T}}. We use $\operatorname{ch}$, $\kappa^*$ and $\operatorname{Hom}^n_G$ as in Definition~\textup{\ref{s6:chdef}}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $Q\in\mathfrak{B}$ and $f\in\operatorname{Hom}^n(QM,M'Q^\phi)$ in $\mathfrak{B}_x$ let $[Q,f]$ be the element of $\mathcal{T}^n(M,M')$ in Lemma~\textup{\ref{s6:finite}(ii)}. Then the map $[Q,f]\mapsto[Q,f]_q$ defined by~\eqref{s6:bracket} induces an isomorphism
\begin{equation*}
 K\otimes_{\overline{\mathbb{Q}}}\bigl(\mathcal{T}^n(M,M')/(x-q)\mathcal{T}^n(M,M')\bigr)\ \cong\ \operatorname{Hom}^n_G(\operatorname{ch}(M),\operatorname{ch}(M')),
\end{equation*}
which is natural in $M'$ for morphisms of degree $0$ in $\mathfrak{B}$.
\item The localisation of $\mathcal{T}^n(M,M')$ at the prime ideal $(x-q)$ is a free module of finite rank.
\item Let $Q'\in\mathfrak{B}$. Then there is a homomorphism $\varrho_{Q'}\colon\mathcal{T}(M,M'Q'^\phi)\to\mathcal{T}(M,Q'M')$ of degree $0$ with $\varrho_{Q'}([Q,f])=[Q'Q,1_{Q'}f]$ for all $Q\in\mathfrak{B}$ and $f\in\operatorname{Hom}^*(QM,M'Q'^\phi Q^\phi)$ in $\mathfrak{B}_x$. It is natural in $M'$ and in $Q'$ for morphisms of degree $0$ in $\mathfrak{B}$. At $x=q$ it corresponds by the isomorphisms in \textup{(i)} to the composition with $\kappa^*_{Q',M'}\colon\operatorname{ch}(M'F_*Q')\to\operatorname{ch}(Q'M')$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\nu$, $\psi$ and $\Upsilon=\bigoplus_n\Upsilon^n$ be as in Lemma~\ref{s6:kernel}, and let $\mathcal{K}$ and the isomorphisms~\eqref{s6:adj} and~\eqref{s6:Gtwo} be chosen as in part~(iii) of this lemma. With $M_0$ and $\Gamma$ as in Definition~\ref{s6:T} write $\Gamma^e=\Gamma\otimes\Gamma^{\mathrm{op}}$. Let $\mathcal{G}=M_0\boxtimes M_0^\vee$, $\Gamma_K=K\otimes\Gamma$ and $\Gamma_K^e=K\otimes\Gamma^e$. For $\mathcal{A}\in D(\mathcal{X}^2)$ let $\Xi^n(\mathcal{A})=\operatorname{Hom}^n(\mathcal{G},\mathcal{A})$ and $\Xi(\mathcal{A})=\bigoplus_n\Xi^n(\mathcal{A})$. To prove \textup{(i)} and \textup{(ii)} we use a bound on weights to construct a free resolution of $\Xi(\mathcal{K})$ that remains exact in positive homological degrees after tensoring over $\Gamma_K^e$ with $\Gamma_K$.

\emph{Step 1. The map in \textup{(i)} is given by composition.} By Lemma~\ref{s6:P}(i) for $\mathbf{G}\times\mathbf{G}$ the map $\alpha\otimes\beta\mapsto\alpha\boxtimes\beta^\vee$ is an isomorphism of algebras from $\Gamma_K^e$ onto $\Xi(\mathcal{G})$. Indeed exterior products correspond to tensor products over $K$ of finitely generated bimodules, duality reverses products, and no signs occur in composition, since $\Gamma$ is concentrated in even degrees by Lemma~\ref{s6:modules}(i). By Lemma~\ref{s6:kernel}(i), by~\eqref{s6:adj} and by~\eqref{s6:dual} we have isomorphisms for $Q,Q'\in\mathfrak{B}$
\begin{equation*}\begin{aligned}[c]
 \Upsilon(Q'\boxtimes Q^\vee)&=\operatorname{Hom}^*(\mathbf{1},Q^\vee Q')\cong\operatorname{Hom}^*(Q,Q'),\\
 \operatorname{Hom}^*(Q'\boxtimes Q^\vee,\mathcal{K})&\cong\operatorname{Hom}^*(Q'MF_*Q^\vee,M')\cong\operatorname{Hom}^*(Q'M,M'F_*Q).
\end{aligned}\end{equation*}
They are natural in $Q'$ and, by the definition of $\alpha^\vee$, in $Q$. For $Q=Q'=M_0$ these give $\Upsilon(\mathcal{G})=\Gamma_K$ and $\Xi(\mathcal{K})=K\otimes\bigl(\mathcal{M}(M,M')/(x-q)\mathcal{M}(M,M')\bigr)$ with the actions of $\Gamma_K^e$ after Definition~\ref{s6:T}, since $F_*\alpha$ is the value of $\alpha^\phi$ at $x=q$. Composition gives
\begin{equation*}
 \tau_{\mathcal{A}}\colon\Xi(\mathcal{A})\otimes_{\Gamma_K^e}\Gamma_K\to\Upsilon(\mathcal{A}),\qquad t\otimes\gamma\mapsto\Upsilon(t)\gamma .
\end{equation*}
For $Q=Q'$ the identity of $Q$ corresponds to $\operatorname{coev}_Q$, and $f_q$ in~\eqref{s6:bracket} corresponds to $(1F_*\operatorname{ev}_Q)(f_q1)$. Thus composition gives $[Q,f]_q$ by~\eqref{s6:comp}. For arbitrary $Q,Q'$ composition with $\alpha\in\operatorname{Hom}^*(Q,Q')$ gives both sides of~\eqref{s6:relT} at $x=q$ by the naturality in $Q$ and in $Q'$. As shown after Lemma~\ref{s6:finite}, the map in~(i) is therefore well defined. It is $\tau_{\mathcal{K}}$ by the case $Q=M_0$, and it is natural in $M'$ by~\eqref{s6:bracket}.

\emph{Step 2. Let $\mathcal{A}\in D(\mathcal{X}^2)$ have an $F_0$-structure such that $\Xi^n(\mathcal{A})$ is pure of weight $n$ for every $n$. Then $\Upsilon^n(\mathcal{A})$ has weights at least $n$ for every $n$.} An $F_0$-module has \emph{weights at least} $n$, or \emph{at most} $n$, if the eigenvalues of $F_0$ are algebraic numbers all of whose complex conjugates have absolute value at least $q_0^{n/2}$, or at most $q_0^{n/2}$. The map $\nu$ is a base change of the diagonal of $\mathbf{B}\backslash\mathrm{pt}$ and is smooth of relative dimension $\dim\mathbf{B}$ by~\ref{s4:S3}. Thus $\Upsilon(\mathcal{A})=\operatorname{Hom}^*(\nu_!\psi^*\mathbf{1}[2\dim\mathbf{B}](\dim\mathbf{B}),\mathcal{A})$ by~\ref{s4:S1}. The complex $\psi^*\mathbf{1}$ is the constant sheaf on the closed substack $\mathbf{B}_1=\mathbf{B}_2$, extended by zero, and on this substack $\nu$ is the map $(\mathbf{B}_0,\mathbf{B}_1)\mapsto((\mathbf{B}_0,\mathbf{B}_1),(\mathbf{B}_1,\mathbf{B}_0))$ from $\mathcal{X}$ to $\mathcal{X}^2$. For $w\in W$ let $\dot{w}$ be the representative in Section~\ref{s3:setting}, and let $\mathbf{H}=\mathbf{B}\cap\dot{w}\mathbf{B}\dot{w}^{-1}$. The map $(\mathbf{B}_0,\mathbf{B}_1)\mapsto(\mathbf{B}_1,\mathbf{B}_0)$ is an isomorphism from $\mathcal{X}_{w^{-1}}$ onto $\mathcal{X}_w=\mathbf{H}\backslash\mathrm{pt}$. After composition with this isomorphism on the second factor the restriction of $\nu$ to $\mathcal{X}_w$ is the diagonal of $\mathbf{H}\backslash\mathrm{pt}$. Its fibres are isomorphic to $\mathbf{H}$. Hence the cohomology sheaves of $\nu_!\psi^*\mathbf{1}$ on $\mathcal{X}_w\times\mathcal{X}_{w^{-1}}$ are constant by~\ref{s4:S4}, with fibres $\mathrm{H}_c^j(\mathbf{H},K)$ in degree $j$. Their weights are at most $j$, since over $\mathbb{F}_{q_0}$ the variety $\mathbf{H}$ is a product of an affine space and a split torus. On the other strata of $\mathcal{X}^2$ the restriction of $\nu_!\psi^*\mathbf{1}$ is zero.

By excision, truncation and~\eqref{s6:exact} for reduced words of $w$ and of $w^{-1}$, $\nu_!\psi^*\mathbf{1}[2\dim\mathbf{B}](\dim\mathbf{B})$ is an iterated extension of objects
\begin{equation*}
 (\Theta_{\underline{u}}\boxtimes\Theta_{\underline{v}})[-i]\otimes U,
\end{equation*}
where $\underline{u}$ and $\underline{v}$ are words in $S$, $i\in\mathbb{Z}$ and $U$ is an $F_0$-module of weights at most $i$. Indeed let $j$ be the cohomological degree on the stratum and let $c,c'$ be the indices in~\eqref{s6:exact} for the two reduced words. Then $i=j+c+c'-2\dim\mathbf{B}$, and the weights of $U=\mathrm{H}_c^j(\mathbf{H},K)(\dim\mathbf{B})$ are at most $j-2\dim\mathbf{B}\leq i$. By Lemma~\ref{s6:modules}(ii) for $\Theta_{\underline{u}}$ and $\Theta_{\underline{v}}^\vee$ and by duality, $\Theta_{\underline{u}}\boxtimes\Theta_{\underline{v}}$ is a direct summand of a finite direct sum of objects $\mathcal{G}[2r](r)$, with maps that commute with $F_0$ by Lemma~\ref{s6:P}(ii). The space $\operatorname{Hom}^{n+i}(\mathcal{G}[2r](r),\mathcal{A})$ is $\Xi^{n+i-2r}(\mathcal{A})$ with $F_0$ multiplied by $q_0^r$, and it is pure of weight $n+i$. The dual of $U$ has weights at least $-i$. Thus the spaces of morphisms of degree $n$ from these objects to $\mathcal{A}$ have weights at least $n$, and so has $\Upsilon^n(\mathcal{A})$.

\emph{Step 3. The map $\tau_{\mathcal{K}}$ is bijective, and $\operatorname{Tor}_i^{\Gamma_K^e}(\Xi(\mathcal{K}),\Gamma_K)=0$ for all $i\geq1$.} The ring $\Gamma_K^e$ is noetherian, since it is finite over the noetherian ring $K\otimes R^{\otimes4}$, which acts by central elements. We consider objects $\mathcal{A}$ of $D(\mathcal{X}^2)$ with an $F_0$-structure such that the $\Gamma_K^e$-module $\Xi(\mathcal{A})$ is finitely generated and such that $\Xi^n(\mathcal{A})$ and $\Upsilon^n(\mathcal{A})$ are pure of weight $n$ for every $n$. The object $\mathcal{K}$ has these properties. By~\eqref{s6:adj} and Lemmas~\ref{s6:modules}(i) and~\ref{s6:P}(ii), $\Xi^n(\mathcal{K})$ is pure of weight $n$. For $\Upsilon^n(\mathcal{K})$ this follows from~\eqref{s6:Gtwo}, \eqref{s6:homG} and Lemma~\ref{s6:smooth}, since $F_0$ acts trivially on $G$. By Step~1 the module $\Xi(\mathcal{K})$ is $\operatorname{Hom}^*(M_0M,M'F_*M_0)$. It is finite over $K\otimes R^{\otimes2}$, where the first factor $R$ acts on $M_0$ from the left and the second on $F_*M_0$ from the right. Both actions are given by elements of $\Gamma_K^e$, since $F^*$ is invertible on $K\otimes R$.

Let $\mathcal{A}$ be such an object. The module $\Xi(\mathcal{A})$ is generated by the spaces $\Xi^n(\mathcal{A})$ for finitely many $n$. Let $\mathcal{L}$ be the direct sum of the objects $\mathcal{G}[-n]\otimes\Xi^n(\mathcal{A})$ for these $n$. We complete the evaluation map $\mathcal{L}\to\mathcal{A}$ to a distinguished triangle
\begin{equation*}
 \mathcal{A}'\to\mathcal{L}\to\mathcal{A}\to\mathcal{A}'[1] .
\end{equation*}
The evaluation map commutes with $F_0$. Hence by the axiom on morphisms of triangles the $F_0$-structures of $\mathcal{L}$ and $\mathcal{A}$ extend to the triangle. By Step~1 and Lemma~\ref{s6:P}(ii) the spaces $\Xi^n(\mathcal{G})$ and $\Upsilon^n(\mathcal{G})$ are pure of weight $n$, and hence so are $\Xi^n(\mathcal{L})$ and $\Upsilon^n(\mathcal{L})$. Since $\Xi(\mathcal{L})\to\Xi(\mathcal{A})$ is surjective, $\Xi(\mathcal{A}')$ is its kernel. Therefore $\Xi(\mathcal{A}')$ is finitely generated, and $\Xi^n(\mathcal{A}')$ is pure of weight $n$ for every $n$. By Step~2 the space $\Upsilon^{n+1}(\mathcal{A}')$ has weights at least $n+1$. Since $\Upsilon^n(\mathcal{A})$ is pure of weight $n$, the map $\Upsilon^n(\mathcal{A})\to\Upsilon^{n+1}(\mathcal{A}')$ is zero for every $n$. Thus $\Upsilon(\mathcal{L})\to\Upsilon(\mathcal{A})$ is surjective with kernel $\Upsilon(\mathcal{A}')$, and $\mathcal{A}'$ has the same properties as $\mathcal{A}$.

Starting with $\mathcal{K}$ we obtain by induction a resolution of $\Xi(\mathcal{K})$ by free modules $\Xi(\mathcal{L})$. After tensoring with $\Gamma_K$ it becomes a resolution of $\Upsilon(\mathcal{K})$, since $\tau$ is natural and by Step~1 bijective on $\mathcal{G}$, hence on the objects $\mathcal{L}$. This proves Step~3 and~(i).

\emph{Step 4. Assertion \textup{(ii)} holds.} Let $\mathcal{M}=\mathcal{M}(M,M')$. The multiplication by $x-q$ on $\mathcal{M}$ is injective, since $\mathcal{M}$ is a free $\overline{\mathbb{Q}}[x,x^{-1}]$-module. By Steps~1 and~3 we have $\operatorname{Tor}_1^{\Gamma^e}(\mathcal{M}/(x-q)\mathcal{M},\Gamma)=0$, since this space is zero after the extension of scalars from $\overline{\mathbb{Q}}$ to $K$. Therefore the multiplication by $x-q$ is also injective on $\mathcal{M}\otimes_{\Gamma^e}\Gamma=\mathcal{T}(M,M')$. By Lemma~\ref{s6:finite}(i) the localisation of $\mathcal{T}^n(M,M')$ at $(x-q)$ is thus a finitely generated torsion-free module over a discrete valuation ring, and it is free.

\emph{Step 5. Assertion \textup{(iii)} holds.} Let $\mu\colon Q'\to Q''$ be a morphism of degree $0$ in $\mathfrak{B}$, and let $\alpha\in\operatorname{Hom}^*(Q,Q_1)$ and $f\in\operatorname{Hom}^*(Q_1M,M'Q'^\phi Q^\phi)$ with $Q,Q_1\in\mathfrak{B}$. The relation~\eqref{s6:relT} for $\mu\otimes\alpha\colon Q'Q\to Q''Q_1$ and $1_{Q''}f$ says that
\begin{equation*}
 \bigl[Q'Q,(\mu1)\bigl(1_{Q'}(f(\alpha1_M))\bigr)\bigr]=\bigl[Q''Q_1,1_{Q''}\bigl((1_{M'}(\mu\otimes\alpha)^\phi)f\bigr)\bigr].
\end{equation*}
For $\mu=1$ this shows that the elements $\langle Q,f\rangle=[Q'Q,1_{Q'}f]$ of $\mathcal{T}(M,Q'M')$ satisfy~\eqref{s6:relT}. As shown after Lemma~\ref{s6:finite}, the homomorphism $\varrho_{Q'}$ is therefore well defined. It has degree $0$, and it is natural in $M'$. For $\alpha=1$ the left side is the image of $\varrho_{Q'}([Q,f])$ under $\mu1_{M'}$, and the right side is the image of $[Q,(1_{M'}\mu^\phi1)f]$ under $\varrho_{Q''}$. Hence $\varrho_{Q'}$ is natural in $Q'$.

It remains to consider the fibre at $x=q$. For $Q\in\mathfrak{B}$ and $f\in\operatorname{Hom}^*(QM,M'Q'^\phi Q^\phi)$ let $g=(1F_*\operatorname{ev}_Q)(f_q1)\colon QMF_*Q^\vee\to M'F_*Q'$. We have $\operatorname{ev}_{Q'Q}=\operatorname{ev}_{Q'}(1\operatorname{ev}_Q1)$ and $\operatorname{coev}_{Q'Q}=(1\operatorname{coev}_{Q'}1)\operatorname{coev}_Q$ by the definition of these homomorphisms in Section~\ref{s6:bimodules}. By~\eqref{s6:kappa}, by the naturality of $\kappa^*$ for $\operatorname{coev}_{Q'}$, $g$ and $\operatorname{ev}_{Q'}$ and by~\eqref{s6:dual} for $Q'$ we obtain
\begin{equation*}\begin{aligned}[c]
 [Q'Q,1_{Q'}f]_q
 &=\operatorname{ch}(1F_*\operatorname{ev}_{Q'})\operatorname{ch}(1_{Q'}g1)\,\kappa^*_{Q',QMF_*(Q^\vee Q'^\vee)}\operatorname{ch}(1F_*\operatorname{coev}_{Q'})\,\kappa^*_{Q,MF_*Q^\vee}\operatorname{ch}(1_MF_*\operatorname{coev}_Q)\\
 &=\operatorname{ch}(1F_*\operatorname{ev}_{Q'})\,\kappa^*_{Q',M'F_*(Q'Q'^\vee)}\operatorname{ch}(1F_*\operatorname{coev}_{Q'})\,[Q,f]_q\\
 &=\kappa^*_{Q',M'}\operatorname{ch}\bigl(1_{M'}F_*((\operatorname{ev}_{Q'}1)(1\operatorname{coev}_{Q'}))\bigr)[Q,f]_q=\kappa^*_{Q',M'}\,[Q,f]_q .
\end{aligned}\end{equation*}
This proves the last assertion of~(iii).
\end{proof}

\subsection{The complexes associated with words in the simple reflections}

Assume Hypothesis~\ref{s6:pair}, and let $\underline{v}=(s_1,\dots,s_r)$ be a word in $S$. By~\eqref{s3:explicit} the variety $X(\underline{v})$ in Definition~\ref{s6:words} is the variety $X(v\phi)$ of the braid $v=\mathbf{s}_1\cdots\mathbf{s}_r$. Two words for the same braid define varieties that are canonically isomorphic. The inverse image of~\eqref{s6:exact} on $\overline{X}(\underline{v})$ defines a spectral sequence of $KG$-modules with an action of $F_0$,
\begin{equation}\label{s6:ss}
 E_1^{c,j}(\underline{v})=\mathrm{H}^j(\operatorname{ch}(\Theta_{\underline{v}}^c))=\bigoplus_{|J|=c}\mathrm{H}^j(\overline{X}(\underline{v}_J),K)\otimes\textstyle\bigwedge^c(K^J)\ \Rightarrow\ \mathrm{H}_c^{c+j}(X(\underline{v}),K).
\end{equation}
By Lemma~\ref{s6:smooth} the space $E_1^{c,j}(\underline{v})$ is pure of weight $j$. The differentials of $E_m$ with $m\geq2$ change the index $j$ and commute with $F_0$. Hence they are zero, and $E_2=E_\infty$. For a fixed degree $c+j$ the spaces $E_2^{c,j}(\underline{v})$ have different weights. Therefore $E_2^{c,j}(\underline{v})$ is canonically isomorphic to the part of weight $j$ of $\mathrm{H}_c^{c+j}(X(\underline{v}),K)$, that is, to its largest $F_0$-submodule that is pure of weight $j$.

\begin{definition}\label{s6:Tv}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$. Let $\underline{v}$ be a word of length $r$ in $S$, let $M_0$ be as in Definition~\ref{s6:T}, and let $l(w_0)$ be the length of the longest element $w_0$ of $W$. We define $\mathcal{T}_{\underline{v}}^\bullet$ to be the complex with the terms
\begin{equation*}
 \mathcal{T}_{\underline{v}}^c=\bigoplus_{-2l(w_0)\leq n\leq2r}\mathcal{T}^n(M_0,\Theta_{\underline{v}}^c)\qquad(0\leq c\leq r),
\end{equation*}
where the $\overline{\mathbb{Q}}[x,x^{-1}]$-modules $\mathcal{T}^n(M_0,\Theta_{\underline{v}}^c)$ are those of Definition~\ref{s6:T} and the differentials are induced by those of the complex $\Theta_{\underline{v}}^\bullet$ with the terms~\eqref{s6:rouquier}.
\end{definition}

With the reduced words $\underline{w}$ for $w\in W$ fixed as in Section~\ref{s6:bimodules}, the complex $\mathcal{T}_{\underline{v}}^\bullet$ depends only on $(W,S)$, $\phi$ and $\underline{v}$. By Lemma~\ref{s6:finite}(i) the terms of $\mathcal{T}_{\underline{v}}^\bullet$ are finitely generated. Assume Hypothesis~\ref{s6:pair}. By Lemma~\ref{s6:smooth} the varieties $\overline{X}(\underline{w})$ with $w\in W$ and $\overline{X}(\underline{v}_J)$ have dimensions $l(w)\leq l(w_0)$ and $r-|J|$. Hence the spaces~\eqref{s6:homG} for $M_0$ and $\Theta_{\underline{v}}^c$ are zero unless $-2l(w_0)\leq n\leq2r$. By Theorem~\ref{s6:hom}(i), by~\eqref{s6:homG} and since $KG$ is semisimple, we have
\begin{equation}\label{s6:fibre}
 \mathrm{H}^c\Bigl(K\otimes_{\overline{\mathbb{Q}}}\bigl(\mathcal{T}_{\underline{v}}^\bullet/(x-q)\mathcal{T}_{\underline{v}}^\bullet\bigr)\Bigr)=\bigoplus_{i,j}\operatorname{Hom}_{KG}\bigl(\mathrm{H}^i(\operatorname{ch}(M_0)),E_2^{c,j}(\underline{v})\bigr).
\end{equation}
By~\eqref{s6:ss} and Lemma~\ref{s6:modules}(ii) each irreducible constituent of $\mathrm{H}_c^*(X(\underline{v}),K)$ occurs in $\mathrm{H}^*(\operatorname{ch}(M_0))$.

\begin{lemma}\label{s6:rotation}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, and suppose that there is a pair of type $(W,S,\phi)$. For words $\underline{u}=(s_1,\dots,s_m)$ and $\underline{v}_1$ in $S$ let $u=\mathbf{s}_1\cdots\mathbf{s}_m$, $\underline{v}=\underline{u}\,\underline{v}_1$ and $\underline{v}'=\underline{v}_1(\phi(s_1),\dots,\phi(s_m))$. Then there is a morphism $\varrho\colon\mathcal{T}_{\underline{v}'}^\bullet\to\mathcal{T}_{\underline{v}}^\bullet$ of the complexes in Definition~\textup{\ref{s6:Tv}} such that the following holds for every pair and every prime as in Hypothesis~\textup{\ref{s6:pair}}. On the spaces~\eqref{s6:fibre} the morphism $\varrho$ induces the map given by the inverse image $D_u^*\colon\mathrm{H}_c^*(X(\underline{v}'),K)\to\mathrm{H}_c^*(X(\underline{v}),K)$ under the map $D_u$ defined after~\eqref{s3:Du} between the varieties in Definition~\textup{\ref{s6:words}}.
\end{lemma}

\begin{proof}
Let $r$ be the length of $\underline{v}$. For $s\in S$ we have $\Theta_s^\phi=\Theta_{\phi(s)}$ in $\mathfrak{B}_x$ by~\eqref{s6:twist}, and $\mu_s^\phi$ is the map $\mu_{\phi(s)}$. Hence in $\mathfrak{B}_x$ the complex $\Theta_{\underline{v}'}^\bullet$ is the tensor product of $\Theta_{\underline{v}_1}^\bullet$ and $(\Theta_{\underline{u}}^\bullet)^\phi$. The complex $\Theta_{\underline{v}}^\bullet$ is the tensor product of $\Theta_{\underline{u}}^\bullet$ and $\Theta_{\underline{v}_1}^\bullet$. We compare the index sets $J$ by the bijection that takes $i$ to $i+m$ for $1\leq i\leq r-m$ and to $i+m-r$ for $r-m<i\leq r$. It also defines isomorphisms between the spaces $\bigwedge^c(\overline{\mathbb{Q}}{}^J)$. These are compatible with exterior multiplication by basis vectors and hence with the differentials. For $J_1\subseteq\{1,\dots,r-m\}$ and $J_2\subseteq\{1,\dots,m\}$ let $M'=\Theta_{(\underline{v}_1)_{J_1}}$ and $Q'=\Theta_{\underline{u}_{J_2}}$. On the summands $\mathcal{T}^n(M_0,M'Q'^\phi)$ let $\varrho$ be the map $\varrho_{Q'}$ of Theorem~\ref{s6:hom}(iii), which has degree $0$. The formula in this theorem determines $\varrho_{Q'}$, and hence $\varrho$ does not depend on a pair $(\mathbf{G},F)$. Since $\varrho_{Q'}$ is natural in $M'$ and in $Q'$, the map $\varrho$ is a morphism of complexes.

Assume Hypothesis~\ref{s6:pair}. By Theorem~\ref{s6:hom}(iii) the map $\varrho$ on $\mathcal{T}^n(M_0,M'Q'^\phi)$ at $x=q$ is composition with $\kappa^*_{Q',M'}$. The isomorphisms $\kappa^*_{Q',M'}$ are inverse images under the restrictions of the map
\begin{equation*}
 \overline{X}(\underline{v})\to\overline{X}(\underline{v}'),\qquad(\mathbf{B}_0,\dots,\mathbf{B}_r)\mapsto(\mathbf{B}_m,\dots,\mathbf{B}_r,F(\mathbf{B}_1),\dots,F(\mathbf{B}_m)).
\end{equation*}
By Section~\ref{s3:maps} this map extends $D_u$, and $X(\underline{v})$ is the inverse image of $X(\underline{v}')$, since $F$ is injective on geometric points. Hence the corresponding map of the spectral sequences~\eqref{s6:ss} induces $D_u^*$ on their limits, and the assertion follows.
\end{proof}

\begin{lemma}\label{s6:braid}
Let $(W,S)$ be a finite Coxeter system with an automorphism $\phi$, and suppose that there is a pair of type $(W,S,\phi)$. For distinct $s,s'\in S$ let $\underline{t}$ and $\underline{t}'$ be the two reduced words of the longest element of $\langle s,s'\rangle$. For words $\underline{v}_1$ and $\underline{v}_2$ in $S$ let $\underline{v}=\underline{v}_1\,\underline{t}\,\underline{v}_2$ and $\underline{v}'=\underline{v}_1\,\underline{t}'\,\underline{v}_2$. Then there is a morphism $\mathcal{T}_{\underline{v}}^\bullet\to\mathcal{T}_{\underline{v}'}^\bullet$ of the complexes in Definition~\textup{\ref{s6:Tv}} such that the following holds for every pair and every prime as in Hypothesis~\textup{\ref{s6:pair}}. On the spaces~\eqref{s6:fibre} this morphism induces the map given by inverse image under the canonical isomorphism $X(\underline{v}')\to X(\underline{v})$ of the varieties in Definition~\textup{\ref{s6:words}}.
\end{lemma}

\begin{proof}
To compare a homotopy equivalence with the map induced by the canonical isomorphism of varieties we determine a scalar by restriction to the orbit of the longest element of the dihedral subgroup. By~\cite[Propositions~9.2 and~9.4]{Rouquier06} there is a homotopy equivalence $h\colon\Theta_{\underline{t}}^\bullet\to\Theta_{\underline{t}'}^\bullet$ of complexes in $\mathfrak{B}$ with maps of degree $0$. The part of degree $0$ of $\Theta_{\underline{t}'}$ is spanned by the element $1=1\otimes\cdots\otimes1$. Hence $h^0(1)=\theta1$ with $\theta\in\overline{\mathbb{Q}}$. Let $\alpha=1h1\colon\Theta_{\underline{v}}^\bullet\to\Theta_{\underline{v}'}^\bullet$. Assume Hypothesis~\ref{s6:pair}. Over $K$ every morphism of complexes from $\Theta_{\underline{v}}^\bullet$ to $\Theta_{\underline{v}'}^\bullet$ with maps of degree $0$ is homotopic to a multiple of $\alpha$. Indeed both complexes are invertible in the homotopy category of complexes of graded bimodules by~\cite[Proposition~9.4]{Rouquier06}, and the endomorphisms of degree $0$ of the bimodule $K\otimes R$ are the scalars.

For a word $\underline{a}$ and $c\geq0$ let $\mathcal{Z}_{\underline{a}}^c$ be the direct image on $\mathcal{X}$ of the subcomplex $\mathcal{J}^{\geq c}$ of the complex $\mathcal{J}^\bullet$ in~\eqref{s6:exact} for $\underline{a}$. There are distinguished triangles with $F_0$-structures
\begin{equation*}
 \mathcal{Z}_{\underline{a}}^{c+1}\to\mathcal{Z}_{\underline{a}}^c\to\Theta_{\underline{a}}^c[-c]\to\mathcal{Z}_{\underline{a}}^{c+1}[1].
\end{equation*}
The composites $\Theta_{\underline{a}}^c[-c]\to\mathcal{Z}_{\underline{a}}^{c+1}[1]\to\Theta_{\underline{a}}^{c+1}[-c]$ are the differentials of $\Theta_{\underline{a}}^\bullet$, up to signs that depend only on $c$. The functor $\operatorname{ch}$ takes these triangles to those that define the spectral sequence~\eqref{s6:ss} for $\underline{a}$. By~\eqref{s6:exact} the complex $\mathcal{Z}_{\underline{a}}^0$ is the direct image with compact support of $K$ on $\mathbf{G}\backslash\mathcal{O}(\underline{a})$, and the map $\iota_{\underline{a}}\colon\mathcal{Z}_{\underline{a}}^0\to\Theta_{\underline{a}}$ in the triangle for $c=0$ is induced by the inclusion $K_{\mathcal{O}(\underline{a})}\to K_{\overline{\mathcal{O}}(\underline{a})}$.

Let $w$ be the element of $W$ with the reduced word $\underline{t}$. The isomorphisms $\mathcal{O}(\underline{t})\cong\mathcal{O}_w\cong\mathcal{O}(\underline{t}')$ induce an isomorphism $\beta_{\underline{t}}\colon\mathcal{Z}_{\underline{t}}^0\to\mathcal{Z}_{\underline{t}'}^0$. By Lemma~\ref{s6:P}(i) the maps $h^c$ are morphisms in $D(\mathcal{X})$, and we restrict them to $\mathcal{X}_w$. The terms with $c>0$ of both complexes restrict to zero, since a word that is obtained from $\underline{t}$ or $\underline{t}'$ by omitting a letter has length less than $l(w)$. The complexes $\Theta_{\underline{t}}$ and $\Theta_{\underline{t}'}$ restrict to the constant sheaf, and their sections $1$ restrict to its section $1$. Thus $h^0$ restricts to the multiplication by $\theta$. The restriction of the homotopy equivalence $h$ is an isomorphism, since both complexes are concentrated in degree $0$ on $\mathcal{X}_w$. Hence $\theta\neq0$. Both $\Theta_{\underline{t}}$ and $\Theta_{\underline{t}'}$ are supported on the closure of $\mathcal{X}_w$. By adjunction for the extension by zero from $\mathcal{X}_w$ to this closure we have $h^0\iota_{\underline{t}}=\theta\iota_{\underline{t}'}\beta_{\underline{t}}$. Let $\beta\colon\mathcal{Z}_{\underline{v}}^0\to\mathcal{Z}_{\underline{v}'}^0$ be the convolution of $\beta_{\underline{t}}$ with the identities of $\mathcal{Z}_{\underline{v}_1}^0$ and $\mathcal{Z}_{\underline{v}_2}^0$. By base change we have $\iota_{\underline{v}}=\iota_{\underline{v}_1}*\iota_{\underline{t}}*\iota_{\underline{v}_2}$, and the same holds for $\underline{v}'$. Hence $\alpha^0\iota_{\underline{v}}=\theta\iota_{\underline{v}'}\beta$.

Let $f_0=\beta$, which commutes with $F_0$. By induction on $c$ we construct morphisms $f_c\colon\mathcal{Z}_{\underline{v}}^c\to\mathcal{Z}_{\underline{v}'}^c$ in the generalised eigenspace of $F_0$ for the eigenvalue $1$. The spaces of morphisms between the objects in these triangles have finite dimension by induction along the triangles, using Lemmas~\ref{s6:modules}(i) and~\ref{s6:P}(i). For $a>c$ the space $\operatorname{Hom}^{a-c}(\Theta_{\underline{v}}^a,\Theta_{\underline{v}'}^c)$ is pure of weight $a-c>0$ by Lemmas~\ref{s6:modules}(i) and~\ref{s6:P}(ii). The triangles for $\underline{v}$ show that $\mathcal{Z}_{\underline{v}}^{c+1}$ is obtained by successive extensions of the objects $\Theta_{\underline{v}}^a[-a]$ with $a>c$. Hence $1$ is not an eigenvalue of $F_0$ on $\operatorname{Hom}(\mathcal{Z}_{\underline{v}}^{c+1},\Theta_{\underline{v}'}^c[-c])$. It follows that the composite $\mathcal{Z}_{\underline{v}}^{c+1}\to\mathcal{Z}_{\underline{v}}^c\xrightarrow{f_c}\mathcal{Z}_{\underline{v}'}^c\to\Theta_{\underline{v}'}^c[-c]$ is zero. We apply $\operatorname{Hom}(\mathcal{Z}_{\underline{v}}^{c+1},\cdot)$ to the triangle for $\underline{v}'$ and take the generalised eigenspaces for the eigenvalue $1$. Since the resulting sequence is exact, there is a morphism $f_{c+1}\colon\mathcal{Z}_{\underline{v}}^{c+1}\to\mathcal{Z}_{\underline{v}'}^{c+1}$ in this generalised eigenspace whose composite with $\mathcal{Z}_{\underline{v}'}^{c+1}\to\mathcal{Z}_{\underline{v}'}^c$ is the composite of $\mathcal{Z}_{\underline{v}}^{c+1}\to\mathcal{Z}_{\underline{v}}^c$ and $f_c$. We complete $f_{c+1}$ and $f_c$ to a morphism of triangles, with a map $g^c[-c]$ on the third terms. The maps $g^c$ commute with the differentials, since the signs are the same for $\underline{v}$ and $\underline{v}'$. By Lemma~\ref{s6:P}(i) they form a morphism of complexes $g\colon\Theta_{\underline{v}}^\bullet\to\Theta_{\underline{v}'}^\bullet$ over $K$.

The morphism of triangles for $c=0$ shows that $g^0\iota_{\underline{v}}=\iota_{\underline{v}'}\beta$. The left side depends only on the homotopy class of $g$, since the composite of $\iota_{\underline{v}}$ and the differential $\Theta_{\underline{v}}^0\to\Theta_{\underline{v}}^1$ is zero. Moreover $\iota_{\underline{v}'}\neq0$. Indeed let $r$ be the length of $\underline{v}'$. By~\eqref{s6:ss} and Lemma~\ref{s6:smooth} the map $\operatorname{ch}(\iota_{\underline{v}'})$ induces an isomorphism from $\mathrm{H}_c^{2r}(X(\underline{v}'),K)$ onto $\mathrm{H}^{2r}(\overline{X}(\underline{v}'),K)\neq0$. Since $g$ is homotopic to a multiple of $\alpha$ and $\alpha^0\iota_{\underline{v}}=\theta\iota_{\underline{v}'}\beta$, it follows that $g$ is homotopic to $\theta^{-1}\alpha$.

The functor $\operatorname{ch}$ takes the morphisms of triangles to a morphism of the spectral sequences~\eqref{s6:ss} for $\underline{v}$ and $\underline{v}'$. It is given by $g$ on the terms $E_1$ and by $\operatorname{ch}(\beta)$ on the limits. By base change $\operatorname{ch}(\beta)$ is the map from $\mathrm{H}_c^*(X(\underline{v}),K)$ to $\mathrm{H}_c^*(X(\underline{v}'),K)$ given by inverse image under the canonical isomorphism $X(\underline{v}')\to X(\underline{v})$, which commutes with $F_0$. Since $E_2^{c,j}$ is the part of weight $j$ of the limit in degree $c+j$, the maps on the terms $E_2$ are those given by the canonical isomorphism. By homotopy invariance $\theta^{-1}\alpha$ induces the same maps on $E_2$ as $g$, and it depends neither on the pair nor on the prime. The isomorphisms in Theorem~\ref{s6:hom}(i) are natural in $M'$. Hence the morphism $\mathcal{T}_{\underline{v}}^\bullet\to\mathcal{T}_{\underline{v}'}^\bullet$ defined by $\theta^{-1}\alpha$ has the required property.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{s6:main}}{on degrees}}

\begin{proof}
As shown in Section~\ref{s6:statement}, we may consider only pairs $(\mathbf{G},F)$ of type $(W,S,\phi)$ such that $\mathbf{G}$ is semisimple. For such a pair and a prime $\ell\neq p$ let $K$ and $G$ be as in Hypothesis~\ref{s6:pair}. Let $X=X(I,b\phi)$, $Y=Y(I,b\phi)$, $F_I$ and $G_I$ be as in Definition~\ref{s3:defXY}. Let $\mathcal{U}=\mathcal{D}(b,b)$ be the monoid of ribbons in $B(C)$, as explained after Hypothesis~\ref{s3:periodic}. By Theorem~\ref{s2:conjthm}(iii) every element of $B(C)$ has the form $u\Pi_I^{-m}$ with $u\in\mathcal{U}$ and $m\geq0$, and $\Pi_I\in\mathcal{U}$. In an algebra of finite dimension the inverse of an invertible element is a polynomial in this element. Hence for every homomorphism from $B(C)$ to the group of units of such an algebra the images of $\mathcal{U}$ and of $B(C)$ span the same subalgebra.

\emph{Step 1. For each irreducible constituent $\rho$ of $\mathrm{H}_c^*(X,K)$ the weight of its isotypic component for $(F^\delta)^*$ is an integer determined by the action of $\Pi_I$.} Write $F_0=F^\delta$. By Theorem~\ref{thm:end}(ii) the algebra $\operatorname{End}_{KG}(\mathrm{H}_c^*(X,K))$ is spanned by the operators $D_u^*$ with $u\in B(C)$. These operators preserve the degrees. It follows that
\begin{equation*}
 \mathrm{H}_c^*(X,K)=\bigoplus_\rho S_\rho\otimes\rho ,
\end{equation*}
where $\rho$ runs over the irreducible constituents, each $\rho$ occurs in only one degree $i(\rho)$, and the $S_\rho$ are pairwise nonisomorphic simple $K[B(C)]$-modules. By the observation before Step~1 their restrictions to the monoid algebra $K[\mathcal{U}]$ are again pairwise nonisomorphic simple modules. The operator $F_0^*$ commutes with $G$, since $F_0$ acts trivially on $G$, and it commutes with $B(C)$ by Proposition~\ref{s3:action}(i). Hence it acts on $S_\rho\otimes\rho$ as a scalar. The finite \'etale map $X(b\phi)\to X$ in~\eqref{s3:chain} gives an injection on cohomology by inverse image, since the trace composed with inverse image is multiplication by the degree. By~\eqref{s6:ss} for a word $\underline{b}$ for $b$ the weight of $S_\rho\otimes\rho$ for $F_0^*$ is an integer $j(\rho)$, and $0\leq c(\rho)=i(\rho)-j(\rho)\leq l(b)$. Let $M_0$ be as in Definition~\ref{s6:T}. By the observation after~\eqref{s6:fibre} the multiplicity $m_\rho$ of $\rho$ in $\mathrm{H}^*(\operatorname{ch}(M_0))$ is positive.

Choose integers $a$ and $n_{H,j}$ for which the map in Theorem~\ref{thm:end}(ii) is an isomorphism for this pair, prime and embedding. We multiply these integers by the integer $a'$ in Lemma~\ref{s5:irr} and denote the products again by $a$ and $n_{H,j}$. This leaves the ratios $n_{H,j}/a$ and hence the specialised algebra unchanged. Let $y_0=q^{1/a}$ and $\eta=\exp(2\pi ik/(ad))$. The algebra $\mathcal{H}_q(C)$ is semisimple, and by Lemma~\ref{s5:irr}(ii) each $S_\rho$ has the character $\chi_{y_0}$ for exactly one $\chi\in\operatorname{Irr}(\mathscr{H})$. The element $T_{\Pi_I}$ is central and invertible in $\mathscr{H}$, and its image in $\mathscr{H}_\eta$ is $1$, since $\overline{\Pi_I}=1$. Hence by Lemma~\ref{s5:central}(ii) there are integers $e_\chi$ such that $\chi(T_{\Pi_I})/\chi(1)=(y/\eta)^{e_\chi}$ for all $\chi\in\operatorname{Irr}(\mathscr{H})$. For each $\chi$ let $\rho$ be the constituent such that $S_\rho$ has the character $\chi_{y_0}$. By~\eqref{s3:frob} the operator $(F_0^*)^d$ is the action of $\Pi_I^{k\delta}$. On $S_\rho\otimes\rho$ it is the scalar $(y_0/\eta)^{k\delta e_\chi}$, whose absolute value is $q^{k\delta e_\chi/a}$. On the other hand $F_0^*$ acts on this space as a scalar of absolute value $q^{\delta j(\rho)/2}$. It follows that $j(\rho)=2ke_\chi/(ad)=j_\chi$, and $j_\chi$ is an integer.

\emph{Step 2. The cohomology of $X$ is an eigenspace of an operator on the cohomology of $X(\mathbf{w}_Ib\phi)$, where $w_I$ is the longest element of $W_I$.} Let $N=l(w_I)$, $b_+=\mathbf{w}_I b=b\mathbf{w}_{\phi(I)}$ and $Z=X(b_+\phi)$. Let $\psi$ be the automorphism of $(W_I,I)$ induced by $\overline{b}\phi$, and let $U$ be the variety $X(\mathbf{w}_I\psi)$ of Definition~\ref{s3:defXY} for the group $\mathbf{L}_I$ with the isogeny $F_I$. By Lemma~\ref{s4:levigroup} we may replace $\delta$ by a multiple such that $F_I^\delta=F^\delta$ on $\mathbf{L}_I$, with the same $q$. This replaces $F_0$ by the corresponding power and leaves the weights unchanged. We have $\mathbf{w}_I\in\mathcal{D}(b_+,b_+)$ for the empty subset of $S$, since $\mathbf{w}_I\leq b_+$ and $\mathbf{w}_Ib_+=b_+\mathbf{w}_{\phi(I)}=b_+\phi(\mathbf{w}_I)$. By~\cite[Proposition~7.19(ii) and Corollary~7.25]{DM14} we have
\begin{equation*}
 Z\cong Y\times^{G_I}U,\qquad D_{\mathbf{w}_I}=1\times F_I .
\end{equation*}
Let $\mathbf{B}_I=\mathbf{B}\cap\mathbf{L}_I$. The points of $U$ are the cosets $m\mathbf{B}_I$ with $m\in\mathbf{L}_I$ such that $(m\mathbf{B},F_I(m)\mathbf{B})\in\mathcal{O}(\varnothing,\mathbf{w}_I)$. Let $(\gamma,g\mathbf{U}_I)\in Y$ and $m\mathbf{B}_I\in U$. The isomorphism takes the class of this pair to the composite of the morphism $(gm\mathbf{B},gF_I(m)\mathbf{B})$ of type $\mathbf{w}_I$ and the morphism with source $gF_I(m)\mathbf{B}$ that lies over $\gamma$. By Lemma~\ref{s3:cosets}(ii) and~(iii) the target of the composite is
\begin{equation*}
 F(g)\dot{b}^{-1}F_I(m)\dot{b}\mathbf{B}=F(gm)\mathbf{B}.
\end{equation*}
Conversely a point of $Z$ is the composite of a morphism $(\mathbf{B}_0,\mathbf{B}_1)$ of type $\mathbf{w}_I$ and a morphism that lies over a point $\gamma$ of $X$. If $(\gamma,g\mathbf{U}_I)\in Y$ and $m\in\mathbf{L}_I$ with $\mathbf{B}_0=gm\mathbf{B}$, then $\mathbf{B}_1=gF_I(m)\mathbf{B}$, because the target is $F(\mathbf{B}_0)$. For $m'\in G_I$ the pairs $((\gamma,gm'\mathbf{U}_I),m'^{-1}m\mathbf{B}_I)$ and $((\gamma,g\mathbf{U}_I),m\mathbf{B}_I)$ have the same image. The map $D_{\mathbf{w}_I}$ moves the morphism of type $\mathbf{w}_I$ to the end and applies $F$ to it. Hence it replaces $m\mathbf{B}_I$ by $F_I(m)\mathbf{B}_I$.

For $u\in\mathcal{U}$ we have $u\in\mathcal{D}(b_+,b_+)$ for the empty subset of $S$. Indeed conjugation by $u$ permutes the elements $\mathbf{s}$ with $s\in I$, and hence $u$ commutes with $\mathbf{w}_I$. Thus $ub_+=b_+\phi(u)$. Moreover $u$ divides $b^{(r)}$ for large $r$, and hence it also divides $b_+^{(r)}=b^{(r)}\mathbf{w}_{\phi^r(I)}^{\,r}$. The maps $D_u$ and $D_{\mathbf{w}_I}$ of $Z$ commute by Lemma~\ref{s3:points}(i). Under the isomorphism $Z\cong Y\times^{G_I}U$ the map $D_u$ on $Z$ corresponds to the map $D_u$ on $Y$ and the map $m\mathbf{B}_I\mapsto\dot{u}^{-1}m\dot{u}\mathbf{B}_I$ on $U$.

We first describe the maps on the factors for a ribbon $\mathbf{h}\colon I\to J$ with $h\in W$ and $\mathbf{h}\leq b$. Let $b'=\mathbf{h}^{-1}b\phi(\mathbf{h})$. Then $\mathbf{w}_I\mathbf{h}=\mathbf{h}\mathbf{w}_J$ by~\eqref{s2:morphisms}, and this element is the lift of $w_Ih$, since $h\alpha_J=\alpha_I$. From $\mathbf{h}\leq b\leq b\mathbf{w}_{\phi(I)}=b_+$ and $\mathbf{h}^{-1}b_+\phi(\mathbf{h})=\mathbf{w}_Jb'$ we obtain $\mathbf{h}\in\mathcal{D}(b_+,\mathbf{w}_Jb')$ for the empty subset of $S$. Let $Z'$, $Y'$ and $U'$ be the varieties defined by $J$ and $b'$ in the same way as $Z$, $Y$ and $U$ are defined by $I$ and $b$. Let $F'_J$ be the isogeny of $\mathbf{L}_J$ in Definition~\ref{s3:defXY} for $b'$. As $\dot{b}'=\dot{h}^{-1}\dot{b}F(\dot{h})$, we have $F'_J(\dot{h}^{-1}m\dot{h})=\dot{h}^{-1}F_I(m)\dot{h}$ for $m\in\mathbf{L}_I$. Let $(\gamma,g\mathbf{U}_I)\in Y$ and $m\mathbf{B}_I\in U$, and let $g'\mathbf{U}_J=(g\mathbf{U}_I)\gamma_{\mathbf{h}}$. By Lemma~\ref{s3:cosets}(ii) and~(iii) the morphisms of type $\mathbf{h}$ with the sources $gm\mathbf{B}$ and $gF_I(m)\mathbf{B}$ that lie over $\gamma_{\mathbf{h}}$ have the targets
\begin{equation*}
 g'\dot{h}^{-1}m\dot{h}\mathbf{B},\qquad g'\dot{h}^{-1}F_I(m)\dot{h}\mathbf{B}.
\end{equation*}
These two cosets form a morphism of type $\mathbf{w}_J$, because $h^{-1}w_Ih=w_J$. A morphism whose type is the lift of an element of $W$ is determined by its source and its target. Hence the point of $Z$ that corresponds to $(\gamma,g\mathbf{U}_I)$ and $m\mathbf{B}_I$ begins with the morphism of type $\mathbf{h}$ from $gm\mathbf{B}$ to $g'\dot{h}^{-1}m\dot{h}\mathbf{B}$. By~\eqref{s3:Du} the map $D_{\mathbf{h}}\colon Z\to Z'$ takes it to the point that corresponds to
\begin{equation*}
 D_{\mathbf{h}}(\gamma,g\mathbf{U}_I)\in Y'\qquad\text{and}\qquad(\dot{h}^{-1}m\dot{h})(\mathbf{B}\cap\mathbf{L}_J)\in U'.
\end{equation*}
By Lemma~\ref{s2:factorisation} the ribbon $u$ is a product of ribbons $\mathbf{h}$ of this kind for successive cyclic conjugations from $b\phi$ to itself. By Lemma~\ref{s3:points}(i) the maps $D_u$ on $Z$ and on $Y$ are the composites of the corresponding maps $D_{\mathbf{h}}$. The assertion follows, since $u\mapsto\dot{u}$ is a homomorphism.

The variety $U$ is open in the flag variety of $\mathbf{L}_I$ and nonempty by the Lang--Steinberg theorem. Hence it is smooth and irreducible of dimension $N$. On $\mathrm{H}_c^{2N}(U,K)=K(-N)$ the group $G_I$ and the conjugations by $\dot{u}^{-1}$ act trivially, since the trace map is invariant under isomorphisms. The automorphism $\psi$ fixes $w_I$, and $(\mathbf{w}_I\psi)^2=\boldsymbol{\pi}_I\psi^2$. By Lemma~\ref{s4:levigroup} the group $\mathbf{L}_I$ with the isogeny $F_I$ is a pair of type $(W_I,I,\psi)$. The element $\mathbf{w}_I\psi$ is $(2,2)$-periodic at the empty subset of $I$, and it is non-extendable by Definition~\ref{s2:nonextdef}. We apply Step~1 to this pair, the empty subset of $I$, the ribbon $\mathbf{w}_I$, $d=2$ and $k=1$. As shown in Section~\ref{s6:statement}, we may replace the Levi subgroup by its quotient by the connected centre. By Lemma~\ref{s3:points}(i) and~(iii) the action of $\boldsymbol{\pi}_I$ on $\mathrm{H}_c^*(U,K)$ is $(F_I^*)^2$. Write $a_I$ for the integer $a$ in Step~1 for this pair and let $\eta_I=\exp(\pi i/a_I)$. Let $\chi$ be an irreducible character of the cyclotomic Hecke algebra for this pair as in Step~1, and let $e_\chi$ be the corresponding exponent for $\boldsymbol{\pi}_I$. If the corresponding simple module occurs in $\mathrm{H}_c^n(U,K)$, then its weight is $j=e_\chi/a_I$ by Step~1. Hence the scalar for $\boldsymbol{\pi}_I$ is
\begin{equation*}
 (q^{1/a_I}/\eta_I)^{e_\chi}=(-q)^j.
\end{equation*}
By~\eqref{s6:ss} we have $0\leq j\leq n$, since $E_1^{c,j}=0$ for $c<0$ or $j<0$. Thus $j=2N$ occurs only in degree $2N$, where the weight is $2N$.

Let
\begin{equation*}
 \Omega(t,x)=\prod_{j=0}^{2N-1}\bigl(t-(-x)^j\bigr),\qquad \varpi(x)=\Omega(x^{2N},x).
\end{equation*}
When $N=0$ the product is $1$. In all cases $\varpi(q)\ne0$ since $q>1$. By the K\"unneth formula and passage to $G_I$-invariants the image of the projection $\Omega((D_{\mathbf{w}_I}^*)^2,q)/\varpi(q)$ on $\mathrm{H}_c^i(Z,K)$ is
\begin{equation*}
 \bigl(\mathrm{H}_c^{i-2N}(Y,K)\otimes K(-N)\bigr)^{G_I}
 \cong\mathrm{H}_c^{i-2N}(X,K)(-N).
\end{equation*}
This isomorphism commutes with $G$, $D_u^*$ for $u\in\mathcal{U}$ and $F_0^*$. Thus degree and weight both increase by $2N$.

\emph{Step 3. For every pair, prime and embedding formula~\eqref{s6:fibreb} computes the traces on the projected summands of the cohomology of the fibre at $x=q$ from cohomology modulo torsion.} Fix a word $\underline{b}_+$ for $b_+$ and let $\mathcal{T}^\bullet=\mathcal{T}_{\underline{b}_+}^\bullet$ as in Definition~\ref{s6:Tv}. We first construct an endomorphism $\mathscr{E}_u$ of this complex for each $u\in\mathcal{D}(b_+,b_+)$ for the empty subset of $S$. In particular this applies to $\mathbf{w}_I$ and to all $u\in\mathcal{U}$ by Step~2. For $u\in\mathcal{D}(b_+,b_+)$ we apply Lemma~\ref{s2:factorisation} to $b_+$ at $\varnothing$. Thus we have $u=\mathbf{w}_1\cdots\mathbf{w}_m$ with $m\geq0$ and $w_1,\dots,w_m\in W$, and there are elements $b_0,\dots,b_m$ of $B^+$ with $b_0=b_m=b_+$ such that $\mathbf{w}_i\leq b_{i-1}$ and $b_i=\mathbf{w}_i^{-1}b_{i-1}\phi(\mathbf{w}_i)$ for $1\leq i\leq m$. We choose words $\underline{b}_i$ for $b_i$ with $\underline{b}_0=\underline{b}_m=\underline{b}_+$. The factorisation and the words depend neither on a pair $(\mathbf{G},F)$ nor on a prime $\ell$. Let $1\leq i\leq m$, let $(s_1,\dots,s_n)$ be a reduced word of $w_i$, and let $\underline{v}$ be a word for $\mathbf{w}_i^{-1}b_{i-1}$. Then $(s_1,\dots,s_n)\underline{v}$ is a word for $b_{i-1}$ and $\underline{v}(\phi(s_1),\dots,\phi(s_n))$ is a word for $b_i$. By Lemma~\ref{s6:rotation} we obtain a morphism from the complex for the second word to the complex for the first word, which induces $D_{\mathbf{w}_i}^*$. Two words for the same element of $B^+$ are related by braid relations. Hence by Lemma~\ref{s6:braid} there are morphisms in both directions between their complexes which on the spaces~\eqref{s6:fibre} induce the maps given by inverse image under the canonical isomorphisms of the varieties. By composition we obtain a morphism $\varrho_i\colon\mathcal{T}_{\underline{b}_i}^\bullet\to\mathcal{T}_{\underline{b}_{i-1}}^\bullet$ which induces $D_{\mathbf{w}_i}^*$. Let $\mathscr{E}_u=\varrho_1\cdots\varrho_m$, with $\mathscr{E}_u=1$ if $m=0$. By Lemma~\ref{s3:points}(i) we have $D_u=D_{\mathbf{w}_m}\cdots D_{\mathbf{w}_1}$ and hence $D_u^*=D_{\mathbf{w}_1}^*\cdots D_{\mathbf{w}_m}^*$. Thus $\mathscr{E}_u$ induces $D_u^*$ in~\eqref{s6:fibre} for every pair, prime and embedding.

Let $A_x=\overline{\mathbb{Q}}[x,x^{-1}]$, let $\mathscr{R}=\Omega(\mathscr{E}_{\mathbf{w}_I}^2,x)$ and let $\mathcal{N}^c$ be the quotient of $\mathrm{H}^c(\mathcal{T}^\bullet)$ by its torsion submodule. By Lemma~\ref{s6:finite}(i) the terms of $\mathcal{T}^\bullet$ are finitely generated over $A_x$. Since $A_x$ is a principal ideal domain, $\mathcal{N}^c$ is free of finite rank. For $u\in\mathcal{U}$ let
\begin{equation*}
 f_u^c(x)=\frac{1}{\varpi(x)}\operatorname{Tr}(\mathscr{R}\mathscr{E}_u\mid\mathcal{N}^c).
\end{equation*}
We claim that for every pair, prime and embedding we have
\begin{equation}\label{s6:fibreb}
 f_u^c(q)=\sum_{c(\rho)=c}m_\rho\operatorname{Tr}(D_u^*\mid S_\rho).
\end{equation}

Let $z=x-q$. By Theorem~\ref{s6:hom}(ii) the terms of $\mathcal{T}^\bullet$ become free of finite rank over the local ring $(A_x)_{(z)}$. We work over this ring and extend scalars from $\overline{\mathbb{Q}}$ to $K$ on all spaces obtained by reduction modulo $z$. Localisation commutes with cohomology and does not change reduction modulo $z$. On $\mathrm{H}^c_q=\mathrm{H}^c(\mathcal{T}^\bullet/z\mathcal{T}^\bullet)$ the operator $\mathscr{R}/\varpi(q)$ is a projection commuting with $\mathscr{E}_u$ for $u\in\mathcal{U}$ by Step~2 and~\eqref{s6:fibre}. By Step~2 the constituent $\rho$ occurs in the image of this projection on $\mathrm{H}_c^*(Z,K)$ in degree $i(\rho)+2N$ with weight $j(\rho)+2N$, and the difference is $c(\rho)$. Thus the image on $\mathrm{H}_q^c$ is $\bigoplus_{c(\rho)=c} S_\rho^{\,m_\rho}$ with $\mathscr{E}_u$ acting by $D_u^*$. Since the localised terms are free, multiplication by $z$ is injective on them. The cohomology sequence for multiplication by $z$ gives an injection
\begin{equation*}
 \mathrm{H}^c(\mathcal{T}^\bullet)/z\mathrm{H}^c(\mathcal{T}^\bullet)\longrightarrow\mathrm{H}_q^c
\end{equation*}
compatible with all these operators. Thus $\mathcal{N}^c/z\mathcal{N}^c$ is a subquotient of $\mathrm{H}_q^c$. Taking the image of a projection is exact on spaces with compatible projections. The image on $\mathcal{N}^c/z\mathcal{N}^c$ is therefore a subquotient of $\bigoplus_{c(\rho)=c} S_\rho^{\,m_\rho}$. Since this direct sum is a semisimple $K[\mathcal{U}]$-module by Step~1, there are integers $0\le m'_\rho\le m_\rho$ such that $f_u^c(q)=\sum_{c(\rho)=c}m'_\rho\operatorname{Tr}(D_u^*\mid S_\rho)$ for every $u\in\mathcal{U}$.

Over the fraction field of $A_x$ the alternating trace of $\mathscr{R}\mathscr{E}_u$ on cohomology is
\begin{equation*}
 \varpi(x)\sum_c(-1)^c f_u^c(x).
\end{equation*}
This equals the alternating trace on the terms of the complex over $(A_x)_{(z)}$. Since these terms are free, reduction modulo $z$ gives the alternating trace on the terms of the fibre and hence on its cohomology. By the description of the image of $\mathscr{R}/\varpi(q)$ on $\mathrm{H}_q^c$ this trace is $\varpi(q)\sum_\rho(-1)^{c(\rho)}m_\rho\operatorname{Tr}(D_u^*\mid S_\rho)$.

Dividing by $\varpi(q)\ne0$ we obtain
\begin{equation*}
 \sum_c(-1)^cf_u^c(q)=\sum_\rho(-1)^{c(\rho)}m_\rho\operatorname{Tr}(D_u^*\mid S_\rho)\qquad(u\in\mathcal{U}).
\end{equation*}
By the observation before Step~1 and Theorem~\ref{thm:end}(ii) the images of $\mathcal{U}$ span the product of the matrix algebras on the $S_\rho$. Hence the characters of the $S_\rho$ are linearly independent on $\mathcal{U}$. Substituting the expression for $f_u^c(q)$ in terms of the multiplicities $m'_\rho$ into the alternating sum, we obtain $\sum_\rho(-1)^{c(\rho)}(m_\rho-m'_\rho)\operatorname{Tr}(D_u^*\mid S_\rho)=0$ for all $u\in\mathcal{U}$. Therefore $m'_\rho=m_\rho$ for all $\rho$, which proves~\eqref{s6:fibreb}.

\emph{Step 4. The formula~\eqref{s6:generic} holds for a common choice of $a$ and $n_{H,j}$ for all $c$.} Fix a pair $(\mathbf{G},F)$, a prime $\ell_0\ne p$ and an embedding of $\overline{\mathbb{Q}}$ in $\overline{\mathbb{Q}}_{\ell_0}$. For $i\ge0$ the pairs $(\mathbf{G},F^{1+i\delta})$ have the same type by Definition~\ref{s6:type} and the observation following it. In Theorem~\ref{thm:end}(ii) the integer $a$ depends only on $C$, and the bounds on $n_{H,j}$ leave only finitely many choices. We choose $a$ and $n_{H,j}$ such that the isomorphism in Theorem~\ref{thm:end}(ii) holds for $(\mathbf{G},F^{1+i\delta})$ for infinitely many $i$. As in Step~1 we multiply them by the integer $a'$ in Lemma~\ref{s5:irr}, which depends only on $C$.

For these $i$ the algebra $\mathscr{H}_{y_i}$ with $y_i=q^{(1+i\delta)/a}$ is semisimple by Theorem~\ref{thm:end}(ii). By Lemma~\ref{s5:irr}(ii) each $\chi\in\operatorname{Irr}(\mathscr{H})$ gives the character $\chi_{y_i}$ of exactly one $S_\rho$. Let $m_{\chi,i}^c=m_\rho$ if $c=c(\rho)$ and $m_{\chi,i}^c=0$ otherwise. By Step~3, $f_1^c(q^{1+i\delta})$ is the dimension of the image of a projection on the fibre of $\mathcal{N}^c$ at $x=q^{1+i\delta}$. Hence~\eqref{s6:fibreb} at $u=1$ bounds $m_{\chi,i}^c$ by the rank of $\mathcal{N}^c$. As $0\le c(\rho)\le l(b)$, on an infinite subset of these indices $i$ the multiplicities agree for all $\chi$ and $c$. Denote them by $m_\chi^c$. Let $c_\chi$ be the unique index with $m_\chi^{c_\chi}>0$. For each $u\in\mathcal{U}$ and each $c$ the two sides of~\eqref{s6:generic} agree at all these $y_i$ by~\eqref{s6:fibreb}. This gives the identity of rational functions
\begin{equation}\label{s6:generic}
 f_u^c(y^a)=\sum_{\chi\in\operatorname{Irr}(\mathscr{H})}m_\chi^c\,\chi(T_u)\qquad(u\in\mathcal{U}).
\end{equation}
In particular $f_u^c(x)$ is a Laurent polynomial, since a pole at a nonzero point would give a pole of the left side at an $a$th root of that point, whereas the right side is a Laurent polynomial.

\emph{Step 5. The assertions \textup{(i)} to \textup{(iii)} hold for all pairs.} Take any pair, prime and embedding, and let $y_0=q^{1/a}$. By Lemma~\ref{s5:eta} and the argument with $\Pi_I$ at the beginning of the proof, $u\mapsto T_u$ maps $K[\mathcal{U}]$ onto $\mathcal{H}_q(C)$ for the integers chosen in Step~4. By Step~1 and Theorem~\ref{thm:end}(ii), $u\mapsto D_u^*$ maps $K[\mathcal{U}]$ onto $\mathcal{A}=\prod_\rho\operatorname{End}_K(S_\rho)$. The integers in this theorem for the given pair need not be those of Step~4. Let $v$ be in the kernel of $K[\mathcal{U}]\to\mathcal{H}_q(C)$ and let $v_\rho$ be its image in $\operatorname{End}_K(S_\rho)$. By~\eqref{s6:fibreb} and~\eqref{s6:generic} at $y_0$, applied by linearity to $vu$ and summed over $c$, we have
\begin{equation*}
 \sum_\rho m_\rho\operatorname{Tr}(v_\rho D_u^*\mid S_\rho)=0\qquad(u\in\mathcal{U}),
\end{equation*}
since each $\chi_{y_0}$ is a linear form on $\mathcal{H}_q(C)$. The trace pairing on each matrix algebra is nondegenerate and $m_\rho>0$. Since the images of $u$ span $\mathcal{A}$, we have $v_\rho=0$ for every $\rho$. We obtain a surjection $\mathcal{H}_q(C)\to\mathcal{A}$, hence an isomorphism since both dimensions are $|C|$ by Lemma~\ref{s5:eta} and Theorem~\ref{thm:end}(ii). This isomorphism commutes with the action of $B(C)$, since $\mathcal{U}$ generates $B(C)$. This proves~\textup{(i)}.

By Lemma~\ref{s5:irr}(ii) the $\chi_{y_0}$ are now the characters of the $S_\rho$. Comparing~\eqref{s6:fibreb} and~\eqref{s6:generic} on $\mathcal{U}$ gives $c(\rho)=c_\chi$ when $S_\rho$ has character $\chi_{y_0}$.

We compute the weight $j(\rho)$ as in Step~1 with the integers $a$ and $n_{H,j}$ chosen in Step~4. This gives $j(\rho)=j_\chi=2ke_\chi/(ad)$ and proves~\textup{(iii)} with $n_\chi=c_\chi+j_\chi$. The only degree in which $S_\rho$ occurs is $i(\rho)=c(\rho)+j(\rho)=n_\chi$, as asserted in~\textup{(ii)}.
\end{proof}

\begin{remark}\label{s6:computation}
Assume Hypothesis~\ref{s6:setting}. Let $a$, $\mathscr{H}$, $\chi\in\operatorname{Irr}(\mathscr{H})$, $n_\chi$, $\eta$ and $e_\chi$ be as in Theorem~\ref{s6:main}. The steps mentioned below are those of the proof of Theorem~\ref{s6:main}. Let $\mathcal{U}=\mathcal{D}(b,b)$ be the monoid of ribbons in $B(C)$. We can compute $n_\chi$ from the character table of $C$ and the functions $f_u^c$ of Step~3 for $u\in\mathcal{U}$ and $c\in\mathbb{Z}$. By Step~4 these functions belong to $\overline{\mathbb{Q}}[x,x^{-1}]$. We cancel the denominator $\varpi(x)$ defined in Step~2 before evaluating them at $\zeta=\eta^a$, since $\varpi(\zeta)$ may be zero. The complex $\mathcal{T}_{\underline{b}_+}^\bullet$ and its endomorphisms $\mathscr{R}$ and $\mathscr{E}_u$ of Step~3 are constructed from Soergel bimodules, and no pair $(\mathbf{G},F)$ occurs in their construction. Let $g\in C$. By Theorem~\ref{s2:conjthm}(ii) and~(iii) there is an element $u\in\mathcal{U}$ with $\overline{u}=g$, since $\overline{\Pi_I}=1$. By Lemma~\ref{s5:central}(i) we have $\chi(T_{\Pi_I u})=(y/\eta)^{e_\chi}\chi(T_u)$ for all $\chi\in\operatorname{Irr}(\mathscr{H})$. For each $c$ we have
\begin{equation*}
 f_u^c(\zeta)=\sum_\chi m_\chi^c\,\chi_\eta(g),\qquad
 \zeta\,(f_{\Pi_I u}^c-f_u^c)'(\zeta)=\sum_\chi m_\chi^c\,\frac{e_\chi}{a}\,\chi_\eta(g).
\end{equation*}
The first equality follows from~\eqref{s6:generic} for $u$ at $y=\eta$. For the second we subtract~\eqref{s6:generic} for $u$ from the corresponding equation for $\Pi_I u$. We differentiate with respect to $y$ and multiply the derivative at $y=\eta$ by $\eta/a$. By Lemma~\ref{s5:irr}(ii) the functions $\chi_\eta$ are the irreducible characters of $C$. Hence the index $c_\chi$ of Step~4 is the only $c$ for which $\chi_\eta$ has a nonzero coefficient $m_\chi^c$ in the first sum. For $c=c_\chi$ the coefficient in the second sum determines $e_\chi/a$, and we have $n_\chi=c_\chi+(2k/d)(e_\chi/a)$.
\end{remark}

\subsection{Ordinary cohomology}\label{s6:ordsec}

The conjectures of Brou\'e and Michel~\cite[Conjectures~5.7]{BM97} are formulated for the ordinary cohomology groups. By Poincar\'e duality we deduce the following proposition from Theorems~\ref{thm:end}, \ref{thm:degree} and~\ref{s6:main}.

\begin{proposition}\label{s6:ordinary}
Let $\mathbf{G}$, $F$, $\delta$, $q$, $G$, $W$, $S$, $\phi$, $d$, $k$, $I$, $b$, $X$, $K$ and $C$ be as in Theorem~\textup{\ref{thm:end}}. We use the isomorphism $B(C)\cong C_{\mathcal{C}}(b\phi)$ and the homomorphism $B(C)\to C$, $u\mapsto\overline{u}$, of Theorem~\textup{\ref{s2:conjthm}(ii)}. Let $l$ be as in Theorem~\textup{\ref{thm:end}(ii)} and let $P$ and $\tau$ be as in Theorem~\textup{\ref{thm:end}(iii)}. For every reflecting hyperplane $H$ of $C$ let $e_H$ be the order of its pointwise stabiliser in $C$. In~\textup{(i)} to~\textup{(iii)} let $a$ and $n_{H,j}$ be the integers in Theorem~\textup{\ref{thm:end}(ii)}. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $\mathrm{H}^n(X,K)=0$ for every integer $n>l(b)$. For distinct integers $n$ and $n'$ the $KG$-modules $\mathrm{H}^n(X,K)$ and $\mathrm{H}^{n'}(X,K)$ have no common constituent.
\item There is exactly one action $u\mapsto D_u^*$ of $B(C)$ on the groups $\mathrm{H}^n(X,K)$ for $n\in\mathbb{Z}$ such that the action commutes with $G$ and $D_u^*$ is the inverse image under the map $D_u$ defined after~\eqref{s3:Du} for every ribbon $u\in B(C)$. For every reflecting hyperplane $H$ of $C$ all braid reflections $\sigma$ around $H$ have the same length $l(\sigma)$, and $ke_H\,l(\sigma)/d$ is an integer. For each such $H$ and $0\leq j<e_H$ let $n'_{H,j}=a\,l(\sigma)-n_{H,j'}$, where $\sigma$ is a braid reflection around $H$, $0\leq j'<e_H$ and $j+j'\equiv ke_H\,l(\sigma)/d\pmod{e_H}$. Then $n'_{H,j}\geq0$, and this integer depends only on $j$ and on the $C$-orbit of $H$. The map $u\mapsto D_u^*$ induces an isomorphism from the quotient of $K[B(C)]$ by the relations~\eqref{s1:relations} for $a$ and the integers $n'_{H,j}$ onto $\operatorname{End}_{KG}\bigl(\bigoplus_n\mathrm{H}^n(X,K)\bigr)$.
\item For all $u\in B(C)$ we have
\begin{equation*}
 \sum_n(-1)^n\operatorname{Tr}\bigl(D_u^*\mid\mathrm{H}^n(X,K)\bigr)=P\,q^{l(u)}\,\tau(u^{-1}).
\end{equation*}
\item There are integers $a$ and $n_{H,j}$ as in Theorem~\textup{\ref{thm:degree}} that depend only on $(W,S)$, $\phi$, $I$, $b$, $d$ and $k$ and that have the following properties. We have $n_{H,j}\leq a\,l(\sigma)$ for all $H$, all $j$ and all braid reflections $\sigma$ around $H$, and~\textup{(ii)} also holds for these integers. For this choice of $a$ and $n_{H,j}$ let $n'_{H,j}$ be as in~\textup{(ii)}. For an irreducible character $\chi$ of $C$ let $n_\chi$ be the integer in Theorem~\textup{\ref{thm:degree}(ii)} for $a$ and the integers $n_{H,j}$. Then there is an irreducible character $\chi'$ of $C$ with $\chi'(\overline{u})=\exp(2\pi ik\,l(u)/d)\,\chi(\overline{u}^{\,-1})$ for all $u\in B(C)$, and $\chi\mapsto\chi'$ is a permutation of the irreducible characters of $C$. Let $\mathscr{H}'$ be the algebra in Theorem~\textup{\ref{thm:degree}} for the same $a$ and with $n'_{H,j}$ in place of $n_{H,j}$. Then every irreducible character of $\mathscr{H}'$ over an algebraic closure of $\overline{\mathbb{Q}}(y)$ has values in $\overline{\mathbb{Q}}[y,y^{-1}]$ on $\mathscr{H}'$. Let $\widetilde{\chi}'$ be the irreducible character of $\mathscr{H}'$ with the specialisation $\chi'$ at $y=\exp(2\pi ik/(ad))$. Then for every integer $n$ the simple $K[B(C)]$-module whose character is the specialisation of $\widetilde{\chi}'$ at $y=q^{1/a}$ occurs in $\mathrm{H}^n(X,K)$ if and only if $n=2l(b)-n_\chi$.
\end{enumerate}
\end{proposition}

\begin{proof}
We choose an isomorphism $K(1)\cong K$. Let $\operatorname{tr}\colon\mathrm{H}_c^{2l(b)}(X,K)\to K$ be the trace map. By Lemma~\ref{s5:positive}(i) the variety $X$ is smooth of pure dimension $l(b)$.

\emph{Step 1. The assertions \textup{(i)} and \textup{(iii)} and the first assertion of \textup{(ii)} hold.} By Poincar\'e duality the bilinear forms
\begin{equation*}
 \langle\alpha,\beta\rangle=\operatorname{tr}(\alpha\cup\beta)\qquad(\alpha\in\mathrm{H}^n(X,K),\ \beta\in\mathrm{H}_c^{2l(b)-n}(X,K))
\end{equation*}
are perfect, and they are invariant under $G$. We have $\mathrm{H}_c^i(X,K)=0$ for $i<l(b)$ by~\cite[Corollary~7.35(iii)]{DM14} applied to the trivial character. Thus assertion~(i) follows from Theorem~\ref{thm:end}\textup{(i)}. Inverse images are compatible with cup products. Hence for a ribbon $u\in B(C)$ we have $\langle D_u^*\alpha,D_u^*\beta\rangle=q^{l(u)}\langle\alpha,\beta\rangle$ by Lemma~\ref{s5:positive}(i). With $D_{u^{-1}}^*\beta$ in place of $\beta$ we obtain
\begin{equation}\label{s6:adjoint}
 \langle D_u^*\alpha,\beta\rangle=q^{l(u)}\,\langle\alpha,D_{u^{-1}}^*\beta\rangle\qquad(\alpha\in\mathrm{H}^n(X,K),\ \beta\in\mathrm{H}_c^{2l(b)-n}(X,K)).
\end{equation}
Since the forms are perfect, this equation defines an operator $D_u^*$ on $\mathrm{H}^n(X,K)$ for every $u\in B(C)$. We obtain an action of $B(C)$ that commutes with $G$. This action is unique, since the ribbons generate $B(C)$ by Theorem~\ref{s2:conjthm}(iii). By~\eqref{s6:adjoint} the trace of $D_u^*$ on $\mathrm{H}^n(X,K)$ is the product of $q^{l(u)}$ and the trace of $D_{u^{-1}}^*$ on $\mathrm{H}_c^{2l(b)-n}(X,K)$. Hence~(iii) follows from Theorem~\ref{thm:end}(iii).

\emph{Step 2. Assertion \textup{(ii)} holds.} Let $\eta=\exp(2\pi ik/(ad))$ and $y_0=q^{1/a}>1$, and let $U_{H,j}$ be the functions in~\eqref{s5:U}. Let $H$ be a reflecting hyperplane of $C$, and let $\sigma$ be a braid reflection around $H$. By Lemma~\ref{s2:reflections}(ii) the length $l(\sigma)$ depends only on the $C$-orbit of $H$. By Theorem~\ref{thm:end}(ii) the operator $\prod_j(D_\sigma^*-U_{H,j}(y_0))$ is zero on $\mathrm{H}_c^{2l(b)}(X,K)$. Since $\operatorname{tr}\neq0$, it follows from Lemma~\ref{s5:positive}(i) that $U_{H,j}(y_0)=q^{l(\sigma)}$ for some $j$. The absolute values show that $n_{H,j}=a\,l(\sigma)$, and we obtain $\exp(2\pi ij/e_H)=\eta^{a\,l(\sigma)}=\exp(2\pi ik\,l(\sigma)/d)$. Hence $ke_H\,l(\sigma)/d$ is an integer. By Theorem~\ref{thm:end}(ii) we have $n'_{H,j}\geq0$ for all $j$, and these integers depend only on $j$ and on the $C$-orbit of $H$. Let $U'_{H,j}$ be the functions in~\eqref{s5:U} for the integers $n'_{H,j}$. For $j$ and $j'$ as in~(ii) we have
\begin{equation}\label{s6:Udual}
 U'_{H,j}(y)\,U_{H,j'}(y)=\exp\Bigl(\frac{2\pi ik\,l(\sigma)}{d}\Bigr)\Bigl(\frac{y}{\eta}\Bigr)^{a\,l(\sigma)}=y^{a\,l(\sigma)} .
\end{equation}

Let $\iota$ be the anti-automorphism of the $K$-algebra $K[B(C)]$ with $\iota(u)=q^{l(u)}u^{-1}$ for $u\in B(C)$. By~\eqref{s6:Udual} we have $\iota(\sigma-U'_{H,j}(y_0))=-U'_{H,j}(y_0)\,\sigma^{-1}(\sigma-U_{H,j'}(y_0))$. The map $j\mapsto j'$ is a permutation of the integers from $0$ to $e_H-1$. Hence $\iota$ maps the ideal generated by the relations~\eqref{s1:relations} for the integers $n'_{H,j}$ onto the ideal for the integers $n_{H,j}$. By~\eqref{s6:adjoint} an element $h$ of $K[B(C)]$ acts on $\bigoplus_n\mathrm{H}^n(X,K)$ as the transpose of the action of $\iota(h)$ on $\bigoplus_n\mathrm{H}_c^n(X,K)$. The transposition is an anti-isomorphism between the endomorphism algebras of these two $KG$-modules. Therefore~(ii) follows from Theorem~\ref{thm:end}(ii).

\emph{Step 3. Assertion \textup{(iv)} holds.} Let $a$ and $n_{H,j}$ be integers as in Theorem~\ref{s6:main}. They depend only on $(W,S)$, $\phi$, $I$, $b$, $d$ and $k$, and they satisfy the inequality in~(iv). As shown in the deduction of Theorem~\ref{thm:degree} from Theorem~\ref{s6:main}, these integers also have the properties required in Theorem~\ref{thm:degree}. For this $a$ let $\eta=\exp(2\pi ik/(ad))$ and $y_0=q^{1/a}>1$. For these integers we apply Theorem~\ref{thm:degree}(i) to the cohomology with compact support. As in Step~2, the action on $\mathrm{H}_c^{2l(b)}(X,K)$ gives $ke_H\,l(\sigma)/d\in\mathbb{Z}$, and the bound in~(iv) gives $n'_{H,j}\geq0$. The transposition in Step~2 then gives the isomorphism in~(ii). Let $\mathscr{H}$ and $\mathscr{H}'$ be the algebras in Definition~\ref{s5:algebra} for the integers $n_{H,j}$ and $n'_{H,j}$. By~\eqref{s6:Udual} the map $T_u\mapsto y^{a\,l(u)}T_{u^{-1}}$ defines an anti-isomorphism from $\mathscr{H}'$ onto $\mathscr{H}$. For every homomorphism from $\overline{\mathbb{Q}}[y,y^{-1}]$ to a field it defines, after extension of scalars and by transposition, a bijection between the simple modules of the two algebras. Therefore the maps $\widetilde{\chi}'$ with $\widetilde{\chi}'(T_u)=y^{a\,l(u)}\widetilde{\chi}(T_{u^{-1}})$ for $u\in B(C)$ and $\widetilde{\chi}\in\operatorname{Irr}(\mathscr{H})$ form a set $\operatorname{Irr}(\mathscr{H}')$ as in Lemma~\ref{s5:irr}. By part~(i) of this lemma they are the restrictions to $\mathscr{H}'$ of the irreducible characters of $\mathscr{H}'$ over an algebraic closure of $\overline{\mathbb{Q}}(y)$. For $\widetilde{\chi}\in\operatorname{Irr}(\mathscr{H})$ let $\chi=\widetilde{\chi}_\eta$ and $\chi'=\widetilde{\chi}'_\eta$ be the specialisations of $\widetilde{\chi}$ and $\widetilde{\chi}'$ at $y=\eta$. By Lemma~\ref{s5:eta} and by Lemma~\ref{s5:irr}(ii) for $\mathscr{H}$ and $\mathscr{H}'$ the maps $\widetilde{\chi}\mapsto\chi$ and $\widetilde{\chi}'\mapsto\chi'$ are bijections onto the set of irreducible characters of $C$. Hence $\chi\mapsto\chi'$ is a permutation of this set. Since $\eta^{a\,l(u)}=\exp(2\pi ik\,l(u)/d)$, we have $\chi'(\overline{u})=\exp(2\pi ik\,l(u)/d)\,\chi(\overline{u}^{\,-1})$ for all $u\in B(C)$. Thus $\chi'$ and $\widetilde{\chi}'$ are the characters in~(iv), and $\widetilde{\chi}$ is the character in Theorem~\ref{thm:degree}(ii). By~\eqref{s6:adjoint} the simple module with the character $\widetilde{\chi}'_{y_0}$ occurs in $\mathrm{H}^n(X,K)$ if and only if the simple module with the character $\widetilde{\chi}_{y_0}$ occurs in $\mathrm{H}_c^{2l(b)-n}(X,K)$. With Theorem~\ref{thm:degree}(ii) this proves~(iv).
\end{proof}

Suppose that $I=\varnothing$, $k=1$ and $\phi=1$. Then $C=C_W(\overline{b})$ by Remark~\ref{s5:comparison}. We explain why the isomorphism in Proposition~\ref{s6:ordinary}\textup{(ii)} gives the presentation by a diagram in~\cite[Conjectures~5.7(3)(a)]{BM97}. For each irreducible factor of $C$ we take the diagram of~\cite[Annexe~3]{BM97}, with a single vertex for a cyclic factor. The braid group of a direct product is the direct product of the braid groups, since the complements of the reflecting hyperplanes and their orbit spaces are products. We therefore impose commutation between vertices of different factors.

These diagrams give presentations of $B(C)$ by braid reflections, by~\cite[Theorem~2.27]{BMR98} and, for $G_{31}$, by~\cite[Theorem~5.2 and Section~5.3.1]{Garnier26}. Of the six exceptions in~\cite[Theorem~2.27]{BMR98} only $G_{31}$ occurs in~\cite[Annexe~3]{BM97}. Brou\'e, Malle and Rouquier use the opposite diagram. Since we compose paths from left to right, we reverse the order of the letters in each of its relations. For $G_{31}$ the map from the vertices of~\cite[Annexe~3]{BM97} to the generators in the presentation of Garnier is given by $s\mapsto w$, $t\mapsto u$, $u\mapsto s$, $v\mapsto t$ and $w\mapsto v$. In the abelianisation of $B(C)$ the classes of braid reflections form a basis indexed by the $C$-orbits of reflecting hyperplanes~\cite[Theorem~2.17(2)]{BMR98}. Since the vertices generate $B(C)$, every orbit occurs. Thus each braid reflection is conjugate to a vertex by Lemma~\ref{s2:reflections}\textup{(ii)}.

It follows that it suffices to impose~\eqref{s1:relations} on the vertices, since the polynomial for a hyperplane is constant on its orbit. Conversely, in the specialised algebra of~\cite[Definition~4.11]{BM97} the relation for each vertex $T$ has the form $TQ(T)+c=0$ with $c\ne0$. Hence $T$ is invertible with inverse $-Q(T)/c$. The maps that send corresponding generators to one another are therefore well defined and mutually inverse. In particular the images of the elements of the submonoid of $B(C)$ generated by the vertices span the algebra. The exponents $n'_{H,j}/a$ are nonnegative rational numbers and can be chosen independently of $q$ by Proposition~\ref{s6:ordinary}\textup{(iv)}.

We now compare two actions of $B(C)$ on ordinary cohomology. The first is the action by inverse images in Proposition~\ref{s6:ordinary}. There is also a right action. By~\eqref{s6:adjoint} the transpose of the action of $u$ on cohomology with compact support is
\begin{equation*}
 \alpha\cdot u=q^{l(u)}D_{u^{-1}}^*\alpha
 \qquad\bigl(\alpha\in\mathrm{H}^n(X,K),\ u\in B(C)\bigr).
\end{equation*}
This right action factors through the algebra in Theorem~\ref{thm:end}\textup{(ii)}. Its alternating trace at $u$ is $P\,\tau(u)$, since the paired degrees $n$ and $2l(b)-n$ have the same parity.

Brou\'e and Michel~\cite[Conjectures~5.7(3)(b)]{BM97} conjectured that the alternating trace on ordinary cohomology is a multiple of the specialisation of the form in~\cite[4.15]{BM97}. We consider the operators $D_u^*$ of Proposition~\ref{s6:ordinary} in Example~\ref{s5:sltwo}. In this example $a=2$, $n_{H,0}=0$ and $n_{H,1}=2$. Since $ke_H\,l(\mathbf{s})/d=1$, we have $n'_{H,0}=2-n_{H,1}=0$ and $n'_{H,1}=2-n_{H,0}=2$. Hence the algebra for ordinary cohomology and the algebra for cohomology with compact support are defined by the same relation, and $\tau$ is the specialisation of the canonical symmetrising trace to both of them. By the formula for $f(T_{\mathbf{s}^j})$ at $y=\sqrt{q}$ we have $\tau(\mathbf{s})=0$ and $\tau(\mathbf{s}^{-1})=(q^{-1}-q)/(1-q)$. By Proposition~\ref{s6:ordinary}\textup{(iii)} the alternating trace of $D_{\mathbf{s}}^*$ on ordinary cohomology is $(1-q)\,q\,\tau(\mathbf{s}^{-1})=1-q^2\neq0$. The specialisation of the form in~\cite[4.15(b)]{BM97} agrees with $\tau$ in this example, since both forms have values $1$ and $0$ on the basis $1,T_{\mathbf{s}}$. Thus the alternating trace is not a multiple of $\tau$.

\section{The full twist and the principal series}\label{s7:full}

We prove Theorem~\ref{thm:full} with the notation of Section~\ref{s1:principal}. For a torus both the variety of rational flags and $X$ consist of one point, so the assertion holds. Suppose that $S$ is nonempty.

\subsection{The generators and the trace}
We apply Theorem~\ref{thm:end} with $I=\varnothing$, $d=k=1$ and $b=\boldsymbol{\pi}$. Non-extendability follows from Theorem~\ref{s2:nonextthm}\textup{(ii)} since the subspace spanned by the roots of $I$ is zero. If $E$ is the complexified reflection representation of $W$, then the eigenspace in Theorem~\ref{thm:end} is $E^\phi$. It contains a point $x_0$ in the open fundamental chamber, obtained by averaging a point of that chamber. The setwise stabiliser of $E^\phi$ is $C=W^\phi$. Certainly $C$ stabilises $E^\phi$. Conversely, if $w$ stabilises $E^\phi$, then $w^{-1}\phi(w)$ fixes $x_0$ and is trivial.

We check the choice of generators in the isomorphism of braid groups used in Theorem~\ref{thm:end}. The lift of $x_0$ in the fundamental chamber is fixed by $\phi$, and rotation through $2\pi$ takes this lift to its translate by $\boldsymbol{\pi}$ according to~\eqref{s2:fulltwist}. By Remark~\ref{s2:dmhom} we may therefore use the inclusion of the regular part of $E^\phi$ into the regular part of $E$. In $E^\phi$ the chamber of $x_0$ and its translate by $w_J$ are adjacent. The positive generator between them is represented by the path
\begin{equation*}
 t\longmapsto (1-t)x_0+t w_Jx_0+\mathrm i\,t(1-t)x_0,\qquad 0\le t\le1.
\end{equation*}
Indeed the real segment crosses just their common wall, and the imaginary part is on the side of $x_0$ there. In $E$ the real part of each root on this path has at most one zero and changes sign there. At a zero its imaginary part has the sign of the root at $x_0$. Lemma~\ref{s2:crossing}\textup{(ii)} gives the positive lift of $w_J$ in the braid group of $W$.

By~\cite[Th\'eor\`eme~5.3.4]{DMR07} the operators $D_{\mathbf{w}_J}^*$ define an action of $\mathcal{H}_q(C)$ commuting with $G$. They generate the full commuting algebra by Theorem~\ref{thm:end}\textup{(ii)} and the preceding description of the generators. The dimension of this algebra is $|C|$ by Theorem~\ref{s4:disjoint}\textup{(ii)}, so the homomorphism from $\mathcal{H}_q(C)$ is an isomorphism.

The trivial and sign representations of $\mathcal{H}_q(C)$ give the two distinct eigenvalues $q^{l(w_J)}$ and $-1$ of $T_{w_J}$. Thus the quadratic relation in~\eqref{s1:relations} is minimal. Here $a=e_H=2$ for every reflecting hyperplane $H$ of $C$. For the wall of $w_J$ the roots in~\eqref{s1:relations} are $(-\sqrt q)^{n_{H,0}}$ and $-(-\sqrt q)^{n_{H,1}}$. Since $q>1$, it follows that $n_{H,0}=2l(w_J)$ and $n_{H,1}=0$. With $y=v$ in~\eqref{s5:U} we obtain the generic parameters of Section~\ref{s1:principal}. The group specialisation $y=\eta$ in Definition~\ref{s5:algebra} is at $v=-1$ since $\eta=\exp(2\pi i/2)=-1$. It gives $\chi^\natural$ in place of the label $\chi$ at $v=1$.

For these parameters the canonical symmetrising trace $\tau$ of Section~\ref{s5:formsec} takes the value $1$ on $T_1$ and $0$ on $T_w$ for $w\ne1$ by the Coxeter case of~\cite[Lemma~2.3, p.~176]{BMM99}. The trace on $\mathcal{P}_G$ divided by $\dim\mathcal{P}_G$ also equals $\tau$ since a flag has relative position $1$ with itself.

\subsection{Restriction to Levi subgroups}

For a $\phi$-stable subset $I$ of $S$ let $\mathbf{L}_I$ be the standard Levi subgroup, $L_I=\mathbf{L}_I^F$ and $C_I=W_I^\phi$. Write $\boldsymbol{\pi}_I$ for the full twist of $W_I$ and $\mathcal{H}_q(C_I)$ for the parabolic subalgebra of $\mathcal{H}_q(C)$ with generators $T_{w_J}$ for $J\subseteq I$. Let $\Theta_G$ be the alternating sum on the left in Theorem~\ref{thm:full}, and let $\Theta_{L_I}$ be the corresponding character for $\mathbf{L}_I$ and $\boldsymbol{\pi}_I$. Denote Harish-Chandra induction from $L_I$ by $R_{L_I}^G$. The restriction of $F^\delta$ to $\mathbf{L}_I$ is again a split Frobenius endomorphism for $\mathbb{F}_{q^\delta}$, so Theorem~\ref{thm:end} applies also to this Levi subgroup.

We shall use the following identity of virtual characters of $KG\otimes_K\mathcal{H}_q(C_I)$.
\begin{equation}\label{s7:par}
 \operatorname{Res}_{\mathcal{H}_q(C_I)} \Theta_G=R_{L_I}^G \Theta_{L_I}.
\end{equation}
Here restriction acts on the Hecke algebra factor and induction on the group factor. This is the application of~\cite[Th\'eor\`eme~5.2.10]{DMR07} in~\cite[Lemma~7.5]{DM06}. Indeed $\boldsymbol{\pi}\phi$ normalises the parabolic braid group on $I$. The greatest left divisor of $\boldsymbol{\pi}$ in the positive parabolic braid monoid is $\boldsymbol{\pi}_I$, since the quotient $\boldsymbol{\pi}_I^{-1}\boldsymbol{\pi}$ is a ribbon by Lemma~\ref{s2:ribbonlemma}\textup{(iii)} and hence has no nontrivial left divisor in $B_I^+$. The quotient has trivial image in $W$, so its representative in the normaliser of the torus can be taken to be $1$. The parabolic is $F$-stable, and the induction in that theorem is Harish-Chandra induction. The positive lift of each $w_J$ with $J\subseteq I$ divides $\boldsymbol{\pi}_I$ on the left and centralises $\boldsymbol{\pi}\phi$. Such a lift is an endomorphism in the positive category of that theorem. Compositions give the formula on all products of the generators and hence on their span.

For $I=\varnothing$ the Levi variety is a point, so the underlying virtual $G$-character of $\Theta_G$ is $[\mathcal{P}_G]$. By the disjointness in Theorem~\ref{thm:end}\textup{(i)} no constituent can cancel in this alternating sum. Thus every constituent occurs in even degree and is one of the $\rho_\chi$, with total multiplicity $\chi(1)$. Since $\mathcal{H}_q(C)$ is the full commuting algebra, the multiplicity spaces are simple and pairwise nonisomorphic, and they exhaust the simple modules. The change of sign of $v$ permutes the labels. Hence there is a permutation $\chi\mapsto\chi'$ of $\operatorname{Irr}(C)$ such that
\begin{equation}\label{s7:perm}
 \Theta_G=\sum_{\chi\in\operatorname{Irr}(C)}\rho_\chi\otimes((\chi')^\natural)_q .
\end{equation}
The Euler characteristic $P$ in Theorem~\ref{thm:end}\textup{(iii)} is $\dim \mathcal{P}_G$. Applying that theorem to the positive lift of each $w\in C$ gives $P\tau(T_w)=\operatorname{Tr}(T_w\mid \mathcal{P}_G)$ for the alternating trace. Since the $T_w$ form a basis, the Hecke characters in~\eqref{s1:flags} and~\eqref{s7:perm} agree. Comparing the coefficients of $((\chi')^\natural)_q$ gives
\begin{equation}\label{s7:degrees}
 \rho_\chi(1)=\rho_{(\chi')^\natural}(1).
\end{equation}
We shall use~\eqref{s7:degrees} only at the given value of $q$.

We argue by induction on $|S|$. Suppose $I\subsetneq S$ is $\phi$-stable. For $\psi\in\operatorname{Irr}(C_I)$ write $\rho^I_\psi$ for the corresponding constituent of the flag module of $L_I$. Then
\begin{equation}\label{s7:mult}
 \langle\rho_\chi,R_{L_I}^G\rho^I_\psi\rangle_G
 =\langle\operatorname{Res}^{C}_{C_I}\chi,\psi\rangle_{C_I}.
\end{equation}
In fact the flags above a rational parabolic of type $I$ form the flag set of its Levi quotient, and the operators $T_{w_J}$ for $J\subseteq I$ act within these fibres by the same incidence relations. Thus the restriction of $\mathcal{P}_G$ to $G$ and $\mathcal{H}_q(C_I)$ is obtained by Harish-Chandra induction of the flag module for $L_I$. Decomposing both modules gives~\eqref{s7:mult}, since the multiplicities upon restriction of a generic Hecke character specialise to the same integers at $v=1$ and $v=\sqrt q$. This last assertion follows by specialising the decomposition into irreducibles, using the specialisation bijections of Section~\ref{s1:principal} for $C$ and $C_I$. Applying $v\mapsto-v$ to the generic decomposition fixes the standard basis elements and the integer multiplicities. Hence the change of sign commutes with restriction. In particular, if it fixes every label of $C_I$, the restrictions of $\chi$ and $\chi^\natural$ to $C_I$ coincide.

Apply the induction hypothesis to $L_I$ in~\eqref{s7:par}. Comparing the coefficients of $\rho_\chi$ by~\eqref{s7:mult} gives
\begin{equation*}
 \operatorname{Res}_{\mathcal{H}_q(C_I)}((\chi')^\natural)_q
 =\sum_{\psi\in\operatorname{Irr}(C_I)}
 \langle\operatorname{Res}^{C}_{C_I}\chi,\psi\rangle_{C_I}\,(\psi^\natural)_q .
\end{equation*}
The specialised irreducibles are linearly independent. We conclude that
\begin{equation}\label{s7:res}
 \operatorname{Res}^{C}_{C_I}\chi'=\operatorname{Res}^{C}_{C_I}\chi
 \qquad(I\subsetneq S,\ \phi(I)=I).
\end{equation}
All standard parabolic subgroups of $C$ occur this way. The induction includes Levi subgroups whose components are permuted by $F$.

\subsection{Determination by parabolic restrictions}\label{s7:determination}

We show that $\chi'=\chi$. If $C$ has at least two irreducible factors, each is a proper standard parabolic subgroup. Restriction of an irreducible character to any one factor is a positive multiple of its irreducible character on that factor. Thus~\eqref{s7:res} determines every tensor factor.

Suppose $C$ is irreducible. Then $\phi$ permutes the connected components of the diagram of $W$ transitively. Write $r$ for their number and $Q=q^r$. Projection to the first component induces an isomorphism from $C$ to the fixed subgroup there under $\phi^r$. An orbit of simple reflections under $\phi^r$ is repeated in each of the $r$ components, so the length of its longest element is multiplied by $r$ in $W$. The generic square root for one component is therefore $v^r$, and specialises to $\sqrt Q$. By~\cite[Example~3.2.6 and Table~3.1]{GM20}, besides the untwisted types we need the following possibilities.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Type of a component with $\phi^r$ & Type of $C$\\
\hline
$ {}^2\mathsf{A}_{2n-1},\,{}^2\mathsf{A}_{2n},\,{}^2\mathsf{D}_{n+1}$ & $\mathsf{B}_n$\\
$ {}^2\mathsf{E}_6$ & $\mathsf{F}_4$\\
$ {}^2\mathsf{B}_2,\,{}^2\mathsf{G}_2$ & $\mathsf{A}_1$\\
$ {}^3\mathsf{D}_4,\,{}^2\mathsf{F}_4$ & $\mathsf{I}_2(6),\,\mathsf{I}_2(8)$ respectively\\
\hline
\end{tabular}
\end{center}
Here $\mathsf{B}_1=\mathsf{A}_1$ and $\mathsf{B}_2=\mathsf{I}_2(4)$. We treat rank one and the even dihedral groups in Section~\ref{s7:small}.

\subsubsection{Symmetric groups and signed permutation groups}
For types $\mathsf{A}_{n-1}$ and $\mathsf{B}_n$ with $n\ge3$ we use the branching rule~\cite[Proposition~4.6.3]{GM20}. Restriction to the symmetric group on $n-1$ letters or to the signed permutation group on $n-1$ letters gives all diagrams or ordered pairs of diagrams obtained by deleting one corner from the label. If there are two different deletions, their componentwise union recovers the original label. A unique deletion means that just one diagram is nonempty and it is a rectangle. For a rectangle with at least two rows and columns we recover it by completing the shortened last row. A single row or column can be recognised after deletion since $n-1\ge2$. In an ordered pair the position of the nonempty diagram remains visible.

\subsubsection{Even signed permutations}
For type $\mathsf{D}_n$ with $n\ge4$ regard $C$ as the subgroup of even sign changes and permutations in the signed permutation group. An ordered pair $(\lambda,\mu)$ of diagrams of total size $n$ with $\lambda\ne\mu$ gives an irreducible character on restriction to $C$, labelled by $\{\lambda,\mu\}$. An equal pair gives two irreducibles, called the split characters~\cite[Example~4.1.4]{GM20}.

Let $\epsilon_1$ change the sign of the first coordinate. With the fork at the first two coordinates, $\mathfrak S_n$ and $\epsilon_1\mathfrak S_n\epsilon_1^{-1}$ are the two standard parabolics obtained by deleting one end of the fork. Thus~\eqref{s7:res} determines the function
\begin{equation*}
 w\longmapsto\chi(w)-\chi(\epsilon_1 w\epsilon_1^{-1})\qquad(w\in\mathfrak S_n).
\end{equation*}
It vanishes for each nonsplit character, since that character extends to the signed permutation group.

For an equal pair $(\lambda,\lambda)$ write $n=2f$. In the induced representation for this pair the summands are $S^\lambda(Y)\otimes S^\lambda(Y^c)$, one for each $f$-subset $Y$ of $\{1,\dots,n\}$. Here $Y^c=\{1,\ldots,n\}\setminus Y$ and $S^\lambda(Y)$ is the Specht module with entries from $Y$. Permutations relabel entries, and a diagonal sign change acts by the product of its signs on $Y$. The involution $\iota$ interchanging the tensor factors and the subsets commutes with $C$ and anticommutes with $\epsilon_1$. Hence the characters of its two eigenspaces are the two split characters and $\epsilon_1$ interchanges them.

The difference of their values at $w$ is $\operatorname{Tr}(\iota w)$ up to sign. Only subsets with $wY=Y^c$ contribute, so each cycle must be even. If the cycle lengths are $2\mu_1,\ldots,2\mu_c$, write $\mu=(\mu_1,\ldots,\mu_c)$. There are then $2^c$ ways to choose alternate entries around the cycles. On each contributing summand the trace is the trace of $w^2$ on $S^\lambda(Y)$, since the trace of a tensor product followed by interchange is the trace of the composite of the two maps, as one sees on a tensor basis. Our function on this class is therefore $\pm2^c\chi^\lambda(\mu)$, where $\chi^\lambda$ is the character of the Specht module for $\mathfrak S_f$. The irreducible characters of $\mathfrak S_f$ are linearly independent, so this determines the equal pair and distinguishes its two constituents.

For a nonsplit character with label $\{\lambda,\mu\}$ restrict first from the signed permutation group to the signed permutation group on $n-1$ letters and then to the subgroup of type $\mathsf{D}_{n-1}$. Here $\mathsf{D}_3=\mathsf{A}_3$. By the branching rule this gives the multiset of unordered pairs obtained by deleting one corner, provided that for each equal pair we count its two split constituents together as one occurrence. Both occur with the same multiplicity since we restricted an entire module for the signed permutation group.

All resulting pairs contain the empty diagram exactly when one original diagram was empty. Indeed if both were nonempty, one would have size at least two and could be shortened without becoming empty. In the case of an empty diagram the single diagram argument applies. Otherwise the largest size of an individual diagram after deletion is $f=\max(|\lambda|,|\mu|)$. If $2f=n$ the diagrams of that size recover both originals. If $2f>n$ write $\lambda$ for the larger diagram, now known. Discard the pairs containing $\lambda$. In the remaining pairs the individual diagrams are all the corner deletions of $\lambda$ together with one copy of $\mu$ for each deletion. Subtracting the known multiset of deletions recovers $\mu$, even when one of the remaining pairs is equal.

\subsubsection{The exceptional Weyl groups of rank at least four}\label{s7:exceptional}
For $\mathsf{F}_4$ take the first and third simple reflections $s,t$ along the chain. For $\mathsf{E}_n$ take the chain $1,\ldots,n-1$ with vertex $n$ attached to vertex $3$. Take the parabolic subgroup $C'$ on vertices $1,\ldots,5$ in $\mathsf{E}_6$, on $2,\ldots,7$ in $\mathsf{E}_7$ and on $1,\ldots,6,8$ in $\mathsf{E}_8$. Write $s$ for the first listed generator of $C'$ and $h$ for its longest element. The following table gives all repeated tuples of character values on the indicated initial columns and the two values on the last column for each such tuple. Each choice of a sign in the fourth column denotes a separate pair.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\hline
$C$ & Initial columns & Last column & Repeated tuple & Last values\\
\hline
$\mathsf{F}_4$ & $1,s,t$ & $st$ & $(6,0,0)$ & $-2,2$\\
$\mathsf{E}_6$ & $1,s$ & $h$ & $(15,-5)$ & $-1,3$\\
 & & & $(15,5)$ & $-3,1$\\
$\mathsf{E}_7$ & $1,s$ & $h$ & $(280,\pm40)$ & $-40,40$\\
 & & & $(512,0)$ & $0,0$\\
$\mathsf{E}_8$ & $1,s$ & $h$ & $(4096,\pm512)$ & $-512,512$\\
\hline
\end{tabular}
\end{center}

In the Cartan matrix $(a_{ij})$ take diagonal entries $2$, entries $-1$ along edges and $0$ elsewhere off the diagonal, changing $a_{23}$ to $-2$ in type $\mathsf{F}_4$. Generate the roots from the basis vectors $e_j$ by $s_i(e_j)=e_j-a_{ij}e_i$. Compute the ordinary character table of the permutation group on these roots. Find the column of each word by testing conjugacy with the class representatives of that table. For $h$ in $\mathsf{E}_6$ use the product of the words $s_1\cdots s_j$ for $j=5,4,\ldots,1$. In $\mathsf{E}_7$ and $\mathsf{E}_8$ raise the product of the listed generators in order to the fifth and ninth powers respectively. Each of these three words for $h$ takes the indicated simple roots to their negatives in some order. There are $25$ irreducible characters in both $\mathsf{F}_4$ and $\mathsf{E}_6$, $60$ in $\mathsf{E}_7$ and $112$ in $\mathsf{E}_8$. Group the rows by their values on the initial columns and list the groups of size greater than one. Each such group consists of two rows. The table includes all irreducible characters of degree $512$ in type $\mathsf{E}_7$ and all of degree $4096$ in type $\mathsf{E}_8$. The accompanying program \texttt{anc/weyl.gap} computed these columns with GAP~4.16.0 in less than $15$ seconds with a peak working set of $144$~MiB.

One can also read these columns from the printed tables. In type $\mathsf{F}_4$ the classes are those denoted by $1,d,\tau,\tau d$ in the notation of~\cite[pp.~413--414]{Car85}, up to interchanging $s$ and $t$. Indeed the two simple roots are orthogonal and of different lengths. In the three types $\mathsf{E}_n$ the classes can be recognised by the traces of the involutions in the reflection representation.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $\mathsf{E}_6$ both $s$ and $h$ have determinant $-1$. Their traces are $4$ and $0$ since $h$ reverses six letters on the parabolic subgroup of type $\mathsf{A}_5$. These are the classes $2\mathrm C$ and $2\mathrm D$ of $U_4(2).2$ in~\cite[pp.~26--27]{Atlas85}.
\item In $\mathsf{E}_7$ the group is the direct product of $\langle-1\rangle$ and $\operatorname{Sp}_6(2)$. Both $-s$ and $h$ have trace $-5$, since $h$ acts as $-1$ on the subspace of type $\mathsf{D}_6$ and fixes its orthogonal complement. Both belong to class $2\mathrm A$ in the second factor~\cite[pp.~46--47]{Atlas85}. Each irreducible character of that factor has the two extensions obtained by letting $-1$ act by either sign.
\item In $\mathsf{E}_8$ the traces of $s$ and $h$ are $6$ and $-6$ since $h$ acts as $-1$ on the subspace of type $\mathsf{E}_7$. These are the two lifts of class $2\mathrm F$ in the table of $2.O_8^+(2).2$~\cite[pp.~85--87]{Atlas85}.
\end{enumerate}
For the groups in \textup{(i)} and \textup{(iii)} one takes both extensions of each invariant irreducible character of the subgroup of determinant one. Each pair of irreducible characters interchanged by conjugation gives one induced character of twice the degree, zero at $s$ and $h$.

Each element used in the table belongs to a proper parabolic subgroup. Thus only the two characters of degree $512$ in type $\mathsf{E}_7$ remain to be distinguished.

\subsection{Rank one and the dihedral groups}\label{s7:small}

In rank one with simple reflection $s$ and parameter $Q_s>1$ the two labels are fixed by the change of sign of $v$, since the values of the generator are $Q_s$ and $-1$, both specialisations of even functions of $v$. The trace of the generator on $\mathcal{P}_G$ is zero. Its $Q_s$-eigenspace consists of the constants, since the generator sums over all other flags. The two principal series degrees are therefore $1$ and $Q_s$, and~\eqref{s7:degrees} settles this case.

Suppose $C$ is of type $\mathsf{I}_2(2e)$ with $e=2,3,4$. The two standard parabolic subgroups of rank one distinguish all four linear characters. The change of sign fixes these characters since each generator has value $-1$ or an even power of $v$. In dimension two there is only one label when $e=2$. For $e=3,4$ we use~\eqref{s7:degrees}. We give the calculation since for $e=4$ two degrees can agree at a real parameter greater than one.

Write $Q_s,Q_t$ for the parameters at the two generators $s,t$ and set
\begin{equation*}
 U_s=T_s/\sqrt{Q_s},\qquad U_t=T_t/\sqrt{Q_t},\qquad
 a_s=\sqrt{Q_s}-1/\sqrt{Q_s},\qquad a_t=\sqrt{Q_t}-1/\sqrt{Q_t} .
\end{equation*}
Each of $U_s,U_t$ has both its possible eigenvalues on a simple module of dimension two, since otherwise the other generator would have an invariant line stable under both. Their traces are $a_s,a_t$ and both determinants are $-1$. The braid relation makes $(U_sU_t)^e$ central, so its scalar is $1$ or $-1$ by the determinant. Hence the eigenvalues of $U_sU_t$ are constant roots of unity in the deformation. At $v=1$ they are $\exp(\pm\mathrm i\theta)$, with $\theta=\pi j/e$ for the two-dimensional labels $1\le j<e$.

An alternating product of length $2k$ thus has trace $2\cos(k\theta)$. For odd lengths we have
\begin{equation}\label{s7:odd}
 \operatorname{Tr}((U_sU_t)^k U_s)
   =\frac{a_s\sin((k+1)\theta)+a_t\sin(k\theta)}{\sin\theta}.
\end{equation}
Indeed the first two values are $a_s$ and $2a_s\cos\theta+a_t$ by $U_s^2=a_sU_s+1$, and the characteristic polynomial of $U_sU_t$ gives the recurrence. Interchanging $a_s$ and $a_t$ gives the other odd word. In the unnormalised basis the even traces acquire a factor $(\sqrt{Q_sQ_t})^k$ and the odd ones the additional factor $\sqrt{Q_s}$ or $\sqrt{Q_t}$. The exponents of $v^2$ in the two parameters are $r,r$ in type $\mathsf{G}_2$, $r,3r$ in type $ {}^3\mathsf{D}_4$ and $2r,4r$ in type $ {}^2\mathsf{F}_4$. Indeed the two orbits for triality have types $\mathsf{A}_1$ and $\mathsf{A}_1^3$, and those for $ {}^2\mathsf{F}_4$ have types $\mathsf{A}_1^2$ and $\mathsf{B}_2$. Thus $\sqrt{Q_sQ_t}$ and $\sqrt{Q_s/Q_t}$ are integral powers of $v^2$ before specialisation. As $\sqrt{Q_s}\,a_s=Q_s-1$ and $\sqrt{Q_s}\,a_t=(Q_t-1)\sqrt{Q_s/Q_t}$, all these traces are fixed by the change of sign of $v$.

Write $c_j$ for the Schur element of the character with label $j$ relative to $\tau$. Its principal series degree is $\dim \mathcal{P}_G/c_j$ by~\eqref{s1:flags} and the character expansion of $\tau$. The basis of normalised reduced products is dual for $\tau$ to the basis of reversed products. Indeed left multiplication by $U_s$ or $U_t$ is symmetric in the normalised basis, by the quadratic relation on each pair of words differing by a left descent. The coefficient of the identity in the product of a reversed word and a second word is therefore their ordinary coordinate inner product. By Schur orthogonality~\cite[Propositions~6.3.6(ii) and~6.3.7]{DM20}, twice $c_j$ is the sum of the squares of the traces, since reversal preserves these traces.

The even lengths contribute $4e$, counting the identity and the longest word once each and the intermediate lengths twice. For the odd lengths sum the squares in~\eqref{s7:odd} and its counterpart for $0\le k<e$. Since $\sum_{k=0}^{e-1}\exp(2\mathrm{i}\,k\theta)=0$, the sums of $\sin^2(k\theta)$ and of $\sin(k\theta)\sin((k+1)\theta)$ are $e/2$ and $(e/2)\cos\theta$, respectively. We obtain
\begin{equation*}
 c_j=2e+\frac{e}{2}\,
 \frac{a_s^2+a_t^2+2a_sa_t\cos\theta}{\sin^2\theta}.
\end{equation*}
For $e=3$ the two cosines are $1/2,-1/2$ and the denominators agree. Since $a_sa_t>0$, the Schur elements differ.

For $e=4$ order the parameters as $Q_s=Q^2$, $Q_t=Q^4$. Then $c_1$ is strictly largest. Equality of $c_2$ and $c_3$ would give $\xi^2-2\sqrt2 \xi+1=0$ for $\xi=a_t/a_s=Q+Q^{-1}>2$, hence $\xi=1+\sqrt2$. On the coroot space of one component we have $\phi^{2r}=1$, so $F^{2r}$ acts by $Q^2$ on its coroot lattice. Hence $Q^2$ is an integer. In particular $\xi^2=Q^2+2+Q^{-2}$ is rational. This excludes the only possible coincidence. Equation~\eqref{s7:degrees} now gives the desired equality of labels in all these cases.

\subsection{The two characters of degree 512}

Suppose $C$ is of type $\mathsf{E}_7$. We use two fixed point counts to compare the labels in~\eqref{s7:perm}. Both counts involve the same cuspidal unipotent character of the split group of type $\mathsf{E}_7$. Its Frobenius eigenvalue, divided by the appropriate positive power of the field parameter, has square $-1$. This determines which of the two labels occurs.

\subsubsection{Reduction to a split component}
We may pass to the adjoint quotient of $\mathbf{G}$. Indeed the central quotient induces an isomorphism of flag varieties preserving relative positions and commuting with Frobenius. It therefore induces an isomorphism of the varieties of flag sequences commuting with the cyclic shifts. The two groups of rational points have the same commuting algebra on the common flag module, since for each group it is spanned by the same relative position operators. Consequently the multiplicity space of each simple Hecke module is irreducible for both groups, with the same label. The principal series characters and the asserted identity for the original group are therefore obtained by pullback. No surjectivity on rational points is needed.

Number the adjoint factors $\mathbf{G}_1,\ldots,\mathbf{G}_r$ so that $F$ acts from one to the next, with indices read cyclically. Let $F_1=F^r|_{\mathbf{G}_1}$. The automorphism $\phi^r$ fixes the simple roots of the first component since its diagram has no nontrivial automorphism. By Section~\ref{s3:setting}, $F_1$ acts by the scalar $Q=q^r$ on the cocharacter space of its torus, since the simple coroots span that space. The scalar preserves the lattice and a power of it is a power of $p$. Hence $Q$ is a power of $p$ and $F_1$ is a split Frobenius endomorphism. Projection gives an isomorphism $G\cong\mathbf{G}_1^{F_1}$ and a bijection of rational flag sets. Indeed the first coordinate determines the others by successive applications of $F$, with the sole condition that $F_1$ fixes it. The Weyl group of $\mathbf{G}_1$ is isomorphic to $C$ by the same projection, and the parameters of the flag algebra are all $Q$. The square root in its generic algebra is $v^r$. In the rest of this section $\chi_Q$ refers to the character for one component with parameter $Q$, so its values are those denoted by $\chi_q$ for the product.

\subsubsection{The coefficients needed in the fixed point formula}
For $u\in C$ let $X_1(u)$ be the variety of flags $\mathfrak{b}$ of $\mathbf{G}_1$ such that $\mathfrak{b}$ and $F_1(\mathfrak{b})$ have relative position $u$. By Lemma~\ref{s4:euler}\textup{(iii)} its alternating cohomology character is $R_u$ in the notation of Definition~\ref{s5:degdef}. For a unipotent character $\rho$ of $\mathbf{G}_1^{F_1}$ write
\begin{equation*}
 R_\chi=\frac{1}{|C|}\sum_{u\in C}\chi(u)R_u,\qquad
 c_{\rho,\chi}=\langle\rho,R_\chi\rangle_{\mathbf{G}_1^{F_1}}
 \quad(\chi\in\operatorname{Irr}(C)).
\end{equation*}
For a unipotent character $\rho$ write $\lambda_\rho$ for the root of unity obtained from its Frobenius eigenvalues by removing the powers of $\sqrt Q$, as in~\cite[Corollaire~3.3.4]{DMR07}. For each integer $j\ge1$ let $\chi_{Q^j}$ be the specialisation of the generic character for $\chi$ on the single component at $v^r=Q^{j/2}$, with the positive square root of $Q$. For any $z\in\mathbf{G}_1^{F_1}$, the split case of~\cite[Proposition~3.3.7]{DMR07} gives
\begin{equation}\label{s7:count}
 |X_1(u)^{zF_1^j}|
 =\sum_{\chi\in\operatorname{Irr}(C)}\chi_{Q^j}(T_u)
     \sum_{\rho}\lambda_\rho^j c_{\rho,\chi}\rho(z),
\end{equation}
where $\rho$ runs over the unipotent characters. The divisibility condition on $j$ in that proposition is automatic for the split map $F_1$.

Choose either cuspidal unipotent character $\rho_0$ of $\mathbf{G}_1^{F_1}$. In a suitable order $\chi_1,\chi_2$ of the two characters of degree $512$ we have
\begin{equation}\label{s7:coeff}
 c_{\rho_0,\chi_1}=\tfrac12,\qquad c_{\rho_0,\chi_2}=-\tfrac12,\qquad
 c_{\rho_0,\chi}=0\quad(\chi\ne\chi_1,\chi_2),\qquad \lambda_{\rho_0}^2=-1.
\end{equation}
We apply Lusztig's multiplicity formula~\cite[Theorem~4.23 and Proposition~7.12]{Lusztig84} since the adjoint group $\mathbf{G}_1$ has connected centre. The family of the two labels has group $C_2=\{1,z_2\}$. Its two Weyl group parameters are $(1,1)$ and $(1,\varepsilon)$, where $\varepsilon(z_2)=-1$. The two cuspidal parameters are $(z_2,\nu)$ with $\nu=1,\varepsilon$ by~\cite[Section~4.12 and Appendix, pp.~361--362, 365]{Lusztig84}. The pairing of $(z_2,\nu)$ with $(1,\omega)$ is $\omega(z_2)/2$ by~\cite[(4.14.3)]{Lusztig84}, since $C_2$ is abelian. The sign in the multiplicity formula at $(z_2,\nu)$ is $-1$, and different families pair to zero by~\cite[Sections~4.14 and~4.21]{Lusztig84}. This gives the three coefficient assertions. The last equality follows from~\cite[Theorem~11.2 and Section~11.3]{Lusztig84}, where the two roots of unity are $\mathrm i$ and $-\mathrm i$. These results hold in every characteristic.

\subsubsection{Rational flags}
Write $g=(g_i)\in G$ and take $y\in\mathbf{G}_1$ with $y^{-1}F_1(y)=g_1$ by Lang's theorem. Let $z=yF_1(y)^{-1}$. Then $F_1(z)=z$. The assignment $g_1\mapsto z$ induces a bijection on the conjugacy classes of $\mathbf{G}_1^{F_1}$. Indeed another choice of $y$ is obtained by multiplication on the left by an element of $\mathbf{G}_1^{F_1}$, which conjugates $z$. Multiplication on the right by a rational element conjugates $g_1$ and leaves $z$ unchanged. Using $y^{-1}$ in place of $y$ interchanges $g_1$ and $z$.

Conjugation by $y$ takes the two maps $g_1F_1,F_1$ on the flag variety to $F_1,zF_1$, respectively. Thus a rational flag $\mathfrak{b}$ with $\mathfrak{b}$ and $g_1\mathfrak{b}$ in position $u$ corresponds under $\mathfrak{b}\mapsto y\mathfrak{b}$ to a point of $X_1(u)$ fixed by $zF_1$. By the convention in Section~\ref{s1:principal} the number of these flags is $\operatorname{Tr}(g_1^{-1}T_{u^{-1}}\mid \mathcal{P}_G)$, since the diagonal coefficient counts flags for which $g_1\mathfrak{b}$ and $\mathfrak{b}$ have relative position $u^{-1}$. The anti-involution $T_u\mapsto T_{u^{-1}}$ followed by transposition fixes the simple labels. Indeed at $v=1$ it takes each Weyl group representation to its dual, and the Weyl group characters are real. Thus $\chi_Q(T_{u^{-1}})=\chi_Q(T_u)$. Comparing~\eqref{s1:flags} with~\eqref{s7:count} for $j=1$ and using linear independence of the characters $\chi_Q$ on the basis $(T_u)_{u\in C}$ gives
\begin{equation}\label{s7:first}
 \rho_\chi(g_1^{-1})=\sum_\rho\lambda_\rho c_{\rho,\chi}\rho(z).
\end{equation}

\subsubsection{The cyclic shift}
Write $w_C$ for the longest element of $C$. Its positive lift maps to $\mathbf{w}_0$ in the braid group of $W$, since a reduced expression for $w_C$ gives one reduced expression for the longest element in each factor. Write $\mathfrak{a}\xrightarrow{w_0}\mathfrak{b}$ when two flags $\mathfrak{a},\mathfrak{b}$ are in relative position $w_0$. By~\eqref{s3:explicit} and Definition~\ref{s3:defD} we may describe the points of $X$ and the cyclic shift as follows.
\begin{equation*}
 \mathfrak{a}\xrightarrow{w_0}\mathfrak{b}\xrightarrow{w_0}F(\mathfrak{a}),\qquad
 D_{\mathbf{w}_0}(\mathfrak{a},\mathfrak{b})=(\mathfrak{b},F(\mathfrak{a})).
\end{equation*}
By Lemma~\ref{s3:points}\textup{(i)--(iii)} we have $D_{\mathbf{w}_0}^2=F$. We count fixed points of $gD_{\mathbf{w}_0}F^r$ on this variety.

Let $\gamma=gF^r$ and let $\gamma_i$ be its action in component $i$. As $\gamma$ commutes with $F$, the fixed point conditions are
\begin{equation*}
 \mathfrak{a}=\gamma\mathfrak{b},\qquad \mathfrak{b}=\gamma^2F(\mathfrak{b}),\qquad \gamma\mathfrak{b}\xrightarrow{w_0}\mathfrak{b} .
\end{equation*}
Indeed $\gamma F$ takes the pair $(\gamma\mathfrak{b},\mathfrak{b})$ to $(\mathfrak{b},F(\mathfrak{a}))$, so the second condition on relative position holds. If $f_i$ is the map from component $i$ to component $i+1$ induced by $F$, then $\mathfrak{b}_{i+1}=\gamma_{i+1}^2 f_i(\mathfrak{b}_i)$. Thus $\mathfrak{b}_1$ determines all the components. Since $f_i \gamma_i=\gamma_{i+1}f_i$, closing the cycle gives precisely
\begin{equation*}
 \mathfrak{b}_1=\gamma_1^{2r}F_1(\mathfrak{b}_1),\qquad \gamma_1\mathfrak{b}_1\xrightarrow{w_C}\mathfrak{b}_1 .
\end{equation*}
The relative positions in the other components follow by applying the same maps to both flags, since these maps preserve the longest relative position. Conjugating by $y$ and using $w_C^{-1}=w_C$ gives a bijection with $X_1(w_C)^{zF_1^{2r+1}}$.

Write $m=2r+1$ and $\beta(\chi)=(\chi')^\natural$ in~\eqref{s7:perm}. We may use the trace formula for $gD_{\mathbf{w}_0}F^r$ by~\cite[Proposition~5.2.2(i)]{DMR07} with $d=2$ and $n=r$, since $\mathbf{w}_0$ is an $F$-fixed positive lift. By Proposition~\ref{s3:action}\textup{(i)} its inverse image acts as $g^{-1}T_{w_C}^m$ by the identity $D_{\mathbf{w}_0}^2=F$ and our convention for the group action. Applying~\eqref{s7:count} now gives
\begin{equation}\label{s7:second}
 \sum_\chi\beta(\chi)_Q(T_{w_C}^m)\rho_\chi(g_1^{-1})
 =\sum_\chi\chi_{Q^m}(T_{w_C})
             \sum_\rho\lambda_\rho^m c_{\rho,\chi}\rho(z).
\end{equation}
Insert~\eqref{s7:first} on the left of~\eqref{s7:second} and compare the coefficients of $\rho_0(z)$. This is legitimate since $z$ runs over all rational conjugacy classes. By~\eqref{s7:coeff} division by $\lambda_{\rho_0}/2$ gives
\begin{equation}\label{s7:test}
 (\beta(\chi_1)_Q-\beta(\chi_2)_Q)(T_{w_C}^m)
        =(-1)^r((\chi_1)_{Q^m}-(\chi_2)_{Q^m})(T_{w_C}).
\end{equation}

\subsubsection{The scalar of the longest element}\label{s7:scalar}
We give a calculation that will also apply in type $\mathsf{E}_8$. Suppose that the longest element $w_C$ is $-1$ and all simple reflections of $C$ are conjugate. Let $N$ be the length of $w_C$ in $C$, let $s$ be a simple reflection of $C$ and suppose the common parameter is $v^{2r}$. On the representation with character $\widetilde{\chi}$ the multiplicity of the eigenvalue $v^{2r}$ of $T_s$ is $(\chi(1)+\chi(s))/2$ by specialisation at $v=1$. The element $T_{w_C}$ is central since conjugation by the longest lift permutes the generators as $w_C$ does. Taking determinants along a reduced expression of $w_C$ gives its scalar
\begin{equation}\label{s7:central}
 \frac{\chi(w_C)}{\chi(1)}\,v^{rN(1+\chi(s)/\chi(1))}.
\end{equation}
Indeed the scalar raised to the power $\chi(1)$ is the product of the $N$ determinants, each equal to $v^{r(\chi(1)+\chi(s))}$ up to sign. The scalar belongs to $K(v)$ since it is the trace divided by the degree. Taking its order at $v=0$ shows that $rN(1+\chi(s)/\chi(1))$ is an integer. After division by the indicated power of $v$ the scalar is a constant root of unity. At $v=1$ it is the scalar of $w_C$, which is a sign since $w_C^2=1$.

In type $\mathsf{E}_7$ we have $N=63$ and $\chi_i(s)=0$ for $i=1,2$ by Section~\ref{s7:exceptional}. The two characters have opposite values at $w_C$, since tensoring by the sign character changes this value and preserves the degree. Thus the two scalars are $v^{63r}$ and $-v^{63r}$ in some order.

It follows that the change of sign preserves this pair and interchanges the two characters precisely when $r$ is odd. The permutation $\chi\mapsto\chi'$ also preserves the pair by~\eqref{s7:res} and the table in Section~\ref{s7:exceptional}. Since $m$ is odd, for $\chi=\chi_1,\chi_2$ the two traces $\chi_Q(T_{w_C}^m)$ and $\chi_{Q^m}(T_{w_C})$ are equal to the same signed value $512\,Q^{63m/2}$. The signs are opposite for the two characters. Hence~\eqref{s7:test} forces $\beta$ to act on the pair as the change of sign of $v$ does. This proves $\chi'=\chi$ in the remaining case and completes the induction for Theorem~\ref{thm:full}.

\subsection{The change of sign of the square root}

\begin{proposition}\label{s7:sign}
Let $W$, $\phi$, $C$ and the permutation $\chi\mapsto\chi^\natural$ be as in Section~\ref{s1:principal}. Then this permutation acts separately on the factors of $C$ corresponding to the orbits of $\phi$ on the components of $W$. On an orbit of size $r$ it is the identity except in the following cases with $r$ odd.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In type $\mathsf{E}_7$ it interchanges the two irreducible characters of degree $512$.
\item In type $\mathsf{E}_8$ it interchanges the two irreducible characters of degree $4096$ with value $512$ at a reflection and the two of that degree with value $-512$ at a reflection.
\end{enumerate}
\end{proposition}

\begin{proof}
The generic characters of a direct product are tensor products, so it suffices to consider one orbit. If $r$ is even the change of sign fixes $v^r$ and hence all characters, since the character values on the standard basis are polynomials in $v^r$.

Suppose $r$ is odd. In rank one and for dihedral groups the calculations in Section~\ref{s7:small} give the assertion. We argue by induction on the rank. If the change of sign fixes all characters of each proper standard parabolic subgroup, then $\chi$ and $\chi^\natural$ have the same restrictions to these subgroups. This follows from the compatibility with restriction proved before~\eqref{s7:res}. Section~\ref{s7:determination} now gives the assertion for the classical types and types $\mathsf{F}_4$ and $\mathsf{E}_6$. In type $\mathsf{E}_7$ it leaves only the pair treated in Section~\ref{s7:scalar}.

In type $\mathsf{E}_8$ the degree and reflection value are unchanged, since the change of sign fixes the two eigenvalues of each generator $T_s$. The table in Section~\ref{s7:exceptional} shows that these two values determine every irreducible character except the four of degree $4096$. Thus every other character is fixed. Here $w_C=-1$ and $N=120$. The exponent in~\eqref{s7:central} is $135r$ for $\chi(s)=512$ and $105r$ for $\chi(s)=-512$. Both exponents are odd. Thus the central scalar changes sign in each case, which forces both interchanges. Specialising at $v=1$ shows that in each pair one character takes the value $4096$ at $-1$ and the other takes the value $-4096$.
\end{proof}


\begin{thebibliography}{99}

\bibitem{BessisGar}
D.~Bessis, \emph{Garside categories, periodic loops and cyclic sets}, arXiv:math/0610778v1, 26~October 2006.

\bibitem{Bessis15}
D.~Bessis, \emph{Finite complex reflection arrangements are $K(\pi,1)$}, Ann. of Math. (2) \textbf{181} (2015), 809--904.

\bibitem{BDM02}
D.~Bessis, F.~Digne and J.~Michel, \emph{Springer theory in braid groups and the Birman--Ko--Lee monoid}, Pacific J. Math. \textbf{205} (2002), 287--309. We use the numbering of arXiv:math/0010254v1, 26~October 2000.

\bibitem{BY13}
R.~Bezrukavnikov and Z.~Yun, \emph{On Koszul duality for Kac--Moody groups}, Represent. Theory \textbf{17} (2013), 1--98.

\bibitem{BDR20}
C.~Bonnaf\'e, O.~Dudas and R.~Rouquier, \emph{Translation by the full twist and Deligne--Lusztig varieties}, J. Algebra \textbf{558} (2020), 129--145.

\bibitem{BR03}
C.~Bonnaf\'e and R.~Rouquier, \emph{Cat\'egories d\'eriv\'ees et vari\'et\'es de Deligne--Lusztig}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{97} (2003), 1--59.

\bibitem{Bourbaki68}
N.~Bourbaki, \emph{Groupes et alg\`ebres de Lie}, chapitres IV, V et VI, Hermann, Paris, 1968.

\bibitem{BrSa72}
E.~Brieskorn and K.~Saito, \emph{Artin-Gruppen und Coxeter-Gruppen}, Invent. Math. \textbf{17} (1972), 245--271.

\bibitem{Broue90}
M.~Brou\'e, \emph{Isom\'etries parfaites, types de blocs, cat\'egories d\'eriv\'ees}, Ast\'erisque \textbf{181--182} (1990), 61--92.

\bibitem{BMM99}
M.~Brou\'e, G.~Malle and J.~Michel, \emph{Towards spetses I}, Transform. Groups \textbf{4} (1999), 157--218.

\bibitem{BMR98}
M.~Brou\'e, G.~Malle and R.~Rouquier, \emph{Complex reflection groups, braid groups, Hecke algebras}, J. Reine Angew. Math. \textbf{500} (1998), 127--190.

\bibitem{BM97}
M.~Brou\'e and J.~Michel, \emph{Sur certains \'el\'ements r\'eguliers des groupes de Weyl et les vari\'et\'es de Deligne--Lusztig associ\'ees}, in \emph{Finite Reductive Groups: Related Structures and Representations} (Luminy, 1994), Progr. Math., vol.~141, Birkh\"auser, Boston, 1997, 73--139.

\bibitem{Car85}
R.~W.~Carter, \emph{Finite Groups of Lie Type. Conjugacy Classes and Complex Characters}, Wiley, Chichester, 1985.

\bibitem{CCPP26}
E.~Chavli, M.~Chlouveraki, G.~Pfeiffer and K.~Psaromiligkos, \emph{The BMM symmetrising trace conjecture holds for all complex reflection groups}, arXiv:2611.21912v2, 23~November 2026.

\bibitem{Atlas85}
J.~H.~Conway, R.~T.~Curtis, S.~P.~Norton, R.~A.~Parker and R.~A.~Wilson, \emph{Atlas of Finite Groups}, Clarendon Press, Oxford, 1985.

\bibitem{Craven12}
D.~A.~Craven, \emph{Perverse equivalences and Brou\'e's conjecture II: the cyclic case}, arXiv:1207.0116v1, 30~June 2012.

\bibitem{Deligne72}
P.~Deligne, \emph{Les immeubles des groupes de tresses g\'en\'eralis\'es}, Invent. Math. \textbf{17} (1972), 273--302.

\bibitem{Deligne73}
P.~Deligne, \emph{La formule de dualit\'e globale}, in \emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas} (SGA~4), tome~3, Expos\'e~XVIII, Lecture Notes in Math. \textbf{305}, Springer, Berlin, 1973, 481--587.

\bibitem{Deligne74}
P.~Deligne, \emph{La conjecture de Weil. I}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{43} (1974), 273--307.

\bibitem{Deligne97}
P.~Deligne, \emph{Action du groupe des tresses sur une cat\'egorie}, Invent. Math. \textbf{128} (1997), 159--175.

\bibitem{DL76}
P.~Deligne and G.~Lusztig, \emph{Representations of reductive groups over finite fields}, Ann. of Math. (2) \textbf{103} (1976), 103--161.

\bibitem{DG17}
F.~Digne and T.~Gobet, \emph{Dual braid monoids, Mikado braids and positivity in Hecke algebras}, Math. Z. \textbf{285} (2017), 215--238. We use the numbering of arXiv:1508.06817v3, 31~March 2016.

\bibitem{DM85}
F.~Digne and J.~Michel, \emph{Fonctions $L$ des vari\'et\'es de Deligne--Lusztig et descente de Shintani}, M\'em. Soc. Math. France (N.S.) \textbf{20} (1985).

\bibitem{DM06}
F.~Digne and J.~Michel, \emph{Endomorphisms of Deligne--Lusztig varieties}, Nagoya Math. J. \textbf{183} (2006), 35--103. An erratum to Theorem~11.1 is available at \url{https://www.lamfa.u-picardie.fr/digne/errata3.pdf}.

\bibitem{DM14}
F.~Digne and J.~Michel, \emph{Parabolic Deligne--Lusztig varieties}, Adv. Math. \textbf{257} (2014), 136--218.

\bibitem{DM20}
F.~Digne and J.~Michel, \emph{Representations of Finite Groups of Lie Type}, second ed., London Math. Soc. Stud. Texts, vol.~95, Cambridge University Press, Cambridge, 2020.

\bibitem{DMR07}
F.~Digne, J.~Michel and R.~Rouquier, \emph{Cohomologie des vari\'et\'es de Deligne--Lusztig}, Adv. Math. \textbf{209} (2007), 749--822.

\bibitem{Dudas13}
O.~Dudas, \emph{Cohomology of Deligne--Lusztig varieties for unipotent blocks of $\mathrm{GL}_n(q)$}, Represent. Theory \textbf{17} (2013), 647--662. We use the numbering of arXiv:1112.5383v1, 22~December 2011.

\bibitem{EteveTr}
A.~Eteve, \emph{Jordan decomposition, categorical traces and Deligne--Lusztig theory}, arXiv:2501.04113v2, 27~August 2026.

\bibitem{EteveGen}
A.~Eteve, \emph{Generic unipotent representations of finite reductive groups}, arXiv:2611.16014v2, 17~November 2026.

\bibitem{EteveDisj}
A.~Eteve, \emph{On the Brou\'e--Digne--Michel conjectures: disjointness of the cohomology groups}, arXiv:2611.16017v3, 22~November 2026.

\bibitem{Etingof17}
P.~Etingof, \emph{Proof of the Brou\'e--Malle--Rouquier conjecture in characteristic zero (after I.~Losev and I.~Marin--G.~Pfeiffer)}, Arnold Math. J. \textbf{3} (2017), 445--449. We use the numbering of arXiv:1606.08456v2, 10~March 2017.

\bibitem{Fujiwara97}
K.~Fujiwara, \emph{Rigid geometry, Lefschetz--Verdier trace formula and Deligne's conjecture}, Invent. Math. \textbf{127} (1997), 489--533.

\bibitem{Garnier23}
O.~Garnier, \emph{Regular theory in complex braid groups}, J. Algebra \textbf{620} (2023), 534--557. We use the numbering of arXiv:2205.06383v3, 20~January 2023.

\bibitem{Garnier26}
O.~Garnier, \emph{Springer categories for regular centralizers in well-generated complex braid groups}, Adv. Math. \textbf{495} (2026), 110971. We use the numbering of arXiv:2306.13022v2, 12~February 2026.

\bibitem{GHLY25}
O.~Garnier, E.~Heng, A.~Licata and O.~Yacobi, \emph{Normalisers of parabolic subgroups of Artin--Tits groups and Tits cone intersections}, arXiv:2509.21915v3, 30~July 2026.

\bibitem{GM20}
M.~Geck and G.~Malle, \emph{The Character Theory of Finite Groups of Lie Type: A Guided Tour}, Cambridge Stud. Adv. Math., vol.~187, Cambridge University Press, Cambridge, 2020.

\bibitem{Godelle03}
E.~Godelle, \emph{Normalisateur et groupe d'Artin de type sph\'erique}, J. Algebra \textbf{269} (2003), 263--274.

\bibitem{Godelle10}
E.~Godelle, \emph{Parabolic subgroups of Garside groups II. Ribbons}, J. Pure Appl. Algebra \textbf{214} (2010), 2044--2062.

\bibitem{Haettel24}
T.~Haettel, \emph{Lattices, injective metrics and the $K(\pi,1)$ conjecture}, Algebr. Geom. Topol. \textbf{24} (2024), 4007--4060. We use the numbering of arXiv:2109.07891v5, 25~October 2023.

\bibitem{IW}
O.~Iyama and M.~Wemyss, \emph{Tits cone intersections and applications}, preprint, available at \url{https://www.maths.gla.ac.uk/~mwemyss/MainFile_for_web.pdf}.

\bibitem{LSfirst}
G.~I.~Lehrer and T.~A.~Springer, \emph{Intersection multiplicities and reflection subquotients of unitary reflection groups I}, in \emph{Geometric Group Theory Down Under} (Canberra, 1996), de Gruyter, Berlin, 1999, 181--193.

\bibitem{LS99}
G.~I.~Lehrer and T.~A.~Springer, \emph{Reflection subquotients of unitary reflection groups}, Canad. J. Math. \textbf{51} (1999), 1175--1193.

\bibitem{vdL83}
H.~van der Lek, \emph{The homotopy type of complex hyperplane complements}, Ph.D. thesis, Katholieke Universiteit te Nijmegen, 1983.

\bibitem{LiuZheng12}
Y.~Liu and W.~Zheng, \emph{Enhanced six operations and base change theorem for higher Artin stacks},\newline
arXiv:1211.5948v4, 17~December 2024.

\bibitem{LiuZheng14}
Y.~Liu and W.~Zheng, \emph{Enhanced adic formalism and perverse $t$-structures for higher Artin stacks},\newline
arXiv:1404.1128v2, 26~September 2017.

\bibitem{Lusztig76}
G.~Lusztig, \emph{Coxeter orbits and eigenspaces of Frobenius}, Invent. Math. \textbf{38} (1976), 101--159.

\bibitem{Lusztig78}
G.~Lusztig, \emph{Representations of Finite Chevalley Groups}, CBMS Reg. Conf. Ser. Math., vol.~39, Amer. Math. Soc., Providence, RI, 1978.

\bibitem{Lusztig84}
G.~Lusztig, \emph{Characters of Reductive Groups over a Finite Field}, Ann. of Math. Stud., vol.~107, Princeton University Press, Princeton, NJ, 1984.

\bibitem{Lusztig15}
G.~Lusztig, \emph{Unipotent representations as a categorical centre}, Represent. Theory \textbf{19} (2015), 211--235.

\bibitem{Opdam98}
E.~M.~Opdam, \emph{Complex reflection groups and fake degrees}, arXiv:math/9808026v1, 5~August 1998.

\bibitem{Paris97}
L.~Paris, \emph{Parabolic subgroups of Artin groups}, J. Algebra \textbf{196} (1997), 369--399.

\bibitem{Paris14}
L.~Paris, \emph{$K(\pi,1)$ conjecture for Artin groups}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{23} (2014), 361--415.

\bibitem{Rickard94}
J.~Rickard, \emph{Finite group actions and \'etale cohomology}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{80} (1994), 81--94.

\bibitem{Rouquier06}
R.~Rouquier, \emph{Categorification of $\mathfrak{sl}_2$ and braid groups}, in \emph{Trends in Representation Theory of Algebras and Related Topics}, Contemp. Math., vol.~406, Amer. Math. Soc., Providence, RI, 2006, 137--167.

\bibitem{Soergel07}
W.~Soergel, \emph{Kazhdan--Lusztig-Polynome und unzerlegbare Bimoduln \"uber Polynomringen}, J. Inst. Math. Jussieu \textbf{6} (2007), 501--525.

\bibitem{Springer74}
T.~A.~Springer, \emph{Regular elements of finite reflection groups}, Invent. Math. \textbf{25} (1974), 159--198.

\bibitem{Steinberg64}
R.~Steinberg, \emph{Differential equations invariant under finite reflection groups}, Trans. Amer. Math. Soc. \textbf{112} (1964), 392--400.

\bibitem{Tits66}
J.~Tits, \emph{Normalisateurs de tores I. Groupes de Coxeter \'etendus}, J. Algebra \textbf{4} (1966), 96--116.

\end{thebibliography}
\end{document}